\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Edmund Landau, Papers on the Prime Number Theorem, the Prime Ideal Theorem and Class Numbers, 1903–1918. Original text with an AI translation into English},
pdfsubject={Four papers by Edmund Landau: a new proof of the prime number theorem and the first proof of the prime ideal theorem (1903), solved and unsolved problems on the distribution of the prime numbers and the Riemann zeta function (Cambridge address of 1912), and two papers on the class number of imaginary quadratic fields (1918), in German with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Edmund Landau},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Landau-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Landau}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Landau}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}

\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\UnitName{or}{1}{1\enspace Primzahlsatz und Primidealsatz}
\UnitName{or}{2}{2\enspace Gelöste und ungelöste Probleme}
\UnitName{or}{3}{3\enspace Zahlkörper mit gleicher Klassenzahl}
\UnitName{or}{4}{4\enspace Über die Klassenzahl}
\UnitName{en}{1}{1\enspace Prime number and prime ideal theorem}
\UnitName{en}{2}{2\enspace Solved and unsolved problems}
\UnitName{en}{3}{3\enspace Fields with the same class number}
\UnitName{en}{4}{4\enspace On the class number}

\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{Edmund Landau}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1903 to 1918}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Edmund Landau}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Four Papers on Prime Numbers, Prime Ideals and Class Numbers\par}
\vskip 3.5mm
\noindent{\large\color{Ink}with the address of 1912 on solved and unsolved problems\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large In 1903 Landau found a proof of the prime number theorem that needs very little about the zeta function, and it gave him the prime ideal theorem as well. In 1912 he told the congress in Cambridge what was known about the prime numbers, and closed with four questions that he held to be out of reach. They still are.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{German}
\ReadingChoice{en-1}{English translation}{AI translation of all four papers}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{en-1}{A new proof of the prime number theorem (1903)}\par\smallskip
\Go{en-2}{Solved and unsolved problems (1912)}\par\smallskip
\Go{en-3}{Fields with the same class number (1918)}\par\smallskip
\Go{en-4}{The class number of quadratic fields (1918)}\par
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\URow{1}{1}{Neuer Beweis des Primzahlsatzes und Beweis des Primidealsatzes}{A New Proof of the Prime Number Theorem and a Proof of the Prime Ideal Theorem}{\emph{Math.\ Ann.} 56 (1903), pp.~645--670}
\URow{2}{2}{Gelöste und ungelöste Probleme aus der Theorie der Primzahlverteilung und der Riemannschen Zetafunktion}{Solved and Unsolved Problems in the Theory of the Distribution of the Prime Numbers and of the Riemann Zeta Function}{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 21 (1912), pp.~208--228}
\URow{3}{3}{Über imaginär-quadratische Zahlkörper mit gleicher Klassenzahl}{On Imaginary Quadratic Number Fields with the Same Class Number}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1918), pp.~277--284}
\URow{4}{4}{Über die Klassenzahl imaginär-quadratischer Zahlkörper}{On the Class Number of Imaginary Quadratic Number Fields}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1918), pp.~285--295}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Landau-or-1,level=0]{AI-transcribed original text}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Primzahlsatz und Primidealsatz (1903)}
\Source{\emph{Math.\ Ann.} 56 (1903), pp.~645--670}
\PaperTitle{\NFolio{LA03}{645}Neuer Beweis des Primzahlsatzes und Beweis des Primidealsatzes.}
\Center{Von}
\Center{\Name{Edmund Landau} in Berlin.}
\Head{\HeadMark{1-h2}{Erster Teil. Neuer Beweis des Primzahlsatzes. Einleitung}Erster Teil.\NL Neuer Beweis des Primzahlsatzes.\NL Einleitung.}
Der „Primzahlsatz“\Fn{Diese Benennung entnehme ich der Dissertation von Herrn von \Sp{Schaper}: „Über die Theorie der \Sp{Hadamard}schen Funktionen und ihre Anwendung auf das Problem der Primzahlen“, Göttingen, 1898, S. 58.} lautet: \emph{Wenn \(\pi(x)\) die Anzahl der Primzahlen \(\leqq x\) bezeichnet, so ist}\Fn{\(f(x)\sim g(x)\) soll bedeuten, daß \(\frac{f(x)}{g(x)}\) für positive unendlich wachsende \(x\) sich einem Grenzwerte nähert, und daß dieser Grenzwert gleich 1 ist.}
\[\pi(x)\sim Li(x)=\lim_{\delta=0}\left(\int\limits_{0}^{1-\delta}\frac{dx}{\log x}+\int\limits_{1+\delta}^{x}\frac{dx}{\log x}\right)\sim\int\limits_{2}^{x}\frac{dx}{\log x}\tag{1}\]
\emph{oder, was dasselbe besagt,}
\[\pi(x)\sim\frac{x}{\log x}.\tag{2}\]
Er folgt bekanntlich\Fn{Vergl. die Anmerkung Herrn \Sp{de la Vallée-Poussins} am Schlusse der Arbeit Herrn von \Sp{Mangoldts}: „Über eine Anwendung der \Sp{Riemann}schen Formel für die Anzahl der Primzahlen unter einer gegebenen Grenze“, Journal für die reine und angewandte Mathematik, Bd. 119, 1898, S. 70.} unmittelbar aus dem Satze: \emph{Wenn \(\vartheta(x)\) die Summe der natürlichen Logarithmen aller Primzahlen \(\leqq x\) bezeichnet, so ist}
\[\EqKey{or-eq-3-3}\vartheta(x)=\sum_{p\leqq x}\log p\sim x.\tag{3}\]
Der Nachweis dieser asymptotischen Gleichung ist zum ersten Male von den Herren \Sp{Hadamard}\Fn{„Sur la distribution des zéros de la fonction \(\zeta(s)\) et ses conséquences arithmétiques“, Bulletin de la société mathématique de France, Bd. 24, 1896, S. 199--220.} und \Sp{de la Vallée-Poussin}\Fn{„Recherches analytiques sur la théorie des nombres premiers“, Annales de la société scientifique de Bruxelles, Bd. 20, Teil 2, S. 183--256.} unabhängig \NFolio{LA03}{646}geführt worden, unter Benutzung der \Sp{Hadamard}schen Theorie der ganzen transcendenten Funktionen und der Anwendungen, welche vordem Herr \Sp{Hadamard}\Fn{„Étude sur les propriétés des fonctions entières et en particulier d'une fonction considérée par \Sp{Riemann}“, Journal de mathématiques pures et appliquées, Ser. 4, Bd. 9, 1893, S. 210--215.} selbst von seinen neuen funktionentheoretischen Sätzen (insbesondere von den Beziehungen zwischen dem Geschlecht einer ganzen transcendenten Funktion und der Größe ihrer Koeffizienten) auf die \Sp{Riemann}sche \(\zeta\)-Funktion gemacht hatte.

Es ist mir nun gelungen, für den Satz \Go{or-eq-3-3}{(3)} und damit für den Primzahlsatz einen Beweis zu finden, der von der Theorie der \Sp{Hadamard}schen Funktionen vollkommen unabhängig ist; er soll im Folgenden dargelegt werden. Zwar wende ich auch die grundlegenden Sätze aus der Theorie der Funktionen komplexen Argumentes an (z. B. den Integralsatz von \Sp{Cauchy}) und bediene mich auch der \Sp{Riemann}schen \(\zeta\)-Funktion; von dieser kommen aber nur die elementarsten Eigenschaften zur Anwendung. Insbesondere mache ich nicht Gebrauch davon, daß \((s-1)\zeta(s)\) eine ganze transcendente Funktion ist, die mit einer geraden ganzen Funktion \(\xi(z)\) vom Geschlechte 0 in \(z^{2}\) zusammenhängt; ich gebrauche überhaupt nicht die Tatsache, daß \(\zeta(s)\) links von der Achse des Imaginären existiert und ziehe alle Schlüsse aus den für \(\mathfrak{R}(s)>1\) giltigen Gleichungen\Fn{Vergl. \Sp{Riemann}, „Über die Anzahl der Primzahlen unter einer gegebenen Grösse“, Monatsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1859, S. 671--672; Werke, 2. Aufl., 1892, S. 145.}
\[\EqKey{or-eq-4-4}\zeta(s)=\sum_{n=1}^{\infty}\frac{1}{n^{s}},\tag{4}\]
\[\EqKey{or-eq-4-5}\zeta(s)=\prod_{p}\frac{1}{1-\frac{1}{p^{s}}},\tag{5}\]
(wo \(p\) alle Primzahlen durchläuft) und aus der für \(\mathfrak{R}(s)>0\) giltigen Gleichung\Fn{Vergl. z. B. Jensen, „Sur la fonction \(\zeta(s)\) de \Sp{Riemann}“, Comptes rendus hebdomadaires des séances de l'académie des sciences, Paris, Bd. 104, 1887, S. 1156.}
\[\EqKey{or-eq-4-6}\zeta(s)=1+\frac{1}{s-1}+\sum_{n=1}^{\infty}\left(\frac{1}{s-1}\left(\frac{1}{(n+1)^{s-1}}-\frac{1}{n^{s-1}}\right)+\frac{1}{(n+1)^{s}}\right);\tag{6}\]
\Go{or-eq-4-6}{(6)} lehrt, daß \(\zeta(s)\) rechts von der Achse des Imaginären eine eindeutige analytische Funktion mit dem Pole erster Ordnung \(s=1\) als einziger singulärer Stelle ist, und \Go{or-eq-4-5}{(5)} ergibt, daß rechts von \(\mathfrak{R}(s)=1\) die Funktion \(\zeta(s)\) keine Nullstelle besitzt. Außerdem haben die Herren \Sp{Hadamard}\Fn{„Sur la distribution etc.“, S. 200--202.} \NFolio{LA03}{647}und \Sp{de la Vallée-Poussin}\Fn{l. c., S. 220--242 und 395--397.} aus \Go{or-eq-4-5}{(5)} bewiesen, daß die \(\zeta\)-Funktion auf der Geraden \(\mathfrak{R}(s)=1\) keine Nullstelle hat; Herr \Sp{Mertens}\Fn{„Über eine Eigenschaft der \Sp{Riemann}schen \(\zeta\)-Funktion“, Sitzungsberichte der Kaiserlichen Akademie der Wissenschaften in Wien, Bd. 107, Abth. \(2^{\text{a}}\), 1898, S. 1431--1436.} hat jene Methode dahin weiter ausgebildet, daß sie für \(|\zeta(1+ti)|\) eine untere Schranke liefert, in Gestalt einer wesentlich positiven Funktion von \(t\). Ausschließlich auf Grund von \Go{or-eq-4-4}{(4)}, \Go{or-eq-4-5}{(5)} und \Go{or-eq-4-6}{(6)} habe ich\Fn{„Über die zu einem algebraischen Zahlkörper gehörige Zetafunktion und die Ausdehnung der \Sp{Tschebyschef}schen Primzahlentheorie auf das Problem der Verteilung der Primideale“, Journal für die reine und angewandte Mathematik, Bd. 125, 1902, S. 98.} jüngst durch weiteres Verfolgen jenes Gedankens den (durch die neuesten, auf der Theorie der \Sp{Hadamard}schen Funktionen basierenden Untersuchungen Herrn \Sp{de la Vallée-Poussins}\Fn{„Sur la fonction \(\zeta(s)\) de \Sp{Riemann} et le nombre des nombres premiers inférieurs à une limite donnée“, Mémoires couronnés et autres mémoires publiés par l'academie\Sic{1} royale de Belgique, Bd. 59, 1899, S. 37.} bereits bekannten) Satz hergeleitet:

\emph{Es gibt eine positive Konstante \(B\), so daß rechts von der Kurve}
\[\EqKey{or-eq-5-7}\left\{\begin{aligned}\sigma&=1-\frac{B}{(\log(3+t))^{9}}\quad\text{\emph{für}}\quad t\geqq 0,\\ \sigma&=1-\frac{B}{(\log(3-t))^{9}}\quad\text{\emph{für}}\quad t\leqq 0\end{aligned}\right.\tag{7}\]
\emph{die \(\zeta\)-Funktion keine Nullstelle \(s=\sigma+ti\) besitzt.}

Ich will zunächst den Beweis, den ich a. a. O. hierfür angegeben habe, in \Go{or-1-s1}{§§ 1}--\Go{or-1-s2}{2} reproduzieren, einerseits um den neuen Beweis des Primzahlsatzes hier vollständig auszuführen, andererseits, weil für den vorliegenden Zweck einige Hilfsbetrachtungen weiter zu verfolgen sind, als a. a. O. nötig war. Es ist nämlich von großer Wichtigkeit für das Folgende, daß sich der Satz vom Nichtverschwinden der Funktion \(\zeta(s)\) in dem Teil der Ebene rechts von der Kurve \Go{or-eq-5-7}{(7)} mit elementaren Mitteln dahin verschärfen läßt, daß nachgewiesen\Fn{Von dem Stück \(0\leqq t\leqq 10\) genügt es für das Folgende, zu wissen, daß \(\zeta(1+ti)\) nicht verschwindet, und auf negative \(t\) lassen sich zum Schluß wegen \[|\zeta(\sigma+ti)|=|\zeta(\sigma-ti)|,\quad |\zeta'(\sigma+ti)|=|\zeta'(\sigma-ti)|\] alle Ungleichungen ohne weiteres übertragen.} wird:

\emph{Es gibt zwei positive Konstanten \(b\), \(c\), sodaß für}
\[s=\sigma+ti,\quad t\geqq 10,\quad 1-\frac{b}{\log^{9}t}\leqq\sigma\leqq 2\]
\[\EqKey{or-eq-7-8}\left|\frac{\zeta'(s)}{\zeta(s)}\right|<c\log^{9}t\tag{8}\]
\emph{ist.}

\NFolio{LA03}{648}\Go{or-eq-7-8}{(8)} ist, wie vorweg erwähnt sei, darum eine wesentliche Stütze meines Beweises des Primzahlsatzes, weil auf der rechten Seite eine Funktion steht, welche für \(t=\infty\) so schwach unendlich wird, daß das über die Kurve \(\sigma=1-\frac{b}{\log^{9}t}\) erstreckte Integral
\[\int\limits_{1-\frac{b}{\log^{9}10}+10i}^{1+\infty i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds\quad(x>0)\]
einen Sinn hat.

\Head{\SecKey{1-s1}§ 1.}
Aus \Go{or-eq-4-5}{(5)} folgt für \(\mathfrak{R}(s)>1\)
\[\begin{aligned}\log\zeta(s)=\log\prod_{p}\frac{1}{1-\frac{1}{p^{s}}}&=-\sum_{p}\log\left(1-\frac{1}{p^{s}}\right)\\ &=\sum_{p}\frac{1}{p^{s}}+\frac{1}{2}\sum_{p}\frac{1}{p^{2s}}+\frac{1}{3}\sum_{p}\frac{1}{p^{3s}}+\cdots\\ &=\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1}{p^{ms}},\end{aligned}\]
also für \(\varepsilon>0\), \(t\gtreqqless 0\)
\[\begin{aligned}2\log\zeta(1+\varepsilon+ti)&=2\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1}{p^{m(1+\varepsilon+ti)}},\\ 2\log\zeta(1+\varepsilon-ti)&=2\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1}{p^{m(1+\varepsilon-ti)}},\\ 4\log\zeta(1+\varepsilon)&=4\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1}{p^{m(1+\varepsilon)}},\end{aligned}\]
also durch Addition
\[4\log|\zeta(1+\varepsilon+ti)|+4\log\zeta(1+\varepsilon)=\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{4(1+\cos(mt\log p))}{p^{m(1+\varepsilon)}}\]
und daher wegen
\[4(1+\cos\alpha)\geqq 2(1+\cos\alpha)(1-\cos\alpha)=2-2\cos^{2}\alpha=1-\cos 2\alpha\]
\NFolio{LA03}{649}\[\begin{aligned}4\log|\zeta(1+\varepsilon+ti)|+4\log\zeta(1+\varepsilon)&\geqq\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1-\cos(2mt\log p)}{p^{m(1+\varepsilon)}}\\ &=\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1}{p^{m(1+\varepsilon)}}-\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{\cos(2mt\log p)}{p^{m(1+\varepsilon)}}\\ &=\log\zeta(1+\varepsilon)-\log|\zeta(1+\varepsilon+2ti)|,\end{aligned}\]
\[4\log|\zeta(1+\varepsilon+ti)|\geqq-3\log\zeta(1+\varepsilon)-\log|\zeta(1+\varepsilon+2ti)|,\]
\[|\zeta(1+\varepsilon+ti)|\geqq\frac{1}{\left(\zeta(1+\varepsilon)\right)^{\frac{3}{4}}|\zeta(1+\varepsilon+2ti)|^{\frac{1}{4}}}.\]
Da für \(0<\varepsilon\leqq 1\)
\[\zeta(1+\varepsilon)=\sum_{n=1}^{\infty}\frac{1}{n^{1+\varepsilon}}<1+\int\limits_{1}^{\infty}\frac{du}{u^{1+\varepsilon}}=1+\frac{1}{\varepsilon}\leqq\frac{1}{\varepsilon}+\frac{1}{\varepsilon}=\frac{2}{\varepsilon}\]
ist, erhält man
\[\EqKey{or-eq-10-9}|\zeta(1+\varepsilon+ti)|\geqq\frac{\varepsilon^{\frac{3}{4}}}{2^{\frac{3}{4}}|\zeta(1+\varepsilon+2ti)|^{\frac{1}{4}}}\FnM{or1}\quad\left(0<\varepsilon\leqq 1, t\gtreqqless 0\right).\tag{9}\]\FnT{or1}{Bis hierher folge ich genau den Entwickelungen von Herrn \Sp{Mertens}. Übrigens folgt aus (9) das Nichtverschwinden von \(\zeta(1+ti)\) für \(t\gtrless 0\) darum, weil nach (9) der Quotient \(\frac{|\zeta(1+\varepsilon+ti)|}{\varepsilon}\) für \(\varepsilon=0\) unendlich wird.}

\Head{\SecKey{1-s2}§ 2.}
Wegen
\[\frac{1}{s-1}\left(\frac{1}{(n+1)^{s-1}}-\frac{1}{n^{s-1}}\right)+\frac{1}{(n+1)^{s}}=-s\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}\]
kann \Go{or-eq-4-6}{(6)} auch so geschrieben werden\Fn{In dieser Form stellt Herr \Sp{de la Vallée-Poussin} in seiner Arbeit „Démonstration simplifiée du théorème de \Sp{Dirichlet} sur la progression arithmétique“ (Mémoires couronnés et autres mémoires publiés par l'académie royale de Belgique, Bd. 53, 1896, S. 7) die \(\zeta\)-Funktion für \(\mathfrak{R}(s)>0\) dar; vergl. auch seine „Recherches etc.“, S. 185.}:
\[\zeta(s)=1+\frac{1}{s-1}-s\sum_{n=1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}\quad(\mathfrak{R}(s)>0).\]
Ich werde eine gemischte Schreibweise anwenden:
\NFolio{LA03}{650}\[\begin{aligned}\zeta(s)&=1+\frac{1}{s-1}+\sum_{n=1}^{m}\left(\frac{1}{s-1}\left(\frac{1}{(n+1)^{s-1}}-\frac{1}{n^{s-1}}\right)+\frac{1}{(n+1)^{s}}\right)-s\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}\\ &=1+\frac{1}{s-1}+\frac{1}{s-1}\left(\frac{1}{(m+1)^{s-1}}-1\right)+\sum_{n=1}^{m}\frac{1}{(n+1)^{s}}-s\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}},\end{aligned}\]
\[\EqKey{or-eq-12-10}\zeta(s)=\frac{1}{s-1}\frac{1}{(m+1)^{s-1}}+\sum_{n=1}^{m+1}\frac{1}{n^{s}}-s\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}},\tag{10}\]
wo die Verfügung über die ganze Zahl \(m\) vorbehalten bleibt. Aus \Go{or-eq-12-10}{(10)} ergibt sich durch Differentiation:
\[\EqKey{or-eq-12-11}\left\{\begin{aligned}\zeta'(s)=&-\frac{1}{(s-1)^{2}}\frac{1}{(m+1)^{s-1}}-\frac{1}{s-1}\frac{\log(m+1)}{(m+1)^{s-1}}-\sum_{n=1}^{m+1}\frac{\log n}{n^{s}}\\ &-\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}+s\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\log(n+u)\,du}{(n+u)^{s+1}}.\end{aligned}\right.\tag{11}\]

Aus \Go{or-eq-12-10}{(10)} folgt für \(s=1+\varepsilon+2ti\), \(0\leqq\varepsilon\leqq 1\), \(t>0\):
\[\begin{aligned}|\zeta(1+\varepsilon+2ti)|&\leqq\frac{1}{|\varepsilon+2ti|}\frac{1}{|(m+1)^{\varepsilon+2ti}|}+\sum_{n=1}^{m+1}\frac{1}{|n^{1+\varepsilon+2ti}|}\\ &\quad+|1+\varepsilon+2ti|\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{|(n+u)^{2+\varepsilon+2ti}|}\\ &<\frac{1}{2t}\frac{1}{(m+1)^{\varepsilon}}+\sum_{n=1}^{m+1}\frac{1}{n^{1+\varepsilon}}+(1+\varepsilon+2t)\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{2+\varepsilon}}\\ &<\frac{1}{2t}+\sum_{n=1}^{m+1}\frac{1}{n}+(2+2t)\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{n^{2}}\\ &=\frac{1}{2t}+\frac{1}{m+1}+\sum_{n=1}^{m}\frac{1}{n}+(1+t)\sum_{n=m+1}^{\infty}\frac{1}{n^{2}}\\ &<\frac{1}{2t}+\frac{1}{m+1}+\left(\log m+\frac{3}{5}+\frac{1}{2m}\right)+(1+t)\sum_{n=m+1}^{\infty}\left(\frac{1}{n-1}-\frac{1}{n}\right)\\ &<\frac{1}{2t}+\frac{1}{m}+\log m+\frac{3}{5}+\frac{1}{2m}+(1+t)\frac{1}{m}.\end{aligned}\] \NFolio{LA03}{651}Ich nehme nun \(t\geqq 10\) an, setze \(m=[t]\), d. h. gleich der größten ganzen Zahl \(\leqq t\) und erhalte wegen \(\frac{t}{m}=\frac{t}{[t]}<\frac{t}{t-1}\leqq\frac{t}{t-\frac{1}{10}t}=\frac{10}{9}\)
\[|\zeta(1+\varepsilon+2ti)|<\frac{1}{20}+\frac{1}{10}+\log t+\frac{3}{5}+\frac{1}{20}+\frac{1}{10}+\frac{10}{9}<\log t+\frac{21}{10},\]
\[\EqKey{or-eq-13-12}|\zeta(1+\varepsilon+2ti)|<2\log t\FnM{or2}\quad(0\leqq\varepsilon\leqq 1, t\geqq 10).\tag{12}\]\FnT{or2}{Es hat für das Folgende kein Interesse, die in den Ungleichungen auftretenden Konstanten tunlichst klein bezw. groß zu wählen; wesentlich sind nur die Größenordnungen der auftretenden Vergleichsfunktionen. Daß für \(\mathfrak{R}(s)=1\) \(\zeta(s)\) nicht stärker als von der Größenordnung \(\log t\) unendlich werden kann, ist übrigens schon durch Herrn \Sp{Mellin} bekannt („Eine Formel für den Logarithmus transcendenter Funktionen von endlichem Geschlecht“, Acta societatis scientiarum Fennicae, Bd. 29, No. 4, 1900, S. 48--49).}

Ferner soll aus \Go{or-eq-12-11}{(11)} für \(|\zeta'(1+\varepsilon+ti)|\) eine obere Schranke hergeleitet werden; hierbei lasse ich aber auch gewisse negative \(\varepsilon\) zu, d. h. gewisse \(s\) mit reellem Teil \(<1\), indem ich \(t\) und \(\varepsilon\) in \(s=1+\varepsilon+ti\) den Ungleichungen
\[\EqKey{or-eq-14-13}t\geqq 10,\quad -\frac{1}{\log t}\leqq\varepsilon\leqq 1\tag{13}\]
unterwerfe. Dann liefert \Go{or-eq-12-11}{(11)}
\[\begin{aligned}|\zeta'(1+\varepsilon+ti)|&\leqq\frac{1}{|\varepsilon+ti|^{2}}\frac{1}{|(m+1)^{\varepsilon+ti}|}+\frac{1}{|\varepsilon+ti|}\frac{\log(m+1)}{|(m+1)^{\varepsilon+ti}|}\\ &\quad+\sum_{n=1}^{m+1}\frac{\log n}{|n^{1+\varepsilon+ti}|}+\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{|(n+u)^{2+\varepsilon+ti}|}+|1+\varepsilon+ti|\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\log(n+u)\,du}{|(n+u)^{2+\varepsilon+ti}|}\\ &<\frac{1}{t^{2}}\frac{1}{(m+1)^{\varepsilon}}+\frac{1}{t}\frac{\log(m+1)}{(m+1)^{\varepsilon}}+\sum_{n=1}^{m+1}\frac{\log n}{n^{1+\varepsilon}}+\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{n^{2+\varepsilon}}\\ &\quad+(1+\varepsilon+t)\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\log(n+1)\,du}{n^{2+\varepsilon}}\\ &<\frac{1}{t^{2}}\frac{1}{(m+1)^{-\frac{1}{\log t}}}+\frac{1}{t}\frac{\log(m+1)}{(m+1)^{-\frac{1}{\log t}}}+\sum_{n=1}^{m+1}\frac{\log n}{n^{1-\frac{1}{\log t}}}\\ &\quad+\frac{1}{2}\sum_{n=m+1}^{\infty}\frac{1}{n^{2+\varepsilon}}+(2+t)\frac{1}{2}\sum_{n=m+1}^{\infty}\frac{\log(n+1)}{n^{2-\frac{1}{\log t}}}\end{aligned}\]
\NFolio{LA03}{652}\[\EqKey{or-eq-14-14}\left\{\begin{aligned}&<\frac{1}{t^{2}}(m+1)^{\frac{1}{\log t}}+\frac{1}{t}\log(m+1)(m+1)^{\frac{1}{\log t}}+\log(m+1)\sum_{n=1}^{m+1}\frac{1}{n^{1-\frac{1}{\log t}}}\\ &\quad+\frac{1}{2}\sum_{n=m+1}^{\infty}\frac{1}{n^{\frac{3}{2}}}+\left(1+\frac{t}{2}\right)\sum_{n=m+1}^{\infty}\frac{\log(n+1)}{n^{2-\frac{1}{\log t}}}.\end{aligned}\right.\tag{14}\]
Hierin ist für jede positive ganze Zahl \(m\)
\[\sum_{n=1}^{m+1}\frac{1}{n^{1-\frac{1}{\log t}}}<1+\int\limits_{1}^{m+1}\frac{du}{u^{1-\frac{1}{\log t}}}=1+\log t\left((m+1)^{\frac{1}{\log t}}-1\right),\]
\[\sum_{n=m+1}^{\infty}\frac{1}{n^{\frac{3}{2}}}<\int\limits_{m}^{\infty}\frac{du}{u^{\frac{3}{2}}}=\frac{2}{\sqrt{m}}\leqq 2\]
und
\[\begin{aligned}\sum_{n=m+1}^{\infty}\frac{\log(n+1)}{n^{2-\frac{1}{\log t}}}&<\int\limits_{m}^{\infty}\frac{\log(u+1)}{u^{2-\frac{1}{\log t}}}\FnM{or3}du<\int\limits_{m}^{\infty}\frac{\log u+\frac{1}{u}}{u^{2-\frac{1}{\log t}}}du\\ &=\frac{\log m}{\left(1-\frac{1}{\log t}\right)m^{1-\frac{1}{\log t}}}+\frac{1}{\left(1-\frac{1}{\log t}\right)^{2}m^{1-\frac{1}{\log t}}}+\frac{1}{\left(2-\frac{1}{\log t}\right)m^{2-\frac{1}{\log t}}}\\ &<\frac{\log m\cdot m^{\frac{1}{\log t}}}{\left(1-\frac{1}{2}\right)m}+\frac{m^{\frac{1}{\log t}}}{\left(1-\frac{1}{2}\right)^{2}m}+\frac{m^{\frac{1}{\log t}}}{\left(2-\frac{1}{2}\right)m^{2}}\\ &=\frac{2\log m\cdot m^{\frac{1}{\log t}}}{m}+\frac{4m^{\frac{1}{\log t}}}{m}+\frac{2m^{\frac{1}{\log t}}}{3m^{2}}.\end{aligned}\]\FnT{or3}{Die Funktion \(\frac{\log(u+1)}{u^{\nu}}\) nimmt tatsächlich \(\left(\text{für }\nu=2-\frac{1}{\log t}>1\right)\) monoton mit wachsendem \(u\) für \(u\geqq 1\) ab, da \(\frac{d}{du}\frac{\log(u+1)}{u^{\nu}}=\frac{1}{u^{\nu}(u+1)}-\frac{\nu\log(u+1)}{u^{\nu+1}}=\frac{1}{u^{\nu+1}}\left(\frac{u}{u+1}-\nu\log(u+1)\right)<\frac{1}{u^{\nu+1}}\left(\frac{u}{u+1}-\log(u+1)\right)\), also für \(1\leqq u\leqq 2\) kleiner als \(\frac{1}{u^{\nu+1}}\left(\frac{2}{3}-\log 2\right)<0\) und für \(u\geqq 2\) kleiner als \(\frac{1}{u^{\nu+1}}(1-\log 3)<0\) ist.}
Aus \Go{or-eq-14-14}{(14)} folgt also, wenn \(t\) und \(\varepsilon\) den Ungleichungen \Go{or-eq-14-13}{(13)} genügen,
\NFolio{LA03}{653}\[\begin{aligned}|\zeta'(1+\varepsilon+ti)|&<\frac{1}{t^{2}}(m+1)^{\frac{1}{\log t}}+\frac{1}{t}\log(m+1)(m+1)^{\frac{1}{\log t}}+\log(m+1)\\ &\quad+\log(m+1)\log t\left((m+1)^{\frac{1}{\log t}}-1\right)+1\\ &\quad+\left(1+\frac{t}{2}\right)\left(\frac{2\log m\cdot m^{\frac{1}{\log t}}}{m}+\frac{4m^{\frac{1}{\log t}}}{m}+\frac{2m^{\frac{1}{\log t}}}{3m^{2}}\right).\end{aligned}\]
Hierin setze ich \(m=[t]-1\) und erhalte wegen \(m+1=[t]\leqq t\), \(m>t-2\geqq t-\frac{t}{5}=\frac{4}{5}t\)
\[\begin{aligned}|\zeta'(1+\varepsilon+ti)|&<\frac{1}{t^{2}}t^{\frac{1}{\log t}}+\frac{1}{t}\log t\cdot t^{\frac{1}{\log t}}+\log t+\log^{2}t\,(t^{\frac{1}{\log t}}-1)+1\\ &\quad+\left(1+\frac{t}{2}\right)\left(\frac{2\log t\cdot t^{\frac{1}{\log t}}}{\frac{4}{5}t}+\frac{4t^{\frac{1}{\log t}}}{\frac{4}{5}t}+\frac{2t^{\frac{1}{\log t}}}{3\cdot\frac{16}{25}t^{2}}\right),\end{aligned}\]
also wegen
\[t^{\frac{1}{\log t}}=e^{\log t\cdot\frac{1}{\log t}}=e\]
\[\begin{aligned}|\zeta'(1+\varepsilon+ti)|&<\frac{e}{t^{2}}+\frac{e\log t}{t}+\log t+(e-1)\log^{2}t+1\\ &\quad+\left(1+\frac{t}{2}\right)\left(\frac{5e\log t}{2t}+\frac{5e}{t}+\frac{25e}{24t^{2}}\right)\\ &<\frac{e}{100}+\frac{e}{10}\log t+\log t+1{,}8\log^{2}t+1\\ &\quad+\left(\frac{1}{t}+\frac{1}{2}\right)\left(\frac{5e}{2}\log t+5e+\frac{5}{48}e\right)\\ &<0{,}03+0{,}3\log t+\log t+1{,}8\log^{2}t+1+0{,}6(7\log t+14)\\ &=9{,}43+5{,}5\log t+1{,}8\log^{2}t\\ &<1{,}8\log^{2}t+2{,}4\log^{2}t+1{,}8\log^{2}t,\end{aligned}\]
\[\EqKey{or-eq-14-15}|\zeta'(1+\varepsilon+ti)|<6\log^{2}t\quad\left(t\geqq 10,-\frac{1}{\log t}\leqq\varepsilon\leqq 1\right).\tag{15}\]

Für diese Wertepaare \(\varepsilon\), \(t\) ist also wegen
\[\zeta(1+\varepsilon+ti)-\zeta(1+ti)=\int\limits_{1+ti}^{1+\varepsilon+ti}\zeta'(s)ds=\int\limits_{1}^{1+\varepsilon}\zeta'(\sigma+ti)d\sigma,\]
da \(\sigma\) während des geradlinigen Integrationsweges jedenfalls zwischen \(1-\frac{1}{\log t}\) und 2 gelegen ist, nach \Go{or-eq-14-15}{(15)}
\[|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\leqq\int\limits_{1}^{1+\varepsilon}|\zeta'(\sigma+ti)|\,|d\sigma|\leqq 6\log^{2}t\int\limits_{1}^{1+\varepsilon}|d\sigma|,\]
\[|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\leqq 6|\varepsilon|\log^{2}t=6\operatorname{sign}\varepsilon\cdot\varepsilon\log^{2}t,\] \NFolio{LA03}{654}also, \(t\geqq 10\) angenommen,
\[\EqKey{or-eq-15-16}\text{für }0\leqq\varepsilon\leqq 1\quad|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\leqq 6\varepsilon\log^{2}t,\tag{16}\]
\[\EqKey{or-eq-15-17}\text{für }0\leqq\eta\leqq\frac{1}{\log t}\quad|\zeta(1-\eta+ti)-\zeta(1+ti)|\leqq 6\eta\log^{2}t.\tag{17}\]

\Go{or-eq-10-9}{(9)} ergibt in Verbindung mit \Go{or-eq-13-12}{(12)} und \Go{or-eq-15-16}{(16)} für \(0<\varepsilon\leqq 1\), \(t\geqq 10\)
\[\begin{aligned}|\zeta(1+ti)|&\geqq|\zeta(1+\varepsilon+ti)|-|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\\ &\geqq\frac{\varepsilon^{\frac{3}{4}}}{2^{\frac{3}{4}}|\zeta(1+\varepsilon+2ti)|^{\frac{1}{4}}}-|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\\ &>\frac{\varepsilon^{\frac{3}{4}}}{2^{\frac{3}{4}}(2\log t)^{\frac{1}{4}}}-6\varepsilon\log^{2}t,\end{aligned}\]
\[\EqKey{or-eq-16-18}|\zeta(1+ti)|>\frac{\varepsilon^{\frac{3}{4}}}{2\log^{\frac{1}{4}}t}(1-12\varepsilon^{\frac{1}{4}}\log^{\frac{9}{4}}t).\tag{18}\]

Wird in \Go{or-eq-16-18}{(18)}
\[\varepsilon=\left(\frac{1}{2\cdot 12\log^{\frac{9}{4}}t}\right)^{4}=\frac{1}{24^{4}\log^{9}t}\]
gesetzt, was tatsächlich zwischen 0 und 1 liegt, so ergibt sich für \(|\zeta(1+ti)|\) die wesentlich positive untere Schranke
\[|\zeta(1+ti)|>\frac{\varepsilon^{\frac{3}{4}}}{2\log^{\frac{1}{4}}t}\left(1-\frac{1}{2}\right)=\frac{\varepsilon^{\frac{3}{4}}}{4\log^{\frac{1}{4}}t}=\frac{1}{4\cdot 24^{3}\log^{\frac{27}{4}}t\cdot\log^{\frac{1}{4}}t},\]
\[\EqKey{or-eq-17-19}|\zeta(1+ti)|>\frac{1}{10^{5}\log^{7}t}\quad(t\geqq 10).\tag{19}\]

Aus \Go{or-eq-15-17}{(17)} und \Go{or-eq-17-19}{(19)} folgt also für \(0\leqq\eta\leqq\frac{1}{10^{6}\log^{9}t}\)
\[|\zeta(1-\eta+ti)|\geqq|\zeta(1+ti)|-|\zeta(1-\eta+ti)-\zeta(1+ti)|>\frac{1}{10^{5}\log^{7}t}-\frac{6\log^{2}t}{10^{6}\log^{9}t},\]
\[|\zeta(1-\eta+ti)|>\frac{1}{10^{6}\log^{7}t},\]
und daraus in Verbindung mit der in \Go{or-eq-14-15}{(15)} enthaltenen Ungleichung
\[|\zeta'(1-\eta+ti)|<6\log^{2}t\]
ergibt sich
\[\left|\frac{\zeta'(1-\eta+ti)}{\zeta(1-\eta+ti)}\right|<10^{7}\log^{9}t,\]
d. h.
\[\EqKey{or-eq-18-20}\left|\frac{\zeta'(s)}{\zeta(s)}\right|<10^{7}\log^{9}t\tag{20}\]
für \(t\geqq 10\), \(1-\frac{1}{10^{6}\log^{9}t}\leqq\mathfrak{R}(s)\leqq 1\).

\NFolio{LA03}{655}Ich behaupte, daß \Go{or-eq-18-20}{(20)} auch für \(t\geqq 10\), \(1\leqq\mathfrak{R}(s)\leqq 2\) gilt. In der Tat ist zunächst für \(s=1+\varepsilon+ti\), \(0\leqq\varepsilon\leqq\frac{1}{10^{6}\log^{9}t}\) analog wie vorhin
\[\begin{aligned}|\zeta(1+\varepsilon+ti)|&\geqq|\zeta(1+ti)|-|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\\ &\geqq\frac{1}{10^{5}\log^{7}t}-\frac{6\log^{2}t}{10^{6}\log^{9}t}>\frac{1}{10^{6}\log^{7}t},\end{aligned}\]
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right|<10^{7}\log^{9}t,\]
und für \(\frac{1}{10^{6}\log^{9}t}\leqq\varepsilon\leqq 1\) ist
\[\begin{aligned}\frac{\zeta'(s)}{\zeta(s)}&=-\sum_{p}\log p\left(\frac{1}{p^{1+\varepsilon+ti}}+\frac{1}{p^{2(1+\varepsilon+ti)}}+\cdots\right),\\ \left|\frac{\zeta'(s)}{\zeta(s)}\right|&\leqq\sum_{p}\log p\left(\frac{1}{p^{1+\varepsilon}}+\frac{1}{p^{2(1+\varepsilon)}}+\cdots\right)\\ &=\sum_{p}\frac{\log p}{p^{1+\varepsilon}-1}<\sum_{p}\frac{\log p}{p^{1+\varepsilon}-\frac{1}{2}p^{1+\varepsilon}}=2\sum_{p}\frac{\log p}{p^{1+\varepsilon}}\\ &=2\sum_{\nu=2}^{\infty}\frac{\vartheta(\nu)-\vartheta(\nu-1)}{\nu^{1+\varepsilon}}=2\sum_{\nu=2}^{\infty}\vartheta(\nu)\left(\frac{1}{\nu^{1+\varepsilon}}-\frac{1}{(\nu+1)^{1+\varepsilon}}\right)\\ &<2\sum_{\nu=2}^{\infty}2\nu\left(\frac{1}{\nu^{1+\varepsilon}}-\frac{1}{(\nu+1)^{1+\varepsilon}}\right)\FnM{or4}\\ &=4\Sic{2}\left(1+\sum_{\nu=2}^{\infty}\frac{1}{\nu^{1+\varepsilon}}(\nu-(\nu-1))\right)=4\left(1+\sum_{\nu=2}^{\infty}\frac{1}{\nu^{1+\varepsilon}}\right)\\ &=4\zeta(1+\varepsilon)<4\cdot\frac{2}{\varepsilon}=\frac{8}{\varepsilon}\leqq 8\cdot 10^{6}\log^{9}t,\end{aligned}\]\FnT{or4}{Wie Herr \Sp{Mertens} („Ein Beitrag zur analytischen Zahlentheorie“, Journal für die reine und angewandte Mathematik, Bd. 78, 1874. S. 48) einfach bewiesen hat, ist stets \(\vartheta(\nu)<2\nu\).}
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right|<10^{7}\log^{9}t.\]

Damit ist, wie in der Einleitung angekündigt wurde, die Existenz zweier positiver Konstanten \(b\left(=\frac{1}{10^{6}}\right)\) und \(c(=10^{7})\) nachgewiesen, sodaß für
\[s=\sigma+ti,\quad t\geqq 10,\quad 1-\frac{b}{\log^{9}t}\leqq\sigma\leqq 2\]
\[\EqKey{or-eq-20-21}\left|\frac{\zeta'(s)}{\zeta(s)}\right|<c\log^{9}t\tag{21}\]
ist.

\NFolio{LA03}{656}Es sei nun \(a\) eine positive Zahl, welche erstens kleiner ist als \(b\) und zweitens kleiner als der Abstand der Geraden \(\mathfrak{R}(s)=1\) von allen etwa vorhandenen\Fn{Die Kenntnis der Tatsache, daß tatsächlich keine solche Nullstelle existiert, ist für den vorliegenden Zweck unerheblich; da auf der Geraden \(\mathfrak{R}(s)=1\) keine Nullstelle liegt und in dem endlichen Gebiet \(\frac{1}{2}\leqq\mathfrak{R}(s)<1\), \(0\leqq\mathfrak{J}(s)\leqq 10\) nicht unendlich viele Nullstellen liegen können (weil sonst \(\zeta(s)\) in jenem Rechteck eine wesentlich singuläre Stelle haben würde), so existiert jedenfalls eine positive Zahl \(a\), die den geforderten Bedingungen entspricht.} Nullstellen von \(\zeta(s)\), deren reeller Teil zwischen \(\frac{1}{2}\) und 1 und deren imaginärer Teil zwischen 0 und 10 liegt. Dann verschwindet die \(\zeta\)-Funktion nicht in dem Teil der Ebene, welcher rechts von der stetigen Kurve
\[\left\{\begin{aligned}\sigma&=1-\frac{a}{\log^{9}t},&t&\geqq 10\\ \sigma&=1-\frac{a}{\log^{9}10},&-10\leqq t&\leqq 10\\ \sigma&=1-\frac{a}{\log^{9}(-t)},&t&\leqq-10\end{aligned}\right.\]
liegt, auch nicht auf dieser Kurve selbst, und nach \Go{or-eq-20-21}{(21)} ist außerdem für \(t\geqq 10\), \(1-\frac{a}{\log^{9}t}\leqq\sigma\leqq 2\)
\[\EqKey{or-eq-21-22}\left|\frac{\zeta'(\sigma+ti)}{\zeta(\sigma+ti)}\right|<c\log^{9}t.\tag{22}\]

\Head{\SecKey{1-s3}§ 3.}
Herr \Sp{Hadamard}\Fn{„Sur la distribution etc.“, S. 217--218.} hat gezeigt, daß zum Nachweise des (dem Primzahlsatze äquivalenten) Satzes
\[\vartheta(x)=\sum_{p\leqq x}\log p\sim x\tag{3}\]
nur erforderlich ist, zu beweisen, dass
\[\sum_{p\leqq x}\log p\log\frac{x}{p}\sim x\tag{23}\]
ist und daß hierzu nur nachgewiesen zu werden braucht\Fn{l. c., S. 213, 216--217.}, daß
\[\EqKey{or-eq-23-24}-\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds\sim x\tag{24}\]
ist; zum Nachweise dieser asymptotischen Gleichung war bisher die Theorie \NFolio{LA03}{657}der \Sp{Hadamard}schen Funktionen notwendig; Herr \Sp{Hadamard}\Fn{l. c., S. 213--216.} geht von der Produktzerlegung der ganzen transcendenten Funktion \((s-1)\zeta(s)\) aus und integriert die mit \(\frac{x^{s}}{s^{2}}\) multiplizierten Partialbrüche von \(\frac{\zeta'(s)}{\zeta(s)}\) auf passender, teilweise die Achse des Imaginären überschreitender Bahn. Ehe ich zeige, wie der Nachweis von \Go{or-eq-23-24}{(24)} allein auf Grund der im Vorangegangenen bewiesenen Sätze möglich ist, will ich in \Go{or-1-s4}{§ 4} der Vollständigkeit wegen im Anschlusse an Herrn \Sp{Hadamard} (wenn auch in etwas modifizierter Form) den Zusammenhang zwischen dem Integral auf der linken Seite von \Go{or-eq-23-24}{(24)} und der Funktion \(\sum\limits_{p\leqq x}\log p\log\frac{x}{p}\) entwickeln. Dann werde ich in \Go{or-1-s5}{§ 5} die asymptotische Gleichung \Go{or-eq-23-24}{(24)} beweisen; dabei wird sich sogar zeigen, daß man mit den angewendeten Mitteln eine noch genauere Gleichung als \Go{or-eq-23-24}{(24)} erhält, und daraus wird dann die asymptotische Gleichung (3) in \Go{or-1-s6}{§ 6} mit noch schärferer Fassung hergeleitet werden.

\Head{\SecKey{1-s4}§ 4.}
Bekanntlich ist
\[\EqKey{or-eq-25-25}\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{y^{s}}{s^{2}}ds\quad\left\{\begin{aligned}&=\log y&&\text{für}\quad y\geqq 1\\ &=0&&\text{für}\quad 0<y\leqq 1.\end{aligned}\right.\tag{25}\]
Aus \Go{or-eq-25-25}{(25)} erhält man für das von \(2-x^{2}i\) bis \(2+x^{2}i\) (wo \(x\) eine positive Zahl bezeichnet) erstreckte Integral wegen
\[\begin{aligned}\left|\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2-x^{2}i}\frac{y^{s}}{s^{2}}ds\right|=\left|\frac{1}{2\pi i}\int\limits_{2+x^{2}i}^{2+\infty i}\frac{y^{s}}{s^{2}}ds\right|&\leqq\frac{1}{2\pi}\int\limits_{x^{2}}^{\infty}\left|\frac{y^{2+ti}}{(2+ti)^{2}}\right|dt\\ &<\frac{y^{2}}{2\pi}\int\limits_{x^{2}}^{\infty}\frac{dt}{t^{2}}=\frac{y^{2}}{2\pi x^{2}}<\frac{y^{2}}{2x^{2}}\end{aligned}\]
die Relation
\[\EqKey{or-eq-25-26}\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{y^{s}}{s^{2}}ds=\left\{\begin{aligned}\log y+\Theta_{(x,y)}\frac{y^{2}}{x^{2}}&\quad\text{für}\quad y\geqq 1\\ \Theta_{(x,y)}\frac{y^{2}}{x^{2}}&\quad\text{für}\quad 0<y\leqq 1,\end{aligned}\right.\tag{26}\]
wo die von \(x\) und \(y\) abhängige Grösse \(\Theta_{(x,y)}\) dem absoluten Betrage nach \(<1\) ist.

Die unendliche Doppelreihe
\[\sum_{p}\sum_{m=1}^{\infty}\frac{\log p}{p^{ms}}=\sum_{p}\left(\frac{\log p}{p^{s}}+\frac{\log p}{p^{2s}}+\cdots+\frac{\log p}{p^{ms}}+\cdots\right)=-\frac{\zeta'(s)}{\zeta(s)}\] \NFolio{LA03}{658}werde nach wachsenden Werten der Primzahlpotenz \(p^{m}\) geordnet:
\[\EqKey{or-eq-26-27}-\frac{\zeta'(s)}{\zeta(s)}=\sum_{n=1}^{\infty}\frac{L(n)}{n^{s}}\FnM{or5},\tag{27}\]\FnT{or5}{Vergl. v. \Sp{Mangoldt}, „Zu \Sp{Riemanns} Abhandlung über die Anzahl der Primzahlen unter einer gegebenen Grösse“, Journal für die reine und angewandte Mathematik, Bd. 114, 1895, S. 277--278.}
wo \(L(1)=0\), \(L(n)=0\) für Nichtprimzahlpotenzen \(n\) und \(L(p^{m})=\log p\); \Go{or-eq-26-27}{(27)} ist für \(\mathfrak{R}(s)>1\) konvergent und für \(s=2+ti\) wegen
\[\left|\frac{1}{n^{2+ti}}\right|=\frac{1}{n^{2}}\]
gleichmäßig konvergent. Die aus \Go{or-eq-26-27}{(27)} durch Multiplikation jedes Gliedes mit \(\frac{x^{s}}{s^{2}}\) entstehende Reihe kann also zwischen den Grenzen \(2-x^{2}i\) und \(2+x^{2}i\) gliedweise integriert werden, und man erhält
\[-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds=\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\sum_{n=1}^{\infty}\frac{x^{s}}{s^{2}}\frac{L(n)}{n^{s}}ds=\frac{1}{2\pi i}\sum_{n=1}^{\infty}L(n)\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{\left(\frac{x}{n}\right)^{s}}{s^{2}}ds,\]
also nach \Go{or-eq-25-26}{(26)}, da für \(n\leqq x\) \(\frac{x}{n}\geqq 1\), für \(n>x\) dagegen \(\frac{x}{n}<1\) ist,
\[\EqKey{or-eq-26-28}\begin{aligned}-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds&=\sum_{n=1}^{x}L(n)\log\frac{x}{n}+\sum_{n=1}^{\infty}L(n)\Theta_{\left(x,\frac{x}{n}\right)}\frac{x^{2}}{n^{2}x^{2}}\\ &=\sum_{n=1}^{x}L(n)\log\frac{x}{n}+\sum_{n=1}^{\infty}L(n)\Theta_{\left(x,\frac{x}{n}\right)}\cdot\frac{1}{n^{2}}.\end{aligned}\tag{28}\]
Hierin ist die zweite Summe wegen
\[\left|\Theta_{\left(x,\frac{x}{n}\right)}\right|\leqq 1,\quad\sum_{n=1}^{\infty}\frac{L(n)}{n^{2}}=-\frac{\zeta'(2)}{\zeta(2)}\]
(konvergent und) dem absoluten Werthe nach unterhalb einer von \(x\) unabhängigen Konstanten gelegen; \Go{or-eq-26-28}{(28)} ergibt also
\[\EqKey{or-eq-26-29}\begin{aligned}-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds&=\sum_{n=1}^{x}L(n)\log\frac{x}{n}+O(1)\FnM{or6}\\ &=\sum_{p\leqq x}\log p\log\frac{x}{p}+\sum_{p\leqq\sqrt{x}}\log p\log\frac{x}{p^{2}}+\cdots+\sum_{p\leqq\sqrt[\nu]{x}}\log p\log\frac{x}{p^{\nu}}+O(1),\end{aligned}\tag{29}\]\FnT{or6}{\(O(f(x))\) bezeichne eine Funktion, deren Quotient durch \(f(x)\) für positive unendlich wachsende \(x\) dem absoluten Betrage nach nicht beliebig großer Werte fähig ist, also zwischen endlichen Unbestimmtheitsgrenzen oscilliert, mögen dieselben verschieden sein oder in 0 oder einem anderen Werte zusammenfallen. Übrigens ist hier die linke Seite der Gleichung, also auch die als \(O(1)\) abgeschätzte Funktion reell.} \NFolio{LA03}{659}wo \(\nu=\left[\frac{\log x}{\log 2}\right]\) ist; für \(m>\frac{\log x}{\log 2}\) ist ja in der Tat \(n=p^{m}\geqq 2^{m}>x\). \Go{or-eq-26-29}{(29)} ergibt weiter wegen
\[\begin{aligned}&\sum_{p\leqq\sqrt{x}}\log p\log\frac{x}{p^{2}}+\cdots+\sum_{p\leqq\sqrt[\nu]{x}}\log p\log\frac{x}{p^{\nu}}\\ &\leqq\sum_{p\leqq\sqrt{x}}\log p\log x+\cdots+\sum_{p\leqq\sqrt{x}}\log p\log x\\ &=(\nu-1)\sum_{p\leqq\sqrt{x}}\log p\log x\leqq\frac{\log x}{\log 2}\log x\sum_{p\leqq\sqrt{x}}\log p\\ &=O\left(\log^{2}x\,\vartheta(\sqrt{x})\right)=O\left(\sqrt{x}\log^{2}x\right)\FnM{or7}\end{aligned}\]\FnT{or7}{Es ist leicht, diese Relation zu verschärfen; doch ist dies für das Folgende ohne Bedeutung.}
die Gleichung
\[\EqKey{or-eq-26-30}-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds=\sum_{p\leqq x}\log p\log\frac{x}{p}+O\left(\sqrt{x}\log^{2}x\right).\tag{30}\]

\Head{\SecKey{1-s5}§ 5.}
Ich wende nun den \Sp{Cauchy}schen Satz auf den Integranden \(\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}\) und den geschlossenen Integrationsweg \(ABCDEFA\) an, wo (\(x>\sqrt{10}\) angenommen)
\[\begin{gathered}A=2-x^{2}i,\quad B=2+x^{2}i,\quad C=1-\frac{a}{\log^{9}(x^{2})}+x^{2}i,\quad D=1-\frac{a}{\log^{9}10}+10i,\\ E=1-\frac{a}{\log^{9}10}-10i,\quad F=1-\frac{a}{\log^{9}(x^{2})}-x^{2}i\end{gathered}\]
ist, die Strecken \(AB\), \(BC\), \(DE\), \(FA\) geradlinig sind, \(CD\) das Kurvenstück
\[s=1-\frac{a}{\log^{9}t}+ti\quad(x^{2}\geqq t\geqq 10)\]
und \(EF\) das Kurvenstück
\[s=1-\frac{a}{\log^{9}(-t)}+ti\quad(-10\geqq t\geqq-x^{2})\]
bezeichnet.

Da nach \Go{or-1-s2}{§ 2} in diesem geschlossenen Gebiete und auf dem Rande \(\zeta(s)\) nirgends verschwindet, hat der Integrand im Innern die Stelle \(s=1\) als einzige Singularität; das Residuum für \(s=1\) ist
\[\lim_{s=1}\frac{x^{s}}{s^{2}}(s-1)\frac{\zeta'(s)}{\zeta(s)}=-x;\] \NFolio{LA03}{660}der \Sp{Cauchy}sche Satz ergibt daher
\[\EqKey{or-eq-29-31}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds=\int\limits_{AB}=-2\pi ix+\int\limits_{AF}+\int\limits_{FE}+\int\limits_{ED}+\int\limits_{DC}+\int\limits_{CB}.\tag{31}\]
Hierin ist zunächst, da auf dem Wege \(ED\) \(\left|\frac{1}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}\right|\) unterhalb einer endlichen, von \(x\) unabhängigen Konstanten liegt,
\[\EqKey{or-eq-29-32}\left|\int\limits_{ED}\right|=O\int\limits_{-10}^{10}\left|x^{1-\frac{a}{\log^{9}10}+ti}\right|dt=O\left(x^{1-\frac{a}{\log^{9}10}}\right).\tag{32}\]
Zweitens ist
\[\left|\int\limits_{CB}\right|=\left|\int\limits_{AF}\right|=\left|\int\limits_{1-\frac{a}{\log^{9}(x^{2})}}^{2}\frac{x^{\sigma+x^{2}i}}{(\sigma+x^{2}i)^{2}}\frac{\zeta'(\sigma+x^{2}i)}{\zeta(\sigma+x^{2}i)}d\sigma\right|,\]
also nach \Go{or-eq-21-22}{(22)}
\[\EqKey{or-eq-29-33}<c\int\limits_{1-\frac{a}{\log^{9}(x^{2})}}^{2}\frac{x^{2}}{x^{4}}\log^{9}(x^{2})d\sigma<c\frac{\log^{9}(x^{2})}{x^{2}}\cdot 2=O\left(\frac{\log^{9}x}{x^{2}}\right).\tag{33}\]
Drittens erhält man unter Anwendung von \Go{or-eq-21-22}{(22)}
\[\begin{aligned}\left|\int\limits_{DC}\right|=\left|\int\limits_{FE}\right|&=\left|\int\limits_{10}^{x^{2}}\frac{x^{1-\frac{a}{\log^{9}t}+ti}}{\left(1-\frac{a}{\log^{9}t}+ti\right)^{2}}\frac{\zeta'\left(1-\frac{a}{\log^{9}t}+ti\right)}{\zeta\left(1-\frac{a}{\log^{9}t}+ti\right)}d\left(1-\frac{a}{\log^{9}t}+ti\right)\right|\\ &<c\int\limits_{10}^{x^{2}}\frac{x^{1-\frac{a}{\log^{9}t}}}{t^{2}}\log^{9}t\left|\frac{9a}{t\log^{10}t}+i\right|dt\\ &<c\left(\frac{9a}{10\log^{10}10}+1\right)\int\limits_{10}^{x^{2}}x^{1-\frac{a}{\log^{9}t}}\frac{\log^{9}t}{t^{2}}dt\\ &<2c\int\limits_{10}^{x^{2}}x^{1-\frac{a}{\log^{9}t}}\frac{\log^{9}t}{t^{2}}dt\\ &=2c\int\limits_{10}^{e^{\sqrt[10]{\log x}}}x^{1-\frac{a}{\log^{9}t}}\frac{\log^{9}t}{t^{2}}dt+2c\int\limits_{e^{\sqrt[10]{\log x}}}^{x^{2}}x^{1-\frac{a}{\log^{9}t}}\frac{\log^{9}t}{t^{2}}dt\FnM{or8}\end{aligned}\]\FnT{or8}{Für alle \(x\) von einer gewissen Stelle \(\left(e^{\log^{10}10}\right)\) an ist \(10\leqq e^{\sqrt[10]{\log x}}<x^{2}\).}
\NFolio{LA03}{661}\[\EqKey{or-eq-29-34}\begin{aligned}&<2cx^{1-\frac{a}{\log^{9}\left(e^{\sqrt[10]{\log x}}\right)}}\int\limits_{10}^{e^{\sqrt[10]{\log x}}}\frac{\log^{9}t}{t^{2}}dt+2cx\log^{9}(x^{2})\int\limits_{e^{\sqrt[10]{\log x}}}^{x^{2}}\frac{dt}{t^{2}}\\ &<2cx^{1-\frac{a}{(\log x)^{\frac{9}{10}}}}\int\limits_{10}^{\infty}\frac{\log^{9}t}{t^{2}}dt+2cx\log^{9}(x^{2})\int\limits_{e^{\sqrt[10]{\log x}}}^{\infty}\frac{dt}{t^{2}}\\ &=O\left(x^{1-\frac{a}{(\log x)^{\frac{9}{10}}}}\right)+O\left(x\log^{9}x\frac{1}{e^{\sqrt[10]{\log x}}}\right)\\ &=O\left(xe^{-\frac{a\log x}{(\log x)^{\frac{9}{10}}}}\right)+O\left(x\frac{1}{e^{\sqrt[11]{\log x}}}\right)\FnM{or9}\\ &=O\left(xe^{-a\sqrt[10]{\log x}}\right)+O\left(xe^{-\sqrt[11]{\log x}}\right)\\ &=O\left(xe^{-\sqrt[11]{\log x}}\right).\FnM{or10}\end{aligned}\tag{34}\]\FnT{or9}{In der Tat ist, \(\log x=u^{110}\) gesetzt, \(\frac{\log^{9}x}{e^{\sqrt[10]{\log x}}}=\frac{u^{990}}{e^{(u^{11})}}\) für hinreichend große \(u\) kleiner als \(\frac{1}{e^{\sqrt[11]{\log x}}}=\frac{1}{e^{(u^{10})}}\).}\FnT{or10}{Die im Exponenten auftretende Zahl 11 könnte natürlich noch verkleinert werden, wie ein Blick auf die letzten Entwickelungen lehrt.}
\Go{or-eq-29-32}{(32)}, \Go{or-eq-29-33}{(33)} und \Go{or-eq-29-34}{(34)} ergeben, in \Go{or-eq-29-31}{(31)} eingesetzt:
\[\begin{aligned}\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds&=-x+O\left(\frac{\log^{9}x}{x^{2}}\right)+O\left(xe^{-\sqrt[11]{\log x}}\right)+O\left(x^{1-\frac{a}{\log^{9}10}}\right)\\ &=-x+O\left(xe^{-\sqrt[11]{\log x}}\right),\end{aligned}\]
also nach \Go{or-eq-26-30}{(30)}
\[\EqKey{or-eq-29-35}\sum_{p\leqq x}\log p\log\frac{x}{p}=x+O\left(xe^{-\sqrt[11]{\log x}}\right);\tag{35}\]
insbesondere liegt hierin der \Sp{Hadamard}sche Satz
\[\sum_{p\leqq x}\log p\log\frac{x}{p}\sim x\]
enthalten.

\NFolio{LA03}{662}\Head{\SecKey{1-s6}§ 6.}
Aus \Go{or-eq-29-35}{(35)} folgt, indem statt \(x\) \((1+h)x\) geschrieben wird, wo zur Abkürzung
\[e^{-\sqrt[12]{\log x}}=h\]
gesetzt ist,
\[\EqKey{or-eq-31-36}\sum_{p\leqq(1+h)x}\log p\log\frac{(1+h)x}{p}=x+hx+O\left(xe^{-\sqrt[11]{\log x}}\right);\tag{36}\]
die Subtraktion ergibt aus \Go{or-eq-29-35}{(35)} und \Go{or-eq-31-36}{(36)}
\[\EqKey{or-eq-31-37}\log(1+h)\sum_{p\leqq x}\log p+\sum_{x<p\leqq(1+h)x}\log p\log\frac{(1+h)x}{p}=hx+O\left(xe^{-\sqrt[11]{\log x}}\right).\tag{37}\]
Die zweite Summe der linken Seite von \Go{or-eq-31-37}{(37)} ist \(\geqq 0\) und
\[\leqq\sum_{x<p\leqq(1+h)x}\log p\log\frac{(1+h)x}{x}=\log(1+h)\sum_{x<p\leqq(1+h)x}\log p.\]
Also liefert \Go{or-eq-31-37}{(37)} einerseits
\[\EqKey{or-eq-31-38}\log(1+h)\sum_{p\leqq x}\log p\leqq hx+O\left(xe^{-\sqrt[11]{\log x}}\right),\tag{38}\]
andererseits
\[\EqKey{or-eq-31-39}\log(1+h)\sum_{p\leqq(1+h)x}\log p\geqq hx+O\left(xe^{-\sqrt[11]{\log x}}\right).\tag{39}\]
In \Go{or-eq-31-39}{(39)} möge statt \(x\) \(\frac{x}{1+h}\) geschrieben werden:
\[\EqKey{or-eq-31-40}\log(1+h)\sum_{p\leqq x}\log p\geqq\frac{h}{1+h}x+O\left(xe^{-\sqrt[11]{\log x}}\right).\tag{40}\]
\Go{or-eq-31-38}{(38)} und \Go{or-eq-31-40}{(40)} ergeben:
\[\EqKey{or-eq-31-41}\vartheta(x)=\sum_{p\leqq x}\log p\leqq\frac{h}{\log(1+h)}x+\frac{1}{\log(1+h)}O\left(xe^{-\sqrt[11]{\log x}}\right)\tag{41}\]
und
\[\EqKey{or-eq-31-42}\vartheta(x)=\sum_{p\leqq x}\log p\geqq\frac{h}{(1+h)\log(1+h)}x+\frac{1}{\log(1+h)}O\left(xe^{-\sqrt[11]{\log x}}\right).\tag{42}\]
\(h=e^{-\sqrt[12]{\log x}}\) nimmt für \(x=\infty\) zu Null ab, und zwar ist
\[\frac{h}{\log(1+h)}=\frac{h}{h+O(h^{2})}=\frac{1}{1+O(h)}=1+O(h)=1+O\left(e^{-\sqrt[12]{\log x}}\right)\FnM{or11},\]\FnT{or11}{Die Abkürzung \(O(g(h))\) bedeutet, daß der Quotient der betreffenden Funktion durch \(g(h)\) für \(x=\infty\), d. h. für \(h=0\) endlich bleibt.}
\NFolio{LA03}{663}\[\begin{aligned}\frac{h}{(1+h)\log(1+h)}&=(1+O(h))\frac{h}{\log(1+h)}=(1+O(h))(1+O(h))\\ &=1+O(h)=1+O\left(e^{-\sqrt[12]{\log x}}\right),\\ \frac{1}{\log(1+h)}O\left(xe^{-\sqrt[11]{\log x}}\right)&=O\left(\frac{1}{h}\right)O\left(xe^{-\sqrt[11]{\log x}}\right)=O\left(e^{\sqrt[12]{\log x}}xe^{-\sqrt[11]{\log x}}\right)\\ &=O\left(xe^{-\sqrt[12]{\log x}}\right).\end{aligned}\]
Aus \Go{or-eq-31-41}{(41)} und \Go{or-eq-31-42}{(42)} folgt also
\[\EqKey{or-eq-31-43}\vartheta(x)=\sum_{p\leqq x}\log p=x+O\left(xe^{-\sqrt[12]{\log x}}\right).\tag{43}\]

\Head{\SecKey{1-s7}§ 7.}
Aus \Go{or-eq-31-43}{(43)} ergibt sich weiter
\[\begin{aligned}\pi(x)&=\sum_{p\leqq x}1=\sum_{p\leqq x}\frac{\log p}{\log p}=\sum_{n=2}^{x}\frac{\vartheta(n)-\vartheta(n-1)}{\log n}\\ &=\sum_{n=2}^{x}\vartheta(n)\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+\frac{\vartheta(x)}{\log(x+1)}\\ &=\sum_{n=2}^{x}n\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+\frac{x}{\log(x+1)}\\ &\quad+O\sum_{n=2}^{x}ne^{-\sqrt[12]{\log n}}\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+O\left(\frac{xe^{-\sqrt[12]{\log x}}}{\log(x+1)}\right)\\ &=\sum_{n=2}^{x}\frac{1}{\log n}(n-(n-1))+O\sum_{n=2}^{x}ne^{-\sqrt[12]{\log n}}\frac{\log\left(1+\frac{1}{n}\right)}{\log^{2}n}+O\left(xe^{-\sqrt[12]{\log x}}\right)\\ &=\sum_{n=2}^{x}\frac{1}{\log n}+O\sum_{n=2}^{x}ne^{-\sqrt[12]{\log n}}\frac{1}{n}+O\left(xe^{-\sqrt[12]{\log x}}\right)\\ &=\int\limits_{2}^{x}\frac{dx}{\log x}+O(1)+O\int\limits_{1}^{x}e^{-\sqrt[12]{\log u}}du+O\left(xe^{-\sqrt[12]{\log x}}\right)\\ &=Li(x)+O\int\limits_{1}^{\sqrt{x}}1\,du+O\int\limits_{\sqrt{x}}^{x}e^{-\sqrt[12]{\log(\sqrt{x})}}du+O\left(xe^{-\sqrt[12]{\log x}}\right)\\ &=Li(x)+O(\sqrt{x})+O\left(xe^{-\frac{1}{\sqrt[12]{2}}\sqrt[12]{\log x}}\right)+O\left(xe^{-\sqrt[12]{\log x}}\right),\end{aligned}\]
\[\EqKey{or-eq-33-44}\pi(x)=Li(x)+O\left(xe^{-\sqrt[13]{\log x}}\right);\tag{44}\]
insbesondere ist hiermit der Primzahlsatz
\[\pi(x)\sim Li(x)\]
bewiesen.

\NFolio{LA03}{664}Übrigens ist Herr \Sp{de la Vallée-Poussin} in seiner letzten Arbeit\Fn{„Sur la fonction etc.“, S. 63.} sogar bis zu dem Nachweise gelangt, daß für eine passend gewählte Konstante \(\gamma\)
\[\EqKey{or-eq-34-45}\pi(x)=Li(x)+O\left(xe^{-\gamma\sqrt{\log x}}\right)\tag{45}\]
ist; aber er stützt sich auf die Theorie der \Sp{Hadamard}schen Funktionen, während ich die Gleichung \Go{or-eq-33-44}{(44)} allein mit den Hilfsmitteln der vorigen Paragraphen erhalten habe; \Go{or-eq-33-44}{(44)} gestattet auch, die wichtige Folgerung zu ziehen, welche Herr \Sp{de la Vallée-Poussin} an \Go{or-eq-34-45}{(45)} angeknüpft hat und auf deren Tragweite er in der Einleitung zu seiner Arbeit mit Recht hingewiesen\Fn{l. c., S. 5--6.} hat:

\emph{Der Integrallogarithmus stellt die Menge der Primzahlen \(\leqq x\) asymptotisch dar und zwar besser als alle seine Näherungswerte in endlicher Form, welche durch die Summe der \(m\) ersten Glieder der (divergenten) Reihenentwickelung}
\[\int\frac{dx}{\log x}=\frac{x}{\log x}+\frac{1!\,x}{\log^{2}x}+\frac{2!\,x}{\log^{3}x}+\frac{3!\,x}{\log^{4}x}+\cdots+\frac{(m-1)!\,x}{\log^{m}x}+\cdots\]
\emph{für \(m=1,\penalty300  2,\penalty300  3,\penalty300  \cdots\) dargestellt werden.}

Denn es ist, wenn \(\alpha\) und \(\beta\) zwei Konstanten bezeichnen, für \(x>2\)
\[Li(x)=\alpha+\int\limits_{2}^{x}\frac{du}{\log u}=\beta+\frac{x}{\log x}+\frac{x}{\log^{2}x}+\cdots+\frac{(m-1)!\,x}{\log^{m}x}+m!\int\limits_{2}^{x}\frac{du}{\log^{m+1}u},\]
also
\[\begin{aligned}Li(x)-\beta-\left(\frac{x}{\log x}+\frac{x}{\log^{2}x}+\cdots+\frac{(m-1)!\,x}{\log^{m}x}\right)&=m!\int\limits_{2}^{x}\frac{du}{\log^{m+1}u}>m!\int\limits_{2}^{x}\frac{du}{\log^{m+1}x}\\ &=\frac{m!\,(x-2)}{\log^{m+1}x};\end{aligned}\]
während also nach \Go{or-eq-33-44}{(44)} für jedes ganzzahlige positive \(m\)
\[\lim_{x=\infty}\frac{\log^{m+1}x}{x}(\pi(x)-Li(x))=0\]
ist, wird
\[\begin{aligned}&\frac{\log^{m+1}x}{x}\left(\pi(x)-\frac{x}{\log x}-\frac{x}{\log^{2}x}-\cdots-\frac{(m-1)!\,x}{\log^{m}x}\right)\\ &=\frac{\log^{m+1}x}{x}(\pi(x)-Li(x))+\frac{\log^{m+1}x}{x}\left(Li(x)-\frac{x}{\log x}-\frac{x}{\log^{2}x}-\cdots-\frac{(m-1)!\,x}{\log^{m}x}\right)\\ &>\frac{\log^{m+1}x}{x}(\pi(x)-Li(x))+\frac{\beta\log^{m+1}x}{x}+m!-\frac{2m!}{x}\end{aligned}\]
für \(x=\infty\) nicht 0, sondern bleibt für alle hinreichend großen \(x\) oberhalb der positiven Zahl \(\frac{m!}{2}\) gelegen.

\NFolio{LA03}{665}\Head{\HeadMark{1-h37}{Zweiter Teil. Beweis des Primidealsatzes. Einleitung}Zweiter Teil.\NL Beweis des Primidealsatzes.\NL Einleitung.}
Über die Verteilung der Primideale eines beliebigen algebraischen Zahlkörpers \(\varkappa\) ist ein dem Primzahlsatz entsprechender Primidealsatz noch niemals bewiesen worden. Es bezeichne \(\pi_{\varkappa}(x)\) die Anzahl der Primideale des Körpers, deren Norm \(\leqq x\) ist; dann läßt sich leicht\Fn{Vergl. meine auf S. 647, Anm. 3 zitierte Arbeit, S. 142.} zeigen, daß, falls \(\lim\limits_{x=\infty}\frac{\pi_{\varkappa}(x)}{Li(x)}\) existiert,
\[\lim_{x=\infty}\frac{\pi_{\varkappa}(x)}{Li(x)}=1\]
ist. Einem Versuche, die Existenz jenes limes nachzuweisen, mußte naturgemäß ein Studium der zu einem beliebigen algebraischen Zahlkörper \(\varkappa\) gehörigen Zetafunktion vorangehen\Fn{Vergl. \Sp{Hilbert}, „Mathematische Probleme“, Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, 1900, S. 275--276 und Archiv der Mathematik und Physik, Ser. 3, Bd. 1, 1901, S. 215.}; Herr \Sp{Dedekind}\Fn{Vergl. z. B. die von ihm herausgegebenen Vorlesungen \Sp{Dirichlets} über Zahlentheorie, 4. Aufl., 1894, S. 610--611.} hat diese Funktion \(\zeta_{\varkappa}(s)\) durch jede der drei für \(\mathfrak{R}(s)>1\) giltigen Gleichungen \Go{or-eq-38-46}{(46)}, \Go{or-eq-38-47}{(47)} und \Go{or-eq-38-48}{(48)} definiert:
\[\EqKey{or-eq-38-46}\zeta_{\varkappa}(s)=\sum_{\mathfrak{n}}\frac{1}{N\mathfrak{n}^{s}},\tag{46}\]
wo \(\mathfrak{n}\) alle Ideale des Körpers durchläuft und \(N\mathfrak{n}\) die Norm von \(\mathfrak{n}\) bezeichnet,
\[\EqKey{or-eq-38-47}\zeta_{\varkappa}(s)=\sum_{n=1}^{\infty}\frac{F(n)}{n^{s}},\tag{47}\]
wo \(F(n)\) die Anzahl der Darstellungen der ganzen rationalen Zahl \(n\) als Norm eines Ideals des Körpers ist, und
\[\EqKey{or-eq-38-48}\zeta_{\varkappa}(s)=\prod_{\mathfrak{p}}\frac{1}{1-\frac{1}{N\mathfrak{p}^{s}}},\tag{48}\]
wo \(\mathfrak{p}\) alle Primideale des Körpers durchläuft.

Von den Sätzen, welche ich a. a. O. über diese Funktion bewiesen habe, gebrauche ich im Folgenden diese vier:

\NFolio{LA03}{666}1)\Fn{l. c., S. 81.} \emph{Wenn \(k\) der Grad des Körpers ist, so ist die Funktion \(\zeta_{\varkappa}(s)\) über die Gerade \(\mathfrak{R}(s)=1\) hinaus mindestens bis zur Geraden \(\mathfrak{R}(s)=1-\frac{1}{k}\) hin fortsetzbar und ist in der Halbebene \(\mathfrak{R}(s)>1-\frac{1}{k}\) eine eindeutige analytische Funktion mit dem Pole erster Ordnung \(s=1\) als einziger singulärer Stelle.}

2)\Fn{l. c., S. 82.} \emph{\(\zeta_{\varkappa}(s)\) verschwindet für kein \(s\) mit dem reellen Teil \(1\).}

3)\Fn{l. c.. S. 96.} \emph{Es gibt eine positive Konstante \(\gamma\), sodaß für alle \(t\geqq 10\)}
\[\EqKey{or-eq-42-49}|\zeta_{\varkappa}(1+ti)|>\frac{\gamma}{\log^{7}t}\tag{49}\]
\emph{ist.}

4)\Fn{l. c., S. 94.} \emph{Es gibt zwei Konstanten \(\lambda\) und \(\varrho\), so daß für}
\[s=\sigma+ti,\quad t\geqq 10,\quad 1-\frac{\lambda}{\log t}\leqq\sigma\leqq 2\]
\[\EqKey{or-eq-43-50}|\zeta_{\varkappa}'(\sigma+ti)|<\varrho\log^{2}t\tag{50}\]
\emph{ist.}

Da von der \(\zeta_{\varkappa}\)-Funktion nichts weiteres bekannt ist als die a. a. O. bewiesenen Sätze, so erschien mir zunächst die Entscheidung über die Richtigkeit des Primidealsatzes noch in einiger Ferne zu liegen. Wenigstens ist bei dem gegenwärtigen Stande der Idealtheorie eine Übertragung der bekannten, beim Beweise des Primzahlsatzes gebräuchlichen analytischen Methoden auf den allgemeinen Fall nicht möglich\Fn{l. c., S. 71 und 143.}.

Aber der im ersten Teile dieser Arbeit angegebene neue Beweis des Primzahlsatzes hat neben seiner elementaren Natur den weiteren Vorteil, daß sich sein Gedankengang in Verbindung mit den angeführten Eigenschaften der \(\zeta_{\varkappa}\)-Funktion ohne weiteres auf den Fall eines beliebigen algebraischen Zahlkörpers übertragen läßt. Dies stellt den ersten Beweis des Primidealsatzes dar, und es ergeben sich zugleich für die Größenordnung des Restgliedes dieselben Abschätzungen wie im ersten Teile dieser Arbeit für die Differenz der Primzahlmenge und des Integrallogarithmus.

\Head{§ 1.}
Aus \Go{or-eq-43-50}{(50)} folgt (analog wie auf S. 653) für \(t\geqq 10\), \(-\frac{\lambda}{\log t}\leqq\varepsilon\leqq 1\)
\[\EqKey{or-eq-47-51}|\zeta_{\varkappa}(1+\varepsilon+ti)-\zeta_{\varkappa}(1+ti)|\leqq\varrho|\varepsilon|\log^{2}t;\tag{51}\] \NFolio{LA03}{667}für \(t\geqq 10\), \(-\frac{\gamma}{2\varrho\log^{9}t}\leqq\varepsilon\leqq\frac{\gamma}{2\varrho\log^{9}t}\)\Fn{Die nur nach unten beschränkte Konstante \(\varrho\) in \Go{or-eq-43-50}{(50)} kann so groß gewählt werden, daß \(\frac{\gamma}{2\varrho}<\lambda\) ist; dann ist \(\frac{\gamma}{2\varrho\log^{9}t}<\frac{\lambda}{\log t}\) und \(<1\).} ist also nach \Go{or-eq-42-49}{(49)} und \Go{or-eq-47-51}{(51)}
\[\begin{aligned}|\zeta_{\varkappa}(1+\varepsilon+ti)|&\geqq|\zeta_{\varkappa}(1+ti)|-|\zeta_{\varkappa}(1+\varepsilon+ti)-\zeta_{\varkappa}(1+ti)|\\ &>\frac{\gamma}{\log^{7}t}-\varrho\cdot\frac{\gamma}{2\varrho\log^{9}t}\log^{2}t=\frac{\gamma}{2\log^{7}t},\end{aligned}\]
und daher in Verbindung mit \Go{or-eq-43-50}{(50)}
\[\EqKey{or-eq-47-52}\left|\frac{\zeta_{\varkappa}'(1+\varepsilon+ti)}{\zeta_{\varkappa}(1+\varepsilon+ti)}\right|<\frac{2\varrho}{\gamma}\log^{9}t.\tag{52}\]
Ferner ist für \(t\geqq 10\), \(\frac{\gamma}{2\varrho\log^{9}t}\leqq\varepsilon\leqq 1\)
\[\EqKey{or-eq-47-53}\begin{aligned}\left|\frac{\zeta_{\varkappa}'(1+\varepsilon+ti)}{\zeta_{\varkappa}(1+\varepsilon+ti)}\right|&=\left|-\sum_{\mathfrak{p}}\log N\mathfrak{p}\left(\frac{1}{N\mathfrak{p}^{1+\varepsilon+ti}}+\frac{1}{N\mathfrak{p}^{2(1+\varepsilon+ti)}}+\cdots\right)\right|\\ &\leqq\sum_{\mathfrak{p}}\log N\mathfrak{p}\left(\frac{1}{N\mathfrak{p}^{1+\varepsilon}}+\frac{1}{N\mathfrak{p}^{2(1+\varepsilon)}}+\cdots\right)=-\frac{\zeta_{\varkappa}'(1+\varepsilon)}{\zeta_{\varkappa}(1+\varepsilon)};\end{aligned}\tag{53}\]
da \(\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}\) in \(s=1\) einen Pol erster Ordnung hat, ist eine Konstante \(\tau\) so bestimmbar, daß für \(0<\varepsilon\leqq 1\)
\[-\frac{\zeta_{\varkappa}'(1+\varepsilon)}{\zeta_{\varkappa}(1+\varepsilon)}=\left|\frac{\zeta_{\varkappa}'(1+\varepsilon)}{\zeta_{\varkappa}(1+\varepsilon)}\right|<\frac{\tau}{\varepsilon}\]
ist, was aus \Go{or-eq-47-53}{(53)}
\[\EqKey{or-eq-47-54}\left|\frac{\zeta_{\varkappa}'(1+\varepsilon+ti)}{\zeta_{\varkappa}(1+\varepsilon+ti)}\right|<\frac{\tau}{\varepsilon}\leqq\frac{2\varrho\tau}{\gamma}\log^{9}t\quad\left(t\geqq 10,\frac{\gamma}{2\varrho\log^{9}t}\leqq\varepsilon\leqq 1\right)\tag{54}\]
ergibt.

\Go{or-eq-47-52}{(52)} und \Go{or-eq-47-54}{(54)} besagen zusammengenommen: Es gibt zwei Konstanten \(b\) und \(c\), sodaß für \(s=\sigma+ti\), \(t\geqq 10\), \(1-\frac{b}{\log^{9}t}\leqq\sigma\leqq 2\)
\[\left|\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}\right|<c\log^{9}t\]
ist. Es sei nun \(a\) eine positive Zahl, welche kleiner ist als \(b\) und als der Abstand der Geraden \(\mathfrak{R}(s)=1\) von allen im Rechteck \(1-\frac{1}{2k}\leqq\mathfrak{R}(s)<1\), \(0\leqq\mathfrak{J}(s)\leqq 10\) etwa vorhandenen Nullstellen der Funktion \(\zeta_{\varkappa}(s)\); dann verschwindet die \(\zeta_{\varkappa}\)-Funktion nicht in dem Teile der Ebene, welcher rechts von der Kurve
\NFolio{LA03}{668}\[\left\{\begin{aligned}\sigma&=1-\frac{a}{\log^{9}t},&t&\geqq 10\\ \sigma&=1-\frac{a}{\log^{9}10},&-10\leqq t&\leqq 10\\ \sigma&=1-\frac{a}{\log^{9}(-t)},&t&\leqq-10\end{aligned}\right.\]
liegt; \(\zeta_{\varkappa}(s)\) verschwindet auch nicht auf dieser Kurve, und es ist für \(t\geqq 10\), \(1-\frac{a}{\log^{9}t}\leqq\sigma\leqq 2\)
\[\EqKey{or-eq-48-55}\left|\frac{\zeta_{\varkappa}'(\sigma+ti)}{\zeta_{\varkappa}(\sigma+ti)}\right|<c\log^{9}t.\tag{55}\]

\Head{§ 2.}
Wenn die in der Halbebene \(\mathfrak{R}(s)>1\) für \(-\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}\) giltige Doppelreihe
\[\sum_{\mathfrak{p}}\sum_{m=1}^{\infty}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}}=\sum_{\mathfrak{p}}\log N\mathfrak{p}\left(\frac{1}{N\mathfrak{p}^{s}}+\frac{1}{N\mathfrak{p}^{2s}}+\cdots\right)=\sum_{n=1}^{\infty}\frac{L_{\varkappa}(n)}{n^{s}}\]
nach wachsenden Normen geordnet ist (\(L_{\varkappa}(n)\) ist \(=\Sigma\log N\mathfrak{p}\), wo \(\mathfrak{p}\) alle Primideale durchläuft, für welche \(n\) Norm oder Normpotenz ist), so ist die Reihe für \(s=2+ti\) wegen \(\left|\frac{1}{n^{2+ti}}\right|=\frac{1}{n^{2}}\) gleichmäßig konvergent.
\[\sum_{n=1}^{\infty}\frac{x^{s}}{s^{2}}\frac{L_{\varkappa}(n)}{n^{s}}\]
kann also zwischen den Grenzen \(2-x^{2}i\) und \(2+x^{2}i\) gliedweise nach \(s\) integriert werden, und man erhält nach \Go{or-eq-25-26}{(26)}
\[\begin{aligned}-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}ds&=\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\sum_{n=1}^{\infty}\frac{x^{s}}{s^{2}}\frac{L_{\varkappa}(n)}{n^{s}}ds=\frac{1}{2\pi i}\sum_{n=1}^{\infty}L_{\varkappa}(n)\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{\left(\frac{x}{n}\right)^{s}}{s^{2}}ds\\ &=\sum_{n=1}^{x}L_{\varkappa}(n)\log\frac{x}{n}+\sum_{n=1}^{\infty}L_{\varkappa}(n)\Theta_{\left(x,\frac{x}{n}\right)}\frac{1}{n^{2}}\\ &=\sum_{n=1}^{x}L_{\varkappa}(n)\log\frac{x}{n}+O(1)\\ &=\sum_{N\mathfrak{p}\leqq x}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}}+\sum_{N\mathfrak{p}\leqq\sqrt{x}}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}^{2}}+\cdots\\ &\quad+\sum_{N\mathfrak{p}\leqq\sqrt[\nu]{x}}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}^{\nu}}+O(1),\end{aligned}\] \NFolio{LA03}{669}wo \(\nu\) die größte ganze Zahl \(\leqq\frac{\log x}{\log 2}\) bezeichnet; wegen
\[\vartheta_{\varkappa}(x)=\sum_{N\mathfrak{p}\leqq x}\log N\mathfrak{p}=O(x)\FnM{or12}\]\FnT{or12}{l. c., S. 122.}
ist hierin
\[\begin{aligned}\sum_{N\mathfrak{p}\leqq\sqrt{x}}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}^{2}}+\cdots+\sum_{N\mathfrak{p}\leqq\sqrt[\nu]{x}}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}^{\nu}}&\leqq(\nu-1)\log x\sum_{N\mathfrak{p}\leqq\sqrt{x}}\log N\mathfrak{p}\\ &=O\left(\log^{2}x\,\vartheta_{\varkappa}(\sqrt{x})\right)=O\left(\sqrt{x}\log^{2}x\right),\end{aligned}\]
also
\[\EqKey{or-eq-50-56}\sum_{N\mathfrak{p}\leqq x}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}}=-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}ds+O\left(\sqrt{x}\log^{2}x\right).\tag{56}\]

\Head{§ 3.}
Die Integration über die auf S. 659 angegebene Bahn ergibt, da das Residuum des Integranden für \(s=1\) auch hier \(-x\) ist und da der Ungleichung \Go{or-eq-21-22}{(22)} hier die gleichlautende Ungleichung \Go{or-eq-48-55}{(55)} entspricht, wörtlich wie in \Go{or-1-s5}{§ 5} des ersten Teiles
\[\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}ds=-x+O\left(xe^{-\sqrt[11]{\log x}}\right),\]
also wegen \Go{or-eq-50-56}{(56)}
\[\sum_{N\mathfrak{p}\leqq x}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}}=x+O\left(xe^{-\sqrt[11]{\log x}}\right).\]

\Head{§ 4.}
\noindent Daraus folgt, wenn \(h\) zur Abkürzung die Funktion \(e^{-\sqrt[12]{\log x}}\) bezeichnet (welche für \(x=\infty\) unendlich klein wird), durch Subtraktion von
\[\sum_{N\mathfrak{p}\leqq(1+h)x}\log N\mathfrak{p}\log\frac{(1+h)x}{N\mathfrak{p}}=x+hx+O\left(xe^{-\sqrt[11]{\log x}}\right)\]
wie in \Go{or-1-s6}{§ 6} des ersten Teiles
\[\EqKey{or-eq-54-57}\vartheta_{\varkappa}(x)=\sum_{N\mathfrak{p}\leqq x}\log N\mathfrak{p}=x+O\left(xe^{-\sqrt[12]{\log x}}\right).\tag{57}\]

\Head{§ 5.}
Es sei \(G(n)\) die Anzahl\Fn{\(G(n)\) kann natürlich nur für Primzahlpotenzen von 0 verschieden sein.} der Darstellungen der ganzen rationalen Zahl \(n\) als Norm eines Primideales; dann ist
\NFolio{LA03}{670}\[\vartheta_{\varkappa}(x)=\sum_{n=1}^{x}G(n)\log n;\]
wegen
\[\pi_{\varkappa}(x)=\sum_{N\mathfrak{p}\leqq x}1=\sum_{n=1}^{x}G(n)=\sum_{n=1}^{x}\frac{G(n)\log n}{\log n}=\sum_{n=1}^{x}\frac{\vartheta_{\varkappa}(n)-\vartheta_{\varkappa}(n-1)}{\log n}\]
ergibt also \Go{or-eq-54-57}{(57)} genau wie \Go{or-eq-31-43}{(43)} auf S. 663, daß
\[\pi_{\varkappa}(x)=Li(x)+O\left(xe^{-\sqrt[13]{\log x}}\right)\]
ist.

A fortiori ist also
\[\pi_{\varkappa}(x)\sim Li(x),\]
\[\pi_{\varkappa}(x)\sim\int\limits_{2}^{x}\frac{dx}{\log x},\]
\[\pi_{\varkappa}(x)\sim\frac{x}{\log x}.\]

\emph{Die Anzahl der Primideale eines algebraischen Zahlkörpers, deren Norm \(\leqq x\) ist, ist asymptotisch gleich dem Integrallogarithmus von \(x\), und die Differenz \(\frac{\pi_{\varkappa}(x)}{Li(x)}-1\) wird für \(x=\infty\) stärker 0 als jede Potenz von \(\log x\) mit negativem Exponenten.}

Wenn also \(\varkappa_{1}\) und \(\varkappa_{2}\) zwei beliebige algebraische Zahlkörper sind (z. B. \(\varkappa_{1}\) beliebig und \(\varkappa_{2}\) gleich dem natürlichen Rationalitätsbereich), so ist
\[\lim_{x=\infty}\frac{\pi_{\varkappa_{1}}(x)}{\pi_{\varkappa_{2}}(x)}=1.\]

\Right{\Sp{Berlin}, den 22. Oktober 1902.}
\selectlanguage{german}\frenchspacing
\UnitStart{2}{No. 2}{2. Gelöste und ungelöste Probleme (1912)}
\Source{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 21 (1912), pp.~208--228}
\PaperTitle{\NFolio{LA12}{208}Gelöste und ungelöste Probleme aus der Theorie der Primzahlverteilung und der Riemannschen Zetafunktion.}
\Center{Vortrag, gehalten in der allgemeinen Sitzung am 23. 8. 12. des Internationalen Mathematikerkongresses zu Cambridge}
\Center{von \Name{Edmund Landau} aus Göttingen.}
Das Organisationskomitee dieses Kongresses war so freundlich, mich vor einigen Monaten aufzufordern, in einer allgemeinen Sitzung einen Vortrag über die Entwicklung eines Kapitels der Mathematik zu halten, dessen Auswahl mir vorbehalten blieb. Ich glaubte, im Sinne dieser ehrenvollen Aufforderung zu handeln, wenn ich das Gebiet wählte, dem die Mehrzahl, ungefähr zwei Drittel, meiner bisherigen eigenen Publikationen angehört, und in dem ich daher neben dem Bericht über die Leistungen anderer auch einige eigene Gedanken entwickeln kann: die Lehre von der Verteilung der Primzahlen und die damit in engem \NFolio{LA12}{209}Zusammenhang stehende Theorie der \Sp{Riemannschen} Zetafunktion. Der Vortrag wird sich jedoch nicht auf diese Probleme allein beschränken, sondern gleichzeitig zu verwandten Fragen der analytischen Zahlentheorie und der speziellen Funktionentheorie Bezug nehmen.

Ich weiß, daß die Kenntnis der Zahlentheorie wenig verbreitet unter den Mathematikern ist, und daß speziell die Schwierigkeit der Methoden der analytischen Zahlentheorie nicht viele Fachgenossen angelockt hat, sich mit den schönen Ergebnissen dieser Disziplin vertraut zu machen. Ich werde daher in diesem Vortrag keine Kenntnisse aus diesem Gebiet voraussetzen und so sprechen, als ob ich vor einer Korona stände, welche von diesen Dingen noch nichts weiß. Natürlich erwartete ich von vornherein unter Ihnen manchen Meister gerade dieses Gebietes, von dem ich früher nur zu lernen hatte.

Was eine Primzahl ist, weiß jeder; es sind die Zahlen 2, 3, 5, 7 u. s. w., welche genau zwei Teiler besitzen, nämlich die Zahl 1 und sich selbst. Aus ihnen lassen sich alle Zahlen \(>1\) durch Multiplikation zusammensetzen, sogar eindeutig. Das ist der Fundamentalsatz der Zahlentheorie und auch jedem aus dem Elementarunterricht bekannt. Daraus allein folgt noch nicht, daß es unendlich viele Primzahlen gibt; denn schon die eine Primzahl 2 erzeugt durch Multiplikation mit sich unendlich viele Zahlen, und es wäre daher nicht ausgeschlossen, daß endlich viele Primzahlen genügen, um alle Zahlen zu erzeugen. Aber bereits \Sp{Euklid} hat vor mehr als zwei Jahrtausenden bewiesen, daß es unendlich viele Primzahlen gibt. Wenn also \(p_{n}\) die \(n\)te Primzahl bezeichnet, so hat dies für jedes positive ganze \(n\) eine Bedeutung, und \(p_{n}\) wächst natürlich mit \(n\) ins Unendliche. Es wäre vom Standpunkte der heutigen Zahlentheorie aus ein unbescheidenes Verlangen, \(p_{n}\) durch \(n\) mit Hilfe eines geschlossenen Ausdrucks darstellen zu wollen, der etwa nur aus denjenigen Funktionen zusammengesetzt ist, mit denen die Mathematik üblicherweise operiert, und der noch dazu einfache Bauart hätte. Vielmehr ging die Fragestellung dahin, \(p_{n}\) für große \(n\) näherungsweise durch eine der einfachen Funktionen von \(n\) darzustellen. Näherungsweise in dem präzisen Sinn, daß der Quotient für \(n=\infty\) den Limes 1 hat. Diese Fragestellung ist gleichwertig mit der folgenden. \(x\) sei eine positive Größe, ganz oder nicht; \(\pi(x)\) bezeichne die Anzahl der Primzahlen \(\leqq x\). Nach \Sp{Euklid} wächst \(\pi(x)\) mit \(x\) ins Unendliche. Das Problem lautet, \(\pi(x)\) mit einer einfachen Funktion so in Beziehung zu setzen, daß der Quotient den Limes 1 hat, d. h. daß er wirklich einen Limes besitzt und dieser gleich 1 ist. \Sp{Gauß}, \Sp{Legendre} und \Sp{Dirichlet} vermuteten, daß
\[\pi(x)\sim\frac{x}{\log x}\] \NFolio{LA12}{210}ist. Das Zeichen \(\sim\) (sprich: asymptotisch gleich) bedeutet eben, daß der Quotient für \(x=\infty\) gegen 1 strebt. Diese höchst bemerkenswerte Vermutung ist völlig identisch mit der anderen, die sich an meine ursprüngliche Fragestellung anlehnt:
\[p_{n}\sim n\log n.\]
Es wäre also
\[\lim_{n=\infty}\frac{p_{n}}{n\log n}=1,\]
folglich
\[\lim_{n=\infty}\frac{p_{n+1}}{p_{n}}=1.\]
Letzteres ist natürlich nur ein Korollar und sagt weniger aus; ist es doch z. B. auch für die Menge der Zahlen \(n^{2}\) statt der \(p_{n}\) erfüllt. Ich bemerke aber gleich, daß mir für dies Korollar kein Beweis bekannt ist, der nicht zugleich auch den schärferen Satz liefert. \Sp{Gauß}, \Sp{Legendre} und \Sp{Dirichlet} gelang es nicht, den Satz über \(\pi(x)\) zu beweisen, den ich den Primzahlsatz nennen will. Und doch hat \Sp{Gauß} ihn schon als ungefähr fünfzehnjähriger Knabe vermutet, wie er in einem Briefe berichtet, den er als 72-jähriger Mann über diese Dinge an \Sp{Encke} geschrieben hat.

Was aber \Sp{Dirichlet} betrifft, so liegt eine seiner berühmtesten Leistungen im Primzahlgebiet. Er hat im Jahre 1837 für die Primzahlen einer beliebigen arithmetischen Progression unter Überwindung großer Schwierigkeiten das geleistet, was für die Primzahlen überhaupt schon durch \Sp{Euklid} bekannt war. Es seien \(k\) und \(l\) positive ganze Zahlen, aber ohne gemeinsamen Teiler; man betrachte alle Zahlen \(ky+l\), wo \(y\) die Werte 0, 1, 2, 3, \(\ldots\) durchläuft; also z. B. (\(k=100\), \(l=19\)) die Zahlen 19, 119, 219, 319, \(\ldots\). \Sp{Dirichlet} hat bewiesen, daß in jeder solchen arithmetischen Reihe unendlich viele Primzahlen vorkommen. Die Hauptschwierigkeit bei seinem Beweise bestand darin zu zeigen, daß gewisse unendliche Reihen, deren Konvergenz trivial ist, eine von 0 verschiedene Summe besitzen. Diese Klippe überwand er auf genialem Umwege durch Heranziehung der Theorie der Klassenzahl quadratischer Formen. Heute kann man dies Nichtverschwinden allerdings nach Herrn \Sp{Mertens} direkt auf wenigen Zeilen beweisen; aber sonst ist \Sp{Dirichlets} Beweis in keinem wesentlichen Punkte vereinfacht worden.

Schon \Sp{Legendre} hatte den \Sp{Dirichlet}schen Satz vermutet und zugleich einen weitergehenden, den auch \Sp{Dirichlet} nennt, ohne ihn beweisen zu können. Es seien zwei solche arithmetische Reihen mit derselben Differenz, aber mit verschiedenen Anfangsgliedern gegeben, nämlich z. B. die oben genannte und 77, 177, 277, 377, \(\ldots\). \(\pi_{1}(x)\) sei die Anzahl der Primzahlen der ersten Progression bis \(x\), wird also nach \NFolio{LA12}{211}dem \Sp{Dirichlet}schen Satz mit \(x\) unendlich; \(\pi_{2}(x)\) sei das entsprechende für die zweite. Dann vermuten \Sp{Legendre} und \Sp{Dirichlet}, daß
\[\pi_{1}(x)\sim\pi_{2}(x)\]
sei.

Ich kehre nun zunächst zum allgemeinen Primzahlproblem zurück. Ein englischer Gelehrter, \Sp{Hargreave}, hat zuerst eine heuristische Plausibelmachung des Primzahlsatzes publiziert, die er selbst nicht etwa als Beweis angesehen wissen wollte. Der berühmte russische Mathematiker \Sp{Tschebyschef} hat bald danach bewiesen, daß der Quotient
\[\pi(x):\frac{x}{\log x}\]
von einem gewissen \(x\) an größer ist als eine positive Konstante und kleiner als eine gewisse endliche Konstante. Man vermutete also, daß er den Limes 1 hat, und \Sp{Tschebyschef} hat bewiesen, daß sein \(\limsup\limits_{x=\infty}\) endlich, außerdem, daß er \(\geqq 1\) ist, und er hat bewiesen, daß der \(\liminf\limits_{x=\infty}\) \(>0\), und außerdem, daß er \(\leqq 1\) ist. Bei \Sp{Tschebyschefs} Untersuchungen spielen neben \(\pi(x)\) noch zwei andere Funktionen \(\vartheta(x)\) und \(\psi(x)\) ein\Sic{3} Rolle, die folgendermaßen erklärt sind: \(\vartheta(x)\) ist die Summe
\[\vartheta(x)=\sum_{p\leqq x}\log p\]
der natürlichen Logarithmen aller Primzahlen bis \(x\); \(\psi(x)\) ist die Summe
\[\psi(x)=\sum_{p^{m}\leqq x}\log p,\]
erstreckt über alle Primzahlpotenzen bis \(x\), wo also für jede 1te, 2te, \(\ldots\) Primzahlpotenz der Logarithmus ihrer Basis in die Summe aufgenommen wird. Für die Quotienten \(\frac{\vartheta(x)}{x}\) und \(\frac{\psi(x)}{x}\) bewies \Sp{Tschebyschef} genau dasselbe, was ich oben über den Quotienten \(\pi(x):\frac{x}{\log x}\) gesagt habe; er bewies es sogar zuerst für diese handlicheren Ausdrücke; daraus folgt aber jenes ohne Schwierigkeit. Überhaupt ist der damals vermutete Primzahlsatz ein unmittelbares Korollar jeder der beiden Vermutungen
\[\vartheta(x)\sim x\]
und
\[\psi(x)\sim x,\]
wie man leicht einsehen kann, und wie übrigens in einer Abhandlung Ihres berühmten Landsmanns \Sp{Sylvester} vom Jahre 1891 besonders hervorgehoben worden ist. Sie können aus dieser Andeutung entnehmen, daß auch im Jahre 1891 das Problem noch nicht gelöst war; und doch bin ich in meiner historischen Auseinandersetzung erst bei \Sp{Tschebyschef}, d. h. in der Mitte des 19ten Jahrhunderts.

\NFolio{LA12}{212}Ich gehe jetzt zu meinem großen Landsmann und Göttinger Vorgänger \Sp{Riemann} über, dem wir im Primzahlgebiete eine kurze, keines der darin enthaltenen Hauptprobleme lösende und doch bahnbrechende Arbeit aus dem Jahre 1859 verdanken. Wir würden alle nichts im Primzahlgebiete erreicht haben, wenn uns \Sp{Riemann} nicht den Weg gewiesen hätte. Übrigens stellte sich \Sp{Riemann} ein anderes Ziel als den Beweis jener asymptotischen Relation, die ich Primzahlsatz nannte. Es handelt sich bei ihm um einen gewissen expliziten Ausdruck für eine mit \(\pi(x)\) eng verwandte Funktion; nämlich eine unendliche Reihe von Integralen, bei der in jedem Glied eine nicht reelle Nullstelle einer von \Sp{Riemann} neu in die Analysis eingeführten Funktion vorkommt, der sog. Zetafunktion. Weder bewies \Sp{Riemann}, daß diese Nullstellen existieren; noch --- ihre Existenz vorausgesetzt --- daß seine unendliche Reihe konvergiert; noch --- die Richtigkeit seiner Formel vorausgesetzt --- daß daraus der Primzahlsatz folgt; ein anderes Problem, welches in seiner Arbeit gestellt ist, ist bis heute ungelöst. Und doch hat \Sp{Riemann} den späteren Forschern durch die Einführung der Zetafunktion und durch das, was er in seiner Abhandlung bewiesen und nicht bewiesen hat, das Werkzeug in die Hand gegeben, mit dem später der Primzahlsatz und vieles andere dem mathematischen Wissen hinzuerobert wurde. Daher ist es sehr wichtig, etwas genauer bei der \Sp{Riemann}schen Abhandlung zu verweilen. \Sp{Riemann} betrachtet die unendliche Reihe
\[\zeta(s)=\sum_{n=1}^{\infty}\frac{1}{n^{s}},\]
wo \(s\) eine komplexe Variable ist, deren Abszisse ich stets \(\sigma\), deren Ordinate ich stets \(t\) nennen werde: \(s=\sigma+ti\). Es bedeutet \(x^{s}\) dabei \(e^{s\log x}\), wo der reelle Wert des Logarithmus gemeint ist. Es ist leicht zu zeigen, daß die unendliche Reihe in der Halbebene \(\sigma>1\) konvergiert, sogar absolut konvergiert und dort eine reguläre analytische Funktion von \(s\) darstellt. Das ist uns heute nach dem \Sp{Weierstraß}schen Doppelreihensatz trivial; \Sp{Riemann} begründete es direkt. Es entsteht nun die Frage, ob \(\zeta(s)\) über die Gerade \(\sigma=1\) fortgesetzt werden kann. \Sp{Riemann} bewies, daß die Funktion \(\zeta(s)\) in der ganzen Ebene bis auf den Punkt \(s=1\) regulär ist, und daß \(s=1\) Pol erster Ordnung mit dem Residuum 1 ist. \(\zeta(s)-\frac{1}{s-1}\) ist also eine ganze transzendente Funktion. \Sp{Riemann} bewies ferner die Funktionalgleichung
\[\zeta(1-s)=\frac{2}{(2\pi)^{s}}\cos\frac{s\pi}{2}\Gamma(s)\zeta(s),\]
welche uns lehrt, daß wir die Funktion in der ganzen Ebene beherrschen, \NFolio{LA12}{213}wenn wir sie in der Halbebene \(\sigma\geqq\frac{1}{2}\) gut genug studiert haben. Für \(\sigma>1\) besteht die leicht beweisbare Identität
\[\zeta(s)=\prod_{p}\frac{1}{1-\frac{1}{p^{s}}},\]
wo \(p\) alle Primzahlen in beliebiger Reihenfolge durchläuft. Sie sagt nichts anderes aus als die Tatsache der eindeutigen Zerlegbarkeit der zusammengesetzten Zahlen in Primfaktoren; wenn nämlich der auf \(p\) bezügliche Faktor in die (sogar für \(\sigma>0\) konvergente) geometrische Reihe
\[\frac{1}{1-\frac{1}{p^{s}}}=1+\frac{1}{p^{s}}+\frac{1}{p^{2s}}+\frac{1}{p^{3s}}+\cdots\]
entwickelt wird und alle diese Reihen multipliziert werden, so kommt für \(\sigma>1\) (wie formal klar und auch leicht zu rechtfertigen ist) genau die Reihe
\[\sum_{n=1}^{\infty}\frac{1}{n^{s}}\]
heraus, da ja jedes \(n\) eindeutig \(2^{a}\,3^{b}\,5^{c}\ldots\) ist, wo alle Exponenten ganze Zahlen \(\geqq 0\) sind. Diese Produktdarstellung, welche natürlich für \Sp{Riemann} die Veranlassung war, \(\zeta(s)\) als Hilfsmittel in die Primzahltheorie einzuführen, lehrt, daß \(\zeta(s)\) rechts von \(\sigma=1\) keine Nullstelle besitzt. Die Funktionalgleichung transformiert diese Halbebene in \(\sigma<0\), und \Sp{Riemann} konnte leicht aus ihr ablesen, daß \(\zeta(s)\) zwar in den Punkten \(-2\), \(-4\), \(-6\), \(\ldots\), \(-2q\), \(\ldots\) je eine Nullstelle erster Ordnung besitzt (ich will diese die trivialen Nullstellen nennen), daß aber sonst in der Halbebene \(\sigma<0\) keine Nullstelle gelegen ist. Jede sonst noch etwa vorhandene Nullstelle gehört daher dem Streifen \(0\leqq\sigma\leqq 1\) an. Daß auf der reellen Strecke 0 bis 1 keine Wurzel liegt, ist leicht einzusehen. Auf Grund der Tatsache, daß die Funktion für reelle \(s\) reell ist, in Verbindung mit der \Sp{Riemann}schen Funktionalgleichung ist ersichtlich, daß alle etwa im Streifen vorhandenen Nullstellen symmetrisch zur reellen Achse und symmetrisch zur Geraden \(\sigma=\frac{1}{2}\) liegen. \Sp{Riemann} sprach nun, ohne irgend eine derselben beweisen zu können, folgende 6 Vermutungen aus; sie sind nicht unabhängig, und ich wähle diese Formulierung, weil die nachfolgenden historischen Erörterungen dann verständlicher sind.

\LineKey{or-eq-70-I}\Go{or-eq-70-I}{(I)} Es gibt unendlich viele Nullstellen von \(\zeta(s)\) im Streifen \(0\leqq\sigma\leqq 1\).

\LineKey{or-eq-71-II}\Go{or-eq-71-II}{(II)} Wenn für \(T>0\) unter \(N(T)\) die Anzahl der Nullstellen des Rechtecks
\[0\leqq\sigma\leqq 1,\quad 0\leqq t\leqq T\] \NFolio{LA12}{214}verstanden wird, die natürlich endlich ist und nach \Go{or-eq-70-I}{(I)} mit \(T\) unendlich wird, so ist
\[N(T)=\frac{1}{2\pi}T\log T-\frac{1+\log(2\pi)}{2\pi}T+O(\log T);\]
unter \(O(g(T))\) verstehe ich immer eine Funktion, deren Quotient durch \(g(T)\) für alle hinreichend großen \(T\) absolut genommen unterhalb einer endlichen Schranke liegt.

\LineKey{or-eq-72-III}\Go{or-eq-72-III}{(III)} [was übrigens aus II reichlich folgt] Wenn \(\varrho\) alle nicht trivialen Wurzeln von \(\zeta(s)\) durchläuft, so ist
\[\sum_{\varrho}\frac{1}{|\varrho|^{2}}\]
konvergent.

\noindent Hieraus folgt in heutiger Bezeichnungsweise, daß die \Sp{Weierstraß}sche Produktdarstellung der ganzen Funktion \((s-1)\zeta(s)\) die Gestalt
\[(s-1)\zeta(s)=e^{K(s)}\prod_{\mathfrak{w}}\left(1-\frac{s}{\mathfrak{w}}\right)e^{\frac{s}{\mathfrak{w}}}\]
hat, wo \(\mathfrak{w}\) alle Wurzeln von \(\zeta(s)\) durchläuft und \(K(s)\) eine ganze transzendente Funktion ist.

\Sp{Riemann} vermutete weiter:

\LineKey{or-eq-75-IV}\Go{or-eq-75-IV}{(IV)} \(K(s)\) ist eine lineare Funktion von \(s\); in heutiger Bezeichnungsweise: die ganze Funktion hat endliches Geschlecht und zwar das Geschlecht 1.

\LineKey{or-eq-76-V}\Go{or-eq-76-V}{(V)} Die Wurzeln von \(\zeta(s)\) im Streifen \(0\leqq\sigma\leqq 1\) haben alle den reellen Teil \(\frac{1}{2}\).

\LineKey{or-eq-77-VI}\Go{or-eq-77-VI}{(VI)} Es besteht eine gewisse Identität für \(\pi(x)\), die ich oben schon erwähnt habe, aber hier nicht aufschreiben will, zumal sie nur das Ende eines Seitenweges darstellt und für die anderen Fortschritte der Primzahltheorie nicht von Bedeutung ist.

Die \Sp{Riemann}schen Anregungen lagen 34 Jahre brach. Erst im Jahre 1893 gelang es Herrn \Sp{Hadamard}, nachdem er zu diesem Zwecke uns als Abschluß früherer Ansätze von \Sp{Poincaré} und \Sp{Laguerre} die Theorie der ganzen Funktionen endlichen Geschlechtes geschenkt hatte, die \Sp{Riemann}schen Vermutungen \Go{or-eq-70-I}{(I)}, \Go{or-eq-72-III}{(III)} und \Go{or-eq-75-IV}{(IV)} zu beweisen, also die Existenz jener geheimnisvollen Nullstellen, die Konvergenz der Summe der absoluten Werte ihrer reziproken Quadrate, und daß die Funktion \((s-1)\zeta(s)\) das Geschlecht 1 hat. Herr \Sp{Hadamard} betont besonders, daß er die \Sp{Riemann}sche Vermutung \Go{or-eq-71-II}{(II)} nicht beweisen konnte, nicht einmal die Existenz des Limes
\[\lim_{T=\infty}\frac{N(T)}{T\log T}.\]

\NFolio{LA12}{215}Des weiteren hat sich Herr \Sp{von Mangoldt} zwei große Verdienste um die Primzahltheorie erworben. Erstens bewies er im Jahre 1895, von den \Sp{Hadamard}schen Resultaten ausgehend, durch Hinzufügung einer langen Reihe weiterer Schlüsse die \Sp{Riemann}sche Primzahlformel \Go{or-eq-77-VI}{(VI)}, und zweitens bewies Herr \Sp{von Mangoldt} im Jahre 1905 die \Sp{Riemann}sche Vermutung \Go{or-eq-71-II}{(II)} über \(N(T)\). Für beide \Sp{von Mangoldt}schen Resultate habe ich übrigens später viel kürzere Beweise angegeben.

Von den 6 \Sp{Riemann}schen Vermutungen blieb also allein \Go{or-eq-76-V}{(V)} offen; und diese Frage, ob wirklich die nicht trivialen Nullstellen \(\beta+\gamma i\) von \(\zeta(s)\) alle den reellen Teil \(\frac{1}{2}\) haben, ist bis heute ungelöst. Bewiesen wurde nur 1896 durch die Herren \Sp{Hadamard} und \Sp{de la Vallée Poussin}, daß \(\beta<1\), also wegen der Funktionalgleichung \(0<\beta<1\) ist, und 1899 durch Herrn \Sp{de la Vallée Poussin}, daß bei passender Wahl einer absoluten positiven Konstanten \(c\) stets
\[\beta<1-\frac{1}{c\log|\gamma|}\]
ist, also
\[\frac{1}{c\log|\gamma|}<\beta<1-\frac{1}{c\log|\gamma|}\]
ist. Von dem Streifen \(0\leqq\sigma\leqq 1\) ist also auf beiden Seiten ein bestimmtes Flächenstück, das oben und unten immer dünner wird, aber doch unendlichen Flächeninhalt hat, herausgeschnitten, so daß dort \(\zeta(s)\neq 0\) ist. Für die ersten Nullstellen hat allerdings Herr \Sp{de la Vallée Poussin} 1899 bewiesen, daß sie auf der Geraden \(\sigma=\frac{1}{2}\) liegen. In besonders geschickter Weise hat kürzlich, 1912, Herr \Sp{Backlund} diesen Beweis für die ersten 58 Nullstellen, nämlich alle zwischen den Ordinaten \(-100\) und \(100\) gelegenen, geführt; diese Wurzeln ergeben sich außerdem als einfache Wurzeln. Mehr weiß man nicht über die Nullstellen der Zetafunktion.

Nun zurück zur Primzahltheorie! Auf die \Sp{Hadamard}schen Resultate gestützt haben unabhängig und gleichzeitig im Jahre 1896 Herr \Sp{Hadamard} und Herr \Sp{de la Vallée Poussin} den Primzahlsatz bewiesen, auf ganz verschiedenen Wegen abgesehen von der gemeinsamen Grundlage. Einen dritten, auch hierauf basierenden Beweis gab Herr \Sp{von Koch} 1901. Ich habe später, im Jahre 1903, einen vierten Beweis angegeben, welcher nicht nur viel kürzer ist, sondern von jener heute klassisch gewordenen \Sp{Hadamard}schen Theorie der ganzen Funktionen keinen Gebrauch macht. Dieser letztere Umstand war von größter Bedeutung für die Theorie der Primideale eines algebraischen Zahlkörpers, welche die Primzahltheorie als Spezialfall enthält. Hier weiß man von \NFolio{LA12}{216}der zugehörigen verallgemeinerten Zetafunktion bis heute nicht, ob sie in der ganzen Ebene existiert, und meine Methode war daher die erste und bis heute einzige, welche zum Beweise des sogenannten Primidealsatzes führt, den ich 1903 entdeckt habe, mit dem Wortlaut: In jedem algebraischen Körper gibt es asymptotisch gleich viele Primideale, deren Norm \(\leqq x\) ist, indem eben diese Anzahl für jeden Körper \(\sim\frac{x}{\log x}\) ist; doch will ich in diesem Vortrag nur von Primzahlen reden und nicht weiter auf Körper und Ideale abschweifen. Ich erwähnte vorhin Herrn \Sp{de la Vallée Poussin} als einen der beiden Forscher, denen unabhängig die Lösung des klassischen \Sp{Gauß-Legendre-Dirichlet}schen Problems geglückt ist; der Primzahlsatz läßt sich auch
\[\pi(x)\sim Li(x)\]
(sprich: Integrallogarithmus von \(x\)) schreiben, indem bekanntlich
\[\frac{x}{\log x}\sim\int\limits_{2}^{x}\frac{du}{\log u}\]
und dies Integral plus einer additiven Konstanten \(=Li(x)\) ist. Das folgende Resultat, welches den Primzahlsatz enthält, hat Herr \Sp{de la Vallée Poussin} allein entdeckt, nämlich den Satz
\[\pi(x)=Li(x)+O\left(\frac{x}{\log^{q}x}\right),\]
wo \(q\) eine beliebig große Konstante ist. Er bewies sogar
\[\pi(x)=Li(x)+O\left(xe^{-\alpha\sqrt{\log x}}\right),\]
wo \(\alpha\) eine bestimmte positive Konstante ist.

Nun kehre ich zur arithmetischen Reihe zurück. Die Herren \Sp{Hadamard} und \Sp{de la Vallée Poussin} bewiesen 1896 unabhängig für die Anzahl \(\pi_1(x)\) der Primzahlen in der Progression \(ky+l\)
\[\pi_1(x)\sim\frac{1}{\varphi(k)}\frac{x}{\log x},\]
woraus durch Division die Richtigkeit der \Sp{Legendre-Dirichlet}schen Vermutung folgt, daß die Anzahlen für zwei Progressionen mit der Differenz \(k\) asymptotisch gleich sind. Herr \Sp{de la Vallée Poussin} konnte, ohne es besonders anzuführen, sogar
\[\pi_1(x)=\frac{1}{\varphi(k)}Li(x)+O\left(xe^{-\alpha\sqrt{\log x}}\right)\]
beweisen, wo \(\alpha\) eine nur von \(k\) und \(l\) abhängige oder, was auf dasselbe hinauskommt, nur von \(k\) abhängige Konstante bezeichnet; ich bewies dies später kürzer und sogar mit absolut konstantem \(\alpha\).

\NFolio{LA12}{217}Nun sei noch von einem anderen analogen Problem die Rede, das ich bisher nicht gestreift habe. Es sei eine quadratische Form \(au^2+buv+cv^2\) gegeben und dabei \(a\), \(b\), \(c\) teilerfremd, ferner \(a>0\) im Falle \(b^2-4ac<0\). Es sind dabei \(u\), \(v\) ganzzahlige Variable. \Sp{Dirichlet} hat einen Beweis dafür skizziert, daß die quadratische Form unendlich viele Primzahlen darstellt, ohne den Hauptpunkt, das Nichtverschwinden gewisser Reihen, genauer auszuführen. Das tat erst Herr \Sp{Weber} 1882; aus einem 1909 herausgegebenen Manuskripte E. \Sp{Scherings} ist ersichtlich, daß auch dieser einen vollständigen Beweis besessen hat. Herr \Sp{de la Vallée Poussin} bewies nun 1897 durch eine lange und scharfsinnige Schlußkette sogar das Analogon zum Primzahlsatz, und meine allgemeinen Untersuchungen über Primideale in sogenannten Idealklassen lieferten 1907 durch passende Spezialisierung den \Sp{de la Vallée Poussin}schen Satz und sogar einen schärferen, nämlich als Anzahl der durch die Form darstellbaren Primzahlen \(\leqq x\)
\[\frac{1}{h}Li(x)+O\left(xe^{-\sqrt[\gamma]{\log x}}\right),\]
wo \(\gamma\) eine positive Konstante ist und \(h\) die Klassenzahl oder (für sog. zweiseitige Klassen) ihr Doppeltes bezeichnet.

Nun habe ich bisher in diesem Vortrag abwechselnd von zwei ganz getrennten Forschungsobjekten gesprochen, einerseits von den Primzahlen, andererseits von der \Sp{Riemann}schen Zetafunktion; allgemeiner ausgedrückt: einerseits von gewissen zahlentheoretischen Funktionen, andererseits von gewissen analytischen Funktionen. Welches ist die Brücke? Wieso hat speziell das Studium der Zetafunktion zum Beweise des Primzahlsatzes geführt?

Es sei \(a_n\) eine beliebige zahlentheoretische Funktion; dann kann ich formal ohne Rücksicht auf Konvergenz die unendliche Reihe
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}\]
aufschreiben. Es besteht nun ein gewisser Zusammenhang zwischen den Eigenschaften dieser Reihe als analytischer Funktion von \(s\) und dem Verhalten der Summe
\[\sum_{n=1}^{[x]}a_n\]
für große \(x\); \([x]\) bezeichnet die größte ganze Zahl \(\leqq x\). Ehe ich diesen Zusammenhang andeute, will ich an einem Beispiel zeigen, welche Zahlenmenge \(a_n\) für das Primzahlproblem ausschlaggebend ist. Ich sagte schon, daß alles auf das Studium der Funktion \(\psi(x)\), d. h. der Funktion
\[\psi(x)-[x]=\sum_{p^m\leqq x}\log p-\sum_{n=1}^{[x]}1,\] \NFolio{LA12}{218}ankommt; da habe ich also zu setzen:
\[a_n=\left\{\begin{aligned}\log p-1&\text{ für }n=p^m(m\geqq 1),\\-1&\text{ sonst.}\end{aligned}\right.\]
Die zugehörige Funktion ist nun aber, wie leicht aus der Produktdarstellung von \(\zeta(s)\) folgt, für \(\sigma>1\)
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}=\sum_{p,m}\frac{\log p}{p^{ms}}-\sum_{n=1}^{\infty}\frac{1}{n^s}=-\frac{\zeta'(s)}{\zeta(s)}-\zeta(s).\]

Nun denken wir uns \(a_n\) wieder allgemein. Über das Konvergenzgebiet einer solchen sog. \Sp{Dirichlet}schen Reihe
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}\]
hat Herr \Sp{Jensen} im Jahre 1884 den fundamentalen Satz entdeckt, daß es eine Halbebene
\[\sigma>\gamma\]
ist, ganz analog, wie das Konvergenzgebiet einer Potenzreihe
\[\sum_{n=1}^{\infty}a_nx^n\]
ein Kreis ist; nämlich Konvergenz rechts von \(\sigma=\gamma\), Divergenz links von \(\sigma=\gamma\), wobei zwei extreme Fälle möglich sind: Konvergenz überall, d. h. \(\gamma=-\infty\), und Konvergenz nirgends, d. h. \(\gamma=+\infty\). Potenzreihen und \Sp{Dirichlet}sche Reihen sind beides Spezialfälle einer allgemeineren Reihenkategorie
\[\sum_{n=1}^{\infty}a_ne^{-\lambda_ns},\]
wo
\[\lambda_1<\lambda_2<\ldots,\lim_{n=\infty}\lambda_n=\infty\]
ist, und bei der Herr \Sp{Jensen} die Existenz einer Konvergenzhalbebene gleichfalls bewies; nämlich die \Sp{Dirichlet}sche Reihe der Spezialfall \(\lambda_n=\log n\), die Potenzreihe der Spezialfall \(\lambda_n=n\), \(e^{-s}=x\) als Variable angesehen; ich will aber hier nicht von diesem allgemeinen Typus \(\lambda_n\) sprechen. In der Konvergenzhalbebene stellt, wie Herr \Sp{Cahen} 1894 als leichte Anwendung der Sätze über gleichmäßige Konvergenz zeigen konnte, die \Sp{Dirichlet}sche Reihe eine reguläre analytische Funktion dar; Herr \Sp{Cahen} konstatierte auch, analog zur bekannten \Sp{Cauchy}schen Darstellung des Konvergenzradius einer Potenzreihe, daß hier im Falle \(\gamma\geqq 0\) die sog. Konvergenzabszisse \(\gamma\) die untere Grenze aller \(c\) ist, für welche die Relation
\[\sum_{n=1}^{[x]}a_n=O(x^c)\] \NFolio{LA12}{219}richtig ist. Die Konvergenzabszisse der \Sp{Dirichlet}schen Reihe gibt uns also Aufschluß über das Anwachsen der summatorischen Funktion
\[\sum_{n=1}^{[x]}a_n\]
in Bezug auf Potenzen von \(x\) als Vergleich. Zum Beweise des Primzahlsatzes mußten allerdings feinere Vergleichsskalen hinzugenommen werden. Denn die bloße Tatsache, daß die \Sp{Dirichlet}sche Reihe für
\[-\frac{\zeta'(s)}{\zeta(s)}-\zeta(s)\]
ihre Konvergenzabszisse \(\leqq 1\) hat (und mehr weiß man bis heute nicht über diese Zahl!) besagt nur, daß \(\psi(x)-x=O(x^c)\) für jedes \(c>1\) ist, was trivial ist; man will aber
\[\lim_{x=\infty}\frac{\psi(x)-x}{x}=0\]
beweisen.

Da ich einmal von der Analogie der \Sp{Dirichlet}schen Reihen mit den Potenzreihen gesprochen habe, so möchte ich nicht unterlassen, auch zweier Unterschiede Erwähnung zu tun.

Erstens: Aus der Konvergenz einer Potenzreihe in einem Punkte folgt bekanntlich ihre absolute Konvergenz in jedem Punkte, welcher näher am Mittelpunkt liegt. Die Potenzreihe konvergiert also absolut im Innern ihres Konvergenzkreises. Bei \Sp{Dirichlet}schen Reihen ist dies nicht der Fall; sondern es folgen --- allgemein gesprochen --- von links nach rechts drei Gebiete auf einander: Eine Halbebene der Divergenz, ein Streifen bedingter Konvergenz, dessen Dicke übrigens höchstens 1 ist, und eine Halbebene absoluter Konvergenz. Beispiel:
\[\sum_{n=1}^{\infty}\frac{(-1)^{n+1}}{n^s}=\frac{1}{1^s}-\frac{1}{2^s}+\frac{1}{3^s}-\frac{1}{4^s}+\cdots\]
divergiert für \(\sigma<0\), konvergiert bedingt für \(0<\sigma<1\), absolut für \(\sigma>1\). Übrigens ist diese Funktion \(=(1-2^{1-s})\zeta(s)\).

Zweiter Unterschied: Auf dem Konvergenzkreis einer Potenzreihe muß mindestens eine singuläre Stelle der Funktion liegen. Bei \Sp{Dirichlet}schen Reihen braucht dies nicht einmal in beliebiger Nähe der Konvergenzgeraden der Fall zu sein. Das soeben genannte Beispiel stellt sogar eine ganze Funktion dar.

Um nun von meinem Beweise des Primzahlsatzes einen skizzenhaften Begriff zu geben, so will ich nur folgendes sagen: Wenn eine \Sp{Dirichlet}sche Reihe
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}=f(s)\] \NFolio{LA12}{220}für \(\sigma>1\) absolut konvergiert, so ist es ganz leicht, für \(x\geqq 1\) bei jedem \(b>1\) und Integration über die unendliche Gerade \(\sigma=b\) die Identität
\[\sum_{n=1}^{[x]}a_n\log\frac{x}{n}=\frac{1}{2\pi i}\int\limits_{b-\infty i}^{b+\infty i}\frac{x^s}{s^2}f(s)ds\]
nachzuweisen, welche einen genauen Ausdruck für eine mit der zu untersuchenden Funktion
\[\sum_{n=1}^{[x]}a_n=A(x)\]
eng zusammenhängende summatorische Funktion liefert. Die linke Seite jener Identität ist nämlich \(\int\limits_{1}^{x}\frac{A(u)}{u}du\). Unter dem Integral rechts kommt \(x\) als Parameter vor; wenn es gelingt, den Integrationsweg auf Grund des \Sp{Cauchy}schen Satzes durch einen links von der Geraden \(\sigma=1\) verlaufenden Integrationsweg zu ersetzen, so ist der Integrand in jedem festen Punkt des neuen Weges \(o(x)\), d. h. so beschaffen, daß der Quotient durch \(x\) für \(x=\infty\) gegen Null strebt; unter Umständen, die eben beim Primzahlproblem und Primidealproblem glücklicherweise eintreten, kann man aber zeigen, daß das ganze Integral \(o(x)\) ist; so erhalte ich z. B., wenn ich den Ansatz auf die oben genannte Funktion
\[f(s)=-\frac{\zeta'(s)}{\zeta(s)}-\zeta(s)\]
anwende, auf Grund gewisser Hilfssätze von mir über die Zetafunktion
\[\int\limits_{1}^{x}\frac{A(u)}{u}du=o(x),\]
woraus man leicht durch elementare Schlüsse zu
\[A(x)=o(x),\]
d. h. hier
\[\begin{gathered}\psi(x)-[x]=o(x),\\\psi(x)\sim x\end{gathered}\]
übergehen kann und somit den Primzahlsatz erhält. Man kann übrigens allgemein auch \(A(x)\) statt \(\int\limits_{1}^{x}\frac{A(u)}{u}du\) mit \(f(s)\) in Verbindung bringen, durch die für nicht ganze \(x>1\) giltige Identität
\[A(x)=\frac{1}{2\pi i}\int\limits_{b-\infty i}^{b+\infty i}\frac{x^s}{s}f(s)ds.\] \NFolio{LA12}{221}Wegen der nur bedingten Konvergenz des Integrals ist es schwieriger, diese Identität den asymptotischen Schlüssen zu Grunde zu legen. Aber in diesem Jahre 1912 ist es mir gelungen, auch auf diesem Weg zum Ziel zu gelangen.

Ich kehre zurück zu der vorher angedeuteten Beziehung zwischen der Größenordnung der Summe und der Konvergenz der zugehörigen \Sp{Dirichlet}schen Reihe. Ich erinnere nochmals daran, daß das Konvergenzgebiet der Reihe, welches für das Studium der Summe ausschlaggebend ist, nicht durch die obere Grenze der Abszissen der singulären Punkte bestimmt ist, wenn es auch natürlich nicht weiter reichen kann. Es fragt sich also, welche Bedingungen zur Regularität hinzukommen müssen, damit man mit Sicherheit schließen kann: eine \Sp{Dirichlet}sche Reihe, deren Konvergenz sagen wir für \(\sigma>1\) bekannt ist, konvergiert sogar sagen wir für \(\sigma>\tau\), wo \(\tau\) eine bestimmte Zahl \(<1\) ist.

In dieser Richtung habe ich die erste Entdeckung gemacht. Es war schon bekannt, daß, wenn \(\sigma_0\) größer ist als die Konvergenzabszisse einer \Sp{Dirichlet}schen Reihe \(f(s)\), in der Halbebene \(\sigma>\sigma_0\) bei positiv oder negativ ins Unendliche rückendem \(t\) gleichmäßig
\[f(\sigma+ti)=O(|t|)\]
ist. Ich habe nun den Satz bewiesen: „Es sei \(a_n=O(n^{\varepsilon})\) für jedes \(\varepsilon>0\), also die Reihe
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}=f(s)\]
für \(\sigma>1\) absolut konvergent. Die analytische Funktion, welche durch \(f(s)\) definiert ist, sei für \(\sigma\geqq\eta\) regulär, wo \(\eta\) eine bestimmte Zahl des Intervalls \(0<\eta<1\) ist, und in der Halbebene \(\sigma\geqq\eta\) sei gleichmäßig
\[f(s)=O(|t|^a),\]
wo \(a\) eine Konstante ist. Dann ist die \Sp{Dirichlet}sche Reihe über \(\sigma=1\) hinaus konvergent.“ Herr \Sp{Schnee} ging dann weiter und bewies: Wenn \(0\leqq a<1\) ist, so ist die Reihe sicher für \(\sigma>\frac{\eta+a}{1+a}\) konvergent; übrigens habe ich hier später die Einschränkung \(a<1\) ohne Modifikation der Behauptung fortgebracht. Der \Sp{Schnee}sche Satz enthält speziell: Falls für \(\sigma\geqq\eta\)
\[f(s)=O(|t|^a)\]
bei jedem noch so kleinen positiven \(a\) richtig ist, so ist die Reihe für \(\sigma>\eta\) konvergent. Wendet man die \Sp{Schnee}sche Beweismethode auf die (in \(s=1\) einen Pol besitzende) Funktion
\[-\frac{\zeta'(s)}{\zeta(s)}\] \NFolio{LA12}{222}an, so erhält man auf Grund gewisser Eigenschaften der Zetafunktion einen Beweis des Satzes, den zuerst Herr \Sp{von Koch} 1901 auf anderem Wege bewiesen hatte: Unter der Annahme der Richtigkeit der \Sp{Riemann}schen Vermutung \Go{or-eq-76-V}{(V)} ist
\[\psi(x)=x+O(x^{\frac{1}{2}+\varepsilon})\]
mit jedem \(\varepsilon>0\), und
\[\pi(x)=Li(x)+O(x^{\frac{1}{2}+\varepsilon})\]
mit jedem \(\varepsilon>0\). \emph{Mutatis mutandis}, falls die obere Grenze der reellen Teile der Nullstellen von \(\zeta(s)\) zwischen \(\frac{1}{2}\) exkl. und 1 exkl. liegen sollte. Übrigens wäre, wie Herr \Sp{von Koch} damals zuerst und ich später mit meinen Methoden kürzer bewies, das \(x^{\varepsilon}\) in den beiden letzten Formeln auch durch \(\log^2x\) bezw. \(\log x\) ersetzbar.

Ich benutze diese Gelegenheit, um über eine andere spezielle \Sp{Dirichlet}sche Reihe ein paar Worte zu sagen: Für \(\sigma>1\) ist
\[\frac{1}{\zeta(s)}=\sum_{n=1}^{\infty}\frac{\mu(n)}{n^s},\]
wo \(\mu(n)\) die sog. \Sp{Möbius}sche Funktion bezeichnet:

\(\mu(1)=1\);

\(\mu(n)=0\) für Zahlen, die mindestens eine Primzahl öfter als einmal enthalten;

\(\mu(n)=(-1)^{\varrho}\) für quadratfreie Zahlen \(>1\), die aus genau \(\varrho\) verschiedenen Primfaktoren bestehen.

\noindent \Sp{Stieltjes} sprach 1885 die Behauptung
\[\sum_{n=1}^{x}\mu(n)=O(\sqrt{x})\]
aus, ohne seinen vermeintlichen Beweis mitzuteilen. Ob \Sp{Stieltjes}' Behauptung richtig ist, weiß ich nicht. Mit ihr wäre auch die \Sp{Riemann}sche Vermutung bewiesen, indem aus \Sp{Stieltjes}' Behauptung \emph{a fortiori} die Konvergenz von
\[\sum_{n=1}^{\infty}\frac{\mu(n)}{n^s}\]
für \(\sigma>\frac{1}{2}\), also die \Sp{Riemann}sche Behauptung und noch mehr --- z. B. daß alle Nullstellen von \(\zeta(s)\) einfache seien --- folgen würde. Ich habe aus meinem oben genannten Satz über \Sp{Dirichlet}sche Reihen, dessen Voraussetzungen bei \(\frac{1}{\zeta(s)}\) verifiziert werden können, folgern können, daß umgekehrt aus der Richtigkeit der \Sp{Riemann}schen Vermutung die Konvergenz der Reihe
\[\sum_{n=1}^{\infty}\frac{\mu(n)}{n^s}\] \NFolio{LA12}{223}über \(s=1\) hinaus folgen würde. Aber es blieb einem jüngeren englischen Forscher aus dieser Stadt Cambridge, Herrn \Sp{Littlewood}, vorbehalten, in diesem Jahre 1912 zu beweisen, daß diese Reihe dann sogar für \(\sigma>\frac{1}{2}\) konvergieren würde. Es gelang ihm nämlich durch scharfsinnige Schlüsse, für jedes \(\delta>0\) und jedes \(\varepsilon>0\) zu beweisen, daß unter der Annahme der Richtigkeit der \Sp{Riemann}schen Vermutung für \(\sigma\geqq\frac{1}{2}+\delta\)
\[\frac{1}{\zeta(s)}=O(|t|^{\varepsilon})\]
wäre; daraus folgt nach dem Satz von \Sp{Schnee} ohne weiteres die Behauptung.

Nun will ich wieder von der \Sp{Riemann}schen Vermutung absehen und mich auf den festen Boden der mathematischen Wahrheiten zurückbegeben. Was weiß man über die \(\mu\)-Reihe? \Sp{Euler} vermutete 1748, ohne es beweisen zu können, und Herr \Sp{von Mangoldt} bewies 1897, daß
\[\sum_{n=1}^{\infty}\frac{\mu(n)}{n}\]
konvergiert; \Sp{Möbius} vermutete 1832, ohne es beweisen zu können, und ich bewies 1899, daß sogar
\[\sum_{n=1}^{\infty}\frac{\mu(n)\log n}{n}\]
konvergiert. Ich bewies 1903, daß
\[\sum_{n=1}^{\infty}\frac{\mu(n)}{n^s}\]
auf der ganzen Geraden \(\sigma=1\) konvergiert und natürlich \(\frac{1}{\zeta(s)}\) darstellt, ja sogar, daß
\[\sum_{n=1}^{\infty}\frac{\mu(n)\log^qn}{n^s}\]
für jedes noch so große feste \(q\) auf der Geraden \(\sigma=1\) konvergiert; viel mehr weiß man über diese Frage nicht. Ich habe aber 1905 die Konvergenz der soeben genannten Reihe auch mit der Modifikation bewiesen, daß \(n\) nicht alle ganzen Zahlen, sondern nur die einer arithmetischen Progression durchläuft. Desgleichen, wenn statt \(\mu(n)\) die \Sp{Liouville}sche Funktion \(\lambda(n)\) steht, die stets \(+1\) oder \(-1\) ist, je nachdem die Anzahl der Primfaktoren von \(n\), mehrfache mehrfach gezählt, gerade oder ungerade ist. Hieraus ergab sich das Korollar: In jeder arithmetischen Progression gibt es asymptotisch ebensoviele Zahlen, die aus einer geraden, als solche, die aus einer ungeraden Anzahl von Primfaktoren zusammengesetzt sind.

\NFolio{LA12}{224}Übrigens ist es nicht ohne Interesse zu untersuchen, ob die genannten aus denselben transzendenten Quellen geschöpften Sätze über \(\pi(x)\) und \(\mu(n)\) aus einander direkt durch elementare Schlüsse hergeleitet werden können. Erst 1911 gelang es mir zu beweisen, daß der Primzahlsatz und der \Sp{von Mangoldt}sche Satz
\[\sum_{n=1}^{\infty}\frac{\mu(n)}{n}=0\]
in diesem Sinne äquivalent sind; die eine Hälfte hiervon hatte ich schon 1899 in meiner Dissertation bewiesen.

Über Primzahlen möchte ich nur noch weniges sagen, um mich dann etwas in die Theorie der Zetafunktion zu vertiefen, deren Studium auch ohne Rücksicht auf vorläufige Anwendbarkeit in einer Reihe hervorragender Arbeiten der neueren Zeit, insbesondere meines Freundes \Sp{Bohr} in Kopenhagen, zum Selbstzweck geworden ist.

Die Primzahlen will ich verlassen, nachdem ich einige Fragen genannt haben werde, welche ich für unangreifbar beim gegenwärtigen Stande der Wissenschaft halte. Ich wähle Fragen mit präzisem Wortlaut, nicht so verschwommene wie: „Das Gesetz der Primzahlen zu finden“ oder „\(\pi(x)\) für große \(x\) möglichst gut abzuschätzen.“ Ich nenne vier Fragen und wähle in ihnen spezielle Konstanten, um den Kern deutlicher hervortreten zu lassen.

(1) Stellt die Funktion \(u^2+1\) für ganzzahliges \(u\) unendlich viele Primzahlen dar?

(2) Hat die Gleichung \(m=p+p'\) für jedes gerade \(m>2\) eine Lösung in Primzahlen?

(3) Hat die Gleichung \(2=p-p'\) unendlich viele Lösungen in Primzahlen?

(4) Liegt zwischen \(n^2\) und \((n+1)^2\) für alle positiven ganzen \(n\) mindestens eine Primzahl?

Nun zur Zetafunktion zurück: Für jedes feste \(\sigma\) verstehe ich unter \(\nu(\sigma)\) die untere Grenze der Konstanten \(c\), für welche bei unendlich wachsendem \(t\)
\[\zeta(\sigma+ti)=O(t^c)\]
ist. Leicht beweisbar ist, daß dies \(\nu\) endlich ist, und daß
\[\nu(\sigma)=0\text{ für }\sigma\geqq 1\]
ist; auch folgt aus der \Sp{Riemann}schen Funktionalgleichung und einer \Sp{Stieltjes}schen Abschätzung der Gammafunktion leicht
\[\nu(1-\sigma)=\nu(\sigma)+\sigma-\frac{1}{2}\] \NFolio{LA12}{225}für jedes reelle \(\sigma\); für \(\sigma\leqq 0\) ist also
\[\nu(\sigma)=\frac{1}{2}-\sigma.\]
Wie verläuft nun die Kurve \(\nu=\nu(\sigma)\) auf der Strecke \(0\leqq\sigma\leqq 1\)? Herr \Sp{Lindelöf} hat auf Grund eines allgemeinen funktionentheoretischen Satzes von ihm selbst und Herrn \Sp{Phragmén} bewiesen, daß die Kurve stetig und konvex ist; daraus folgt insbesondere, daß für \(0\leqq\sigma\leqq 1\)
\[\nu(\sigma)\leqq\frac{1-\sigma}{2}\]
ist. Das \Sp{Lindelöf}sche Endresultat ist, daß das Kurvenstück fürs Intervall \(0\leqq\sigma\leqq 1\) dem Dreieck mit den Ecken \((0,\frac{1}{2})\), \((\frac{1}{2},0)\), \((1,0)\) angehört. Mehr weiß ich darüber nicht. Aber Herr \Sp{Littlewood} hat bewiesen, daß unter der Annahme der Richtigkeit der \Sp{Riemann}schen Vermutung für \(\frac{1}{2}\leqq\sigma\leqq 1\)
\[\nu(\sigma)=0,\]
also für \(0\leqq\sigma\leqq\frac{1}{2}\)
\[\nu(\sigma)=\frac{1}{2}-\sigma\]
wäre. Da ich wieder einmal den festen Boden verlassen habe, füge ich hinzu, daß ich 1911 aus der Richtigkeit der \Sp{Riemann}schen Vermutung die Folgerung ziehen konnte, daß dann die Differenz
\[N(T)-\frac{1}{2\pi}T\log T-\frac{1+\log(2\pi)}{2\pi}\Sic{4}T,\]
die nach Herrn \Sp{von Mangoldt} \(O(\log T)\) ist, nicht \(O(1)\) sein könnte.

Und indem ich zur Wirklichkeit zurückkehre, erwähne ich noch, daß es mir zwar nicht gelungen ist, Licht über die geheimnisvollen Zetanullstellen zu verbreiten, wohl aber ein neues Rätsel durch die Entdeckung der folgenden Tatsache (1912) aufzugeben, welche auf einen geheimnisvollen unbekannten Zusammenhang der Nullstellen mit den Primzahlen deutet. Es sei \(x>0\), und \(\varrho\) durchlaufe alle Nullstellen, die der oberen Halbebene angehören, nach wachsender Ordinate geordnet. Dann ist die Reihe
\[\sum_{\varrho}\frac{x^{\varrho}}{\varrho}\]
divergent für \(x=1\), \(x=p^m\), \(x=\frac{1}{p^m}\); konvergent für alle anderen \(x>0\); gleichmäßig konvergent in jedem Intervall \(x_0<x<x_1\), welches innen und an den Enden von jenen Divergenzpunkten frei ist; ungleichmäßig konvergent in jedem Intervall \(x_0<x<x_1\), welches innen keinen Divergenzpunkt enthält, aber an mindestens einen solchen angrenzt.

Ich komme jetzt zu einigen anderen Untersuchungen über \(\zeta(s)\). Es sind bei einer analytischen Funktion die Punkte, an denen sie 0 ist, zwar sehr wichtig; ebenso interessant sind aber die Punkte, an denen \NFolio{LA12}{226}sie einen bestimmten Wert \(a\) annimmt. Zu beweisen, daß \(\zeta(s)\) jeden Wert \(a\) annimmt, ist ein leichtes. Wo liegen aber die Wurzeln von \(\zeta(s)=a\)? Die erste Frage ist, welche Werte \(\zeta(s)\) in der Halbebene \(\sigma>1\) annimmt, aus der eine Umgebung des Poles \(s=1\), z. B. durch einen Halbkreis mit dem Radius 1, herausgeschnitten ist. Herr \Sp{Bohr} hat 1910 die --- für mich wenigstens --- ganz unerwartete Tatsache bewiesen, daß \(\zeta(s)\) in diesem Gebiet nicht beschränkt ist. D. h. die Ungleichung
\[|\zeta(s)|>g\]
hat bei gegebenem \(g>0\) und gegebenem \(t_0>0\) in der Viertelebene \(\sigma>1\), \(t>t_0\) eine Lösung. Daraus schlossen \Sp{Bohr} und ich 1910 in einer gemeinsamen Arbeit, einen \Sp{Lindelöf}schen Ansatz und die Arbeiten von Herrn \Sp{Schottky} und mir über gewisse Verallgemeinerungen des \Sp{Picard}schen Satzes uns zunutze machend: Wenn \(\delta>0\) beliebig gegeben ist, so nimmt \(\zeta(s)\) im Streifen \(1-\delta<\sigma<1+\delta\) alle Werte mit höchstens einer Ausnahme an.

Dadurch entstand Hoffnung, die \Sp{Riemann}sche Vermutung zu widerlegen, indem es z. B. gelingen könnte nachzuweisen, daß \(\zeta(s)\) in der Halbebene \(\sigma>\frac{3}{4}\) den Wert 1 nicht annimmt; dann müßte ja \(\zeta(s)\) daselbst alle übrigen Werte, insbesondere also den Wert 0 annehmen, während die \Sp{Riemann}sche Vermutung offenbar mit der Behauptung \(\zeta(s)\neq 0\) für \(\sigma>\frac{1}{2}\) identisch ist. Die Möglichkeit, auf diesem Wege das \Sp{Riemann}sche Problem zu lösen, verschwand aber dadurch, daß Herr \Sp{Bohr} 1911 die erstaunliche Tatsache nachwies, daß \(\zeta(s)\) bereits im Streifen \(1<\sigma<1+\delta\) jeden von 0 verschiedenen Wert annimmt, sogar unendlich oft.

Nun bewies Herr \Sp{Littlewood} in der schon mehrfach erwähnten Arbeit aus diesem Jahre noch den Satz: Für jedes \(\delta>0\) hat in der Halbebene \(\sigma>1-\delta\) mindestens eine der beiden Funktionen \(\zeta(s)\) und \(\zeta'(s)\) eine Nullstelle. Danach wäre also die \Sp{Riemann}sche Vermutung widerlegt, wenn man das Nichtverschwinden von \(\zeta'(s)\) z. B. in der Halbebene \(\sigma>\frac{9}{10}\) beweisen könnte. Die Untersuchung der Nullstellen in \(\zeta'(s)\) ist ein schwieriges Problem, indem für \(\zeta'(s)\) die schöne Produktdarstellung fehlt, welche das Studium von \(\zeta(s)\) erleichtert. Aber auch hier wußte Herr \Sp{Bohr} Rat, und es gelang ihm in einer am 4. Juni dieses Jahres erschienenen Arbeit zu beweisen: \(\zeta'(s)\) hat sogar in der Halbebene \(\sigma>1\) eine Nullstelle, übrigens unendlich viele, so daß also der \Sp{Littlewood}sche Satz zu keiner Lösung des \Sp{Riemann}schen Problems führen kann. Das fand \Sp{Bohr} mit dem Umwege über
\[\frac{\zeta'(s)}{\zeta(s)}=-\sum_{p}\frac{\log p}{p^s-1};\] \NFolio{LA12}{227}er stellte fest, daß diese Funktion in der Halbebene \(\sigma>1\) den Wert 0 und sogar jeden Wert annimmt; übrigens sogar im festen Streifen \(1<\sigma<1+\delta\), und zwar unendlich oft.

Zum Schluß meines Vortrags will ich erwähnen, daß meine für die Primzahltheorie geschaffenen Hilfsmittel sich auch kürzlich als geeignet erwiesen haben, andere Probleme aus der analytischen Zahlentheorie und über Abzählung von Gitterpunkten in gewissen mehrdimensionalen Bereichen zu lösen, welche vordem unerledigt geblieben waren. Ich habe dies in einer kürzlich erschienenen Abhandlung auseinandergesetzt und will hier nur einen ganz speziellen Satz daraus erwähnen. Die beiden \Sp{Dirichlet}schen Reihen
\[f(s)=1-\frac{1}{3^s}+\frac{1}{5^s}-\frac{1}{7^s}+\frac{1}{9^s}-\frac{1}{11^s}+\cdots\]
und
\[g(s)=1-\frac{1}{5^s}+\frac{1}{7^s}-\frac{1}{11^s}+\frac{1}{13^s}-\frac{1}{17^s}+\cdots\]
konvergieren offenbar für \(\sigma>0\). Ihr formal gebildetes Produkt ist wieder eine \Sp{Dirichlet}sche Reihe
\[\sum_{n=1}^{\infty}\frac{c_n}{n^s};\]
dieselbe konvergiert natürlich für \(\sigma>1\), wo ja die gegebenen Reihen absolut konvergieren; nach einem leicht beweisbaren Satze von \Sp{Stieltjes} (1885) über \Sp{Dirichlet}sche Reihen konvergiert das formale Produkt sogar für \(\sigma>\frac{1}{2}\). Andererseits hat Herr \Sp{Bohr} (1910) ein Beispiel zweier \Sp{Dirichlet}scher Reihen
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}\]
und
\[\sum_{n=1}^{\infty}\frac{b_n}{n^s}\]
gebildet, die für \(\sigma>0\) konvergieren, während ihr formales Produkt
\[\sum_{n=1}^{\infty}\frac{c_n}{n^s}\]
nicht über die durch den \Sp{Stieltjes}schen Satz gelieferte Gerade \(\sigma=\frac{1}{2}\) hinaus konvergiert. Für mein obiges Beispiel \(f(s)g(s)\) kann ich aber Konvergenz für \(\sigma>\frac{1}{3}\) beweisen. Dies spezielle Beispiel repräsentiert natürlich zwei Reihen vom Typus
\[\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s},\] \NFolio{LA12}{228}wo \(\chi(n)\) ein sogenannter Charakter nach einem Modul \(k\) ist. Diese Reihen waren durch \Sp{Dirichlet} beim Beweise des Satzes von der arithmetischen Progression eingeführt, und für jedes Paar solcher Reihen, wenn nur keiner der beiden Charaktere Hauptcharakter ist (sonst konvergiert bekanntlich das Produkt überhaupt nicht einmal für \(s=1\)), kann ich Konvergenz für \(\sigma>\frac{1}{3}\) beweisen.

Ich bitte um Entschuldigung für die Länge meines Vortrags; aber ich habe ohnehin zahlreiche unter mein Thema fallende Dinge nicht berührt. Umfaßt doch allein das Literaturverzeichnis meines 1909 erschienenen \emph{Handbuchs der Lehre von der Verteilung der Primzahlen} mehr als 600 Abhandlungen. Und habe ich doch durch dies Handbuch erreicht, daß zahlreiche Forscher sich diesem interessanten Gebiet zuwandten, so daß seitdem viele weitere Arbeiten darüber erschienen sind. Ich würde mich freuen, wenn es mir durch diesen Vortrag gelungen sein sollte, den einen oder anderen Mitarbeiter noch hinzuzugewinnen.

\selectlanguage{german}\frenchspacing
\UnitStart{3}{No. 3}{3. Zahlkörper mit gleicher Klassenzahl (1918)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1918), pp.~277--284}
\PaperTitle{\NFolio{LA18a}{277}Über imaginär-quadratische Zahlkörper mit gleicher Klassenzahl.}
\Center{Von}
\Center{Edmund Landau.}
\Center{Vorgelegt in der Sitzung vom 15. November 1918.}
\Head{\SecKey{3-s1}\HeadMark{3-h116}{§ 1. Bemerkung von Herrn Remak zu einem klassischen Dirichletschen Beweise}§ 1. Bemerkung von Herrn Remak zu einem klassischen Dirichletschen Beweise.}
Es sei \(k\) eine positive ganze rationale Zahl, \(\chi(n)\) ein Charakter\Fn{Vergl. § 99 meines \emph{Handbuchs der Lehre von der Verteilung der Primzahlen} [Leipzig und Berlin (Teubner), 1909].} \(\mkern-8mu\mo{k}\), \(L(s)=L(s,\chi)\) die zugehörige \Sp{Dirichlet}sche Reihe
\[L(s)=\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s},\]
wo beim Hauptcharakter \(s>1\), sonst \(s>0\) ist. Die ganze Schwierigkeit bei \Sp{Dirichlets} Beweise des Satzes vom Vorhandensein unendlich vieler Primzahlen \(\equiv l\Mod{k}\), wo \((k,l)=1\) ist, besteht bekanntlich darin, für jeden reellen Nicht-Hauptcharakter
\[\EqKey{or-eq-117-1}L(1)\neq 0\tag{1}\]
zu zeigen. Für jeden nicht reellen Charakter pflegt man\Fn{\emph{Handbuch}, § 105.} (1) mühelos aus der Identität
\[\EqKey{or-eq-117-2}\prod_{\chi}L(s,\chi)=e^{\varphi(k)\sum\limits_{p^m\equiv 1\Mod{k}}\frac{1}{mp^{ms}}}\quad(s>1),\tag{2}\]
wo \(\chi\) alle Charaktere durchläuft, so zu schließen: Aus \(L(1,\chi)=0\) würde für den konjugiert-komplexen Charakter \(L(1,\overline{\chi})=0\) folgen; \NFolio{LA18a}{278}wenn \(L_0(s)\) dem Hauptcharakter, \(L_1(s)\) und \(L_2(s)\) jenen beiden Charakteren und \(L_3(s)\), \(\ldots\) den übrigen Charakteren entsprechen, würde also wegen
\[\prod_{\chi}L(s,\chi)=(s-1).(s-1)L_0(s)\cdot\frac{L_1(s)}{s-1}\cdot\frac{L_2(s)}{s-1}\cdot L_3(s)\ldots\]
die linke Seite von \Go{or-eq-117-2}{(2)} bei zu 1 abnehmendem \(s\) gegen
\[0\cdot\frac{\varphi(k)}{k}\cdot L_1'(1).L_2'(1).L_3(1)\cdots=0\]
streben, während nach \Go{or-eq-117-2}{(2)} für \(s>1\)
\[\EqKey{or-eq-117-3}\prod_{\chi}L(s,\chi)>1\tag{3}\]
ist.

Aber für einen reellen Nicht-Hauptcharakter versagt diese Beweismethode, da das Verschwinden eines Faktors der linken Seite von \Go{or-eq-117-2}{(2)} für \(s=1\) nicht das Verschwinden eines zweiten mit sich zieht.

Andererseits folgt bekanntlich, wenn die Ungleichung \Go{or-eq-117-1}{(1)} für jeden \textbf{eigentlichen}\Fn{\emph{Handbuch}, § 125.} reellen Nicht-Hauptcharakter (bei jedem \(k\)) bewiesen ist, ihre Giltigkeit ohne weiteres für jeden \textbf{uneigentlichen} reellen Nicht-Hauptcharakter \(\chi(n)\mo{k}\), wegen der Gleichung\Fn{\emph{Handbuch}, S. 482, Z. 1 v. u.}
\[\EqKey{or-eq-119-4}\sum_{n=1}^{\infty}\frac{\chi(n)}{n}=\prod_{p/k}\left(1-\frac{X(p)}{p}\right)\sum_{n=1}^{\infty}\frac{X(n)}{n},\tag{4}\]
wo \(X(n)\) der zugehörige eigentliche Charakter \(\mkern-8mu\mo{K}\) ist (\(K/k\)).

Herr \Sp{Remak} teilte mir nun kürzlich die folgende hübsche Bemerkung mit: Aus der obigen klassischen Ungleichung \Go{or-eq-117-3}{(3)}, in der ja links auch nicht zwei \textbf{reelle} Faktoren für \(s=1\) verschwinden können, folgt \Go{or-eq-117-1}{(1)} für \textbf{jeden} eigentlichen reellen Nicht-Hauptcharakter mit etwaiger Ausnahme \textbf{eines} einzigen nach \textbf{einem} einzigen Modul \(k\). Herr \Sp{Remak} schließt nämlich so: Es sei \(k_1\neq k_2\); es gebe \(\mkern-8mu\mo{k_1}\) bezw. \(k_2\) je mindestens einen eigentlichen reellen Nicht-Hauptcharakter \(X_1(n)\) bezw. \(X_2(n)\). Dann mögen \(\chi_1(n)\) und \(\chi_2(n)\) die beiden folgendermaßen erklärten uneigentlichen reellen Nicht-Hauptcharaktere \(\mkern-8mu\mo{k_1k_2}\) sein:
\[\begin{aligned}&\chi_1(n)=X_1(n),\quad\chi_2(n)=X_2(n)&&\text{ für }(n,k_1k_2)=1,\\&\chi_1(n)=\chi_2(n)=0&&\text{ für }(n,k_1k_2)>1.\end{aligned}\] \NFolio{LA18a}{279}Die beiden Charaktere \(\chi_1(n)\) und \(\chi_2(n)\) sind verschieden\Fn{Denn ohne Beschränkung der Allgemeinheit sei \(k_1>k_2\). Ich setze \((k_1,k_2)=d\), so daß \(d<k_1\) und \(d/k_1\) ist. Da \(X_1(n)\) eigentlicher Charakter \(\mkern-8mu\mo{k_1}\) ist, gibt es ein \(n_1\), so daß \[n_1\equiv 1\Mod{d},\quad(n_1,k_1)=1,\quad X_1(n_1)\neq 1\] ist. (Denn wäre für \(n_1\equiv 1\Mod{d}\), \((n_1,k_1)=1\) stets \(X_1(n_1)=1\), so wäre stets für \(n_2\equiv n_3\Mod{d}\), \((n_2,k_1)=1\), \((n_3,k_1)=1\), wenn \(n_4\) aus \(n_2\equiv n_3n_4\Mod{k_1}\) bestimmt wird, wegen \((n_4,k_1)=1\) nebst \(n_4\equiv 1\Mod{d}\) \[X_1(n_2)=X_1(n_3)X_1(n_4)=X_1(n_3).)\] Alsdann wähle ich \(n_5\) so, daß \[n_5\equiv n_1\Mod{k_1},\quad n_5\equiv 1\Mod{k_2}\] ist (was wegen \(d/n_1-1\) geht). Dann ist \((n_5,k_1k_2)=1\), also \[\begin{aligned}\chi_1(n_5)&=X_1(n_5)=X_1(n_1)\neq 1,\\\chi_2(n_5)&=X_2(n_5)=X_2(1)=1\neq\chi_1(n_5).\end{aligned}\]}. Wäre nun
\[\EqKey{or-eq-120-5}\sum_{n=1}^{\infty}\frac{X_1(n)}{n}=0=\sum_{n=1}^{\infty}\frac{X_2(n)}{n},\tag{5}\]
also nach \Go{or-eq-119-4}{(4)}
\[\EqKey{or-eq-120-6}\sum_{n=1}^{\infty}\frac{\chi_1(n)}{n}=0=\sum_{n=1}^{\infty}\frac{\chi_2(n)}{n},\tag{6}\]
so folgte aus der für den Modul \(k_1k_2\) aufgeschriebenen Ungleichung \Go{or-eq-117-3}{(3)} nach dem obigen ein Widerspruch.

Diese \Sp{Remak}sche Bemerkung lehrt u. a., daß der \Sp{Dirichlet}sche Satz für alle Primzahlmoduln bis auf höchstens einen unmittelbar aus dem klassischen Beweisanfange folgt. Leider ist hiermit die etwaige Ausnahmeprimzahl nicht abgefangen und unschädlich gemacht.

\Head{\SecKey{3-s2}\HeadMark{3-h122}{§ 2. Modifizierte Ungleichung}§ 2. Modifizierte Ungleichung.}
Für das folgende ist es von ausschlaggebender Bedeutung, daß ich den \Sp{Remak}schen Gedanken etwas abändere und statt der Ungleichung \Go{or-eq-117-3}{(3)} die folgende verwende, die links nicht eine unbeschränkte, sondern die absolut feste Anzahl von 4 Charakteren enthält. Es sei \(\chi_0(n)\) der Hauptcharakter \(\mkern-8mu\mo{k_1k_2}\), \(\chi_3(n)\) der Charakter \(\chi_1(n)\chi_2(n)\), der von \(\chi_0(n)\), \(\chi_1(n)\) und \(\chi_2(n)\) verschieden ist. Es werde für \(\nu=0\), \(s>1\) und für \(\nu=1\), \(2\), \(3\), \(s>0\)
\[L_{\nu}(s)=\sum_{n=1}^{\infty}\frac{\chi_{\nu}(n)}{n^s}\] \NFolio{LA18a}{280}gesetzt. Dann ist für \(s>1\)
\[\EqKey{or-eq-123-7}L_0(s)L_1(s)L_2(s)L_3(s)=\prod_{\nu=1}^{4}\Sic{5}e^{\sum\limits_{p,m}\frac{\chi_{\nu}(p^m)}{mp^{ms}}}=e^{\sum\limits_{p,m}\frac{\sum\limits_{\nu=1}^{4}\chi_{\nu}(p^m)}{mp^{ms}}}\Sic{6}>1,\tag{7}\]
da \(\sum\limits_{\nu=1}^{4}\Sic{7}\chi_{\nu}(p^m)=4\) im Falle \(\chi_1(p^m)=\chi_2(p^m)=1\), sonst aber \(=0\) ist\Fn{Natürlich liegt eben eine Untergruppe vierter Ordnung der Gruppe der Charaktere \(\mkern-8mu\mo{k_1k_2}\) vor.}. Aus \Go{or-eq-123-7}{(7)} folgt offenbar, wenn \Go{or-eq-120-5}{(5)}, also \Go{or-eq-120-6}{(6)} gilt, der Widerspruch so wie oben.

\Head{\SecKey{3-s3}\HeadMark{3-h124}{§ 3. Hauptsatz}§ 3. Hauptsatz.}
Es sei \(-k\) eine negative Fundamentaldiskriminante, \(h(k)\) die Anzahl der Idealklassen des imaginär-quadratischen Körpers \(P(\sqrt{-k})\). Bekanntlich weiß man nicht, ob \(h(k)\) mit \(k\) ins Unendliche wächst; nicht einmal, ob es nur endlich viele imaginär-quadratische Körper mit der Klassenzahl 1 gibt (in denen also alle Ideale Hauptideale sind). Ich kann diese Fragen nicht beantworten, werde aber zum ersten Mal u. a. beweisen:

\emph{Wenn die Gleichung \(h(k)=1\) unendlich viele Lösungen hat, nämlich}
\[\EqKey{or-eq-126-8}k^{(1)}<k^{(2)}<\cdots<k^{(\nu)}<\cdots,\tag{8}\]
\emph{so gilt}
\[k^{(\nu+1)}-k^{(\nu)}\longrightarrow\infty,\]
\emph{sogar von einer Stelle an}
\[k^{(\nu+1)}>k^{(\nu)^{1000}}.\]

Allgemeiner: \emph{Wenn die Gleichung \(h(k)=m\) für irgend ein \(m\) unendlich viele Lösungen} \Go{or-eq-126-8}{(8)} \emph{hat, so ist für jedes reelle \(\omega\) von einer Stelle \(\nu_0=\nu_0(m,\omega)\) an}
\[\EqKey{or-eq-127-9}k^{(\nu+1)}>k^{(\nu)^{\omega}}.\tag{9}\]

Noch allgemeiner: \emph{Wenn die Ungleichung \(h(k)<k^{\frac{1}{2}-\delta}\) für irgend ein \(\delta>0\) unendlich viele Lösungen} \Go{or-eq-126-8}{(8)} \emph{hat, so gilt} \Go{or-eq-127-9}{(9)} \emph{von einer Stelle \(\nu_1=\nu_1(\delta,\omega)\) an.}

Beim Beweise (\Go{or-3-s4}{§ 4}--\Go{or-3-s5}{5}) verwende ich außer der Ungleichung \Go{or-eq-123-7}{(7)} noch die folgenden beiden bekannten Tatsachen:

Erstens die für \(k>4\) giltige Klassenzahlformel\Fn{\Sp{Dirichlet-Dedekind}, \emph{Vorlesungen über Zahlentheorie}, 4. Aufl. [Braunschweig (Vieweg), 1894], S. 638.}
\NFolio{LA18a}{281}\[h(k)=\frac{\sqrt{k}}{\pi}\sum_{k=1}^{\infty}\Sic{8}\left(\frac{-k}{n}\right)\frac{1}{n},\]
wo das \Sp{Kronecker}sche Symbol \(\left(\frac{-k}{n}\right)\) ein eigentlicher reeller Nicht-Hauptcharakter \(\chi(n)\mo{k}\) ist; anders geschrieben:
\[\EqKey{or-eq-130-10}h(k)=\frac{\sqrt{k}}{\pi}L(1)\tag{10}\]
für das zugehörige
\[L(s)=\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s}.\]

Zweitens die bei jedem Nicht-Hauptcharakter \(\mkern-8mu\mo{g}\) giltigen Abschätzungen\Fn{Vergl. S. 74--75 meiner Arbeit \emph{Über das Nichtverschwinden der Dirichletschen Reihen, welche komplexen Charakteren entsprechen} [Mathematische Annalen, Bd. LXX (1911), S. 69--78].}
\[\EqKey{or-eq-131-11}|L(s)|<3\log g\text{ für }s\geqq 1,\tag{11}\]
\[\EqKey{or-eq-131-12}|L'(s)|<2\log^2g\text{ für }s\geqq 1.\tag{12}\]

\Head{\SecKey{3-s4}\HeadMark{3-h132}{§ 4. Relation zwischen zwei Klassenzahlen}§ 4. Relation zwischen zwei Klassenzahlen.}
Ich beweise nunmehr die neue und wichtige Ungleichung:

\emph{Es seien \(-k_1\) und \(-k_2\) verschiedene negative Fundamentaldiskriminanten. Es werde \(h(k_1)=h_1\), \(h(k_2)=h_2\) gesetzt. Dann ist}
\[\EqKey{or-eq-134-13}\frac{h_1}{\sqrt{k_1}\log^2k_1}+\frac{h_2}{\sqrt{k_2}\log^2k_2}>\frac{1}{5\log^5(k_1k_2)}.\tag{13}\]

\textbf{Beweis:} Ich darf mich auf \(k_1>4\), \(k_2>4\) beschränken, da z. B. für \(k_1=3\) oder \(4\) bereits
\[\frac{h_1}{\sqrt{k_1}\log^2k_1}>\frac{1}{2\log^5k_1}>\frac{1}{5\log^5(k_1k_2)}\]
ist.

Ich setze \(X_1(n)=\left(\frac{-k_1}{n}\right)\), \(X_2(n)=\left(\frac{-k_2}{n}\right)\), erkläre \(\chi_0(n)\), \(\chi_1(n)\), \(\chi_2(n)\), \(\chi_3(n)\), \(L_{\nu}(s)\) wie in \Go{or-3-s2}{§ 2} und gehe von der Ungleichung \Go{or-eq-123-7}{(7)} aus:
\[\EqKey{or-eq-136-14}L_0(s)L_1(s)L_2(s)L_3(s)>1\quad(s>1).\tag{14}\]

Hierin ist, wenn noch für \(s>0\)
\[\Lambda_1(s)=\sum_{n=1}^{\infty}\frac{X_1(n)}{n^s},\quad\Lambda_2(s)=\sum_{n=1}^{\infty}\frac{X_2(n)}{n^s}\] \NFolio{LA18a}{282}gesetzt wird, nach \Go{or-eq-130-10}{(10)}
\[\EqKey{or-eq-137-15}\frac{\pi h_1}{\sqrt{k_1}}=\Lambda_1(1)\tag{15}\]
und
\[\EqKey{or-eq-137-16}\frac{\pi h_2}{\sqrt{k_2}}=\Lambda_2(1),\tag{16}\]
ferner\Fn{\emph{Handbuch}, S. 482, Z. 1 v. u.} für \(s>1\)
\[\begin{aligned}L_1(s)&=\prod_{p/k_1k_2}\left(1-\frac{X_1(p)}{p^s}\right)\Lambda_1(s),\\L_2(s)&=\prod_{p/k_1k_2}\left(1-\frac{X_2(p)}{p^s}\right)\Lambda_2(s)\end{aligned}\]
und
\[L_0(s)=\prod_{p/k_1k_2}\left(1-\frac{1}{p^s}\right)\zeta(s).\]
Nun ist für \(s>1\) und alle \(p/k_1k_2\)
\[\left(1-\frac{X_1(p)}{p^s}\right)\left(1-\frac{X_2(p)}{p^s}\right)\leqq 1+\frac{1}{p^s},\]
weil mindestens eine der beiden Zahlen \(X_1(p)\), \(X_2(p)\) verschwindet Aus \Go{or-eq-136-14}{(14)} folgt also für \(s>1\) (mit Rücksicht darauf, daß \(\zeta(s)\) \(\Lambda_1(s)\), \(\Lambda_2(s)\) und \(L_3(s)\) positiv sind)
\[\EqKey{or-eq-137-17}\begin{aligned}1&<\prod_{p/k_1k_2}\left(1-\frac{1}{p^s}\right)\prod_{p/k_1k_2}\left(1+\frac{1}{p^s}\right)\zeta(s)\Lambda_1(s)\Lambda_2(s)L_3(s)\\&=\prod_{p/k_1k_2}\left(1-\frac{1}{p^{2s}}\right)\zeta(s)\Lambda_1(s)\Lambda_2(s)L_3(s)<\zeta(s)\Lambda_1(s)\Lambda_2(s)L_3(s);\end{aligned}\tag{17}\]
ferner ist nach \Go{or-eq-131-11}{(11)}
\[\EqKey{or-eq-137-18}L_3(s)<3\log(k_1k_2),\tag{18}\]
nach \Go{or-eq-131-12}{(12)} und \Go{or-eq-137-15}{(15)}
\[\EqKey{or-eq-137-19}\Lambda_1(s)=\Lambda_1(1)+\int_{1}^{s}\Lambda_1'(z)dz<\frac{\pi h_1}{\sqrt{k_1}}+2(s-1)\log^2k_1.\tag{19}\]
Für \(1<s<2\) ist ferner
\[\EqKey{or-eq-137-20}\zeta(s)=\sum_{n=1}^{\infty}\frac{1}{n^s}<1+\int_{1}^{\infty}\frac{dz}{z^s}=1+\frac{1}{s-1}=\frac{s}{s-1}<\frac{2}{s-1}.\tag{20}\]

\NFolio{LA18a}{283}Ich setze nun \(s=1+\frac{\pi h_1}{2\sqrt{k_1}\log^2k_1}=s_0\). Es ist \(1<s_0<2\), weil nach \Go{or-eq-137-15}{(15)} und \Go{or-eq-131-11}{(11)} und mit Rücksicht auf \(\log k_1\geqq\log 7>\frac{3}{2}\)
\[\frac{\pi h_1}{\sqrt{k_1}}<3\log k_1<2\log^2k_1\]
ist. Aus \Go{or-eq-137-19}{(19)} folgt, da beide Glieder rechts gleich werden,
\[\EqKey{or-eq-138-21}\Lambda_1(s_0)<4(s_0-1)\log^2k_1.\tag{21}\]

\Go{or-eq-137-17}{(17)}, \Go{or-eq-137-18}{(18)}, \Go{or-eq-137-20}{(20)} und \Go{or-eq-138-21}{(21)} ergeben
\[\begin{aligned}1&<\frac{2}{s_0-1}4(s_0-1)\log^2k_1\Lambda_2(s_0)3\log(k_1k_2)\\&=24\log^2k_1\log(k_1k_2)\Lambda_2(s_0),\end{aligned}\]
\[\EqKey{or-eq-139-22}\Lambda_2(s_0)>\frac{1}{24\log^2k_1\log(k_1k_2)};\tag{22}\]
nunmehr liefern \Go{or-eq-131-12}{(12)}, \Go{or-eq-137-16}{(16)} und \Go{or-eq-139-22}{(22)}
\[\begin{gathered}\begin{aligned}\frac{\pi h_2}{\sqrt{k_2}}&=\Lambda_2(1)=\Lambda_2(s_0)-\int_{1}^{s_0}\Lambda_2'(z)dz\\&>\frac{1}{24\log^2k_1\log(k_1k_2)}-2(s_0-1)\log^2k_2\\&=\frac{1}{24\log^2k_1\log(k_1k_2)}-\frac{\pi h_1}{\sqrt{k_1}}\frac{\log^2k_2}{\log^2k_1},\end{aligned}\\\frac{h_1}{\sqrt{k_1}\log^2k_1}+\frac{h_2}{\sqrt{k_2}\log^2k_2}>\frac{1}{24\pi\log^2k_1\log^2k_2\log(k_1k_2)},\end{gathered}\]
womit \Go{or-eq-134-13}{(13)} wegen \(\log k_1\log k_2<\left(\frac{\log k_1+\log k_2}{2}\right)^2=\frac{\log^2(k_1k_2)}{4}\), \(24\pi\cdot\frac{1}{16}=\frac{3}{2}\pi<5\) bewiesen ist.

\Head{\SecKey{3-s5}\HeadMark{3-h140}{§ 5. Beweis des Hauptsatzes}§ 5. Beweis des Hauptsatzes.}
Es sei \(\delta>0\), \(k_1<k_2<\frac{e^{k_1^{\frac{\delta}{5}}}}{k_1}\), also \(\log(k_1k_2)<k_1^{\frac{\delta}{5}}\). Dann folgt aus \Go{or-eq-134-13}{(13)}
\[\EqKey{or-eq-141-23}\frac{h_2}{\sqrt{k_2}\log^2k_2}>\frac{1}{5k_1^{\delta}}-\frac{h_1}{\sqrt{k_1}\log^2k_1}.\tag{23}\]

Es sei (für obiges \(\delta\)) unendlich oft
\[h(k)<k^{\frac{1}{2}-\delta},\] \NFolio{LA18a}{284}nämlich für die Zahlen \Go{or-eq-126-8}{(8)}. Dann ist für jedes etwa im Intervall \(k^{(\nu)}<k_2<\frac{e^{k^{(\nu)^{\frac{\delta}{5}}}}}{k^{(\nu)}}\) gelegene \(k_2\) nach \Go{or-eq-141-23}{(23)}
\[\frac{h_2}{\sqrt{k_2}\log^2k_2}>\frac{1}{5k^{(\nu)^{\delta}}}-\frac{k^{(\nu)^{\frac{1}{2}-\delta}}}{\sqrt{k^{(\nu)}}\log^2k^{(\nu)}}=\frac{1}{k^{(\nu)^{\delta}}}\left(\frac{1}{5}-\frac{1}{\log^2k^{(\nu)}}\right),\]
also für \(\nu\geqq\nu_2\)
\[\begin{gathered}\frac{h_2}{\sqrt{k_2}\log^2k_2}>\frac{1}{6k^{(\nu)^{\delta}}}>\frac{1}{6k_2^{\delta}},\\h_2>\frac{1}{6}k_2^{\frac{1}{2}-\delta}\log^2k_2,\end{gathered}\]
folglich für \(\nu\geqq\nu_3\)
\[\EqKey{or-eq-142-24}h_2>k_2^{\frac{1}{2}-\delta}.\tag{24}\]

Falls \(k^{(\nu)}<k_2\leqq k^{(\nu)^{\omega}}\) ist, gilt also wegen \(\lim\limits_{x=\infty}x^{\omega}:\frac{e^{x^{\frac{\delta}{5}}}}{x}=0\) für \(\nu\geqq\nu_1(\delta,\omega)\) die Ungleichung \Go{or-eq-142-24}{(24)}; d. h. für \(\nu\geqq\nu_1(\delta,\omega)\) ist
\[k^{(\nu+1)}>k^{(\nu)^{\omega}},\tag{9}\]
q. e. d.

\selectlanguage{german}\frenchspacing
\UnitStart{4}{No. 4}{4. Über die Klassenzahl (1918)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1918), pp.~285--295}
\PaperTitle{\NFolio{LA18b}{285}Über die Klassenzahl imaginär-quadratischer Zahlkörper.}
\Center{Von}
\Center{Edmund Landau.}
\Center{Vorgelegt in der Sitzung vom 29. November 1918.}
In meiner Abhandlung \emph{Über imaginär-quadratische Zahlkörper mit gleicher Klassenzahl} [diese Nachrichten, Jahrgang 1918, S. 277--284] habe ich mit verhältnismäßig einfachen Mitteln bewiesen:

\emph{Es gebe zu einem \(\delta>0\) unendlich viele negative Fundamentaldiskriminanten}
\[\EqKey{or-eq-148-1}-k^{(1)}>-k^{(2)}>\cdots>-k^{(\nu)}>\cdots,\tag{1}\]
\emph{so daß die Anzahl \(h(k)\) der Idealklassen des Körpers \(\varkappa=P(\sqrt{-k})\) für alle \(k=k^{(\nu)}\) der Ungleichung}
\[\EqKey{or-eq-148-2}h(k)<k^{\frac{1}{2}-\delta}\tag{2}\]
\emph{genügt; dann ist bei jedem \(\omega>1\) für \(\nu\geqq\nu_1=\nu_1(\delta,\omega)\)}
\[k^{(\nu+1)}>k^{(\nu)^{\omega}}.\tag{3}\]

Andererseits war seit 5 Jahren bekannt:

\emph{Unter der} (für alle Fundamentaldiskriminanten \(k\Sic{9}\) von einer Stelle an unbewiesenen!) \emph{Annahme, daß die Zetafunktion \(\zeta_{\varkappa}(s)\) des Körpers \(\varkappa=P(\sqrt{-k})\) keine Wurzel auf der reellen Strecke \(\frac{1}{2}<s<1\) hat\Fn{Insbesondere also, wenn \(\zeta_{\varkappa}(s)\) in der Halbebene \(\sigma>\frac{1}{2}\) nicht verschwindet (verallgemeinerte \Sp{Riemann}sche Vermutung).} oder auch nur keine Wurzel auf der reellen Strecke \(1-\frac{a}{\log k}\leqq s<1\) hat, wo \(a\) irgend eine absolute positive Konstante ist, hat} \Go{or-eq-148-2}{(2)} \emph{bei jedem \(\delta>0\) nur endlich viele Lösungen; zu jedem \(a>0\) gibt es} \NFolio{LA18b}{286}\emph{nämlich ein \(b=b(a)>0\), so daß für jedes \(k\), bei dem \(\zeta_{\varkappa}(s)\neq 0\) auf der Strecke \(1-\frac{a}{\log k}\leqq s<1\) ist,}
\[\EqKey{or-eq-150-4}h(k)>b\frac{\sqrt{k}}{\log k(\log\log k)^{\frac{1}{2}}}\tag{4}\]
\emph{ist.}

Dieser Wortlaut kommt zwar nicht in der Literatur vor, ist aber implizit in einer wichtigen Arbeit von Herrn \Sp{Gronwall}\Fn{\emph{Sur les séries de \Sp{Dirichlet} correspondant à des caractères complexes}\Sic{10} Rendiconti del Circolo Matematico di Palermo, Bd. XXXV (1913), S. 145--159]. Ich mache allerdings darauf aufmerksam, daß Herr \Sp{Gronwall} zwar in den §§ 1--2 für jeden komplexen Charakter die Ungleichung \[\left|\sum_{n=1}^{\infty}\frac{\chi(n)}{n}\right|>\frac{c}{\log k(\log\log k)^{\frac{3}{8}}}\] mit absolut konstantem \(c>0\) richtig bewiesen hat, aber in § 3 die Ungleichung \Go{or-eq-151-7}{(7)} meines Textes für reelle Charaktere irrtümlich auch mit \(\frac{3}{8}\) (statt \(\frac{1}{2}\)) im letz[\Sic{11}en Exponenten ausspricht, als angeblich unmittelbare Folge der Beweismethode aus §§ 1--2. Tatsächlich hatte er in § 2 von der Annahme, daß \(\chi\) komplex ist, nicht nur bei dem in § 1 festgestellten Nichtvorhandensein reeller Wurzeln auf \(s\geqq 1-\frac{a}{\log k}\) Gebrauch gemacht (wofür ja bei reellem \(\chi\) das Postulat \Go{or-eq-151-6}{(6)} eintritt), sondern außerdem auf S. 157, Z. 8 v. u. Immerhin führt sein Weg zu der oben angegebenen Abschätzung \Go{or-eq-151-7}{(7)}. Daß er noch an einer zweiten Stelle, auf S. 156, Z. 2 v. u., die Annahme, daß \(\chi\) komplex ist, benutzt, ist unerheblich; hier hat er übersehen, daß (mag \(\chi\) komplex oder reell sein) die auf S. 156, Z. 6 v. u. bis S. 157, Z. 2 v. o. durch tiefere Betrachtungen hergeleitete Abschätzung \[\left|\mathfrak{R}\frac{L'}{L}\left(\sigma+\frac{1}{8a\log k\sqrt{\log\log k}},\chi\right)\right|<c_{13}\log k\sqrt{\log\log k}\quad(1\leqq\sigma\leqq 2),\] sogar ohne \(\mathfrak{R}\) links, durch die primitivste Majorantenabschätzung \[\left|\frac{L'}{L}(1+\varepsilon,\chi)\right|\leqq-\frac{\zeta'}{\zeta}(1+\varepsilon)<\frac{c_0}{\varepsilon}\quad(\varepsilon>0)\] unmittelbar folgt.} bewiesen worden. Denn erstens ist
\[\EqKey{or-eq-151-5}\zeta_{\varkappa}(s)=\zeta(s)\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s}=\sum_{n=1}^{\infty}\frac{1}{n^s}\cdot\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s},\tag{5}\]
wo \(\chi(n)\) der Charakter \(\left(\frac{-k}{n}\right)\mo{k}\) ist; zweitens ist für \(k>4\)
\[h(k)=\frac{\sqrt{k}}{\pi}\sum_{n=1}^{\infty}\frac{\chi(n)}{n};\] \NFolio{LA18b}{287}drittens hat Herr \Sp{Gronwall} a. a. O. gezeigt: Bei passender Wahl von \(b_1=b_1(a)>0\) gilt bei jedem reellen Nicht-Hauptcharakter \(\chi(n)\mo{k}\) mit
\[\EqKey{or-eq-151-6}\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s}\neq 0\text{ für }s\geqq 1-\frac{a}{\log k}\tag{6}\]
die Abschätzung
\[\EqKey{or-eq-151-7}\sum_{n=1}^{\infty}\frac{\chi(n)}{n}>\frac{b_1}{\log k(\log\log k)^{\frac{1}{2}}}.\tag{7}\]

Herr \Sp{Hecke} teilte mir nun im vorigen Jahre folgenden schönen und kürzeren Beweis für \Go{or-eq-150-4}{(4)} und zugleich für die schärfere Behauptung mit:

\emph{Es ist}
\[\EqKey{or-eq-153-8}h(k)>b_2\frac{\sqrt{k}}{\log k},\tag{8}\]
\emph{wo \(a\) irgend eine absolute positive Konstante ist, das betreffende \(\zeta_{\varkappa}(s)\neq 0\) für \(1-\frac{a}{\log k}\leqq s<1\) vorausgesetzt wird und ein positives \(b_2=b_2(a)\) passend wählbar ist.}

Herr \Sp{Hecke} gestattet mir freundlichst, seinen Beweis dieses Satzes, den ich anwenden werde, einstweilen hier zu publizieren; er selbst will auf die Beweismethode in allgemeinerem Rahmen später zurückkommen.

\textbf{Beweis:} Es ist erlaubt, alsbald \(k>4\) anzunehmen, so daß der Körper \(\varkappa\) genau zwei Einheiten enthält. Für jede Idealklasse \(\mathfrak{K}\) werde
\[\zeta(s;\mathfrak{K})=\sum_{\mathfrak{b}\text{ in }\mathfrak{K}}\frac{1}{N\mathfrak{b}^s}\quad(s>1)\]
gesetzt, so daß
\[\EqKey{or-eq-155-9}\zeta_{\varkappa}(s)=\sum_{\mathfrak{K}}\zeta(s;\mathfrak{K})\quad(s>1)\tag{9}\]
ist. Es bezeichne \(\mathfrak{a}\) ein festes Ideal der Klasse \(\mathfrak{K}^{-1}\); \(\alpha_1\), \(\alpha_2\) irgend eine Basis von \(\mathfrak{a}\); \(Ax^2+Bxy+Cy^2\) bedeute die quadratische Form \(\frac{2}{N\mathfrak{a}\sqrt{k}}(\alpha_1x+\alpha_2y)(\overline{\alpha}_1x+\overline{\alpha}_2y)\) und \(A'x^2+B'xy+C'y^2\) die reziproke Form. Dann ist bekanntlich\Fn{Man pflegt \Go{or-eq-155-10}{(10)} so zu beweisen. Durchläuft \(\mathfrak{b}\) die Klasse \(\mathfrak{K}\), so durchläuft \(\mathfrak{a}\mathfrak{b}\) alle durch \(\mathfrak{a}\) teilbaren Hauptideale; je zwei Zahlen \(\xi\neq 0\) des Ideals \(\mathfrak{a}\) entspricht ein solches Hauptideal; für \(s>1\) ist also \[\begin{gathered}2\zeta(s;\mathfrak{K})=N\mathfrak{a}^s\sum'_{x,y}\frac{1}{(N(\alpha_1x+\alpha_2y))^s}=\left(\frac{2}{\sqrt{k}}\right)^s\sum'_{x,y}\frac{1}{(Ax^2+Bxy+Cy^2)^s},\\2\left(\frac{\sqrt{k}}{2\pi}\right)^s\Gamma(s)\zeta(s;\mathfrak{K})=\sum'_{x,y}\frac{\Gamma(s)}{(\pi(Ax^2+Bxy+Cy^2))^s}\\=\sum'_{x,y}\int_{0}^{\infty}e^{-\pi(Ax^2+Bxy+Cy^2)z}z^{s-1}dz\\=\int_{0}^{\infty}z^{s-1}\sum'_{x,y}e^{-\pi(Ax^2+Bxy+Cy^2)z}dz=\int_{1}^{\infty}+\int_{0}^{1}.\end{gathered}\] Wegen \[\begin{aligned}B^2-4AC&=\frac{4}{N\mathfrak{a}^2k}((\alpha_1\overline{\alpha}_2+\alpha_1\Sic{12}\alpha_2)^2-4\alpha_1\overline{\alpha}_1\alpha_2\overline{\alpha}_2)=\frac{4}{N\mathfrak{a}^2k}(\alpha_1\overline{\alpha}_2-\overline{\alpha}_1\alpha_2)^2\\&=\frac{4}{N\mathfrak{a}^2k}\Delta(\alpha_1,\alpha_2)=-4\end{aligned}\] ist nach einer klassischen Thetaformel für \(z>0\) \[1+\sum'_{x,y}e^{-\pi(Ax^2+Bxy+Cy^2)z}=\frac{1}{z}\left(1+\sum'_{x,y}e^{-\pi(A'x^2+B'xy+C'y^2)\frac{1}{z}}\right),\] also \[\begin{aligned}&\frac{1}{s}+\int_{0}^{1}z^{s-1}\sum'_{x,y}e^{-\pi(Ax^2+Bxy+Cy^2)z}dz\\&=\frac{1}{s-1}+\int_{0}^{1}z^{s-2}\sum'_{x,y}e^{-\pi(A'x^2+B'xy+C'y^2)\frac{1}{z}}dz\\&=\frac{1}{s-1}+\int_{1}^{\infty}z^{-s}\sum'_{x,y}e^{-\pi(A'x^2+B'xy+C'y^2)z}dz.\end{aligned}\]}
\NFolio{LA18b}{288}\[\EqKey{or-eq-155-10}\left\{\begin{aligned}2\left(\frac{\sqrt{k}}{2\pi}\right)^s\Gamma(s)\zeta(s;\mathfrak{K})=&-\frac{1}{s(1-s)}\\&+\int_{1}^{\infty}z^{s-1}\sum'_{x,y}e^{-\pi(Ax^2+Bxy+Cy^2)z}dz\\&+\int_{1}^{\infty}z^{-s}\sum'_{x,y}e^{-\pi(A'x^2+B'xy+C'y^2)z}dz,\end{aligned}\right.\tag{10}\]
wo \(x\), \(y\) in \(\sum'\) alle ganzzahligen Wertepaare exkl. \(x=y=0\) durchlaufen. \Go{or-eq-155-10}{(10)} liefert die Fortsetzung von \(\zeta(s;\mathfrak{K})\) in der ganzen Ebene.

Aus \Go{or-eq-155-10}{(10)} folgt für reelle \(s\), da alle Glieder in beiden \(\sum'\) positiv sind,
\NFolio{LA18b}{289}\[\EqKey{or-eq-156-11}2\left(\frac{\sqrt{k}}{2\pi}\right)^s\Gamma(s)\zeta(s;\mathfrak{K})>-\frac{1}{s(1-s)};\tag{11}\]
für die Hauptklasse \(\mathfrak{K}_0\) speziell schärfer, da \(\mathfrak{a}=\mathfrak{o}\) und hierzu \(\alpha_1=1\) gewählt werden kann, also die Form \(Ax^2+Bxy+Cy^2\) für \(x=1\), \(y=0\) die Zahl \(\frac{2}{\sqrt{k}}\) darstellt,
\[\EqKey{or-eq-156-12}2\left(\frac{\sqrt{k}}{2\pi}\right)^s\Gamma(s)\zeta(s;\mathfrak{K}_0)>-\frac{1}{s(1-s)}+\int_{1}^{\infty}z^{s-1}e^{-\frac{2\pi}{\sqrt{k}}z}dz.\tag{12}\]
Durch Addition der Ungleichung \Go{or-eq-156-12}{(12)} und der \(h(k)-1\) auf die übrigen Klassen bezüglichen Ungleichungen \Go{or-eq-156-11}{(11)} entsteht nach \Go{or-eq-155-9}{(9)}
\[2\left(\frac{\sqrt{k}}{2\pi}\right)^s\Gamma(s)\zeta_{\varkappa}(s)>-\frac{h(k)}{s(1-s)}+\int_{1}^{\infty}z^{s-1}e^{-\frac{2\pi}{\sqrt{k}}z}dz.\]
Ist also \(\zeta_{\varkappa}(s)\) für ein bestimmtes \(s_0\) der Strecke \(0<s<1\) negativ, so folgt
\[h(k)>s_0(1-s_0)\int_{1}^{\infty}z^{s_0-1}e^{-\frac{2\pi}{\sqrt{k}}z}dz;\]
hierin ist
\[\begin{gathered}\int_{1}^{\infty}z^{s_0-1}e^{-\frac{2\pi}{\sqrt{k}}z}dz>\int_{\sqrt{k}}^{\infty}z^{s_0-1}e^{-\frac{2\pi}{\sqrt{k}}z}dz\\=(\sqrt{k})^{s_0}\int_{1}^{\infty}u^{s_0-1}e^{-2\pi u}du>(\sqrt{k})^{s_0}\int_{1}^{\infty}u^{-1}e^{-2\pi u}du=a_1k^{\frac{s_0}{2}},\end{gathered}\]
wo \(a_1\) (desgl. nachher \(a_2\), \(a_3\), \(\ldots\)) eine absolute positive Konstante bezeichnet; also ist
\[\EqKey{or-eq-156-13}h(k)>a_1s_0(1-s_0)k^{\frac{s_0}{2}}.\tag{13}\]
Wenn nun \(\zeta_{\varkappa}(s)\) für \(1-\frac{a}{\log k}\leqq s<1\) nicht verschwindet, wo ohne Beschränkung der Allgemeinheit \(0<a<\log 7\) sei, so setze ich \(s_0=1-\frac{a}{\log k}\); dann ist \(\zeta_{\varkappa}(s_0)\) negativ, da \(\zeta_{\varkappa}(s)\) beim Durchgang durch den Pol erster Ordnung \(s=1\) sein Vorzeichen wechselt, also nach \Go{or-eq-156-13}{(13)}
\NFolio{LA18b}{290}\[\begin{aligned}h(k)&>a_1\left(1-\frac{a}{\log k}\right)\frac{a}{\log k}k^{\frac{1}{2}-\frac{a}{2\log k}}\\&\geqq a_1\left(1-\frac{a}{\log 7}\right)\frac{a}{\log k}k^{\frac{1}{2}}e^{-\frac{a}{2}}=b_2(a)\frac{\sqrt{k}}{\log k},\end{aligned}\]
womit \Go{or-eq-153-8}{(8)} bewiesen ist.

Soweit Herrn \Sp{Heckes} Mitteilung.

Unter Benutzung dieses \Sp{Hecke}schen Satzes, zweier Gedanken von Herrn \Sp{Gronwall}\Fn{Ich meine die Formel \Go{or-eq-164-18}{(18)} meines Textes und den Nachweis seines § 3, daß \(L(s,\chi)\) --- kurz gesagt --- nicht zwei reelle Wurzeln allzu nahe an 1 haben kann.} und des Ansatzes meiner oben genannten Abhandlung werde ich nun beweisen:

\emph{Es gibt zu jedem \(\omega>1\) ein \(c=c(\omega)>0\) mit folgender Eigenschaft: Wenn unendlich viele negative Fundamentaldiskriminanten} \Go{or-eq-148-1}{(1)} \emph{mit}
\[\EqKey{or-eq-159-14}h(k)<c\frac{\sqrt{k}}{\log k}\tag{14}\]
\emph{vorhanden sind, so ist für alle \(\nu\geqq 1\)}
\[\EqKey{or-eq-159-3}k^{(\nu+1)}>k^{(\nu)^{\omega}}.\tag{3}\]

\textbf{Vorbemerkungen:} 1) Dies enthält natürlich meinen Anfangs zitierten Satz. Denn wenn \Go{or-eq-148-2}{(2)} bei einem \(\delta>0\) für die \(k=k^{(\nu)}\) gilt, schließe ich so: Bei gegebenem \(\omega>1\) ist \(\nu_1=\nu_1(\delta,\omega)\) so wählbar, daß für \(\nu\geqq\nu_1\)
\[k^{(\nu)^{\frac{1}{2}-\delta}}<c(\omega)\frac{\sqrt{k^{(\nu)}}}{\log k^{(\nu)}}\]
ist; für \(\nu\geqq\nu_1\) ist also
\[h(k^{(\nu)})<c\frac{\sqrt{k^{(\nu)}}}{\log k^{(\nu)}},\]
also nach dem neuen Satz \Go{or-eq-159-3}{(3)} für \(\nu\geqq\nu_1\) erfüllt.

2) Der neue Satz besagt für jedes \(\omega>1\): Wenn \(-k\) alle negativen Fundamentaldiskriminanten mit etwaiger Ausnahme einer gewissen Folge (die ich aber nicht angeben kann!), welche \Go{or-eq-159-3}{(3)} erfüllt, durchläuft, ist
\[\liminf_{k=\infty}\left(h(k):\frac{\sqrt{k}}{\log k}\right)>0.\]

3) Aus der Ungleichung \Go{or-eq-134-13}{(13)} meiner vorigen Arbeit
\[\EqKey{or-eq-162-15}\frac{h(k_1)}{\sqrt{k_1}\log^2k_1}+\frac{h(k_2)}{\sqrt{k_2}\log^2k_2}>\frac{1}{5\log^5(k_1k_2)}\tag{15}\] \NFolio{LA18b}{291}(wo \(-k_1\) und \(-k_2\) verschiedene Fundamentaldiskriminanten sind) hätte ich nur das entsprechende Ergebnis bei der Relation
\[\EqKey{or-eq-162-16}h(k)<c\frac{\sqrt{k}}{\log^3k}\tag{16}\]
(statt \Go{or-eq-159-14}{(14)}) ableiten können. Dies Ergebnis bei \Go{or-eq-162-16}{(16)} kommt aus \Go{or-eq-162-15}{(15)} so heraus: Für \(k_1<k_2\leqq k_1^{\omega}\) wäre nach \Go{or-eq-162-15}{(15)}, wenn
\[h(k_1)<\frac{1}{10(\omega+1)^5}\frac{\sqrt{k_1}}{\log^3k_1},\quad h(k_2)<\frac{1}{10(\omega+1)^5}\frac{\sqrt{k_2}}{\log^3k_2}\]
wäre,
\[\frac{1}{10(\omega+1)^5}\left(\frac{1}{\log^5k_1}+\frac{1}{\log^5k_2}\right)>\frac{1}{5\log^5(k_1^{\omega+1})}=\frac{1}{5(\omega+1)^5}\frac{1}{\log^5k_1},\]
also
\[\frac{1}{10(\omega+1)^5}\frac{2}{\log^5k_1}>\frac{1}{5(\omega+1)^5}\frac{1}{\log^5k_1},\]
während beide Seiten gleich sind. Für \(c=\frac{1}{10(\omega+1)^5}\) ist also die Strecke \(k^{(\nu)}<k\leqq k^{(\nu)^{\omega}}\) frei von einer Lösung von \Go{or-eq-162-16}{(16)}; also gilt \Go{or-eq-159-3}{(3)}.

\textbf{Beweis:} Es sei \(\chi(n)\) ein eigentlicher reeller Nicht-Hauptcharakter \(\mkern-8mu\mo{k}\),
\[L(s)=\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s}\quad(s>0).\]
Nach der bekannten\Fn{\emph{Handbuch}, S. 506, Z. 10.} \Sp{Weierstraß}schen Produktzerlegung
\[\xi(s)=\left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}}\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)L(s)=Ae^{Bs}\prod_{\varrho}\left(1-\frac{s}{\varrho}\right)e^{\frac{s}{\varrho}}\]
(wo \(\mathfrak{a}=0\) im Falle \(\chi(-1)=1\), \(\mathfrak{a}=1\) im Falle \(\chi(-1)=-1\) und \(A\), \(B\) von \(k\), \(\chi\) abhängige Konstanten sind, während \(\varrho\) die nicht der Halbgeraden \(s\leqq 0\) angehörigen Wurzeln von \(L(s)\) durchläuft), ist
\[-\frac{L'}{L}(s)=-B+\frac{1}{2}\log\frac{k}{\pi}+\frac{1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s+\mathfrak{a}}{2}\right)-\sum_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right),\]
wo die Reihe rechts absolut konvergiert. Zufolge der Funktionalgleichung\Fn{\emph{Handbuch}, S. 497, Z. 12.}
\NFolio{LA18b}{292}\[\frac{\xi'}{\xi}(s)=-\frac{\xi'}{\xi}(1-s)\]
ist
\[B+\sum_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)=-B-\sum_{\varrho}\left(\frac{1}{1-s-\varrho}+\frac{1}{\varrho}\right),\]
also, \(s=1\) eingesetzt,
\[B+\sum_{\varrho}\left(\frac{1}{1-\varrho}+\frac{1}{\varrho}\right)=-B,\]
folglich, wenn die \(\varrho\) nach absolut wachsender Ordinate geordnet werden (weil \(1-\varrho\) dieselben Zahlen in entsprechender Anordnung durchläuft),
\[\begin{gathered}B+B+\sum_{\varrho}\frac{1}{\varrho}+\sum_{\varrho}\frac{1}{\varrho}=0,\\B+\sum_{\varrho}\frac{1}{\varrho}=0,\\-\frac{L'}{L}(s)=\frac{1}{2}\log\frac{k}{\pi}+\frac{1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s+\mathfrak{a}}{2}\right)-\sum_{\varrho}\frac{1}{s-\varrho}.\end{gathered}\]
Für reelle \(s\) ist also, \(\varrho=\beta+\gamma i\) gesetzt, wenn in der letzten Gleichung der reelle Teil genommen wird,
\[\EqKey{or-eq-163-17}-\frac{L'}{L}(s)=\frac{1}{2}\log\frac{k}{\pi}+\frac{1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s+\mathfrak{a}}{2}\right)-\sum_{\varrho}\frac{s-\beta}{(s-\beta)^2+\gamma^2}.\tag{17}\]

Aus \Go{or-eq-163-17}{(17)} folgt zunächst für \(1<s<2\), da jedes Glied der letzten Summe positiv ist,
\[\EqKey{or-eq-164-18}\begin{gathered}-\frac{L'}{L}(s)<\frac{1}{2}\log k-\frac{1}{2}\log\pi+\frac{1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s+\mathfrak{a}}{2}\right)<\frac{1}{2}\log k+a_2\\<a_3\log k.\end{gathered}\tag{18}\]

Nun sei \(\chi(n)\) ein uneigentlicher reeller Nicht-Hauptcharakter \(\mkern-8mu\mo{k}\). Dann gilt in den Bezeichnungen von S. 482--483 des \emph{Handbuchs} (\(X(n)\) der zugehörige eigentliche Charakter \(\mkern-8mu\mo{K}\), \(L(s,\chi)=\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s}\), \(L_0(s,X)=\sum\limits_{n=1}^{\infty}\frac{X(n)}{n^s}\))
\[-\frac{L'}{L}(s,\chi)=-\sum_{p/k}\frac{X(p)\log p}{p^s-X(p)}-\frac{L_0'}{L_0}(s,X),\]
also für \(1<s<2\) nach \Go{or-eq-164-18}{(18)}
\[\EqKey{or-eq-165-19}\begin{aligned}-\frac{L'}{L}(s,\chi)&<\sum_{p/k}\frac{\log p}{p-1}+a_3\log K\leqq\sum_{p/k}\log p+a_3\log k\\&=\log\prod_{p/k}p+a_3\log k\leqq\log k+a_3\log k.\end{aligned}\tag{19}\]

\NFolio{LA18b}{293}Aus \Go{or-eq-164-18}{(18)} und \Go{or-eq-165-19}{(19)} folgt für jeden reellen Nicht-Hauptcharakter \(\mkern-8mu\mo{k}\) und \(1<s<2\)
\[\EqKey{or-eq-166-20}-\frac{L'}{L}(s)<a_4\log k.\tag{20}\]

Jetzt seien \(k_1\) und \(k_2\Sic{13}\) verschiedene negative Fundamentaldiskriminanten, und es mögen \(\chi_0(n)\), \(\chi_1(n)\), \(\chi_2(n)\), \(\chi_3(n)\), \(L_0(s)\), \(L_1(s)\), \(L_2(s)\), \(L_3(s)\), \(\Lambda_1(s)\), \(\Lambda_2(s)\) die Bedeutung aus \Go{or-3-s4}{§ 4} meiner vorigen Arbeit haben. Für \(s>1\) ist
\[\EqKey{or-eq-167-21}-\frac{L_0'}{L_0}(s)-\frac{L_1'}{L_1}(s)-\frac{L_2'}{L_2}(s)-\frac{L_3'}{L_3}(s)=\sum_{p,m}\frac{\log p}{p^{ms}}\sum_{\nu=1}^{4}\Sic{14}\chi_{\nu}(p^m)>0,\tag{21}\]
weil \(\sum\limits_{\nu=1}^{4}\Sic{15}\chi_{\nu}(p^m)=4\) im Falle \(\chi_1(p^m)=\chi_2(p^m)=1\), sonst \(=0\) ist. Hierin ist für \(1<s<2\) nach \Go{or-eq-166-20}{(20)}
\[-\frac{L_3'}{L_3}(s)<a_4\log(k_1k_2),\]
ferner
\[-\frac{L_0'}{L_0}(s)=-\sum_{p/k_1k_2}\frac{\log p}{p^s-1}-\frac{\zeta'}{\zeta}(s)<-\frac{\zeta'}{\zeta}(s)<\frac{1}{s-1}+a_5;\]
daher ist nach \Go{or-eq-167-21}{(21)}
\[\EqKey{or-eq-167-22}\frac{L_1'}{L_1}(s)+\frac{L_2'}{L_2}(s)<\frac{1}{s-1}+a_5+a_4\log(k_1k_2)<\frac{1}{s-1}+a_6\log(k_1k_2).\tag{22}\]

Aus
\[\frac{\Lambda_1'}{\Lambda_1}(s)=\frac{L_1'}{L_1}(s)-\sum_{p/k_1k_2}\frac{X_1(p)\log p}{p^s-X_1(p)}\]
folgt
\[\frac{\Lambda_1'}{\Lambda_1}(s)<\frac{L_1'}{L_1}(s)+\sum_{p/k_1k_2}\log p\leqq\frac{L_1'}{L_1}(s)+\log(k_1k_2);\]
ebenso ist
\[\frac{\Lambda_2'}{\Lambda_2}(s)<\frac{L_2'}{L_2}(s)+\log(k_1k_2).\]
Daraus folgt nach \Go{or-eq-167-22}{(22)}
\[\EqKey{or-eq-168-23}\begin{aligned}\frac{\Lambda_1'}{\Lambda_1}(s)+\frac{\Lambda_2'}{\Lambda_2}(s)&<\frac{1}{s-1}+a_6\log(k_1k_2)+2\log(k_1k_2)\\&=\frac{1}{s-1}+a_7\log(k_1k_2).\end{aligned}\tag{23}\]

Nun wende ich \Go{or-eq-163-17}{(17)} auf \(\Lambda_1(s)\) und \(\Lambda_2(s)\) an. Es sei, wenn \NFolio{LA18b}{294}überhaupt sowohl \(\Lambda_1(s)\) als auch \(\Lambda_2(s)\) eine positive Wurzel hat, \(\vartheta_1\) bezw. \(\vartheta_2\) die größte Wurzel von \(\Lambda_1(s)\) bezw. \(\Lambda_2(s)\). Dann ist nach \Go{or-eq-163-17}{(17)} für \(1<s<2\), wegen
\[\begin{gathered}\sum_{\varrho}\frac{s-\beta}{(s-\beta)^2+\gamma^2}>\frac{1}{s-\vartheta_1},\\\frac{1}{s-\vartheta_1}<\frac{\Lambda_1'}{\Lambda_1}(s)+\frac{1}{2}\log\frac{k_1}{\pi}+\frac{1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s+\mathfrak{a}}{2}\right)<\frac{\Lambda_1'}{\Lambda_1}(s)+a_8\log k_1,\end{gathered}\]
ebenso
\[\frac{1}{s-\vartheta_2}<\frac{\Lambda_2'}{\Lambda_2}(s)+a_9\log k_2,\]
also nach \Go{or-eq-168-23}{(23)}
\[\begin{aligned}\frac{1}{s-\vartheta_1}+\frac{1}{s-\vartheta_2}&<\frac{1}{s-1}+(a_7+a_8+a_9)\log(k_1k_2)\\&=\frac{1}{s-1}+a_{10}\log(k_1k_2).\end{aligned}\]
Ich setze \(\operatorname{Min.}(\vartheta_1,\vartheta_2)=\vartheta\); dann ist
\[\EqKey{or-eq-169-24}\frac{2}{s-\vartheta}<\frac{1}{s-1}+a_{10}\log(k_1k_2).\tag{24}\]

Hierin werde für \(s\) der Wert
\[s_0=1+\frac{1}{2a_{10}\log(k_1k_2)}\]
eingesetzt; wegen \(a_{10}>a_7>2\) ist \(1<s_0<2\). \Go{or-eq-169-24}{(24)} ergibt
\[\begin{gathered}\frac{2}{s_0-\vartheta}<3a_{10}\log(k_1k_2),\\\begin{aligned}1-\vartheta=(s_0-\vartheta)-(s_0-1)&>\frac{2}{3}\frac{1}{a_{10}\log(k_1k_2)}-\frac{1}{2}\frac{1}{a_{10}\log(k_1k_2)}\\&=\frac{1}{6a_{10}\log(k_2k_2)}\Sic{16}=\frac{a_{11}}{\log(k_1k_2)}.\end{aligned}\end{gathered}\]

In jedem Falle hat also \(\left(\text{wegen }1-\frac{a_{11}}{\log(k_1k_2)}>0\right)\) auf \(s\geqq 1-\frac{a_{11}}{\log(k_1k_2)}\) mindestens eine der beiden Funktionen \(\Lambda_1(s)\) und \(\Lambda_2(s)\) keine Wurzel.

Es sei nun \(\omega>1\) gegeben und \(k_1<k_2\leqq k_1^{\omega}\). Dann hat entweder \(\Lambda_1(s)\), also nach \Go{or-eq-151-5}{(5)} die zu \(P(\sqrt{-k_1})\) gehörige Zetafunktion
\[\zeta_{\varkappa_1}(s)=\zeta(s)\Lambda_1(s)\] \NFolio{LA18b}{295}keine Wurzel auf \(s\geqq 1-\frac{a_{11}}{\log(k_1k_1^{\omega})}=1-\frac{a_{11}}{(\omega+1)\log k_1}\); oder \(\Lambda_2(s)\), also die zu \(P(\sqrt{-k_2})\) gehörige Zetafunktion \(\zeta_{\varkappa_2}(s)\) hat keine Wurzel auf \(s\geqq 1-\frac{a_{11}}{\log(k_2^{\omega}k_2)}=1-\frac{a_{11}}{(\omega+1)\log k_2}\). Nach dem \Sp{Hecke}schen Satz ist also, \(c(\omega)=b_2\left(\frac{a_{11}}{\omega+1}\right)\) gesetzt, mindestens eine der beiden Relationen
\[h(k_1)>c(\omega)\frac{\sqrt{k_1}}{\log k_1},\quad h(k_2)>c(\omega)\frac{\sqrt{k_2}}{\log k_2}\]
erfüllt. Wenn also für \(k=k^{(\nu)}\), \(\nu=1\), \(2\), \(\ldots\)
\[h(k)<c(\omega)\frac{\sqrt{k}}{\log k}\]
ist, so ist auf der Strecke \(k^{(\nu)}<k\leqq k^{(\nu)^{\omega}}\)
\[h(k)>c(\omega)\frac{\sqrt{k}}{\log k};\]
d. h. es ist für alle \(\nu\geqq 1\)
\[k^{(\nu+1)}>k^{(\nu)^{\omega}},\tag{3}\]
q. e. d.

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Landau-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Prime number and prime ideal theorem (1903)}
\Source{\emph{Math.\ Ann.} 56 (1903), pp.~645--670}
\PaperTitle{\NFolio{LA03}{645}A New Proof of the Prime Number Theorem and a Proof of the Prime Ideal Theorem.}
\Center{By}
\Center{\Name{Edmund Landau} in Berlin.}
\Head{\HeadMark{1-h2}{Part One. A New Proof of the Prime Number Theorem. Introduction}Part One.\NL A New Proof of the Prime Number Theorem.\NL Introduction.}
The ``prime number theorem''\Fn{I take this name from the dissertation of Mr. von \Sp{Schaper}: ``Über die Theorie der \Sp{Hadamard}schen Funktionen und ihre Anwendung auf das Problem der Primzahlen'', Göttingen, 1898, p. 58.} states: \emph{If \(\pi(x)\) denotes the number of prime numbers \(\leqq x\), then}\Fn{\(f(x)\sim g(x)\) is to mean that \(\frac{f(x)}{g(x)}\) approaches a limit as positive \(x\) increases without bound, and that this limit is 1.}
\[\pi(x)\sim Li(x)=\lim_{\delta=0}\left(\int\limits_{0}^{1-\delta}\frac{dx}{\log x}+\int\limits_{1+\delta}^{x}\frac{dx}{\log x}\right)\sim\int\limits_{2}^{x}\frac{dx}{\log x},\tag{1}\]
\emph{or, what amounts to the same thing,}
\[\pi(x)\sim\frac{x}{\log x}.\tag{2}\]
As is well known,\Fn{Cf. Mr. \Sp{de la Vallée-Poussin}'s note at the end of Mr. von \Sp{Mangoldt}'s paper: ``Über eine Anwendung der \Sp{Riemann}schen Formel für die Anzahl der Primzahlen unter einer gegebenen Grenze'', Journal für die reine und angewandte Mathematik, vol. 119, 1898, p. 70.} it follows directly from the theorem: \emph{If \(\vartheta(x)\) denotes the sum of the natural logarithms of all prime numbers \(\leqq x\), then}
\[\EqKey{en-eq-3-3}\vartheta(x)=\sum_{p\leqq x}\log p\sim x.\tag{3}\]
Messrs. \Sp{Hadamard}\Fn{``Sur la distribution des zéros de la fonction \(\zeta(s)\) et ses conséquences arithmétiques''\Qm{1}, Bulletin de la société mathématique de France, vol. 24, 1896, p. 199--220.}\Qt{1}{``On the Distribution of the Zeros of the Function \(\zeta(s)\) and Its Arithmetic Consequences''} and \Sp{de la Vallée-Poussin}\Fn{``Recherches analytiques sur la théorie des nombres premiers''\Qm{2}, Annales de la société scientifique de Bruxelles, vol. 20, part 2, p. 183--256.}\Qt{2}{``Analytic Investigations on the Theory of Prime Numbers''} were the first, independently of each other, \NFolio{LA03}{646}to prove this asymptotic equality. They used \Sp{Hadamard}'s theory of transcendental entire functions and drew on the applications Mr. \Sp{Hadamard}\Fn{``Étude sur les propriétés des fonctions entières et en particulier d'une fonction considérée par \Sp{Riemann}''\Qm{3}, Journal de mathématiques pures et appliquées, Ser. 4, vol. 9, 1893, p. 210--215.}\Qt{3}{``Study of the Properties of Entire Functions and in Particular of a Function Considered by Riemann''} himself had previously made to \Sp{Riemann}'s \(\zeta\)-function of his new function-theoretic theorems (in particular, of the relations between the genus of a transcendental entire function and the size of its coefficients).

I have now succeeded in finding a proof of \Go{en-eq-3-3}{(3)}, and so of the prime number theorem, that is entirely independent of the theory of \Sp{Hadamard}'s functions. I will give it below. I do use the basic theorems of the theory of functions of a complex variable (for example, \Sp{Cauchy}'s integral theorem), and I also use \Sp{Riemann}'s \(\zeta\)-function, but only its most elementary properties come into play. In particular, I do not use the fact that \((s-1)\zeta(s)\) is a transcendental entire function related to an even entire function \(\xi(z)\) of genus 0 in \(z^{2}\); I make no use at all of the fact that \(\zeta(s)\) exists to the left of the imaginary axis, and I draw all my conclusions from the equations\Fn{Cf. \Sp{Riemann}, ``Über die Anzahl der Primzahlen unter einer gegebenen Grösse'', Monatsberichte der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1859, p. 671--672; Werke, 2nd ed., 1892, p. 145.} valid for \(\mathfrak{R}(s)>1\),
\[\EqKey{en-eq-4-4}\zeta(s)=\sum_{n=1}^{\infty}\frac{1}{n^{s}},\tag{4}\]
\[\EqKey{en-eq-4-5}\zeta(s)=\prod_{p}\frac{1}{1-\frac{1}{p^{s}}},\tag{5}\]
(where \(p\) runs through all the prime numbers), and from the equation\Fn{Cf. for example Jensen, ``Sur la fonction \(\zeta(s)\) de \Sp{Riemann}''\Qm{4}, Comptes rendus hebdomadaires des séances de l'académie des sciences, Paris, vol. 104, 1887, p. 1156.}\Qt{4}{``On Riemann's Function \(\zeta(s)\)''} valid for \(\mathfrak{R}(s)>0\),
\[\EqKey{en-eq-4-6}\zeta(s)=1+\frac{1}{s-1}+\sum_{n=1}^{\infty}\left(\frac{1}{s-1}\left(\frac{1}{(n+1)^{s-1}}-\frac{1}{n^{s-1}}\right)+\frac{1}{(n+1)^{s}}\right).\tag{6}\]
Equation \Go{en-eq-4-6}{(6)} shows that to the right of the imaginary axis \(\zeta(s)\) is a single-valued analytic function with the simple pole \(s=1\) as its only singular point, and \Go{en-eq-4-5}{(5)} shows that the function \(\zeta(s)\) has no zero to the right of \(\mathfrak{R}(s)=1\). Moreover, Messrs. \Sp{Hadamard}\Fn{``Sur la distribution etc.''\Qm{5}, p. 200--202.}\Qt{5}{``On the Distribution, etc.''} \NFolio{LA03}{647}and \Sp{de la Vallée-Poussin}\Fn{l. c., p. 220--242 and 395--397.} used \Go{en-eq-4-5}{(5)} to prove that the \(\zeta\)-function has no zero on the line \(\mathfrak{R}(s)=1\); Mr. \Sp{Mertens}\Fn{``Über eine Eigenschaft der \Sp{Riemann}schen \(\zeta\)-Funktion'', Sitzungsberichte der Kaiserlichen Akademie der Wissenschaften in Wien, vol. 107, part \(2^{\text{a}}\), 1898, p. 1431--1436.} developed their method further so that it gives a lower bound for \(|\zeta(1+ti)|\) in the form of a strictly positive function of \(t\). Recently, using only \Go{en-eq-4-4}{(4)}, \Go{en-eq-4-5}{(5)}, and \Go{en-eq-4-6}{(6)}, I\Fn{``Über die zu einem algebraischen Zahlkörper gehörige Zetafunktion und die Ausdehnung der \Sp{Tschebyschef}schen Primzahlentheorie auf das Problem der Verteilung der Primideale'', Journal für die reine und angewandte Mathematik, vol. 125, 1902, p. 98.} followed that idea further and derived the following theorem, already known from Mr. \Sp{de la Vallée-Poussin}'s most recent investigations\Fn{``Sur la fonction \(\zeta(s)\) de \Sp{Riemann} et le nombre des nombres premiers inférieurs à une limite donnée''\Qm{6}, Mémoires couronnés et autres mémoires publiés par l'academie royale de Belgique, vol. 59, 1899, p. 37.}\Qt{6}{``On Riemann's Function \(\zeta(s)\) and the Number of Primes Less Than a Given Bound''} based on the theory of \Sp{Hadamard}'s functions:

\emph{There is a positive constant \(B\) such that to the right of the curve}
\[\EqKey{en-eq-5-7}\left\{\begin{aligned}\sigma&=1-\frac{B}{(\log(3+t))^{9}}\quad\text{\emph{for}}\quad t\geqq 0,\\ \sigma&=1-\frac{B}{(\log(3-t))^{9}}\quad\text{\emph{for}}\quad t\leqq 0\end{aligned}\right.\tag{7}\]
\emph{the \(\zeta\)-function has no zero \(s=\sigma+ti\).}

I will first reproduce in \Go{en-1-s1}{§§ 1}--\Go{en-1-s2}{2} the proof I gave for this in the place cited, partly to give the new proof of the prime number theorem here in full, and partly because for the present purpose some auxiliary arguments need to be taken further than was necessary in the place cited. For it is very important in what follows that the theorem that the function \(\zeta(s)\) does not vanish in the part of the plane to the right of the curve \Go{en-eq-5-7}{(7)} can be strengthened by elementary means, by proving\Fn{For the portion \(0\leqq t\leqq 10\) it is enough for what follows to know that \(\zeta(1+ti)\) does not vanish, and in the end all the inequalities carry over at once to negative \(t\) by
\[|\zeta(\sigma+ti)|=|\zeta(\sigma-ti)|,\quad |\zeta'(\sigma+ti)|=|\zeta'(\sigma-ti)|.\]
} the following:

\emph{There are two positive constants \(b\), \(c\), such that for}
\[s=\sigma+ti,\quad t\geqq 10,\quad 1-\frac{b}{\log^{9}t}\leqq\sigma\leqq 2\]
\emph{we have}
\[\EqKey{en-eq-7-8}\left|\frac{\zeta'(s)}{\zeta(s)}\right|<c\log^{9}t.\tag{8}\]

\NFolio{LA03}{648}Let me say in advance why \Go{en-eq-7-8}{(8)} is an essential support for my proof of the prime number theorem: the function on the right grows without bound so slowly in the limit \(t=\infty\) that the integral along the curve \(\sigma=1-\frac{b}{\log^{9}t}\),
\[\int\limits_{1-\frac{b}{\log^{9}10}+10i}^{1+\infty i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds\quad(x>0),\]
makes sense.

\Head{\SecKey{1-s1}§ 1.}
From \Go{en-eq-4-5}{(5)} we have, for \(\mathfrak{R}(s)>1\),
\[\begin{aligned}\log\zeta(s)=\log\prod_{p}\frac{1}{1-\frac{1}{p^{s}}}&=-\sum_{p}\log\left(1-\frac{1}{p^{s}}\right)\\ &=\sum_{p}\frac{1}{p^{s}}+\frac{1}{2}\sum_{p}\frac{1}{p^{2s}}+\frac{1}{3}\sum_{p}\frac{1}{p^{3s}}+\cdots\\ &=\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1}{p^{ms}},\end{aligned}\]
and hence for \(\varepsilon>0\), \(t\gtreqqless 0\),
\[\begin{aligned}2\log\zeta(1+\varepsilon+ti)&=2\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1}{p^{m(1+\varepsilon+ti)}},\\ 2\log\zeta(1+\varepsilon-ti)&=2\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1}{p^{m(1+\varepsilon-ti)}},\\ 4\log\zeta(1+\varepsilon)&=4\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1}{p^{m(1+\varepsilon)}}.\end{aligned}\]
Adding gives
\[4\log|\zeta(1+\varepsilon+ti)|+4\log\zeta(1+\varepsilon)=\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{4(1+\cos(mt\log p))}{p^{m(1+\varepsilon)}},\]
and so by
\[4(1+\cos\alpha)\geqq 2(1+\cos\alpha)(1-\cos\alpha)=2-2\cos^{2}\alpha=1-\cos 2\alpha\]
we get \NFolio{LA03}{649}\[\begin{aligned}4\log|\zeta(1+\varepsilon+ti)|+4\log\zeta(1+\varepsilon)&\geqq\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1-\cos(2mt\log p)}{p^{m(1+\varepsilon)}}\\ &=\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{1}{p^{m(1+\varepsilon)}}-\sum_{m=1}^{\infty}\frac{1}{m}\sum_{p}\frac{\cos(2mt\log p)}{p^{m(1+\varepsilon)}}\\ &=\log\zeta(1+\varepsilon)-\log|\zeta(1+\varepsilon+2ti)|,\end{aligned}\]
\[4\log|\zeta(1+\varepsilon+ti)|\geqq-3\log\zeta(1+\varepsilon)-\log|\zeta(1+\varepsilon+2ti)|,\]
\[|\zeta(1+\varepsilon+ti)|\geqq\frac{1}{\left(\zeta(1+\varepsilon)\right)^{\frac{3}{4}}|\zeta(1+\varepsilon+2ti)|^{\frac{1}{4}}}.\]
Since for \(0<\varepsilon\leqq 1\) we have
\[\zeta(1+\varepsilon)=\sum_{n=1}^{\infty}\frac{1}{n^{1+\varepsilon}}<1+\int\limits_{1}^{\infty}\frac{du}{u^{1+\varepsilon}}=1+\frac{1}{\varepsilon}\leqq\frac{1}{\varepsilon}+\frac{1}{\varepsilon}=\frac{2}{\varepsilon},\]
it follows that
\[\EqKey{en-eq-10-9}|\zeta(1+\varepsilon+ti)|\geqq\frac{\varepsilon^{\frac{3}{4}}}{2^{\frac{3}{4}}|\zeta(1+\varepsilon+2ti)|^{\frac{1}{4}}}\FnM{en13}\quad\left(0<\varepsilon\leqq 1, t\gtreqqless 0\right).\tag{9}\]\FnT{en13}{Up to this point I have followed Mr. \Sp{Mertens}'s derivation exactly. In fact, \Go{en-eq-10-9}{(9)} also shows that \(\zeta(1+ti)\) does not vanish for \(t\gtrless 0\), since by \Go{en-eq-10-9}{(9)} the quotient \(\frac{|\zeta(1+\varepsilon+ti)|}{\varepsilon}\) tends to infinity as we approach \(\varepsilon=0\).}

\Head{\SecKey{1-s2}§ 2.}
Since
\[\frac{1}{s-1}\left(\frac{1}{(n+1)^{s-1}}-\frac{1}{n^{s-1}}\right)+\frac{1}{(n+1)^{s}}=-s\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}},\]
\Go{en-eq-4-6}{(6)} can also be written as follows:\Fn{This is the form in which Mr. \Sp{de la Vallée-Poussin}, in his paper ``Démonstration simplifiée du théorème de \Sp{Dirichlet} sur la progression arithmétique''\Qm{7} (Mémoires couronnés et autres mémoires publiés par l'académie royale de Belgique, vol. 53, 1896, p. 7), represents the \(\zeta\)-function for \(\mathfrak{R}(s)>0\); cf. also his ``Recherches etc.'', p. 185.}\Qt{7}{``Simplified Proof of Dirichlet's Theorem on the Arithmetic Progression''}
\[\zeta(s)=1+\frac{1}{s-1}-s\sum_{n=1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}\quad(\mathfrak{R}(s)>0).\]
I will use a mixed notation: \NFolio{LA03}{650}\[\begin{aligned}\zeta(s)&=1+\frac{1}{s-1}+\sum_{n=1}^{m}\left(\frac{1}{s-1}\left(\frac{1}{(n+1)^{s-1}}-\frac{1}{n^{s-1}}\right)+\frac{1}{(n+1)^{s}}\right)-s\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}\\ &=1+\frac{1}{s-1}+\frac{1}{s-1}\left(\frac{1}{(m+1)^{s-1}}-1\right)+\sum_{n=1}^{m}\frac{1}{(n+1)^{s}}-s\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}},\end{aligned}\]
\[\EqKey{en-eq-12-10}\zeta(s)=\frac{1}{s-1}\frac{1}{(m+1)^{s-1}}+\sum_{n=1}^{m+1}\frac{1}{n^{s}}-s\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}},\tag{10}\]
where we are still free to choose the integer \(m\). Differentiating \Go{en-eq-12-10}{(10)} gives:
\[\EqKey{en-eq-12-11}\left\{\begin{aligned}\zeta'(s)=&-\frac{1}{(s-1)^{2}}\frac{1}{(m+1)^{s-1}}-\frac{1}{s-1}\frac{\log(m+1)}{(m+1)^{s-1}}-\sum_{n=1}^{m+1}\frac{\log n}{n^{s}}\\ &-\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}+s\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\log(n+u)\,du}{(n+u)^{s+1}}.\end{aligned}\right.\tag{11}\]

For \(s=1+\varepsilon+2ti\), \(0\leqq\varepsilon\leqq 1\), \(t>0\), \Go{en-eq-12-10}{(10)} gives:
\[\begin{aligned}|\zeta(1+\varepsilon+2ti)|&\leqq\frac{1}{|\varepsilon+2ti|}\frac{1}{|(m+1)^{\varepsilon+2ti}|}+\sum_{n=1}^{m+1}\frac{1}{|n^{1+\varepsilon+2ti}|}\\ &\quad+|1+\varepsilon+2ti|\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{|(n+u)^{2+\varepsilon+2ti}|}\\ &<\frac{1}{2t}\frac{1}{(m+1)^{\varepsilon}}+\sum_{n=1}^{m+1}\frac{1}{n^{1+\varepsilon}}+(1+\varepsilon+2t)\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{2+\varepsilon}}\\ &<\frac{1}{2t}+\sum_{n=1}^{m+1}\frac{1}{n}+(2+2t)\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{n^{2}}\\ &=\frac{1}{2t}+\frac{1}{m+1}+\sum_{n=1}^{m}\frac{1}{n}+(1+t)\sum_{n=m+1}^{\infty}\frac{1}{n^{2}}\\ &<\frac{1}{2t}+\frac{1}{m+1}+\left(\log m+\frac{3}{5}+\frac{1}{2m}\right)+(1+t)\sum_{n=m+1}^{\infty}\left(\frac{1}{n-1}-\frac{1}{n}\right)\\ &<\frac{1}{2t}+\frac{1}{m}+\log m+\frac{3}{5}+\frac{1}{2m}+(1+t)\frac{1}{m}.\end{aligned}\]
\NFolio{LA03}{651}I now assume \(t\geqq 10\), set \(m=[t]\), that is, equal to the greatest integer \(\leqq t\), and, since \(\frac{t}{m}=\frac{t}{[t]}<\frac{t}{t-1}\leqq\frac{t}{t-\frac{1}{10}t}=\frac{10}{9}\), get
\[|\zeta(1+\varepsilon+2ti)|<\frac{1}{20}+\frac{1}{10}+\log t+\frac{3}{5}+\frac{1}{20}+\frac{1}{10}+\frac{10}{9}<\log t+\frac{21}{10},\]
\[\EqKey{en-eq-13-12}|\zeta(1+\varepsilon+2ti)|<2\log t\FnM{en14}\quad(0\leqq\varepsilon\leqq 1, t\geqq 10).\tag{12}\]\FnT{en14}{For what follows there is no point in choosing the constants in the inequalities as small or as large as possible; all that matters is the orders of magnitude of the comparison functions. Incidentally, it was already known from Mr. \Sp{Mellin} (``Eine Formel für den Logarithmus transcendenter Funktionen von endlichem Geschlecht'', Acta societatis scientiarum Fennicae, vol. 29, No. 4, 1900, p. 48--49) that for \(\mathfrak{R}(s)=1\) the growth of \(\zeta(s)\) cannot exceed order \(\log t\).}

Next I will derive from \Go{en-eq-12-11}{(11)} an upper bound for \(|\zeta'(1+\varepsilon+ti)|\); here, though, I will also allow certain negative \(\varepsilon\), that is, certain \(s\) with real part \(<1\), by imposing on \(t\) and \(\varepsilon\) in \(s=1+\varepsilon+ti\) the inequalities
\[\EqKey{en-eq-14-13}t\geqq 10,\quad -\frac{1}{\log t}\leqq\varepsilon\leqq 1.\tag{13}\]
Then \Go{en-eq-12-11}{(11)} gives
\[\begin{aligned}|\zeta'(1+\varepsilon+ti)|&\leqq\frac{1}{|\varepsilon+ti|^{2}}\frac{1}{|(m+1)^{\varepsilon+ti}|}+\frac{1}{|\varepsilon+ti|}\frac{\log(m+1)}{|(m+1)^{\varepsilon+ti}|}\\ &\quad+\sum_{n=1}^{m+1}\frac{\log n}{|n^{1+\varepsilon+ti}|}+\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{|(n+u)^{2+\varepsilon+ti}|}+|1+\varepsilon+ti|\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\log(n+u)\,du}{|(n+u)^{2+\varepsilon+ti}|}\\ &<\frac{1}{t^{2}}\frac{1}{(m+1)^{\varepsilon}}+\frac{1}{t}\frac{\log(m+1)}{(m+1)^{\varepsilon}}+\sum_{n=1}^{m+1}\frac{\log n}{n^{1+\varepsilon}}+\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{n^{2+\varepsilon}}\\ &\quad+(1+\varepsilon+t)\sum_{n=m+1}^{\infty}\int\limits_{0}^{1}\frac{u\log(n+1)\,du}{n^{2+\varepsilon}}\\ &<\frac{1}{t^{2}}\frac{1}{(m+1)^{-\frac{1}{\log t}}}+\frac{1}{t}\frac{\log(m+1)}{(m+1)^{-\frac{1}{\log t}}}+\sum_{n=1}^{m+1}\frac{\log n}{n^{1-\frac{1}{\log t}}}\\ &\quad+\frac{1}{2}\sum_{n=m+1}^{\infty}\frac{1}{n^{2+\varepsilon}}+(2+t)\frac{1}{2}\sum_{n=m+1}^{\infty}\frac{\log(n+1)}{n^{2-\frac{1}{\log t}}}\end{aligned}\]
\NFolio{LA03}{652}\[\EqKey{en-eq-14-14}\left\{\begin{aligned}&<\frac{1}{t^{2}}(m+1)^{\frac{1}{\log t}}+\frac{1}{t}\log(m+1)(m+1)^{\frac{1}{\log t}}+\log(m+1)\sum_{n=1}^{m+1}\frac{1}{n^{1-\frac{1}{\log t}}}\\ &\quad+\frac{1}{2}\sum_{n=m+1}^{\infty}\frac{1}{n^{\frac{3}{2}}}+\left(1+\frac{t}{2}\right)\sum_{n=m+1}^{\infty}\frac{\log(n+1)}{n^{2-\frac{1}{\log t}}}.\end{aligned}\right.\tag{14}\]
Here, for every positive integer \(m\), we have
\[\sum_{n=1}^{m+1}\frac{1}{n^{1-\frac{1}{\log t}}}<1+\int\limits_{1}^{m+1}\frac{du}{u^{1-\frac{1}{\log t}}}=1+\log t\left((m+1)^{\frac{1}{\log t}}-1\right),\]
\[\sum_{n=m+1}^{\infty}\frac{1}{n^{\frac{3}{2}}}<\int\limits_{m}^{\infty}\frac{du}{u^{\frac{3}{2}}}=\frac{2}{\sqrt{m}}\leqq 2,\]
and
\[\begin{aligned}\sum_{n=m+1}^{\infty}\frac{\log(n+1)}{n^{2-\frac{1}{\log t}}}&<\int\limits_{m}^{\infty}\frac{\log(u+1)}{u^{2-\frac{1}{\log t}}}\FnM{en15}du<\int\limits_{m}^{\infty}\frac{\log u+\frac{1}{u}}{u^{2-\frac{1}{\log t}}}du\\ &=\frac{\log m}{\left(1-\frac{1}{\log t}\right)m^{1-\frac{1}{\log t}}}+\frac{1}{\left(1-\frac{1}{\log t}\right)^{2}m^{1-\frac{1}{\log t}}}+\frac{1}{\left(2-\frac{1}{\log t}\right)m^{2-\frac{1}{\log t}}}\\ &<\frac{\log m\cdot m^{\frac{1}{\log t}}}{\left(1-\frac{1}{2}\right)m}+\frac{m^{\frac{1}{\log t}}}{\left(1-\frac{1}{2}\right)^{2}m}+\frac{m^{\frac{1}{\log t}}}{\left(2-\frac{1}{2}\right)m^{2}}\\ &=\frac{2\log m\cdot m^{\frac{1}{\log t}}}{m}+\frac{4m^{\frac{1}{\log t}}}{m}+\frac{2m^{\frac{1}{\log t}}}{3m^{2}}.\end{aligned}\]\FnT{en15}{The function \(\frac{\log(u+1)}{u^{\nu}}\) does in fact decrease monotonically \(\left(\text{for }\nu=2-\frac{1}{\log t}>1\right)\) as \(u\) increases for \(u\geqq 1\), since \(\frac{d}{du}\frac{\log(u+1)}{u^{\nu}}=\frac{1}{u^{\nu}(u+1)}-\frac{\nu\log(u+1)}{u^{\nu+1}}=\frac{1}{u^{\nu+1}}\left(\frac{u}{u+1}-\nu\log(u+1)\right)<\frac{1}{u^{\nu+1}}\left(\frac{u}{u+1}-\log(u+1)\right)\), so that for \(1\leqq u\leqq 2\) the derivative is less than \(\frac{1}{u^{\nu+1}}\left(\frac{2}{3}-\log 2\right)<0\), and for \(u\geqq 2\) it is less than \(\frac{1}{u^{\nu+1}}(1-\log 3)<0\).} Thus, when \(t\) and \(\varepsilon\) satisfy the inequalities \Go{en-eq-14-13}{(13)}, it follows from \Go{en-eq-14-14}{(14)} that \NFolio{LA03}{653}\[\begin{aligned}|\zeta'(1+\varepsilon+ti)|&<\frac{1}{t^{2}}(m+1)^{\frac{1}{\log t}}+\frac{1}{t}\log(m+1)(m+1)^{\frac{1}{\log t}}+\log(m+1)\\ &\quad+\log(m+1)\log t\left((m+1)^{\frac{1}{\log t}}-1\right)+1\\ &\quad+\left(1+\frac{t}{2}\right)\left(\frac{2\log m\cdot m^{\frac{1}{\log t}}}{m}+\frac{4m^{\frac{1}{\log t}}}{m}+\frac{2m^{\frac{1}{\log t}}}{3m^{2}}\right).\end{aligned}\]
Here I set \(m=[t]-1\) and, since \(m+1=[t]\leqq t\), \(m>t-2\geqq t-\frac{t}{5}=\frac{4}{5}t\), I get
\[\begin{aligned}|\zeta'(1+\varepsilon+ti)|&<\frac{1}{t^{2}}t^{\frac{1}{\log t}}+\frac{1}{t}\log t\cdot t^{\frac{1}{\log t}}+\log t+\log^{2}t\,(t^{\frac{1}{\log t}}-1)+1\\ &\quad+\left(1+\frac{t}{2}\right)\left(\frac{2\log t\cdot t^{\frac{1}{\log t}}}{\frac{4}{5}t}+\frac{4t^{\frac{1}{\log t}}}{\frac{4}{5}t}+\frac{2t^{\frac{1}{\log t}}}{3\cdot\frac{16}{25}t^{2}}\right),\end{aligned}\]
and so, by
\[t^{\frac{1}{\log t}}=e^{\log t\cdot\frac{1}{\log t}}=e,\]
\[\begin{aligned}|\zeta'(1+\varepsilon+ti)|&<\frac{e}{t^{2}}+\frac{e\log t}{t}+\log t+(e-1)\log^{2}t+1\\ &\quad+\left(1+\frac{t}{2}\right)\left(\frac{5e\log t}{2t}+\frac{5e}{t}+\frac{25e}{24t^{2}}\right)\\ &<\frac{e}{100}+\frac{e}{10}\log t+\log t+1.8\log^{2}t+1\\ &\quad+\left(\frac{1}{t}+\frac{1}{2}\right)\left(\frac{5e}{2}\log t+5e+\frac{5}{48}e\right)\\ &<0.03+0.3\log t+\log t+1.8\log^{2}t+1+0.6(7\log t+14)\\ &=9.43+5.5\log t+1.8\log^{2}t\\ &<1.8\log^{2}t+2.4\log^{2}t+1.8\log^{2}t,\end{aligned}\]
\[\EqKey{en-eq-14-15}|\zeta'(1+\varepsilon+ti)|<6\log^{2}t\quad\left(t\geqq 10,-\frac{1}{\log t}\leqq\varepsilon\leqq 1\right).\tag{15}\]

For these pairs of values \(\varepsilon\), \(t\), then, since
\[\zeta(1+\varepsilon+ti)-\zeta(1+ti)=\int\limits_{1+ti}^{1+\varepsilon+ti}\zeta'(s)ds=\int\limits_{1}^{1+\varepsilon}\zeta'(\sigma+ti)d\sigma,\]
and since \(\sigma\) certainly lies between \(1-\frac{1}{\log t}\) and 2 all along the straight path of integration, we have by \Go{en-eq-14-15}{(15)}
\[|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\leqq\int\limits_{1}^{1+\varepsilon}|\zeta'(\sigma+ti)|\,|d\sigma|\leqq 6\log^{2}t\int\limits_{1}^{1+\varepsilon}|d\sigma|,\]
\[|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\leqq 6|\varepsilon|\log^{2}t=6\operatorname{sign}\varepsilon\cdot\varepsilon\log^{2}t,\]
\NFolio{LA03}{654}and thus, assuming \(t\geqq 10\),
\[\EqKey{en-eq-15-16}\text{for }0\leqq\varepsilon\leqq 1\quad|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\leqq 6\varepsilon\log^{2}t,\tag{16}\]
\[\EqKey{en-eq-15-17}\text{for }0\leqq\eta\leqq\frac{1}{\log t}\quad|\zeta(1-\eta+ti)-\zeta(1+ti)|\leqq 6\eta\log^{2}t.\tag{17}\]

Equation \Go{en-eq-10-9}{(9)}, together with \Go{en-eq-13-12}{(12)} and \Go{en-eq-15-16}{(16)}, gives, for \(0<\varepsilon\leqq 1\), \(t\geqq 10\),
\[\begin{aligned}|\zeta(1+ti)|&\geqq|\zeta(1+\varepsilon+ti)|-|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\\ &\geqq\frac{\varepsilon^{\frac{3}{4}}}{2^{\frac{3}{4}}|\zeta(1+\varepsilon+2ti)|^{\frac{1}{4}}}-|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\\ &>\frac{\varepsilon^{\frac{3}{4}}}{2^{\frac{3}{4}}(2\log t)^{\frac{1}{4}}}-6\varepsilon\log^{2}t,\end{aligned}\]
\[\EqKey{en-eq-16-18}|\zeta(1+ti)|>\frac{\varepsilon^{\frac{3}{4}}}{2\log^{\frac{1}{4}}t}(1-12\varepsilon^{\frac{1}{4}}\log^{\frac{9}{4}}t).\tag{18}\]

If in \Go{en-eq-16-18}{(18)} we set
\[\varepsilon=\left(\frac{1}{2\cdot 12\log^{\frac{9}{4}}t}\right)^{4}=\frac{1}{24^{4}\log^{9}t},\]
which does indeed lie between 0 and 1, we find the strictly positive lower bound for \(|\zeta(1+ti)|\):
\[|\zeta(1+ti)|>\frac{\varepsilon^{\frac{3}{4}}}{2\log^{\frac{1}{4}}t}\left(1-\frac{1}{2}\right)=\frac{\varepsilon^{\frac{3}{4}}}{4\log^{\frac{1}{4}}t}=\frac{1}{4\cdot 24^{3}\log^{\frac{27}{4}}t\cdot\log^{\frac{1}{4}}t},\]
\[\EqKey{en-eq-17-19}|\zeta(1+ti)|>\frac{1}{10^{5}\log^{7}t}\quad(t\geqq 10).\tag{19}\]

Thus \Go{en-eq-15-17}{(17)} and \Go{en-eq-17-19}{(19)} give, for \(0\leqq\eta\leqq\frac{1}{10^{6}\log^{9}t}\),
\[|\zeta(1-\eta+ti)|\geqq|\zeta(1+ti)|-|\zeta(1-\eta+ti)-\zeta(1+ti)|>\frac{1}{10^{5}\log^{7}t}-\frac{6\log^{2}t}{10^{6}\log^{9}t},\]
\[|\zeta(1-\eta+ti)|>\frac{1}{10^{6}\log^{7}t},\]
and combining this with the inequality in \Go{en-eq-14-15}{(15)},
\[|\zeta'(1-\eta+ti)|<6\log^{2}t,\]
gives
\[\left|\frac{\zeta'(1-\eta+ti)}{\zeta(1-\eta+ti)}\right|<10^{7}\log^{9}t,\]
that is,
\[\EqKey{en-eq-18-20}\left|\frac{\zeta'(s)}{\zeta(s)}\right|<10^{7}\log^{9}t\tag{20}\]
for \(t\geqq 10\), \(1-\frac{1}{10^{6}\log^{9}t}\leqq\mathfrak{R}(s)\leqq 1\).

\NFolio{LA03}{655}I claim that \Go{en-eq-18-20}{(20)} also holds for \(t\geqq 10\), \(1\leqq\mathfrak{R}(s)\leqq 2\). Indeed, first, for \(s=1+\varepsilon+ti\), \(0\leqq\varepsilon\leqq\frac{1}{10^{6}\log^{9}t}\), we have, just as before,
\[\begin{aligned}|\zeta(1+\varepsilon+ti)|&\geqq|\zeta(1+ti)|-|\zeta(1+\varepsilon+ti)-\zeta(1+ti)|\\ &\geqq\frac{1}{10^{5}\log^{7}t}-\frac{6\log^{2}t}{10^{6}\log^{9}t}>\frac{1}{10^{6}\log^{7}t},\end{aligned}\]
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right|<10^{7}\log^{9}t,\]
and for \(\frac{1}{10^{6}\log^{9}t}\leqq\varepsilon\leqq 1\) we have
\[\begin{aligned}\frac{\zeta'(s)}{\zeta(s)}&=-\sum_{p}\log p\left(\frac{1}{p^{1+\varepsilon+ti}}+\frac{1}{p^{2(1+\varepsilon+ti)}}+\cdots\right),\\ \left|\frac{\zeta'(s)}{\zeta(s)}\right|&\leqq\sum_{p}\log p\left(\frac{1}{p^{1+\varepsilon}}+\frac{1}{p^{2(1+\varepsilon)}}+\cdots\right)\\ &=\sum_{p}\frac{\log p}{p^{1+\varepsilon}-1}<\sum_{p}\frac{\log p}{p^{1+\varepsilon}-\frac{1}{2}p^{1+\varepsilon}}=2\sum_{p}\frac{\log p}{p^{1+\varepsilon}}\\ &=2\sum_{\nu=2}^{\infty}\frac{\vartheta(\nu)-\vartheta(\nu-1)}{\nu^{1+\varepsilon}}=2\sum_{\nu=2}^{\infty}\vartheta(\nu)\left(\frac{1}{\nu^{1+\varepsilon}}-\frac{1}{(\nu+1)^{1+\varepsilon}}\right)\\ &<2\sum_{\nu=2}^{\infty}2\nu\left(\frac{1}{\nu^{1+\varepsilon}}-\frac{1}{(\nu+1)^{1+\varepsilon}}\right)\FnM{en16}\\ &<4\left(1+\sum_{\nu=2}^{\infty}\frac{1}{\nu^{1+\varepsilon}}(\nu-(\nu-1))\right)=4\left(1+\sum_{\nu=2}^{\infty}\frac{1}{\nu^{1+\varepsilon}}\right)\\ &=4\zeta(1+\varepsilon)<4\cdot\frac{2}{\varepsilon}=\frac{8}{\varepsilon}\leqq 8\cdot 10^{6}\log^{9}t,\end{aligned}\]\FnT{en16}{As Mr. \Sp{Mertens} (``Ein Beitrag zur analytischen Zahlentheorie'', Journal für die reine und angewandte Mathematik, vol. 78, 1874. p. 48) has shown by a simple proof, we always have \(\vartheta(\nu)<2\nu\).} hence
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right|<10^{7}\log^{9}t.\]

This proves, as announced in the introduction, that there are two positive constants \(b\left(=\frac{1}{10^{6}}\right)\) and \(c(=10^{7})\) such that for
\[s=\sigma+ti,\quad t\geqq 10,\quad 1-\frac{b}{\log^{9}t}\leqq\sigma\leqq 2\]
we have
\[\EqKey{en-eq-20-21}\left|\frac{\zeta'(s)}{\zeta(s)}\right|<c\log^{9}t.\tag{21}\]

\NFolio{LA03}{656}Now let \(a\) be a positive number smaller, first, than \(b\) and, second, than the distance from the line \(\mathfrak{R}(s)=1\) to any\Fn{Knowing that there is in fact no such zero is immaterial for the present purpose. Since there is no zero on the line \(\mathfrak{R}(s)=1\) and there cannot be infinitely many zeros in the bounded domain \(\frac{1}{2}\leqq\mathfrak{R}(s)<1\), \(0\leqq\mathfrak{J}(s)\leqq 10\) (for otherwise \(\zeta(s)\) would have an essential singular point in that rectangle), there is certainly a positive number \(a\) that meets the required conditions.} zeros of \(\zeta(s)\) there may be whose real parts lie between \(\frac{1}{2}\) and 1 and whose imaginary parts lie between 0 and 10. Then the \(\zeta\)-function does not vanish in the part of the plane to the right of the continuous curve
\[\left\{\begin{aligned}\sigma&=1-\frac{a}{\log^{9}t},&t&\geqq 10\\ \sigma&=1-\frac{a}{\log^{9}10},&-10\leqq t&\leqq 10\\ \sigma&=1-\frac{a}{\log^{9}(-t)},&t&\leqq-10\end{aligned}\right.,\]
or on the curve itself, and by \Go{en-eq-20-21}{(21)} we also have, for \(t\geqq 10\), \(1-\frac{a}{\log^{9}t}\leqq\sigma\leqq 2\),
\[\EqKey{en-eq-21-22}\left|\frac{\zeta'(\sigma+ti)}{\zeta(\sigma+ti)}\right|<c\log^{9}t.\tag{22}\]

\Head{\SecKey{1-s3}§ 3.}
Mr. \Sp{Hadamard}\Fn{``Sur la distribution etc.''\Qm{8}, p. 217--218.}\Qt{8}{``On the Distribution, etc.''} showed that to prove the theorem (equivalent to the prime number theorem)
\[\vartheta(x)=\sum_{p\leqq x}\log p\sim x,\tag{3}\]
one needs only to prove that
\[\sum_{p\leqq x}\log p\log\frac{x}{p}\sim x,\tag{23}\]
and that for this it is enough to show\Fn{l. c., p. 213, 216--217.} that
\[\EqKey{en-eq-23-24}-\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds\sim x.\tag{24}\]
Until now the theory \NFolio{LA03}{657}of \Sp{Hadamard}'s functions has been needed to prove this asymptotic equality. Mr. \Sp{Hadamard}\Fn{l. c., p. 213--216.} starts from the decomposition of the transcendental entire function \((s-1)\zeta(s)\) into a product and integrates the partial fractions of \(\frac{\zeta'(s)}{\zeta(s)}\), multiplied by \(\frac{x^{s}}{s^{2}}\), along a suitable path that goes partly beyond the imaginary axis. Before I show how \Go{en-eq-23-24}{(24)} can be proved using only the theorems proved above, I will, for completeness, work out in \Go{en-1-s4}{§ 4}, following Mr. \Sp{Hadamard} (though in a slightly modified form), how the integral on the left of \Go{en-eq-23-24}{(24)} is related to the function \(\sum\limits_{p\leqq x}\log p\log\frac{x}{p}\). Then in \Go{en-1-s5}{§ 5} I will prove the asymptotic equality \Go{en-eq-23-24}{(24)}; it will turn out that these methods give an even more precise equality than \Go{en-eq-23-24}{(24)}, and from that I will then derive the asymptotic equality (3) in \Go{en-1-s6}{§ 6} in a still sharper form.

\Head{\SecKey{1-s4}§ 4.}
As is well known,
\[\EqKey{en-eq-25-25}\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{y^{s}}{s^{2}}ds\quad\left\{\begin{aligned}&=\log y&&\text{for}\quad y\geqq 1\\ &=0&&\text{for}\quad 0<y\leqq 1.\end{aligned}\right.\tag{25}\]
For the integral taken from \(2-x^{2}i\) to \(2+x^{2}i\) (where \(x\) denotes a positive number), \Go{en-eq-25-25}{(25)} gives, by
\[\begin{aligned}\left|\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2-x^{2}i}\frac{y^{s}}{s^{2}}ds\right|=\left|\frac{1}{2\pi i}\int\limits_{2+x^{2}i}^{2+\infty i}\frac{y^{s}}{s^{2}}ds\right|&\leqq\frac{1}{2\pi}\int\limits_{x^{2}}^{\infty}\left|\frac{y^{2+ti}}{(2+ti)^{2}}\right|dt\\ &<\frac{y^{2}}{2\pi}\int\limits_{x^{2}}^{\infty}\frac{dt}{t^{2}}=\frac{y^{2}}{2\pi x^{2}}<\frac{y^{2}}{2x^{2}}\end{aligned},\]
the relation
\[\EqKey{en-eq-25-26}\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{y^{s}}{s^{2}}ds=\left\{\begin{aligned}\log y+\Theta_{(x,y)}\frac{y^{2}}{x^{2}}&\quad\text{for}\quad y\geqq 1\\ \Theta_{(x,y)}\frac{y^{2}}{x^{2}}&\quad\text{for}\quad 0<y\leqq 1,\end{aligned}\right.\tag{26}\]
where the quantity \(\Theta_{(x,y)}\), which depends on \(x\) and \(y\), has absolute value \(<1\).

Rearrange the infinite double series
\[\sum_{p}\sum_{m=1}^{\infty}\frac{\log p}{p^{ms}}=\sum_{p}\left(\frac{\log p}{p^{s}}+\frac{\log p}{p^{2s}}+\cdots+\frac{\log p}{p^{ms}}+\cdots\right)=-\frac{\zeta'(s)}{\zeta(s)}\]
\NFolio{LA03}{658}in order of increasing values of the prime power \(p^{m}\):
\[\EqKey{en-eq-26-27}-\frac{\zeta'(s)}{\zeta(s)}=\sum_{n=1}^{\infty}\frac{L(n)}{n^{s}}\FnM{en17},\tag{27}\]\FnT{en17}{Cf. v. \Sp{Mangoldt}, ``Zu \Sp{Riemanns} Abhandlung über die Anzahl der Primzahlen unter einer gegebenen Grösse'', Journal für die reine und angewandte Mathematik, vol. 114, 1895, p. 277--278.} where \(L(1)=0\), \(L(n)=0\) when \(n\) is not a prime power, and \(L(p^{m})=\log p\); \Go{en-eq-26-27}{(27)} converges for \(\mathfrak{R}(s)>1\) and converges uniformly for \(s=2+ti\) since
\[\left|\frac{1}{n^{2+ti}}\right|=\frac{1}{n^{2}}.\]
So the series formed from \Go{en-eq-26-27}{(27)} by multiplying each term by \(\frac{x^{s}}{s^{2}}\) can be integrated term by term between the limits \(2-x^{2}i\) and \(2+x^{2}i\), and we get
\[-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds=\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\sum_{n=1}^{\infty}\frac{x^{s}}{s^{2}}\frac{L(n)}{n^{s}}ds=\frac{1}{2\pi i}\sum_{n=1}^{\infty}L(n)\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{\left(\frac{x}{n}\right)^{s}}{s^{2}}ds,\]
and hence by \Go{en-eq-25-26}{(26)}, since for \(n\leqq x\) we have \(\frac{x}{n}\geqq 1\), whereas for \(n>x\) we have \(\frac{x}{n}<1\),
\[\EqKey{en-eq-26-28}\begin{aligned}-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds&=\sum_{n=1}^{x}L(n)\log\frac{x}{n}+\sum_{n=1}^{\infty}L(n)\Theta_{\left(x,\frac{x}{n}\right)}\frac{x^{2}}{n^{2}x^{2}}\\ &=\sum_{n=1}^{x}L(n)\log\frac{x}{n}+\sum_{n=1}^{\infty}L(n)\Theta_{\left(x,\frac{x}{n}\right)}\cdot\frac{1}{n^{2}}.\end{aligned}\tag{28}\]
Since
\[\left|\Theta_{\left(x,\frac{x}{n}\right)}\right|\leqq 1,\quad\sum_{n=1}^{\infty}\frac{L(n)}{n^{2}}=-\frac{\zeta'(2)}{\zeta(2)},\]
the second sum here (converges and) is smaller in absolute value than a constant independent of \(x\); thus \Go{en-eq-26-28}{(28)} gives
\[\EqKey{en-eq-26-29}\begin{aligned}-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds&=\sum_{n=1}^{x}L(n)\log\frac{x}{n}+O(1)\FnM{en18}\\ &=\sum_{p\leqq x}\log p\log\frac{x}{p}+\sum_{p\leqq\sqrt{x}}\log p\log\frac{x}{p^{2}}+\cdots+\sum_{p\leqq\sqrt[\nu]{x}}\log p\log\frac{x}{p^{\nu}}+O(1),\end{aligned}\tag{29}\]\FnT{en18}{Let \(O(f(x))\) denote a function whose quotient by \(f(x)\) cannot take arbitrarily large values in absolute value as positive \(x\) increases without bound, and so oscillates between finite limits of indeterminacy, whether these are distinct or coincide at 0 or at some other value. Incidentally, the left side of the equation is real here, so the function estimated as \(O(1)\) is real too.} \NFolio{LA03}{659}where \(\nu=\left[\frac{\log x}{\log 2}\right]\); for if \(m>\frac{\log x}{\log 2}\) then indeed \(n=p^{m}\geqq 2^{m}>x\). It follows further from \Go{en-eq-26-29}{(29)}, by
\[\begin{aligned}&\sum_{p\leqq\sqrt{x}}\log p\log\frac{x}{p^{2}}+\cdots+\sum_{p\leqq\sqrt[\nu]{x}}\log p\log\frac{x}{p^{\nu}}\\ &\leqq\sum_{p\leqq\sqrt{x}}\log p\log x+\cdots+\sum_{p\leqq\sqrt{x}}\log p\log x\\ &=(\nu-1)\sum_{p\leqq\sqrt{x}}\log p\log x\leqq\frac{\log x}{\log 2}\log x\sum_{p\leqq\sqrt{x}}\log p\\ &=O\left(\log^{2}x\,\vartheta(\sqrt{x})\right)=O\left(\sqrt{x}\log^{2}x\right)\FnM{en19}\end{aligned},\]\FnT{en19}{It is easy to sharpen this relation, but that does not matter for what follows.} that
\[\EqKey{en-eq-26-30}-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds=\sum_{p\leqq x}\log p\log\frac{x}{p}+O\left(\sqrt{x}\log^{2}x\right).\tag{30}\]

\Head{\SecKey{1-s5}§ 5.}
I now apply \Sp{Cauchy}'s theorem to the integrand \(\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}\) and the closed path of integration \(ABCDEFA\), where (assuming \(x>\sqrt{10}\))
\[\begin{gathered}A=2-x^{2}i,\quad B=2+x^{2}i,\quad C=1-\frac{a}{\log^{9}(x^{2})}+x^{2}i,\quad D=1-\frac{a}{\log^{9}10}+10i,\\ E=1-\frac{a}{\log^{9}10}-10i,\quad F=1-\frac{a}{\log^{9}(x^{2})}-x^{2}i\end{gathered},\]
the segments \(AB\), \(BC\), \(DE\), \(FA\) are straight, \(CD\) denotes the arc
\[s=1-\frac{a}{\log^{9}t}+ti\quad(x^{2}\geqq t\geqq 10),\]
and \(EF\) the arc
\[s=1-\frac{a}{\log^{9}(-t)}+ti\quad(-10\geqq t\geqq-x^{2}).\]

By \Go{en-1-s2}{§ 2}, \(\zeta(s)\) vanishes nowhere in this closed domain or on its boundary, so the integrand has just one singularity in the interior, at \(s=1\); the residue at \(s=1\) is
\[\lim_{s=1}\frac{x^{s}}{s^{2}}(s-1)\frac{\zeta'(s)}{\zeta(s)}=-x.\]
\NFolio{LA03}{660}Thus \Sp{Cauchy}'s theorem gives
\[\EqKey{en-eq-29-31}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds=\int\limits_{AB}=-2\pi ix+\int\limits_{AF}+\int\limits_{FE}+\int\limits_{ED}+\int\limits_{DC}+\int\limits_{CB}.\tag{31}\]
First, since on the path \(ED\) the quantity \(\left|\frac{1}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}\right|\) is bounded by a finite constant independent of \(x\), we have
\[\EqKey{en-eq-29-32}\left|\int\limits_{ED}\right|=O\int\limits_{-10}^{10}\left|x^{1-\frac{a}{\log^{9}10}+ti}\right|dt=O\left(x^{1-\frac{a}{\log^{9}10}}\right).\tag{32}\]
Second, we have
\[\left|\int\limits_{CB}\right|=\left|\int\limits_{AF}\right|=\left|\int\limits_{1-\frac{a}{\log^{9}(x^{2})}}^{2}\frac{x^{\sigma+x^{2}i}}{(\sigma+x^{2}i)^{2}}\frac{\zeta'(\sigma+x^{2}i)}{\zeta(\sigma+x^{2}i)}d\sigma\right|,\]
so by \Go{en-eq-21-22}{(22)}
\[\EqKey{en-eq-29-33}<c\int\limits_{1-\frac{a}{\log^{9}(x^{2})}}^{2}\frac{x^{2}}{x^{4}}\log^{9}(x^{2})d\sigma<c\frac{\log^{9}(x^{2})}{x^{2}}\cdot 2=O\left(\frac{\log^{9}x}{x^{2}}\right).\tag{33}\]
Third, using \Go{en-eq-21-22}{(22)} we get
\[\begin{aligned}\left|\int\limits_{DC}\right|=\left|\int\limits_{FE}\right|&=\left|\int\limits_{10}^{x^{2}}\frac{x^{1-\frac{a}{\log^{9}t}+ti}}{\left(1-\frac{a}{\log^{9}t}+ti\right)^{2}}\frac{\zeta'\left(1-\frac{a}{\log^{9}t}+ti\right)}{\zeta\left(1-\frac{a}{\log^{9}t}+ti\right)}d\left(1-\frac{a}{\log^{9}t}+ti\right)\right|\\ &<c\int\limits_{10}^{x^{2}}\frac{x^{1-\frac{a}{\log^{9}t}}}{t^{2}}\log^{9}t\left|\frac{9a}{t\log^{10}t}+i\right|dt\\ &<c\left(\frac{9a}{10\log^{10}10}+1\right)\int\limits_{10}^{x^{2}}x^{1-\frac{a}{\log^{9}t}}\frac{\log^{9}t}{t^{2}}dt\\ &<2c\int\limits_{10}^{x^{2}}x^{1-\frac{a}{\log^{9}t}}\frac{\log^{9}t}{t^{2}}dt\\ &=2c\int\limits_{10}^{e^{\sqrt[10]{\log x}}}x^{1-\frac{a}{\log^{9}t}}\frac{\log^{9}t}{t^{2}}dt+2c\int\limits_{e^{\sqrt[10]{\log x}}}^{x^{2}}x^{1-\frac{a}{\log^{9}t}}\frac{\log^{9}t}{t^{2}}dt\FnM{en20}\end{aligned}\]\FnT{en20}{For all \(x\) from a certain point \(\left(e^{\log^{10}10}\right)\) onward, \(10\leqq e^{\sqrt[10]{\log x}}<x^{2}\).} \NFolio{LA03}{661}\[\EqKey{en-eq-29-34}\begin{aligned}&<2cx^{1-\frac{a}{\log^{9}\left(e^{\sqrt[10]{\log x}}\right)}}\int\limits_{10}^{e^{\sqrt[10]{\log x}}}\frac{\log^{9}t}{t^{2}}dt+2cx\log^{9}(x^{2})\int\limits_{e^{\sqrt[10]{\log x}}}^{x^{2}}\frac{dt}{t^{2}}\\ &<2cx^{1-\frac{a}{(\log x)^{\frac{9}{10}}}}\int\limits_{10}^{\infty}\frac{\log^{9}t}{t^{2}}dt+2cx\log^{9}(x^{2})\int\limits_{e^{\sqrt[10]{\log x}}}^{\infty}\frac{dt}{t^{2}}\\ &=O\left(x^{1-\frac{a}{(\log x)^{\frac{9}{10}}}}\right)+O\left(x\log^{9}x\frac{1}{e^{\sqrt[10]{\log x}}}\right)\\ &=O\left(xe^{-\frac{a\log x}{(\log x)^{\frac{9}{10}}}}\right)+O\left(x\frac{1}{e^{\sqrt[11]{\log x}}}\right)\FnM{en21}\\ &=O\left(xe^{-a\sqrt[10]{\log x}}\right)+O\left(xe^{-\sqrt[11]{\log x}}\right)\\ &=O\left(xe^{-\sqrt[11]{\log x}}\right)\cdot \FnM{en22}\end{aligned}\tag{34}\]\FnT{en21}{Indeed, if we set \(\log x=u^{110}\), for sufficiently large \(u\) the expression \(\frac{\log^{9}x}{e^{\sqrt[10]{\log x}}}=\frac{u^{990}}{e^{(u^{11})}}\) is smaller than \(\frac{1}{e^{\sqrt[11]{\log x}}}=\frac{1}{e^{(u^{10})}}\).}\FnT{en22}{Of course the number 11 appearing in the exponent could be made smaller still, as a glance at the last steps shows.} Substituting \Go{en-eq-29-32}{(32)}, \Go{en-eq-29-33}{(33)}, and \Go{en-eq-29-34}{(34)} into \Go{en-eq-29-31}{(31)} gives:
\[\begin{aligned}\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta'(s)}{\zeta(s)}ds&=-x+O\left(\frac{\log^{9}x}{x^{2}}\right)+O\left(xe^{-\sqrt[11]{\log x}}\right)+O\left(x^{1-\frac{a}{\log^{9}10}}\right)\\ &=-x+O\left(xe^{-\sqrt[11]{\log x}}\right),\end{aligned}\]
and so by \Go{en-eq-26-30}{(30)}
\[\EqKey{en-eq-29-35}\sum_{p\leqq x}\log p\log\frac{x}{p}=x+O\left(xe^{-\sqrt[11]{\log x}}\right);\tag{35}\]
in particular, this contains \Sp{Hadamard}'s theorem
\[\sum_{p\leqq x}\log p\log\frac{x}{p}\sim x.\]

\NFolio{LA03}{662}\Head{\SecKey{1-s6}§ 6.}
If in \Go{en-eq-29-35}{(35)} we replace \(x\) by \((1+h)x\), where for brevity we set
\[e^{-\sqrt[12]{\log x}}=h,\]
we get
\[\EqKey{en-eq-31-36}\sum_{p\leqq(1+h)x}\log p\log\frac{(1+h)x}{p}=x+hx+O\left(xe^{-\sqrt[11]{\log x}}\right);\tag{36}\]
subtracting \Go{en-eq-29-35}{(35)} from \Go{en-eq-31-36}{(36)} gives
\[\EqKey{en-eq-31-37}\log(1+h)\sum_{p\leqq x}\log p+\sum_{x<p\leqq(1+h)x}\log p\log\frac{(1+h)x}{p}=hx+O\left(xe^{-\sqrt[11]{\log x}}\right).\tag{37}\]
The second sum on the left of \Go{en-eq-31-37}{(37)} is \(\geqq 0\) and
\[\leqq\sum_{x<p\leqq(1+h)x}\log p\log\frac{(1+h)x}{x}=\log(1+h)\sum_{x<p\leqq(1+h)x}\log p.\]
Thus \Go{en-eq-31-37}{(37)} gives on the one hand
\[\EqKey{en-eq-31-38}\log(1+h)\sum_{p\leqq x}\log p\leqq hx+O\left(xe^{-\sqrt[11]{\log x}}\right),\tag{38}\]
and on the other
\[\EqKey{en-eq-31-39}\log(1+h)\sum_{p\leqq(1+h)x}\log p\geqq hx+O\left(xe^{-\sqrt[11]{\log x}}\right).\tag{39}\]
Now replace \(x\) by \(\frac{x}{1+h}\) in \Go{en-eq-31-39}{(39)}:
\[\EqKey{en-eq-31-40}\log(1+h)\sum_{p\leqq x}\log p\geqq\frac{h}{1+h}x+O\left(xe^{-\sqrt[11]{\log x}}\right).\tag{40}\]
From \Go{en-eq-31-38}{(38)} and \Go{en-eq-31-40}{(40)} we get
\[\EqKey{en-eq-31-41}\vartheta(x)=\sum_{p\leqq x}\log p\leqq\frac{h}{\log(1+h)}x+\frac{1}{\log(1+h)}O\left(xe^{-\sqrt[11]{\log x}}\right)\tag{41}\]
and
\[\EqKey{en-eq-31-42}\vartheta(x)=\sum_{p\leqq x}\log p\geqq\frac{h}{(1+h)\log(1+h)}x+\frac{1}{\log(1+h)}O\left(xe^{-\sqrt[11]{\log x}}\right).\tag{42}\]
The quantity \(h=e^{-\sqrt[12]{\log x}}\) decreases to zero in the limit \(x=\infty\); more precisely,
\[\frac{h}{\log(1+h)}=\frac{h}{h+O(h^{2})}=\frac{1}{1+O(h)}=1+O(h)=1+O\left(e^{-\sqrt[12]{\log x}}\right)\FnM{en23},\]\FnT{en23}{The notation \(O(g(h))\) means that the quotient of the function in question by \(g(h)\) stays finite in the limit \(x=\infty\), that is, at \(h=0\).} \NFolio{LA03}{663}\[\begin{aligned}\frac{h}{(1+h)\log(1+h)}&=(1+O(h))\frac{h}{\log(1+h)}=(1+O(h))(1+O(h))\\ &=1+O(h)=1+O\left(e^{-\sqrt[12]{\log x}}\right),\\ \frac{1}{\log(1+h)}O\left(xe^{-\sqrt[11]{\log x}}\right)&=O\left(\frac{1}{h}\right)O\left(xe^{-\sqrt[11]{\log x}}\right)=O\left(e^{\sqrt[12]{\log x}}xe^{-\sqrt[11]{\log x}}\right)\\ &=O\left(xe^{-\sqrt[12]{\log x}}\right).\end{aligned}\]
Thus \Go{en-eq-31-41}{(41)} and \Go{en-eq-31-42}{(42)} give
\[\EqKey{en-eq-31-43}\vartheta(x)=\sum_{p\leqq x}\log p=x+O\left(xe^{-\sqrt[12]{\log x}}\right).\tag{43}\]

\Head{\SecKey{1-s7}§ 7.}
From \Go{en-eq-31-43}{(43)} we get further
\[\begin{aligned}\pi(x)&=\sum_{p\leqq x}1=\sum_{p\leqq x}\frac{\log p}{\log p}=\sum_{n=2}^{x}\frac{\vartheta(n)-\vartheta(n-1)}{\log n}\\ &=\sum_{n=2}^{x}\vartheta(n)\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+\frac{\vartheta(x)}{\log(x+1)}\\ &=\sum_{n=2}^{x}n\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+\frac{x}{\log(x+1)}\\ &\quad+O\sum_{n=2}^{x}ne^{-\sqrt[12]{\log n}}\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+O\left(\frac{xe^{-\sqrt[12]{\log x}}}{\log(x+1)}\right)\\ &=\sum_{n=2}^{x}\frac{1}{\log n}(n-(n-1))+O\sum_{n=2}^{x}ne^{-\sqrt[12]{\log n}}\frac{\log\left(1+\frac{1}{n}\right)}{\log^{2}n}+O\left(xe^{-\sqrt[12]{\log x}}\right)\\ &=\sum_{n=2}^{x}\frac{1}{\log n}+O\sum_{n=2}^{x}ne^{-\sqrt[12]{\log n}}\frac{1}{n}+O\left(xe^{-\sqrt[12]{\log x}}\right)\\ &=\int\limits_{2}^{x}\frac{dx}{\log x}+O(1)+O\int\limits_{1}^{x}e^{-\sqrt[12]{\log u}}du+O\left(xe^{-\sqrt[12]{\log x}}\right)\\ &=Li(x)+O\int\limits_{1}^{\sqrt{x}}1\,du+O\int\limits_{\sqrt{x}}^{x}e^{-\sqrt[12]{\log(\sqrt{x})}}du+O\left(xe^{-\sqrt[12]{\log x}}\right)\\ &=Li(x)+O(\sqrt{x})+O\left(xe^{-\frac{1}{\sqrt[12]{2}}\sqrt[12]{\log x}}\right)+O\left(xe^{-\sqrt[12]{\log x}}\right),\end{aligned}\]
\[\EqKey{en-eq-33-44}\pi(x)=Li(x)+O\left(xe^{-\sqrt[13]{\log x}}\right).\tag{44}\]
In particular, this proves the prime number theorem
\[\pi(x)\sim Li(x).\]

\NFolio{LA03}{664}Incidentally, in his latest paper\Fn{``Sur la fonction etc.''\Qm{9}, p. 63.}\Qt{9}{``On the Function, etc.''} Mr. \Sp{de la Vallée-Poussin} went so far as to prove that for a suitably chosen constant \(\gamma\)
\[\EqKey{en-eq-34-45}\pi(x)=Li(x)+O\left(xe^{-\gamma\sqrt{\log x}}\right);\tag{45}\]
but he relies on the theory of \Sp{Hadamard}'s functions, whereas I derived \Go{en-eq-33-44}{(44)} using only the tools of the preceding sections. Equation \Go{en-eq-33-44}{(44)} also lets us draw the important conclusion that Mr. \Sp{de la Vallée-Poussin} drew from \Go{en-eq-34-45}{(45)}, and whose bearing he rightly pointed out\Fn{l. c., p. 5--6.} in the introduction to his paper:

\emph{The logarithmic integral represents the number of prime numbers \(\leqq x\) asymptotically, and does so better than any of its approximations in finite form given by the sum of the first \(m\) terms of the (divergent) series expansion}
\[\int\frac{dx}{\log x}=\frac{x}{\log x}+\frac{1!\,x}{\log^{2}x}+\frac{2!\,x}{\log^{3}x}+\frac{3!\,x}{\log^{4}x}+\cdots+\frac{(m-1)!\,x}{\log^{m}x}+\cdots\]
\emph{for \(m=1,\penalty300  2,\penalty300  3,\penalty300  \cdots\).}

For if \(\alpha\) and \(\beta\) denote two constants, then for \(x>2\) we have
\[Li(x)=\alpha+\int\limits_{2}^{x}\frac{du}{\log u}=\beta+\frac{x}{\log x}+\frac{x}{\log^{2}x}+\cdots+\frac{(m-1)!\,x}{\log^{m}x}+m!\int\limits_{2}^{x}\frac{du}{\log^{m+1}u},\]
and so
\[\begin{aligned}Li(x)-\beta-\left(\frac{x}{\log x}+\frac{x}{\log^{2}x}+\cdots+\frac{(m-1)!\,x}{\log^{m}x}\right)&=m!\int\limits_{2}^{x}\frac{du}{\log^{m+1}u}>m!\int\limits_{2}^{x}\frac{du}{\log^{m+1}x}\\ &=\frac{m!\,(x-2)}{\log^{m+1}x}.\end{aligned}\]
Thus, while by \Go{en-eq-33-44}{(44)} we have for every positive integer \(m\)
\[\lim_{x=\infty}\frac{\log^{m+1}x}{x}(\pi(x)-Li(x))=0,\]
the quantity
\[\begin{aligned}&\frac{\log^{m+1}x}{x}\left(\pi(x)-\frac{x}{\log x}-\frac{x}{\log^{2}x}-\cdots-\frac{(m-1)!\,x}{\log^{m}x}\right)\\ &=\frac{\log^{m+1}x}{x}(\pi(x)-Li(x))+\frac{\log^{m+1}x}{x}\left(Li(x)-\frac{x}{\log x}-\frac{x}{\log^{2}x}-\cdots-\frac{(m-1)!\,x}{\log^{m}x}\right)\\ &>\frac{\log^{m+1}x}{x}(\pi(x)-Li(x))+\frac{\beta\log^{m+1}x}{x}+m!-\frac{2m!}{x}\end{aligned}\]
does not tend to 0 in the limit \(x=\infty\), but stays above the positive number \(\frac{m!}{2}\) for all sufficiently large \(x\).

\NFolio{LA03}{665}\Head{\HeadMark{1-h37}{Part Two. Proof of the Prime Ideal Theorem. Introduction}Part Two.\NL Proof of the Prime Ideal Theorem.\NL Introduction.}
No prime ideal theorem corresponding to the prime number theorem has ever been proved for the distribution of the prime ideals of an arbitrary algebraic number field \(\varkappa\). Let \(\pi_{\varkappa}(x)\) denote the number of prime ideals of the field with norm \(\leqq x\); it is then easy\Fn{Cf. my paper cited on p. 647, note 3, p. 142.} to show that if \(\lim\limits_{x=\infty}\frac{\pi_{\varkappa}(x)}{Li(x)}\) exists, then
\[\lim_{x=\infty}\frac{\pi_{\varkappa}(x)}{Li(x)}=1.\]
Any attempt to prove the existence of that limit naturally had to be preceded by a study of the zeta function belonging to an arbitrary algebraic number field \(\varkappa\)\Fn{Cf. \Sp{Hilbert}, ``Mathematische Probleme'', Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, 1900, p. 275--276 and Archiv der Mathematik und Physik, Ser. 3, vol. 1, 1901, p. 215.}; Mr. \Sp{Dedekind}\Fn{Cf. for example \Sp{Dirichlet}'s Vorlesungen über Zahlentheorie, which he edited, 4th ed., 1894, p. 610--611.} defined this function \(\zeta_{\varkappa}(s)\) by each of the three equations \Go{en-eq-38-46}{(46)}, \Go{en-eq-38-47}{(47)}, and \Go{en-eq-38-48}{(48)}, valid for \(\mathfrak{R}(s)>1\):
\[\EqKey{en-eq-38-46}\zeta_{\varkappa}(s)=\sum_{\mathfrak{n}}\frac{1}{N\mathfrak{n}^{s}},\tag{46}\]
where \(\mathfrak{n}\) runs through all ideals of the field and \(N\mathfrak{n}\) denotes the norm of \(\mathfrak{n}\);
\[\EqKey{en-eq-38-47}\zeta_{\varkappa}(s)=\sum_{n=1}^{\infty}\frac{F(n)}{n^{s}},\tag{47}\]
where \(F(n)\) is the number of representations of the rational integer \(n\) as the norm of an ideal of the field; and
\[\EqKey{en-eq-38-48}\zeta_{\varkappa}(s)=\prod_{\mathfrak{p}}\frac{1}{1-\frac{1}{N\mathfrak{p}^{s}}},\tag{48}\]
where \(\mathfrak{p}\) runs through all the prime ideals of the field.

Of the theorems I proved about this function in the place cited, I use these four below:

\NFolio{LA03}{666}1)\Fn{l. c., p. 81.} \emph{If \(k\) is the degree of the field, the function \(\zeta_{\varkappa}(s)\) can be continued beyond the line \(\mathfrak{R}(s)=1\) at least as far as the line \(\mathfrak{R}(s)=1-\frac{1}{k}\), and in the half-plane \(\mathfrak{R}(s)>1-\frac{1}{k}\) it is a single-valued analytic function with the simple pole \(s=1\) as its only singular point.}

2)\Fn{l. c., p. 82.} \emph{\(\zeta_{\varkappa}(s)\) does not vanish for any \(s\) with real part \(1\).}

3)\Fn{l. c., p. 96.} \emph{There is a positive constant \(\gamma\) such that for all \(t\geqq 10\) the inequality}
\[\EqKey{en-eq-42-49}|\zeta_{\varkappa}(1+ti)|>\frac{\gamma}{\log^{7}t}\tag{49}\]
\emph{holds.}

4)\Fn{l. c., p. 94.} \emph{There are two constants \(\lambda\) and \(\varrho\) such that for}
\[s=\sigma+ti,\quad t\geqq 10,\quad 1-\frac{\lambda}{\log t}\leqq\sigma\leqq 2\]
\emph{we have}
\[\EqKey{en-eq-43-50}|\zeta_{\varkappa}'(\sigma+ti)|<\varrho\log^{2}t.\tag{50}\]

Since nothing more is known about the \(\zeta_{\varkappa}\)-function than the theorems proved in the place cited, it seemed to me at first that we were still some way from deciding whether the prime ideal theorem is true. At least, given the present state of the theory of ideals, the familiar analytic methods used to prove the prime number theorem cannot be carried over to the general case\Fn{l. c., p. 71 and 143.}.

But besides its elementary character, the new proof of the prime number theorem given in the first part of this paper has a further advantage: its line of reasoning, together with the properties of the \(\zeta_{\varkappa}\)-function just listed, carries over at once to the case of an arbitrary algebraic number field. This gives the first proof of the prime ideal theorem, and at the same time we get the same estimates for the order of magnitude of the remainder term as in the first part of this paper for the difference between the number of primes and the logarithmic integral.

\Head{§ 1.}
From \Go{en-eq-43-50}{(50)} we get (just as on p. 653), for \(t\geqq 10\), \(-\frac{\lambda}{\log t}\leqq\varepsilon\leqq 1\),
\[\EqKey{en-eq-47-51}|\zeta_{\varkappa}(1+\varepsilon+ti)-\zeta_{\varkappa}(1+ti)|\leqq\varrho|\varepsilon|\log^{2}t.\tag{51}\]
\NFolio{LA03}{667}Thus for \(t\geqq 10\), \(-\frac{\gamma}{2\varrho\log^{9}t}\leqq\varepsilon\leqq\frac{\gamma}{2\varrho\log^{9}t}\),\Fn{The constant \(\varrho\) in \Go{en-eq-43-50}{(50)}, which is bounded only from below, can be chosen large enough that \(\frac{\gamma}{2\varrho}<\lambda\); then \(\frac{\gamma}{2\varrho\log^{9}t}<\frac{\lambda}{\log t}\) and \(<1\).} we have by \Go{en-eq-42-49}{(49)} and \Go{en-eq-47-51}{(51)}
\[\begin{aligned}|\zeta_{\varkappa}(1+\varepsilon+ti)|&\geqq|\zeta_{\varkappa}(1+ti)|-|\zeta_{\varkappa}(1+\varepsilon+ti)-\zeta_{\varkappa}(1+ti)|\\ &>\frac{\gamma}{\log^{7}t}-\varrho\cdot\frac{\gamma}{2\varrho\log^{9}t}\log^{2}t=\frac{\gamma}{2\log^{7}t},\end{aligned}\]
and so with \Go{en-eq-43-50}{(50)} we get
\[\EqKey{en-eq-47-52}\left|\frac{\zeta_{\varkappa}'(1+\varepsilon+ti)}{\zeta_{\varkappa}(1+\varepsilon+ti)}\right|<\frac{2\varrho}{\gamma}\log^{9}t.\tag{52}\]
Further, for \(t\geqq 10\), \(\frac{\gamma}{2\varrho\log^{9}t}\leqq\varepsilon\leqq 1\), we have
\[\EqKey{en-eq-47-53}\begin{aligned}\left|\frac{\zeta_{\varkappa}'(1+\varepsilon+ti)}{\zeta_{\varkappa}(1+\varepsilon+ti)}\right|&=\left|-\sum_{\mathfrak{p}}\log N\mathfrak{p}\left(\frac{1}{N\mathfrak{p}^{1+\varepsilon+ti}}+\frac{1}{N\mathfrak{p}^{2(1+\varepsilon+ti)}}+\cdots\right)\right|\\ &\leqq\sum_{\mathfrak{p}}\log N\mathfrak{p}\left(\frac{1}{N\mathfrak{p}^{1+\varepsilon}}+\frac{1}{N\mathfrak{p}^{2(1+\varepsilon)}}+\cdots\right)=-\frac{\zeta_{\varkappa}'(1+\varepsilon)}{\zeta_{\varkappa}(1+\varepsilon)};\end{aligned}\tag{53}\]
since \(\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}\) has a simple pole at \(s=1\), a constant \(\tau\) can be chosen so that for \(0<\varepsilon\leqq 1\) we have
\[-\frac{\zeta_{\varkappa}'(1+\varepsilon)}{\zeta_{\varkappa}(1+\varepsilon)}=\left|\frac{\zeta_{\varkappa}'(1+\varepsilon)}{\zeta_{\varkappa}(1+\varepsilon)}\right|<\frac{\tau}{\varepsilon},\]
and so \Go{en-eq-47-53}{(53)} gives
\[\EqKey{en-eq-47-54}\left|\frac{\zeta_{\varkappa}'(1+\varepsilon+ti)}{\zeta_{\varkappa}(1+\varepsilon+ti)}\right|<\frac{\tau}{\varepsilon}\leqq\frac{2\varrho\tau}{\gamma}\log^{9}t\quad\left(t\geqq 10,\frac{\gamma}{2\varrho\log^{9}t}\leqq\varepsilon\leqq 1\right).\tag{54}\]

Taken together, \Go{en-eq-47-52}{(52)} and \Go{en-eq-47-54}{(54)} say this: There are two constants \(b\) and \(c\) such that for \(s=\sigma+ti\), \(t\geqq 10\), \(1-\frac{b}{\log^{9}t}\leqq\sigma\leqq 2\), we have
\[\left|\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}\right|<c\log^{9}t.\]
Now let \(a\) be a positive number smaller than \(b\) and smaller than the distance from the line \(\mathfrak{R}(s)=1\) to any zeros of the function \(\zeta_{\varkappa}(s)\) that there may be in the rectangle \(1-\frac{1}{2k}\leqq\mathfrak{R}(s)<1\), \(0\leqq\mathfrak{J}(s)\leqq 10\); then the \(\zeta_{\varkappa}\)-function does not vanish in the part of the plane to the right of the curve \NFolio{LA03}{668}\[\left\{\begin{aligned}\sigma&=1-\frac{a}{\log^{9}t},&t&\geqq 10\\ \sigma&=1-\frac{a}{\log^{9}10},&-10\leqq t&\leqq 10\\ \sigma&=1-\frac{a}{\log^{9}(-t)},&t&\leqq-10\end{aligned}\right.;\]
\(\zeta_{\varkappa}(s)\) does not vanish on the curve either, and for \(t\geqq 10\), \(1-\frac{a}{\log^{9}t}\leqq\sigma\leqq 2\), we have
\[\EqKey{en-eq-48-55}\left|\frac{\zeta_{\varkappa}'(\sigma+ti)}{\zeta_{\varkappa}(\sigma+ti)}\right|<c\log^{9}t.\tag{55}\]

\Head{§ 2.}
If the double series for \(-\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}\) valid in the half-plane \(\mathfrak{R}(s)>1\),
\[\sum_{\mathfrak{p}}\sum_{m=1}^{\infty}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}}=\sum_{\mathfrak{p}}\log N\mathfrak{p}\left(\frac{1}{N\mathfrak{p}^{s}}+\frac{1}{N\mathfrak{p}^{2s}}+\cdots\right)=\sum_{n=1}^{\infty}\frac{L_{\varkappa}(n)}{n^{s}},\]
is arranged in order of increasing norms (\(L_{\varkappa}(n)\) is \(=\Sigma\log N\mathfrak{p}\), where \(\mathfrak{p}\) runs through all prime ideals for which \(n\) is the norm or a power of the norm), then the series converges uniformly for \(s=2+ti\) since \(\left|\frac{1}{n^{2+ti}}\right|=\frac{1}{n^{2}}\). Thus
\[\sum_{n=1}^{\infty}\frac{x^{s}}{s^{2}}\frac{L_{\varkappa}(n)}{n^{s}}\]
can be integrated term by term with respect to \(s\) between the limits \(2-x^{2}i\) and \(2+x^{2}i\), and by \Go{en-eq-25-26}{(26)} we get
\[\begin{aligned}-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}ds&=\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\sum_{n=1}^{\infty}\frac{x^{s}}{s^{2}}\frac{L_{\varkappa}(n)}{n^{s}}ds=\frac{1}{2\pi i}\sum_{n=1}^{\infty}L_{\varkappa}(n)\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{\left(\frac{x}{n}\right)^{s}}{s^{2}}ds\\ &=\sum_{n=1}^{x}L_{\varkappa}(n)\log\frac{x}{n}+\sum_{n=1}^{\infty}L_{\varkappa}(n)\Theta_{\left(x,\frac{x}{n}\right)}\frac{1}{n^{2}}\\ &=\sum_{n=1}^{x}L_{\varkappa}(n)\log\frac{x}{n}+O(1)\\ &=\sum_{N\mathfrak{p}\leqq x}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}}+\sum_{N\mathfrak{p}\leqq\sqrt{x}}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}^{2}}+\cdots\\ &\quad+\sum_{N\mathfrak{p}\leqq\sqrt[\nu]{x}}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}^{\nu}}+O(1),\end{aligned}\]
\NFolio{LA03}{669}where \(\nu\) denotes the greatest integer \(\leqq\frac{\log x}{\log 2}\); since
\[\vartheta_{\varkappa}(x)=\sum_{N\mathfrak{p}\leqq x}\log N\mathfrak{p}=O(x)\FnM{en24},\]\FnT{en24}{l. c., p. 122.} we have here
\[\begin{aligned}\sum_{N\mathfrak{p}\leqq\sqrt{x}}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}^{2}}+\cdots+\sum_{N\mathfrak{p}\leqq\sqrt[\nu]{x}}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}^{\nu}}&\leqq(\nu-1)\log x\sum_{N\mathfrak{p}\leqq\sqrt{x}}\log N\mathfrak{p}\\ &=O\left(\log^{2}x\,\vartheta_{\varkappa}(\sqrt{x})\right)=O\left(\sqrt{x}\log^{2}x\right),\end{aligned}\]
and so
\[\EqKey{en-eq-50-56}\sum_{N\mathfrak{p}\leqq x}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}}=-\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}ds+O\left(\sqrt{x}\log^{2}x\right).\tag{56}\]

\Head{§ 3.}
The integration along the path given on p. 659 goes word for word as in \Go{en-1-s5}{§ 5} of the first part, since the residue of the integrand at \(s=1\) is again \(-x\) and inequality \Go{en-eq-21-22}{(22)} is matched here by the identical inequality \Go{en-eq-48-55}{(55)}. It gives
\[\frac{1}{2\pi i}\int\limits_{2-x^{2}i}^{2+x^{2}i}\frac{x^{s}}{s^{2}}\frac{\zeta_{\varkappa}'(s)}{\zeta_{\varkappa}(s)}ds=-x+O\left(xe^{-\sqrt[11]{\log x}}\right),\]
and hence by \Go{en-eq-50-56}{(56)}
\[\sum_{N\mathfrak{p}\leqq x}\log N\mathfrak{p}\log\frac{x}{N\mathfrak{p}}=x+O\left(xe^{-\sqrt[11]{\log x}}\right).\]

\Head{§ 4.}
\noindent Hence, if \(h\) stands for the function \(e^{-\sqrt[12]{\log x}}\) (which becomes infinitely small in the limit \(x=\infty\)), subtracting
\[\sum_{N\mathfrak{p}\leqq(1+h)x}\log N\mathfrak{p}\log\frac{(1+h)x}{N\mathfrak{p}}=x+hx+O\left(xe^{-\sqrt[11]{\log x}}\right)\]
gives, as in \Go{en-1-s6}{§ 6} of the first part,
\[\EqKey{en-eq-54-57}\vartheta_{\varkappa}(x)=\sum_{N\mathfrak{p}\leqq x}\log N\mathfrak{p}=x+O\left(xe^{-\sqrt[12]{\log x}}\right).\tag{57}\]

\Head{§ 5.}
Let \(G(n)\) be the number\Fn{\(G(n)\) can of course be nonzero only for prime powers.} of representations of the rational integer \(n\) as the norm of a prime ideal; then \NFolio{LA03}{670}\[\vartheta_{\varkappa}(x)=\sum_{n=1}^{x}G(n)\log n.\]
So, by
\[\pi_{\varkappa}(x)=\sum_{N\mathfrak{p}\leqq x}1=\sum_{n=1}^{x}G(n)=\sum_{n=1}^{x}\frac{G(n)\log n}{\log n}=\sum_{n=1}^{x}\frac{\vartheta_{\varkappa}(n)-\vartheta_{\varkappa}(n-1)}{\log n},\]
\Go{en-eq-54-57}{(57)} gives, just as \Go{en-eq-31-43}{(43)} does on p. 663,
\[\pi_{\varkappa}(x)=Li(x)+O\left(xe^{-\sqrt[13]{\log x}}\right).\]

A fortiori, then,
\[\pi_{\varkappa}(x)\sim Li(x),\]
\[\pi_{\varkappa}(x)\sim\int\limits_{2}^{x}\frac{dx}{\log x},\]
\[\pi_{\varkappa}(x)\sim\frac{x}{\log x}.\]

\emph{The number of prime ideals with norm \(\leqq x\) in an algebraic number field is asymptotically equal to the logarithmic integral of \(x\), and the difference \(\frac{\pi_{\varkappa}(x)}{Li(x)}-1\) tends to 0 in the limit \(x=\infty\) faster than any power of \(\log x\) with a negative exponent.}

Thus if \(\varkappa_{1}\) and \(\varkappa_{2}\) are two arbitrary algebraic number fields (for example, with \(\varkappa_{1}\) arbitrary and \(\varkappa_{2}\) equal to the natural domain of rationality), then
\[\lim_{x=\infty}\frac{\pi_{\varkappa_{1}}(x)}{\pi_{\varkappa_{2}}(x)}=1.\]

\Right{\Sp{Berlin}, October 22, 1902.}
\selectlanguage{english}\frenchspacing
\UnitStart{2}{No. 2}{2. Solved and unsolved problems (1912)}
\Source{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 21 (1912), pp.~208--228}
\PaperTitle{\NFolio{LA12}{208}Solved and Unsolved Problems in the Theory of the Distribution of the Prime Numbers and of the Riemann Zeta Function.}
\Center{Address delivered at the general session of the International Congress of Mathematicians in Cambridge on August 23, 1912}
\Center{by \Name{Edmund Landau} of Göttingen.}
The organizing committee of this Congress was kind enough to ask me a few months ago to give an address at a general session on the development of a chapter of mathematics, leaving the choice to me. I thought I would be acting in the spirit of this invitation, which did me honor, if I chose the field to which most of my own publications to date, about two thirds, belong, and in which I can therefore develop a few ideas of my own alongside an account of what others have accomplished: the study of the distribution of the prime numbers and the closely related \NFolio{LA12}{209}theory of the \Sp{Riemann} zeta function. The address will not, however, be confined to these problems alone but will also touch on related questions in the analytic theory of numbers and the theory of special functions.

I know that knowledge of the theory of numbers is not widespread among mathematicians, and in particular that the difficulty of the methods of the analytic theory of numbers has not tempted many of my colleagues to acquaint themselves with the beautiful results of this discipline. So in this address I will assume no knowledge of the subject and speak as though I stood before a circle of listeners who know nothing of these things yet. Naturally, I expected from the outset to find among you more than one master of this very subject, from whom in earlier days I could only learn.

Everyone knows what a prime number is: the primes are the numbers 2, 3, 5, 7, etc., that have exactly two divisors, namely the number 1 and themselves. All numbers \(>1\) can be built up from them by multiplication, and in just one way. That is the fundamental theorem of arithmetic, and everyone knows it from elementary instruction too. That alone does not yet tell us that there are infinitely many prime numbers; for the single prime number 2 already generates infinitely many numbers by multiplication with itself, so it would not be out of the question for finitely many prime numbers to suffice to generate all numbers. But more than two thousand years ago \Sp{Euclid} proved that there are infinitely many prime numbers. So if \(p_{n}\) denotes the \(n\)th prime number, this has meaning for every positive integer \(n\), and \(p_{n}\) of course grows without bound with \(n\). From the standpoint of the theory of numbers today it would be an immodest demand to want to express \(p_{n}\) in terms of \(n\) by a closed-form expression made up, say, only of functions that mathematics ordinarily uses, and simple in structure besides. Instead the question was how to represent \(p_{n}\) for large \(n\) approximately by one of the simple functions of \(n\). Approximately in the precise sense that the quotient has limit 1 at \(n=\infty\). This question is equivalent to the following. Let \(x\) be a positive quantity, an integer or not; let \(\pi(x)\) denote the number of prime numbers \(\leqq x\). By \Sp{Euclid}, \(\pi(x)\) increases without bound with \(x\). The problem is to relate \(\pi(x)\) to a simple function in such a way that the quotient has limit 1, that is, that it really does have a limit and that this limit is 1. \Sp{Gauss}, \Sp{Legendre}, and \Sp{Dirichlet} conjectured that
\[\pi(x)\sim\frac{x}{\log x}.\]
\NFolio{LA12}{210}The sign \(\sim\) (read: asymptotically equal) means just that the quotient tends to 1 in the limit \(x=\infty\). This most remarkable conjecture is exactly the same as the other one, which takes up my original question:
\[p_{n}\sim n\log n.\]
We would then have
\[\lim_{n=\infty}\frac{p_{n}}{n\log n}=1,\]
and consequently
\[\lim_{n=\infty}\frac{p_{n+1}}{p_{n}}=1.\]
The latter is of course only a corollary and says less; it holds, for example, for the set of numbers \(n^{2}\) in place of the \(p_{n}\). But I should say at once that I know of no proof of this corollary that does not also yield the sharper theorem. \Sp{Gauss}, \Sp{Legendre}, and \Sp{Dirichlet} did not succeed in proving the theorem about \(\pi(x)\) that I will call the prime number theorem. And yet \Sp{Gauss} had already conjectured it as a boy of about fifteen, as he relates in a letter on these matters that he wrote to \Sp{Encke} as a 72-year-old man.

As for \Sp{Dirichlet}, one of his most famous achievements is in the study of prime numbers. In 1837, overcoming great difficulties, he did for the prime numbers in an arbitrary arithmetic progression what had already been known from \Sp{Euclid} for the prime numbers as a whole. Let \(k\) and \(l\) be positive integers but have no common divisor other than 1; consider all the numbers \(ky+l\) as \(y\) takes the values 0, 1, 2, 3, \(\ldots\); for example (\(k=100\), \(l=19\)), the numbers 19, 119, 219, 319, \(\ldots\). \Sp{Dirichlet} proved that each such arithmetic progression contains infinitely many prime numbers. The main difficulty in his proof was to show that certain infinite series whose convergence is trivial have a nonzero sum. He got past this reef by an ingenious detour through the theory of the class number of quadratic forms. Today, to be sure, following Mr. \Sp{Mertens}, we can prove this nonvanishing directly in a few lines; but otherwise \Sp{Dirichlet}'s proof has not been simplified in any essential respect.

\Sp{Legendre} had already conjectured \Sp{Dirichlet}'s theorem, and at the same time a more far-reaching one, which \Sp{Dirichlet} also mentions without being able to prove it. Take two such arithmetic progressions with the same difference but different initial terms, say the one above and 77, 177, 277, 377, \(\ldots\). Let \(\pi_{1}(x)\) be the number of prime numbers in the first progression up to \(x\); by \NFolio{LA12}{211}\Sp{Dirichlet}'s theorem it therefore grows to infinity with \(x\); let \(\pi_{2}(x)\) be the corresponding number for the second. The conjecture of \Sp{Legendre} and \Sp{Dirichlet}, then, is that
\[\pi_{1}(x)\sim\pi_{2}(x).\]

For now I return to the general prime number problem. An English scholar, \Sp{Hargreave}, was the first to publish a heuristic argument to make the prime number theorem plausible, which he himself certainly did not intend to be taken for a proof. Soon afterward the famous Russian mathematician \Sp{Chebyshev} proved that the quotient
\[\pi(x):\frac{x}{\log x},\]
from a certain \(x\) on, is greater than a positive constant and less than a certain finite constant. The conjecture, then, was that it has limit 1, and \Sp{Chebyshev} proved that its \(\limsup\limits_{x=\infty}\) is finite and, moreover, that it is \(\geqq 1\), and he proved that its \(\liminf\limits_{x=\infty}\) is \(>0\) and, moreover, that it is \(\leqq 1\). In \Sp{Chebyshev}'s investigations two other functions, \(\vartheta(x)\) and \(\psi(x)\), play a part alongside \(\pi(x)\). They are defined as follows: \(\vartheta(x)\) is the sum
\[\vartheta(x)=\sum_{p\leqq x}\log p\]
of the natural logarithms of all the prime numbers up to \(x\); \(\psi(x)\) is the sum
\[\psi(x)=\sum_{p^{m}\leqq x}\log p,\]
taken over all prime powers up to \(x\), so that for each first, second, \(\ldots\) power of a prime the logarithm of its base is included in the sum. For the quotients \(\frac{\vartheta(x)}{x}\) and \(\frac{\psi(x)}{x}\), \Sp{Chebyshev} proved exactly what I said above about the quotient \(\pi(x):\frac{x}{\log x}\); in fact he proved it first for these more manageable expressions, and what I said follows from it without difficulty. Indeed, the prime number theorem, still a conjecture at the time, is an immediate corollary of either of the two conjectures
\[\vartheta(x)\sim x\]
and
\[\psi(x)\sim x,\]
as one can easily see, and as was specially pointed out, incidentally, in a paper of your famous countryman \Sp{Sylvester} from 1891. You can gather from that remark that the problem was still unsolved even in 1891; and yet in my historical account I have come only as far as \Sp{Chebyshev}, that is, the middle of the 19th century.

\NFolio{LA12}{212}I come now to my great countryman and predecessor at Göttingen, \Sp{Riemann}, to whom we owe a short paper on prime numbers from 1859 that solved none of the main problems it contained and yet broke new ground. None of us would have achieved anything in the study of prime numbers if \Sp{Riemann} had not shown us the way. Incidentally, \Sp{Riemann} set himself a different goal from proving the asymptotic relation I called the prime number theorem. What he is after is a certain explicit expression for a function closely related to \(\pi(x)\): an infinite series of integrals, each term containing a nonreal zero of a function \Sp{Riemann} newly introduced into analysis, the so-called zeta function. \Sp{Riemann} did not prove that these zeros exist; nor, assuming they exist, that his infinite series converges; nor, assuming his formula is correct, that the prime number theorem follows from it; another problem posed in his paper remains unsolved to this day. And yet by introducing the zeta function, and by what he proved and did not prove in his paper, \Sp{Riemann} put into the hands of later researchers the tool with which they went on to win the prime number theorem and much else for mathematical knowledge. It is therefore very important to spend a little more time on \Sp{Riemann}'s paper. \Sp{Riemann} considers the infinite series
\[\zeta(s)=\sum_{n=1}^{\infty}\frac{1}{n^{s}},\]
where \(s\) is a complex variable whose abscissa I will always call \(\sigma\) and whose ordinate I will always call \(t\): \(s=\sigma+ti\). Here \(x^{s}\) means \(e^{s\log x}\), with the real value of the logarithm understood. It is easy to show that the infinite series converges in the half-plane \(\sigma>1\), that it even converges absolutely, and that it represents a regular analytic function of \(s\) there. Today, by \Sp{Weierstrass}'s theorem on double series, this is trivial for us; \Sp{Riemann} justified it directly. Now the question is whether \(\zeta(s)\) can be continued beyond the line \(\sigma=1\). \Sp{Riemann} proved that the function \(\zeta(s)\) is regular throughout the plane except at the point \(s=1\), and that \(s=1\) is a simple pole with residue 1. So \(\zeta(s)-\frac{1}{s-1}\) is a transcendental entire function. \Sp{Riemann} also proved the functional equation
\[\zeta(1-s)=\frac{2}{(2\pi)^{s}}\cos\frac{s\pi}{2}\Gamma(s)\zeta(s),\]
which tells us that we have the function under control in the whole plane \NFolio{LA12}{213}once we have studied it well enough in the half-plane \(\sigma\geqq\frac{1}{2}\). For \(\sigma>1\) we have the easily proved identity
\[\zeta(s)=\prod_{p}\frac{1}{1-\frac{1}{p^{s}}},\]
where \(p\) runs through all the prime numbers in arbitrary order. It says nothing other than that composite numbers can be uniquely decomposed into prime factors; for if we expand the factor belonging to \(p\) into the geometric series
\[\frac{1}{1-\frac{1}{p^{s}}}=1+\frac{1}{p^{s}}+\frac{1}{p^{2s}}+\frac{1}{p^{3s}}+\cdots,\]
which converges even for \(\sigma>0\), and multiply all these series, then for \(\sigma>1\) what comes out (as is formally clear and also easy to justify) is exactly the series
\[\sum_{n=1}^{\infty}\frac{1}{n^{s}},\]
since every \(n\) is uniquely of the form \(2^{a}\,3^{b}\,5^{c}\ldots\), with all the exponents integers \(\geqq 0\). This representation as a product, which of course was what prompted \Sp{Riemann} to bring \(\zeta(s)\) into the theory of prime numbers as a tool, shows that \(\zeta(s)\) has no zero to the right of \(\sigma=1\). The functional equation transforms this half-plane into \(\sigma<0\), and \Sp{Riemann} could easily read off from it that \(\zeta(s)\) has a simple zero at each of the points \(-2\), \(-4\), \(-6\), \(\ldots\), \(-2q\), \(\ldots\) (I will call these the trivial zeros), but that there is no other zero in the half-plane \(\sigma<0\). So any other zero that there may be belongs to the strip \(0\leqq\sigma\leqq 1\). It is easy to see that there is no root on the real segment from 0 to 1. From the fact that the function is real for real \(s\), together with \Sp{Riemann}'s functional equation, we see that any zeros there may be in the strip are symmetric about the real axis and symmetric about the line \(\sigma=\frac{1}{2}\). Now \Sp{Riemann} stated the following 6 conjectures without being able to prove any one of them. They are not independent, and I choose this formulation because it makes the historical discussion that follows easier to understand.

\LineKey{en-eq-70-I}\Go{en-eq-70-I}{(I)} There are infinitely many zeros of \(\zeta(s)\) in the strip \(0\leqq\sigma\leqq 1\).

\LineKey{en-eq-71-II}\Go{en-eq-71-II}{(II)} If for \(T>0\) we let \(N(T)\) be the number of zeros in the rectangle
\[0\leqq\sigma\leqq 1,\quad 0\leqq t\leqq T,\]
\NFolio{LA12}{214}a number that is of course finite and by \Go{en-eq-70-I}{(I)} grows without bound with \(T\), then
\[N(T)=\frac{1}{2\pi}T\log T-\frac{1+\log(2\pi)}{2\pi}T+O(\log T);\]
by \(O(g(T))\) I always mean a function whose quotient by \(g(T)\) lies below a finite bound in absolute value for all sufficiently large \(T\).

\LineKey{en-eq-72-III}\Go{en-eq-72-III}{(III)} [for which II, incidentally, is more than sufficient] If \(\varrho\) runs through all the nontrivial roots of \(\zeta(s)\), the series
\[\sum_{\varrho}\frac{1}{|\varrho|^{2}}\]
converges.

\noindent It follows, in present-day terminology, that the \Sp{Weierstrass} product representation of the entire function \((s-1)\zeta(s)\) has the form
\[(s-1)\zeta(s)=e^{K(s)}\prod_{\mathfrak{w}}\left(1-\frac{s}{\mathfrak{w}}\right)e^{\frac{s}{\mathfrak{w}}},\]
where \(\mathfrak{w}\) runs through all the roots of \(\zeta(s)\) and \(K(s)\) is an entire transcendental function.

\Sp{Riemann} went on to conjecture:

\LineKey{en-eq-75-IV}\Go{en-eq-75-IV}{(IV)} \(K(s)\) is a linear function of \(s\); in present-day terminology, the entire function has finite genus, and specifically genus 1.

\LineKey{en-eq-76-V}\Go{en-eq-76-V}{(V)} The roots of \(\zeta(s)\) in the strip \(0\leqq\sigma\leqq 1\) all have real part \(\frac{1}{2}\).

\LineKey{en-eq-77-VI}\Go{en-eq-77-VI}{(VI)} A certain identity for \(\pi(x)\) holds, which I have already mentioned but will not write down here, especially since it is only the end of a side path and has no bearing on the other advances in the theory of prime numbers.

\Sp{Riemann}'s suggestions lay fallow for 34 years. It was not until 1893 that Mr. \Sp{Hadamard}, having given us for this purpose the theory of entire functions of finite genus, the culmination of earlier efforts by \Sp{Poincaré} and \Sp{Laguerre}, managed to prove \Sp{Riemann}'s conjectures \Go{en-eq-70-I}{(I)}, \Go{en-eq-72-III}{(III)}, and \Go{en-eq-75-IV}{(IV)}: that those mysterious zeros exist, that the sum of the absolute values of their reciprocal squares converges, and that the function \((s-1)\zeta(s)\) has genus 1. Mr. \Sp{Hadamard} makes a particular point of saying that he could not prove \Sp{Riemann}'s conjecture \Go{en-eq-71-II}{(II)}, not even the existence of the limit
\[\lim_{T=\infty}\frac{N(T)}{T\log T}.\]

\NFolio{LA12}{215}Mr. \Sp{von Mangoldt} went on to make two great contributions to the theory of prime numbers. First, in 1895, starting from \Sp{Hadamard}'s results and adding a long chain of further deductions, he proved \Sp{Riemann}'s prime number formula \Go{en-eq-77-VI}{(VI)}; and second, in 1905 Mr. \Sp{von Mangoldt} proved \Sp{Riemann}'s conjecture \Go{en-eq-71-II}{(II)} about \(N(T)\). Incidentally, I later gave much shorter proofs of both of \Sp{von Mangoldt}'s results.

Of \Sp{Riemann}'s 6 conjectures, then, only \Go{en-eq-76-V}{(V)} remained open; and the question whether the nontrivial zeros \(\beta+\gamma i\) of \(\zeta(s)\) really do all have real part \(\frac{1}{2}\) remains unsolved to this day. All that has been proved is the following: in 1896 Messrs. \Sp{Hadamard} and \Sp{de la Vallée Poussin} showed that \(\beta<1\), so that by the functional equation \(0<\beta<1\), and in 1899 Mr. \Sp{de la Vallée Poussin} showed that with a suitable choice of an absolute positive constant \(c\) we always have
\[\beta<1-\frac{1}{c\log|\gamma|},\]
and hence
\[\frac{1}{c\log|\gamma|}<\beta<1-\frac{1}{c\log|\gamma|}.\]
Thus a certain region has been cut away from the strip \(0\leqq\sigma\leqq 1\) on each side, tapering as it goes up and down but still of infinite area, so that \(\zeta(s)\neq 0\) there. For the first zeros, however, Mr. \Sp{de la Vallée Poussin} did prove in 1899 that they lie on the line \(\sigma=\frac{1}{2}\). Quite recently, in 1912, Mr. \Sp{Backlund} gave this proof in a particularly ingenious way for the first 58 zeros, that is, for all those between the ordinates \(-100\) and \(100\); these roots also turn out to be simple. Nothing more is known about the zeros of the zeta function.

Now back to the theory of prime numbers! Building on \Sp{Hadamard}'s results, Mr. \Sp{Hadamard} and Mr. \Sp{de la Vallée Poussin} proved the prime number theorem independently and at the same time in 1896, by quite different routes apart from their common foundation. Mr. \Sp{von Koch} gave a third proof, also based on these results, in 1901. Later, in 1903, I gave a fourth proof, which is not only much shorter but makes no use of \Sp{Hadamard}'s now classical theory of entire functions. This last point was of the greatest importance for the theory of prime ideals of an algebraic number field, which contains the theory of prime numbers as a special case. Here we still do not know whether \NFolio{LA12}{216}the corresponding generalized zeta function exists throughout the plane, so my method was the first, and to this day is the only one, that leads to a proof of what is called the prime ideal theorem. I discovered it in 1903, and it reads as follows: In every algebraic field there are asymptotically equally many prime ideals whose norm is \(\leqq x\), since this very number is \(\sim\frac{x}{\log x}\) for every field; but in this lecture I want to speak only of prime numbers and not digress any further into fields and ideals. I mentioned Mr. \Sp{de la Vallée Poussin} a moment ago as one of the two researchers who independently succeeded in solving the classical \Sp{Gauss-Legendre-Dirichlet} problem. The prime number theorem can also be written
\[\pi(x)\sim Li(x)\]
(read: the logarithmic integral of \(x\)), since, as is well known,
\[\frac{x}{\log x}\sim\int\limits_{2}^{x}\frac{du}{\log u}\]
and this integral plus an additive constant \(=Li(x)\). Mr. \Sp{de la Vallée Poussin} alone discovered the following result, which contains the prime number theorem, namely, the theorem
\[\pi(x)=Li(x)+O\left(\frac{x}{\log^{q}x}\right),\]
where \(q\) is an arbitrarily large constant. He even proved
\[\pi(x)=Li(x)+O\left(xe^{-\alpha\sqrt{\log x}}\right),\]
where \(\alpha\) is a certain positive constant.

Now I return to the arithmetic progression. In 1896 Messrs. \Sp{Hadamard} and \Sp{de la Vallée Poussin} independently proved, for the number \(\pi_1(x)\) of primes in the progression \(ky+l\), that
\[\pi_1(x)\sim\frac{1}{\varphi(k)}\frac{x}{\log x},\]
from which, by division, the \Sp{Legendre-Dirichlet} conjecture follows: the counts for two progressions with common difference \(k\) are asymptotically equal. Mr. \Sp{de la Vallée Poussin} could even prove, though he did not state it explicitly, that
\[\pi_1(x)=\frac{1}{\varphi(k)}Li(x)+O\left(xe^{-\alpha\sqrt{\log x}}\right),\]
where \(\alpha\) denotes a constant depending only on \(k\) and \(l\) or, what amounts to the same thing, only on \(k\); I later proved this more briefly and even with an absolute constant \(\alpha\).

\NFolio{LA12}{217}Let me now turn to another analogous problem that I have not touched on so far. Let a quadratic form \(au^2+buv+cv^2\) be given, with \(a\), \(b\), and \(c\) coprime, and with \(a>0\) if \(b^2-4ac<0\). Here \(u\), \(v\) are integral variables. \Sp{Dirichlet} outlined a proof that the quadratic form represents infinitely many primes, without carrying out in detail the main point, the nonvanishing of certain series. It was not until 1882 that Mr. \Sp{Weber} did so; a manuscript of E. \Sp{Schering}'s published in 1909 shows that he too had a complete proof. Then, in 1897, by a long and ingenious chain of deductions Mr. \Sp{de la Vallée Poussin} even proved the analogue of the prime number theorem. In 1907, by suitable specialization, my general investigations of prime ideals in what are called ideal classes gave \Sp{de la Vallée Poussin}'s theorem and even a sharper one: the number of primes \(\leqq x\) representable by the form is
\[\frac{1}{h}Li(x)+O\left(xe^{-\sqrt[\gamma]{\log x}}\right),\]
where \(\gamma\) is a positive constant and \(h\) denotes the class number or (for so-called ambiguous classes) twice the class number.

So far in this lecture I have gone back and forth between two quite separate objects of study, on the one hand the prime numbers and on the other the \Sp{Riemann} zeta function; more generally, on the one hand certain number-theoretical functions and on the other certain analytic functions. What is the bridge? How, in particular, did studying the zeta function lead to the proof of the prime number theorem?

Let \(a_n\) be an arbitrary number-theoretical function; I can then write down the infinite series
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}\]
formally, without asking whether it converges. Now there is a certain connection between the properties of this series as an analytic function of \(s\) and the behavior of the sum
\[\sum_{n=1}^{[x]}a_n\]
for large \(x\); \([x]\) denotes the greatest integer \(\leqq x\). Before giving some idea of this connection, I want to show by an example which set of numbers \(a_n\) is decisive for the prime number problem. I said before that everything hinges on studying the function \(\psi(x)\), that is, on studying the function
\[\psi(x)-[x]=\sum_{p^m\leqq x}\log p-\sum_{n=1}^{[x]}1.\]
\NFolio{LA12}{218}So here I have to set
\[a_n=\left\{\begin{aligned}\log p-1&\text{ for }n=p^m(m\geqq 1),\\-1&\text{ otherwise.}\end{aligned}\right..\]
Now, as follows easily from the Euler product for \(\zeta(s)\), the corresponding function for \(\sigma>1\) is
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}=\sum_{p,m}\frac{\log p}{p^{ms}}-\sum_{n=1}^{\infty}\frac{1}{n^s}=-\frac{\zeta'(s)}{\zeta(s)}-\zeta(s).\]

Now let \(a_n\) be general again. In 1884 Mr. \Sp{Jensen} discovered the fundamental theorem on the domain of convergence of such a so-called \Sp{Dirichlet} series
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}:\]
it is a half-plane
\[\sigma>\gamma,\]
just as the domain of convergence of a power series
\[\sum_{n=1}^{\infty}a_nx^n\]
is a disk. That is, there is convergence to the right of \(\sigma=\gamma\) and divergence to the left of \(\sigma=\gamma\), with two extreme cases possible: convergence everywhere, that is, \(\gamma=-\infty\), and convergence nowhere, that is, \(\gamma=+\infty\). Power series and \Sp{Dirichlet} series are both special cases of a more general class of series
\[\sum_{n=1}^{\infty}a_ne^{-\lambda_ns},\]
where
\[\lambda_1<\lambda_2<\ldots,\lim_{n=\infty}\lambda_n=\infty,\]
for which Mr. \Sp{Jensen} likewise proved that there is a half-plane of convergence. The \Sp{Dirichlet} series is the special case \(\lambda_n=\log n\), the power series the special case \(\lambda_n=n\), with \(e^{-s}=x\) taken as the variable; but I do not mean to discuss this general type \(\lambda_n\) here. In the half-plane of convergence the \Sp{Dirichlet} series represents a regular analytic function, as Mr. \Sp{Cahen} was able to show in 1894 simply by applying the theorems on uniform convergence. Mr. \Sp{Cahen} also found, by analogy with the familiar \Sp{Cauchy} formula for the radius of convergence of a power series, that here, in the case \(\gamma\geqq 0\), the so-called abscissa of convergence \(\gamma\) is the greatest lower bound of all \(c\) for which the relation
\[\sum_{n=1}^{[x]}a_n=O(x^c)\]
\NFolio{LA12}{219}holds. So the abscissa of convergence of the \Sp{Dirichlet} series tells us how the summatory function
\[\sum_{n=1}^{[x]}a_n\]
grows when measured against powers of \(x\). To prove the prime number theorem, though, we had to bring in finer scales of comparison. For the mere fact that the \Sp{Dirichlet} series for
\[-\frac{\zeta'(s)}{\zeta(s)}-\zeta(s)\]
has abscissa of convergence \(\leqq 1\) (and no more is known about this number to this day!) tells us only that \(\psi(x)-x=O(x^c)\) for every \(c>1\), which is trivial; but what we want to prove is
\[\lim_{x=\infty}\frac{\psi(x)-x}{x}=0.\]

Since I have brought up the analogy between \Sp{Dirichlet} series and power series, I should not neglect to mention two differences as well.

First: As we know, if a power series converges at one point, it converges absolutely at every point closer to the center. So a power series converges absolutely inside its circle of convergence. With \Sp{Dirichlet} series this is not so; rather, in general, there are three domains in succession from left to right: a half-plane of divergence, a strip of conditional convergence, whose width, incidentally, is at most 1, and a half-plane of absolute convergence. For example,
\[\sum_{n=1}^{\infty}\frac{(-1)^{n+1}}{n^s}=\frac{1}{1^s}-\frac{1}{2^s}+\frac{1}{3^s}-\frac{1}{4^s}+\cdots\]
diverges for \(\sigma<0\), converges conditionally for \(0<\sigma<1\), and converges absolutely for \(\sigma>1\). Incidentally, this function \(=(1-2^{1-s})\zeta(s)\).

Second difference: On the circle of convergence of a power series there must be at least one singular point of the function. For \Sp{Dirichlet} series there need not be one even arbitrarily close to the line of convergence. The example I have just given even represents an entire function.

To give a rough idea of my proof of the prime number theorem, let me say just this: If a \Sp{Dirichlet} series
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}=f(s)\]
\NFolio{LA12}{220}converges absolutely for \(\sigma>1\), it is quite easy to prove, for \(x\geqq 1\), with any \(b>1\) and with integration along the infinite line \(\sigma=b\), the identity
\[\sum_{n=1}^{[x]}a_n\log\frac{x}{n}=\frac{1}{2\pi i}\int\limits_{b-\infty i}^{b+\infty i}\frac{x^s}{s^2}f(s)ds,\]
which gives an exact expression for a summatory function closely connected with the function we want to study,
\[\sum_{n=1}^{[x]}a_n=A(x).\]
The left-hand side of that identity is in fact \(\int\limits_{1}^{x}\frac{A(u)}{u}du\). In the integrand on the right, \(x\) occurs as a parameter; if, using \Sp{Cauchy}'s theorem, we can replace the path of integration by one that runs to the left of the line \(\sigma=1\), then at every fixed point of the new path the integrand is \(o(x)\), that is, its quotient by \(x\) tends to zero in the limit \(x=\infty\). Under circumstances that fortunately do arise in the prime number problem and the prime ideal problem, however, we can show that the whole integral is \(o(x)\). For example, when I apply this approach to the function mentioned above,
\[f(s)=-\frac{\zeta'(s)}{\zeta(s)}-\zeta(s),\]
certain lemmas of mine about the zeta function give me
\[\int\limits_{1}^{x}\frac{A(u)}{u}du=o(x),\]
from which it is easy, by elementary reasoning, to pass to
\[A(x)=o(x),\]
that is, here, to
\[\begin{gathered}\psi(x)-[x]=o(x),\\\psi(x)\sim x\end{gathered},\]
and so we get the prime number theorem. Incidentally, one can also relate \(A(x)\) itself, rather than \(\int\limits_{1}^{x}\frac{A(u)}{u}du\), to \(f(s)\) in general, by the identity valid for nonintegral \(x>1\),
\[A(x)=\frac{1}{2\pi i}\int\limits_{b-\infty i}^{b+\infty i}\frac{x^s}{s}f(s)ds.\]
\NFolio{LA12}{221}Since the integral converges only conditionally, it is harder to use this identity as the basis for asymptotic deductions. But this year, 1912, I have managed to reach the goal by this route too.

I return to the connection, suggested earlier, between the order of magnitude of the sum and the convergence of the corresponding \Sp{Dirichlet} series. Let me recall once more that the convergence domain of the series, which is what matters in studying the sum, is not determined by the least upper bound of the abscissas of the singular points, though of course it cannot extend beyond that bound. The question, then, is what conditions must be added to regularity before we can say with certainty: a \Sp{Dirichlet} series known to converge, say, for \(\sigma>1\) actually converges, say, for \(\sigma>\tau\), where \(\tau\) is a certain number \(<1\).

I made the first discovery in this direction. It was already known that if \(\sigma_0\) is greater than the abscissa of convergence of a \Sp{Dirichlet} series \(f(s)\), then throughout the half-plane \(\sigma>\sigma_0\), as \(t\) goes to positive or negative infinity, we have uniformly
\[f(\sigma+ti)=O(|t|).\]
I proved the following theorem: ``Let \(a_n=O(n^{\varepsilon})\) for every \(\varepsilon>0\), so that the series
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}=f(s)\]
converges absolutely for \(\sigma>1\). Let the analytic function defined by \(f(s)\) be regular for \(\sigma\geqq\eta\), where \(\eta\) is a certain number in the interval \(0<\eta<1\), and suppose that in the half-plane \(\sigma\geqq\eta\) we have uniformly
\[f(s)=O(|t|^a),\]
where \(a\) is a constant. Then the \Sp{Dirichlet} series converges beyond \(\sigma=1\).'' Mr. \Sp{Schnee} went further and proved that if \(0\leqq a<1\), the series certainly converges for \(\sigma>\frac{\eta+a}{1+a}\); incidentally, I later removed the restriction \(a<1\) without changing the assertion. In particular, \Sp{Schnee}'s theorem says: If for \(\sigma\geqq\eta\) the estimate
\[f(s)=O(|t|^a)\]
holds for every positive \(a\), however small, then the series converges for \(\sigma>\eta\). If one applies \Sp{Schnee}'s method of proof to the function
\[-\frac{\zeta'(s)}{\zeta(s)},\]
which has a pole at \(s=1\), \NFolio{LA12}{222}then certain properties of the zeta function give a proof of the theorem first proved by Mr. \Sp{von Koch} in 1901 by another route: If the \Sp{Riemann} hypothesis \Go{en-eq-76-V}{(V)} is true, then
\[\psi(x)=x+O(x^{\frac{1}{2}+\varepsilon})\]
for every \(\varepsilon>0\), and
\[\pi(x)=Li(x)+O(x^{\frac{1}{2}+\varepsilon})\]
for every \(\varepsilon>0\). \emph{Mutatis mutandis} if the least upper bound of the real parts of the zeros of \(\zeta(s)\) should lie strictly between \(\frac{1}{2}\) and 1. Incidentally, as Mr. \Sp{von Koch} first proved at the time and I later proved more briefly by my methods, the \(x^{\varepsilon}\) in the last two formulas could also be replaced by \(\log^2x\) and \(\log x\), respectively.

Let me take this opportunity to say a few words about another particular \Sp{Dirichlet} series. For \(\sigma>1\) we have
\[\frac{1}{\zeta(s)}=\sum_{n=1}^{\infty}\frac{\mu(n)}{n^s},\]
where \(\mu(n)\) denotes the so-called \Sp{Möbius} function:

\(\mu(1)=1\);

\(\mu(n)=0\) for numbers in which at least one prime occurs more than once;

\(\mu(n)=(-1)^{\varrho}\) for squarefree numbers \(>1\) made up of exactly \(\varrho\) distinct prime factors.

\noindent \Sp{Stieltjes} asserted in 1885 that
\[\sum_{n=1}^{x}\mu(n)=O(\sqrt{x}),\]
without making his supposed proof known. I do not know whether \Sp{Stieltjes}'s assertion is true. It would also prove the \Sp{Riemann} hypothesis, since \Sp{Stieltjes}'s assertion would imply, \emph{a fortiori}, convergence of
\[\sum_{n=1}^{\infty}\frac{\mu(n)}{n^s}\]
for \(\sigma>\frac{1}{2}\), and thus \Sp{Riemann}'s assertion and more besides---for example, that all the zeros of \(\zeta(s)\) are simple. From my theorem on \Sp{Dirichlet} series mentioned above, whose hypotheses can be verified for \(\frac{1}{\zeta(s)}\), I was able to deduce that, conversely, the truth of the \Sp{Riemann} hypothesis would imply convergence of the series
\[\sum_{n=1}^{\infty}\frac{\mu(n)}{n^s}\]
\NFolio{LA12}{223}beyond \(s=1\). But it was left to a younger English researcher from this city of Cambridge, Mr. \Sp{Littlewood}, to prove this year, 1912, that the series would then converge even for \(\sigma>\frac{1}{2}\). By ingenious reasoning he managed to prove that for each \(\delta>0\) and each \(\varepsilon>0\), if the \Sp{Riemann} hypothesis were true, then for \(\sigma\geqq\frac{1}{2}+\delta\) we would have
\[\frac{1}{\zeta(s)}=O(|t|^{\varepsilon});\]
the assertion follows immediately from \Sp{Schnee}'s theorem.

Now I will set the \Sp{Riemann} hypothesis aside again and return to the firm ground of mathematical truths. What do we know about the \(\mu\)-series? In 1748 \Sp{Euler} conjectured, without being able to prove it, and in 1897 Mr. \Sp{von Mangoldt} proved, that
\[\sum_{n=1}^{\infty}\frac{\mu(n)}{n}\]
converges; in 1832 \Sp{Möbius} conjectured, without being able to prove it, and in 1899 I proved, that even
\[\sum_{n=1}^{\infty}\frac{\mu(n)\log n}{n}\]
converges. In 1903 I proved that
\[\sum_{n=1}^{\infty}\frac{\mu(n)}{n^s}\]
converges on the whole line \(\sigma=1\) and of course represents \(\frac{1}{\zeta(s)}\), indeed that even
\[\sum_{n=1}^{\infty}\frac{\mu(n)\log^qn}{n^s}\]
converges on the line \(\sigma=1\) for every fixed \(q\), however large; not much more is known about this question. But in 1905 I also proved that the series just mentioned still converges if \(n\) runs not through all integers but only through those of an arithmetic progression. The same holds if \(\mu(n)\) is replaced by the \Sp{Liouville} function \(\lambda(n)\), which is always \(+1\) or \(-1\) according as the number of prime factors of \(n\), counting repeated factors with their multiplicities, is even or odd. This gave the corollary: In every arithmetic progression there are asymptotically just as many numbers made up of an even number of prime factors as of an odd number.

\NFolio{LA12}{224}Incidentally, it is not without interest to ask whether the theorems just mentioned about \(\pi(x)\) and \(\mu(n)\), drawn from the same transcendental sources, can be deduced directly from one another by elementary reasoning. It was not until 1911 that I managed to prove that the prime number theorem and \Sp{von Mangoldt}'s theorem
\[\sum_{n=1}^{\infty}\frac{\mu(n)}{n}=0\]
are equivalent in this sense; I had already proved one half of this in my dissertation in 1899.

I have only a little more to say about prime numbers before going a little deeper into the theory of the zeta function. In a number of outstanding recent papers, especially those of my friend \Sp{Bohr} in Copenhagen, its study has become an end in itself, quite apart from any immediate application.

Before I leave the prime numbers behind, I will name a few questions that I consider unattackable in the present state of science. I choose questions that can be stated precisely, not vague ones such as ``To find the law of the prime numbers'' or ``To estimate \(\pi(x)\) for large \(x\) as well as possible.'' I will name four questions, choosing particular constants in them to bring out the heart of the matter more clearly.

(1) Does the function \(u^2+1\) represent infinitely many primes for integral \(u\)?

(2) Does the equation \(m=p+p'\) have a solution in primes for every even \(m>2\)?

(3) Does the equation \(2=p-p'\) have infinitely many solutions in primes?

(4) Is there at least one prime between \(n^2\) and \((n+1)^2\) for every positive integer \(n\)?

Now back to the zeta function: For each fixed \(\sigma\), by \(\nu(\sigma)\) I mean the greatest lower bound of the constants \(c\) for which, as \(t\) grows to infinity, we have
\[\zeta(\sigma+ti)=O(t^c).\]
It is easy to prove that this \(\nu\) is finite and that
\[\nu(\sigma)=0\text{ for }\sigma\geqq 1;\]
it also follows easily from the \Sp{Riemann} functional equation and an estimate of \Sp{Stieltjes}'s for the gamma function that
\[\nu(1-\sigma)=\nu(\sigma)+\sigma-\frac{1}{2}\]
\NFolio{LA12}{225}for every real \(\sigma\); so for \(\sigma\leqq 0\) we have
\[\nu(\sigma)=\frac{1}{2}-\sigma.\]
How, then, does the curve \(\nu=\nu(\sigma)\) run along the interval \(0\leqq\sigma\leqq 1\)? Using a general function-theoretic theorem of his own and Mr. \Sp{Phragmén}'s, Mr. \Sp{Lindelöf} proved that the curve is continuous and convex; it follows in particular that for \(0\leqq\sigma\leqq 1\) we have
\[\nu(\sigma)\leqq\frac{1-\sigma}{2}.\]
\Sp{Lindelöf}'s final result is that the part of the curve for the interval \(0\leqq\sigma\leqq 1\) lies in the triangle with vertices \((0,\frac{1}{2})\), \((\frac{1}{2},0)\), \((1,0)\). I know no more about it. But Mr. \Sp{Littlewood} has proved that if the \Sp{Riemann} hypothesis is true, we would have, for \(\frac{1}{2}\leqq\sigma\leqq 1\),
\[\nu(\sigma)=0,\]
and thus for \(0\leqq\sigma\leqq\frac{1}{2}\),
\[\nu(\sigma)=\frac{1}{2}-\sigma.\]
Since I have once again left firm ground, I will add that in 1911 I was able to deduce from the truth of the \Sp{Riemann} hypothesis that the difference
\[N(T)-\frac{1}{2\pi}T\log T+\frac{1+\log(2\pi)}{2\pi}T,\]
which according to Mr. \Sp{von Mangoldt} is \(O(\log T)\), could not then be \(O(1)\).

And as I return to reality, let me mention that although I have not managed to shed light on the mysterious zeta zeros, I have at least managed to pose a new riddle by discovering the following fact (1912), which points to a mysterious, unknown connection between the zeros and the prime numbers. Let \(x>0\), and let \(\varrho\) run through all the zeros in the upper half-plane, ordered by increasing ordinate. Then the series
\[\sum_{\varrho}\frac{x^{\varrho}}{\varrho}\]
diverges for \(x=1\), \(x=p^m\), and \(x=\frac{1}{p^m}\); converges for all other \(x>0\); converges uniformly on every interval \(x_0<x<x_1\) with none of those points of divergence in its interior or at its ends; and converges nonuniformly on every interval \(x_0<x<x_1\) with no point of divergence in its interior but with at least one at an endpoint.

I turn now to some other investigations of \(\zeta(s)\). The points where an analytic function is 0 are certainly very important; but just as interesting are the points where \NFolio{LA12}{226}it takes a specified value \(a\). It is easy to prove that \(\zeta(s)\) takes every value \(a\). But where do the roots of \(\zeta(s)=a\) lie? The first question is what values \(\zeta(s)\) takes in the half-plane \(\sigma>1\) after a neighborhood of the pole \(s=1\) has been cut out, for example by a semicircle of radius 1. In 1910 Mr. \Sp{Bohr} proved the fact---quite unexpected, to me at least---that \(\zeta(s)\) is unbounded in this domain. That is, for given \(g>0\) and \(t_0>0\), the inequality
\[|\zeta(s)|>g\]
has a solution in the quarter-plane \(\sigma>1\), \(t>t_0\). From this, in a joint paper in 1910, \Sp{Bohr} and I drew the following conclusion, making use of an approach of \Sp{Lindelöf}'s and of the work of Mr. \Sp{Schottky} and myself on certain generalizations of \Sp{Picard}'s theorem: If \(\delta>0\) is given arbitrarily, then in the strip \(1-\delta<\sigma<1+\delta\), \(\zeta(s)\) takes every value with at most one exception.

This raised hopes of disproving the \Sp{Riemann} hypothesis, since one might, for example, manage to show that \(\zeta(s)\) does not take the value 1 in the half-plane \(\sigma>\frac{3}{4}\). Then \(\zeta(s)\) would have to take every other value there, and so in particular the value 0, whereas the \Sp{Riemann} hypothesis is obviously equivalent to the assertion that \(\zeta(s)\neq 0\) for \(\sigma>\frac{1}{2}\). But the possibility of solving \Sp{Riemann}'s problem by this route vanished when Mr. \Sp{Bohr} showed in 1911 the astonishing fact that \(\zeta(s)\) already takes every value other than 0 in the strip \(1<\sigma<1+\delta\), and takes it infinitely often at that.

Now, in the paper from this year that I have mentioned several times, Mr. \Sp{Littlewood} went on to prove the following theorem: For every \(\delta>0\), at least one of the two functions \(\zeta(s)\) and \(\zeta'(s)\) has a zero in the half-plane \(\sigma>1-\delta\). So the \Sp{Riemann} hypothesis would be disproved if one could show that \(\zeta'(s)\) does not vanish, say in the half-plane \(\sigma>\frac{9}{10}\). It is hard to study the zeros of \(\zeta'(s)\), since \(\zeta'(s)\) lacks the beautiful product representation that makes \(\zeta(s)\) easier to study. But here too Mr. \Sp{Bohr} knew what to do, and in a paper that appeared on June 4 of this year he managed to prove that \(\zeta'(s)\) has a zero even in the half-plane \(\sigma>1\), indeed infinitely many, so that \Sp{Littlewood}'s theorem cannot lead to a solution of \Sp{Riemann}'s problem. \Sp{Bohr} got there by a detour through
\[\frac{\zeta'(s)}{\zeta(s)}=-\sum_{p}\frac{\log p}{p^s-1};\]
\NFolio{LA12}{227}he found that this function takes the value 0 and indeed every value in the half-plane \(\sigma>1\), in fact even in the fixed strip \(1<\sigma<1+\delta\), and infinitely often at that.

In closing my lecture, let me mention that the tools I devised for the theory of prime numbers have recently also proved suitable for settling other problems in the analytic theory of numbers and in counting lattice points in certain multidimensional regions, problems that had previously remained open. I discussed this in a paper that appeared recently and will mention just one very special theorem from it here. The two \Sp{Dirichlet} series
\[f(s)=1-\frac{1}{3^s}+\frac{1}{5^s}-\frac{1}{7^s}+\frac{1}{9^s}-\frac{1}{11^s}+\cdots\]
and
\[g(s)=1-\frac{1}{5^s}+\frac{1}{7^s}-\frac{1}{11^s}+\frac{1}{13^s}-\frac{1}{17^s}+\cdots\]
obviously converge for \(\sigma>0\). Their formal product is again a \Sp{Dirichlet} series
\[\sum_{n=1}^{\infty}\frac{c_n}{n^s};\]
it of course converges for \(\sigma>1\), where the given series converge absolutely. By an easily proved theorem of \Sp{Stieltjes} (1885) on \Sp{Dirichlet} series, the formal product even converges for \(\sigma>\frac{1}{2}\). On the other hand, Mr. \Sp{Bohr} (1910) constructed an example of two \Sp{Dirichlet} series
\[\sum_{n=1}^{\infty}\frac{a_n}{n^s}\]
and
\[\sum_{n=1}^{\infty}\frac{b_n}{n^s}\]
that converge for \(\sigma>0\), while their formal product
\[\sum_{n=1}^{\infty}\frac{c_n}{n^s}\]
does not converge beyond the line \(\sigma=\frac{1}{2}\) given by \Sp{Stieltjes}'s theorem. For my example \(f(s)g(s)\) above, however, I can prove convergence for \(\sigma>\frac{1}{3}\). This particular example of course represents two series of the type
\[\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s},\]
\NFolio{LA12}{228}where \(\chi(n)\) is a so-called character modulo \(k\). These series were introduced by \Sp{Dirichlet} in his proof of the theorem on the arithmetic progression, and for every pair of such series, provided neither of the two characters is a principal character (otherwise, as is well known, the product does not converge even for \(s=1\)), I can prove convergence for \(\sigma>\frac{1}{3}\).

I apologize for the length of my lecture; but even as it is, I have not touched on many things that fall under my topic. The bibliography alone of my \emph{Handbuch der Lehre von der Verteilung der Primzahlen}, which appeared in 1909, contains more than 600 papers, after all. And with this handbook I did get many researchers to turn to this interesting field, so that many more papers on it have appeared since then. I would be glad if through this lecture I had managed to enlist another collaborator or two.

\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. Fields with the same class number (1918)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1918), pp.~277--284}
\PaperTitle{\NFolio{LA18a}{277}On Imaginary Quadratic Number Fields with the Same Class Number.}
\Center{By}
\Center{Edmund Landau.}
\Center{Presented at the meeting of November 15, 1918.}
\Head{\SecKey{3-s1}\HeadMark{3-h116}{§ 1. A Remark by Mr. Remak on a Classical Proof by Dirichlet}§ 1. A Remark by Mr. Remak on a Classical Proof by Dirichlet.}
Let \(k\) be a positive rational integer, \(\chi(n)\) a character\Fn{Cf. § 99 of my \emph{Handbuch der Lehre von der Verteilung der Primzahlen} [Leipzig and Berlin (Teubner), 1909].} \(\mkern-8mu\mo{k}\), and \(L(s)=L(s,\chi)\) the corresponding \Sp{Dirichlet} series
\[L(s)=\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s},\]
where \(s>1\) for the principal character and \(s>0\) otherwise. As is well known, the whole difficulty in \Sp{Dirichlet}'s proof of the theorem that there are infinitely many primes \(\equiv l\Mod{k}\), where \((k,l)=1\), lies in showing that for every real nonprincipal character
\[\EqKey{en-eq-117-1}L(1)\neq 0.\tag{1}\]
For any nonreal character, one usually\Fn{\emph{Handbuch}, § 105.} deduces \Go{en-eq-117-1}{(1)} without difficulty from the identity
\[\EqKey{en-eq-117-2}\prod_{\chi}L(s,\chi)=e^{\varphi(k)\sum\limits_{p^m\equiv 1\Mod{k}}\frac{1}{mp^{ms}}}\quad(s>1),\tag{2}\]
where \(\chi\) runs through all the characters, as follows: From \(L(1,\chi)=0\) it would follow for the complex conjugate character that \(L(1,\overline{\chi})=0\); \NFolio{LA18a}{278}if \(L_0(s)\) corresponds to the principal character, \(L_1(s)\) and \(L_2(s)\) to those two characters, and \(L_3(s)\), \(\ldots\) to the remaining characters, then by
\[\prod_{\chi}L(s,\chi)=(s-1)\cdot (s-1)L_0(s)\cdot\frac{L_1(s)}{s-1}\cdot\frac{L_2(s)}{s-1}\cdot L_3(s)\ldots\]
the left-hand side of \Go{en-eq-117-2}{(2)} would tend, as \(s\) decreases to 1, to
\[0\cdot\frac{\varphi(k)}{k}\cdot L_1'(1)\cdot L_2'(1)\cdot L_3(1)\cdots=0,\]
whereas by \Go{en-eq-117-2}{(2)} for \(s>1\) we have
\[\EqKey{en-eq-117-3}\prod_{\chi}L(s,\chi)>1.\tag{3}\]

But for a real nonprincipal character this method of proof fails, since the vanishing of one factor on the left-hand side of \Go{en-eq-117-2}{(2)} at \(s=1\) does not entail the vanishing of a second.

On the other hand, as is well known, once inequality \Go{en-eq-117-1}{(1)} has been proved for every \textbf{primitive}\Fn{\emph{Handbuch}, § 125.} real nonprincipal character (for every \(k\)), it follows at once for every \textbf{imprimitive} real nonprincipal character \(\chi(n)\mo{k}\), by the equation\Fn{\emph{Handbuch}, p. 482, line 1 from the bottom.}
\[\EqKey{en-eq-119-4}\sum_{n=1}^{\infty}\frac{\chi(n)}{n}=\prod_{p/k}\left(1-\frac{X(p)}{p}\right)\sum_{n=1}^{\infty}\frac{X(n)}{n},\tag{4}\]
where \(X(n)\) is the corresponding primitive character \(\mkern-8mu\mo{K}\) (\(K/k\)).

Mr. \Sp{Remak} recently told me the following nice observation: The classical inequality \Go{en-eq-117-3}{(3)} above, on whose left-hand side two \textbf{real} factors cannot vanish at \(s=1\) either, implies \Go{en-eq-117-1}{(1)} for \textbf{every} primitive real nonprincipal character, with the possible exception of a \textbf{single} one for a \textbf{single} modulus \(k\). Here is Mr. \Sp{Remak}'s reasoning: Let \(k_1\neq k_2\); suppose there is at least one primitive real nonprincipal character for each, \(X_1(n)\) and \(X_2(n)\) \(\mkern-8mu\mo{k_1}\) and \(k_2\), respectively. Let \(\chi_1(n)\) and \(\chi_2(n)\) then be the two imprimitive real nonprincipal characters \(\mkern-8mu\mo{k_1k_2}\) defined as follows:
\[\begin{aligned}&\chi_1(n)=X_1(n),\quad\chi_2(n)=X_2(n)&&\text{ for }(n,k_1k_2)=1,\\&\chi_1(n)=\chi_2(n)=0&&\text{ for }(n,k_1k_2)>1.\end{aligned}\]
\NFolio{LA18a}{279}The two characters \(\chi_1(n)\) and \(\chi_2(n)\) are distinct\Fn{For let \(k_1>k_2\) without loss of generality. I set \((k_1,k_2)=d\), so that \(d<k_1\) and \(d/k_1\). Since \(X_1(n)\) is a primitive character \(\mkern-8mu\mo{k_1}\), there is an \(n_1\) such that
\[n_1\equiv 1\Mod{d},\quad(n_1,k_1)=1,\quad X_1(n_1)\neq 1.\]
(For if, whenever \(n_1\equiv 1\Mod{d}\) and \((n_1,k_1)=1\), we always had \(X_1(n_1)=1\), then for \(n_2\equiv n_3\Mod{d}\), \((n_2,k_1)=1\), \((n_3,k_1)=1\), on determining \(n_4\) from \(n_2\equiv n_3n_4\Mod{k_1}\) we would always have, since \((n_4,k_1)=1\) and \(n_4\equiv 1\Mod{d}\),
\[X_1(n_2)=X_1(n_3)X_1(n_4)=X_1(n_3).).\]
) I then choose \(n_5\) so that
\[n_5\equiv n_1\Mod{k_1},\quad n_5\equiv 1\Mod{k_2}\]
(which is possible because \(d/n_1-1\)). Then \((n_5,k_1k_2)=1\), so
\[\begin{aligned}\chi_1(n_5)&=X_1(n_5)=X_1(n_1)\neq 1,\\\chi_2(n_5)&=X_2(n_5)=X_2(1)=1\neq\chi_1(n_5).\end{aligned}\]
}. Now if
\[\EqKey{en-eq-120-5}\sum_{n=1}^{\infty}\frac{X_1(n)}{n}=0=\sum_{n=1}^{\infty}\frac{X_2(n)}{n},\tag{5}\]
and hence by \Go{en-eq-119-4}{(4)}
\[\EqKey{en-eq-120-6}\sum_{n=1}^{\infty}\frac{\chi_1(n)}{n}=0=\sum_{n=1}^{\infty}\frac{\chi_2(n)}{n},\tag{6}\]
then from \Go{en-eq-117-3}{(3)} as written for the modulus \(k_1k_2\) we would get a contradiction, as above.

This observation of \Sp{Remak}'s shows, among other things, that \Sp{Dirichlet}'s theorem follows immediately from the classical start of the proof for all but at most one prime modulus. Unfortunately, this does not catch the possible exceptional prime and render it harmless.

\Head{\SecKey{3-s2}\HeadMark{3-h122}{§ 2. Modified Inequality}§ 2. Modified Inequality.}
It is of decisive importance for what follows that I change Mr. \Sp{Remak}'s idea a little and use, in place of inequality \Go{en-eq-117-3}{(3)}, the following one, whose left-hand side contains not an unrestricted number of characters but the absolutely fixed number of 4. Let \(\chi_0(n)\) be the principal character \(\mkern-8mu\mo{k_1k_2}\) and \(\chi_3(n)\) the character \(\chi_1(n)\chi_2(n)\), which is distinct from \(\chi_0(n)\), \(\chi_1(n)\), and \(\chi_2(n)\). For \(\nu=0\), \(s>1\), and for \(\nu=1\), \(2\), \(3\), \(s>0\), set
\[L_{\nu}(s)=\sum_{n=1}^{\infty}\frac{\chi_{\nu}(n)}{n^s}.\]
\NFolio{LA18a}{280}Then for \(s>1\) we have
\[\EqKey{en-eq-123-7}L_0(s)L_1(s)L_2(s)L_3(s)=\prod_{\nu=0}^{3}e^{\sum\limits_{p,m}\frac{\chi_{\nu}(p^m)}{mp^{ms}}}=e^{\sum\limits_{p,m}\frac{\sum\limits_{\nu=0}^{3}\chi_{\nu}(p^m)}{mp^{ms}}}>1,\tag{7}\]
since \(\sum\limits_{\nu=0}^{3}\chi_{\nu}(p^m)=4\) if \(\chi_1(p^m)=\chi_2(p^m)=1\), and otherwise \(=0\)\Fn{Of course, what we have here is a subgroup of order four of the group of characters \(\mkern-8mu\mo{k_1k_2}\).}. If \Go{en-eq-120-5}{(5)}, and hence \Go{en-eq-120-6}{(6)}, holds, the contradiction clearly follows from \Go{en-eq-123-7}{(7)} just as above.

\Head{\SecKey{3-s3}\HeadMark{3-h124}{§ 3. Main Theorem}§ 3. Main Theorem.}
Let \(-k\) be a negative fundamental discriminant and \(h(k)\) the number of ideal classes of the imaginary quadratic field \(P(\sqrt{-k})\). As is well known, we do not know whether \(h(k)\) grows to infinity with \(k\), or even whether there are only finitely many imaginary quadratic fields with class number 1 (in which, then, all ideals are principal ideals). I cannot answer these questions, but among other things I will prove the following for the first time:

\emph{If the equation \(h(k)=1\) has infinitely many solutions, namely}
\[\EqKey{en-eq-126-8}k^{(1)}<k^{(2)}<\cdots<k^{(\nu)}<\cdots,\tag{8}\]
\emph{then}
\[k^{(\nu+1)}-k^{(\nu)}\longrightarrow\infty,\]
\emph{and in fact from some point on}
\[k^{(\nu+1)}>k^{(\nu)^{1000}}.\]

More generally: \emph{If for some \(m\) the equation \(h(k)=m\) has infinitely many solutions} \Go{en-eq-126-8}{(8)}, \emph{then for every real \(\omega\), from some point \(\nu_0=\nu_0(m,\omega)\) on,}
\[\EqKey{en-eq-127-9}k^{(\nu+1)}>k^{(\nu)^{\omega}}.\tag{9}\]

More generally still: \emph{If for some \(\delta>0\) the inequality \(h(k)<k^{\frac{1}{2}-\delta}\) has infinitely many solutions} \Go{en-eq-126-8}{(8)}, \emph{then} \Go{en-eq-127-9}{(9)} \emph{holds from some point \(\nu_1=\nu_1(\delta,\omega)\) on.}

In the proof (\Go{en-3-s4}{§§ 4}--\Go{en-3-s5}{5}), I use, besides inequality \Go{en-eq-123-7}{(7)}, the following two familiar facts:

First, for \(k>4\) we have the class number formula\Fn{\Sp{Dirichlet-Dedekind}, \emph{Vorlesungen über Zahlentheorie}, 4th ed. [Braunschweig (Vieweg), 1894], p. 638.} \NFolio{LA18a}{281}\[h(k)=\frac{\sqrt{k}}{\pi}\sum_{n=1}^{\infty}\left(\frac{-k}{n}\right)\frac{1}{n},\]
where the \Sp{Kronecker} symbol \(\left(\frac{-k}{n}\right)\) is a primitive real nonprincipal character \(\chi(n)\mo{k}\); written another way,
\[\EqKey{en-eq-130-10}h(k)=\frac{\sqrt{k}}{\pi}L(1)\tag{10}\]
for the corresponding
\[L(s)=\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s}.\]

Second, the estimates that hold for every nonprincipal character \(\mkern-8mu\mo{g}\)\Fn{Cf. pp. 74--75 of my paper \emph{Über das Nichtverschwinden der Dirichletschen Reihen, welche komplexen Charakteren entsprechen} [Mathematische Annalen, vol. LXX (1911), pp. 69--78].}:
\[\EqKey{en-eq-131-11}|L(s)|<3\log g\text{ for }s\geqq 1,\tag{11}\]
\[\EqKey{en-eq-131-12}|L'(s)|<2\log^2g\text{ for }s\geqq 1.\tag{12}\]

\Head{\SecKey{3-s4}\HeadMark{3-h132}{§ 4. Relation between Two Class Numbers}§ 4. Relation between Two Class Numbers.}
I now prove the new and important inequality:

\emph{Let \(-k_1\) and \(-k_2\) be distinct negative fundamental discriminants. Set \(h(k_1)=h_1\), \(h(k_2)=h_2\). Then}
\[\EqKey{en-eq-134-13}\frac{h_1}{\sqrt{k_1}\log^2k_1}+\frac{h_2}{\sqrt{k_2}\log^2k_2}>\frac{1}{5\log^5(k_1k_2)}.\tag{13}\]

\textbf{Proof:} I may restrict myself to \(k_1>4\), \(k_2>4\), since, for example, for \(k_1=3\) or \(4\) we already have
\[\frac{h_1}{\sqrt{k_1}\log^2k_1}>\frac{1}{2\log^5k_1}>\frac{1}{5\log^5(k_1k_2)}.\]

I set \(X_1(n)=\left(\frac{-k_1}{n}\right)\) and \(X_2(n)=\left(\frac{-k_2}{n}\right)\), define \(\chi_0(n)\), \(\chi_1(n)\), \(\chi_2(n)\), \(\chi_3(n)\), \(L_{\nu}(s)\) as in \Go{en-3-s2}{§ 2}, and start from inequality \Go{en-eq-123-7}{(7)}:
\[\EqKey{en-eq-136-14}L_0(s)L_1(s)L_2(s)L_3(s)>1\quad(s>1).\tag{14}\]

Here, if we also set, for \(s>0\),
\[\Lambda_1(s)=\sum_{n=1}^{\infty}\frac{X_1(n)}{n^s},\quad\Lambda_2(s)=\sum_{n=1}^{\infty}\frac{X_2(n)}{n^s},\]
\NFolio{LA18a}{282}then by \Go{en-eq-130-10}{(10)} we have
\[\EqKey{en-eq-137-15}\frac{\pi h_1}{\sqrt{k_1}}=\Lambda_1(1)\tag{15}\]
and
\[\EqKey{en-eq-137-16}\frac{\pi h_2}{\sqrt{k_2}}=\Lambda_2(1),\tag{16}\]
and furthermore\Fn{\emph{Handbuch}, p. 482, line 1 from the bottom.} for \(s>1\) we have
\[\begin{aligned}L_1(s)&=\prod_{p/k_1k_2}\left(1-\frac{X_1(p)}{p^s}\right)\Lambda_1(s),\\L_2(s)&=\prod_{p/k_1k_2}\left(1-\frac{X_2(p)}{p^s}\right)\Lambda_2(s)\end{aligned}\]
and
\[L_0(s)=\prod_{p/k_1k_2}\left(1-\frac{1}{p^s}\right)\zeta(s).\]
Now for \(s>1\) and every \(p/k_1k_2\) we have
\[\left(1-\frac{X_1(p)}{p^s}\right)\left(1-\frac{X_2(p)}{p^s}\right)\leqq 1+\frac{1}{p^s},\]
since at least one of the two numbers \(X_1(p)\), \(X_2(p)\) vanishes. It follows from \Go{en-eq-136-14}{(14)} that for \(s>1\) (bearing in mind that \(\zeta(s)\), \(\Lambda_1(s)\), \(\Lambda_2(s)\), and \(L_3(s)\) are positive)
\[\EqKey{en-eq-137-17}\begin{aligned}1&<\prod_{p/k_1k_2}\left(1-\frac{1}{p^s}\right)\prod_{p/k_1k_2}\left(1+\frac{1}{p^s}\right)\zeta(s)\Lambda_1(s)\Lambda_2(s)L_3(s)\\&=\prod_{p/k_1k_2}\left(1-\frac{1}{p^{2s}}\right)\zeta(s)\Lambda_1(s)\Lambda_2(s)L_3(s)<\zeta(s)\Lambda_1(s)\Lambda_2(s)L_3(s);\end{aligned}\tag{17}\]
furthermore, by \Go{en-eq-131-11}{(11)} we have
\[\EqKey{en-eq-137-18}L_3(s)<3\log(k_1k_2),\tag{18}\]
and by \Go{en-eq-131-12}{(12)} and \Go{en-eq-137-15}{(15)} we have
\[\EqKey{en-eq-137-19}\Lambda_1(s)=\Lambda_1(1)+\int_{1}^{s}\Lambda_1'(z)dz<\frac{\pi h_1}{\sqrt{k_1}}+2(s-1)\log^2k_1.\tag{19}\]
For \(1<s<2\) we have, moreover,
\[\EqKey{en-eq-137-20}\zeta(s)=\sum_{n=1}^{\infty}\frac{1}{n^s}<1+\int_{1}^{\infty}\frac{dz}{z^s}=1+\frac{1}{s-1}=\frac{s}{s-1}<\frac{2}{s-1}.\tag{20}\]

\NFolio{LA18a}{283}I now set \(s=1+\frac{\pi h_1}{2\sqrt{k_1}\log^2k_1}=s_0\). We have \(1<s_0<2\) because, by \Go{en-eq-137-15}{(15)} and \Go{en-eq-131-11}{(11)} and since \(\log k_1\geqq\log 7>\frac{3}{2}\),
\[\frac{\pi h_1}{\sqrt{k_1}}<3\log k_1<2\log^2k_1.\]
It follows from \Go{en-eq-137-19}{(19)}, since the two terms on the right become equal, that
\[\EqKey{en-eq-138-21}\Lambda_1(s_0)<4(s_0-1)\log^2k_1.\tag{21}\]

\Go{en-eq-137-17}{(17)}, \Go{en-eq-137-18}{(18)}, \Go{en-eq-137-20}{(20)}, and \Go{en-eq-138-21}{(21)} give
\[\begin{aligned}1&<\frac{2}{s_0-1}4(s_0-1)\log^2k_1\Lambda_2(s_0)3\log(k_1k_2)\\&=24\log^2k_1\log(k_1k_2)\Lambda_2(s_0),\end{aligned}\]
and
\[\EqKey{en-eq-139-22}\Lambda_2(s_0)>\frac{1}{24\log^2k_1\log(k_1k_2)};\tag{22}\]
now \Go{en-eq-131-12}{(12)}, \Go{en-eq-137-16}{(16)}, and \Go{en-eq-139-22}{(22)} give
\[\begin{gathered}\begin{aligned}\frac{\pi h_2}{\sqrt{k_2}}&=\Lambda_2(1)=\Lambda_2(s_0)-\int_{1}^{s_0}\Lambda_2'(z)dz\\&>\frac{1}{24\log^2k_1\log(k_1k_2)}-2(s_0-1)\log^2k_2\\&=\frac{1}{24\log^2k_1\log(k_1k_2)}-\frac{\pi h_1}{\sqrt{k_1}}\frac{\log^2k_2}{\log^2k_1},\end{aligned}\\\frac{h_1}{\sqrt{k_1}\log^2k_1}+\frac{h_2}{\sqrt{k_2}\log^2k_2}>\frac{1}{24\pi\log^2k_1\log^2k_2\log(k_1k_2)},\end{gathered}\]
which proves \Go{en-eq-134-13}{(13)}, since \(\log k_1\log k_2<\left(\frac{\log k_1+\log k_2}{2}\right)^2=\frac{\log^2(k_1k_2)}{4}\) and \(24\pi\cdot\frac{1}{16}=\frac{3}{2}\pi<5\).

\Head{\SecKey{3-s5}\HeadMark{3-h140}{§ 5. Proof of the Main Theorem}§ 5. Proof of the Main Theorem.}
Let \(\delta>0\) and \(k_1<k_2<\frac{e^{k_1^{\frac{\delta}{5}}}}{k_1}\), so that \(\log(k_1k_2)<k_1^{\frac{\delta}{5}}\). It then follows from \Go{en-eq-134-13}{(13)} that
\[\EqKey{en-eq-141-23}\frac{h_2}{\sqrt{k_2}\log^2k_2}>\frac{1}{5k_1^{\delta}}-\frac{h_1}{\sqrt{k_1}\log^2k_1}.\tag{23}\]

Suppose that (for the above \(\delta\))
\[h(k)<k^{\frac{1}{2}-\delta}\]
\NFolio{LA18a}{284}holds infinitely often, namely for the numbers \Go{en-eq-126-8}{(8)}. Then for any \(k_2\) that may lie in the interval \(k^{(\nu)}<k_2<\frac{e^{k^{(\nu)^{\frac{\delta}{5}}}}}{k^{(\nu)}}\), we have by \Go{en-eq-141-23}{(23)}
\[\frac{h_2}{\sqrt{k_2}\log^2k_2}>\frac{1}{5k^{(\nu)^{\delta}}}-\frac{k^{(\nu)^{\frac{1}{2}-\delta}}}{\sqrt{k^{(\nu)}}\log^2k^{(\nu)}}=\frac{1}{k^{(\nu)^{\delta}}}\left(\frac{1}{5}-\frac{1}{\log^2k^{(\nu)}}\right),\]
so for \(\nu\geqq\nu_2\) we have
\[\begin{gathered}\frac{h_2}{\sqrt{k_2}\log^2k_2}>\frac{1}{6k^{(\nu)^{\delta}}}>\frac{1}{6k_2^{\delta}},\\h_2>\frac{1}{6}k_2^{\frac{1}{2}-\delta}\log^2k_2,\end{gathered}\]
and consequently for \(\nu\geqq\nu_3\) we have
\[\EqKey{en-eq-142-24}h_2>k_2^{\frac{1}{2}-\delta}.\tag{24}\]

So if \(k^{(\nu)}<k_2\leqq k^{(\nu)^{\omega}}\), then, since \(\lim\limits_{x=\infty}x^{\omega}:\frac{e^{x^{\frac{\delta}{5}}}}{x}=0\), inequality \Go{en-eq-142-24}{(24)} holds for \(\nu\geqq\nu_1(\delta,\omega)\); that is, for \(\nu\geqq\nu_1(\delta,\omega)\) we have
\[k^{(\nu+1)}>k^{(\nu)^{\omega}},\tag{9}\]
q. e. d.

\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. On the class number (1918)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1918), pp.~285--295}
\PaperTitle{\NFolio{LA18b}{285}On the Class Number of Imaginary Quadratic Number Fields.}
\Center{By}
\Center{Edmund Landau.}
\Center{Presented at the meeting of November 29, 1918.}
In my paper \emph{Über imaginär-quadratische Zahlkörper mit gleicher Klassenzahl} [these Nachrichten, 1918 volume, pp. 277--284], I proved by comparatively simple means:

\emph{Suppose there is a \(\delta>0\) for which there are infinitely many negative fundamental discriminants}
\[\EqKey{en-eq-148-1}-k^{(1)}>-k^{(2)}>\cdots>-k^{(\nu)}>\cdots,\tag{1}\]
\emph{such that for all \(k=k^{(\nu)}\) the number \(h(k)\) of ideal classes of the field \(\varkappa=P(\sqrt{-k})\) satisfies the inequality}
\[\EqKey{en-eq-148-2}h(k)<k^{\frac{1}{2}-\delta};\tag{2}\]
\emph{then for every \(\omega>1\) and for \(\nu\geqq\nu_1=\nu_1(\delta,\omega)\) we have}
\[k^{(\nu+1)}>k^{(\nu)^{\omega}}.\tag{3}\]

On the other hand, the following had been known for 5 years:

\emph{On the assumption} (unproved for all fundamental discriminants \(-k\) from some point on!) \emph{that the zeta function \(\zeta_{\varkappa}(s)\) of the field \(\varkappa=P(\sqrt{-k})\) has no root on the real interval \(\frac{1}{2}<s<1\)\Fn{In particular, then, if \(\zeta_{\varkappa}(s)\) does not vanish in the half-plane \(\sigma>\frac{1}{2}\) (generalized \Sp{Riemann} hypothesis).} or even just has no root on the real interval \(1-\frac{a}{\log k}\leqq s<1\), where \(a\) is any absolute positive constant,} \Go{en-eq-148-2}{(2)} \emph{has only finitely many solutions for every \(\delta>0\). For every \(a>0\) there is in fact} \NFolio{LA18b}{286}\emph{a \(b=b(a)>0\) such that for each \(k\) for which \(\zeta_{\varkappa}(s)\neq 0\) on the interval \(1-\frac{a}{\log k}\leqq s<1\), we have}
\[\EqKey{en-eq-150-4}h(k)>b\frac{\sqrt{k}}{\log k(\log\log k)^{\frac{1}{2}}}.\tag{4}\]

This formulation does not occur in the literature, but it was proved implicitly in an important paper by Mr. \Sp{Gronwall}\Fn{\emph{Sur les séries de \Sp{Dirichlet} correspondant à des caractères complexes}\Qm{10} Rendiconti del Circolo Matematico di Palermo, vol. XXXV (1913), pp. 145--159. I should point out, though, that in §§ 1--2 Mr. \Sp{Gronwall} did correctly prove, for every nonreal character, the inequality
\[\left|\sum_{n=1}^{\infty}\frac{\chi(n)}{n}\right|>\frac{c}{\log k(\log\log k)^{\frac{3}{8}}}\]
with an absolute constant \(c>0\), but in § 3 he mistakenly states inequality \Go{en-eq-151-7}{(7)} of my text for real characters with \(\frac{3}{8}\) as well (instead of \(\frac{1}{2}\)) in the last exponent, claiming that it follows directly from the method of proof in §§ 1--2. In fact, in § 2 he used the assumption that \(\chi\) is nonreal not only in relying on the absence of real roots on \(s\geqq 1-\frac{a}{\log k}\) established in § 1 (which of course is replaced by postulate \Go{en-eq-151-6}{(6)} when \(\chi\) is real), but also on p. 157, line 8 from the bottom. Still, his method leads to the estimate \Go{en-eq-151-7}{(7)} given above. That he uses the assumption that \(\chi\) is nonreal at one other point, on p. 156, line 2 from the bottom, does not matter; here he overlooked that (whether \(\chi\) is nonreal or real) the estimate
\[\left|\mathfrak{R}\frac{L'}{L}\left(\sigma+\frac{1}{8a\log k\sqrt{\log\log k}},\chi\right)\right|<c_{13}\log k\sqrt{\log\log k}\quad(1\leqq\sigma\leqq 2),\]
which he derives by deeper arguments from p. 156, line 6 from the bottom, to p. 157, line 2 from the top, follows immediately, even without \(\mathfrak{R}\) on the left, from the most elementary majorant estimate
\[\left|\frac{L'}{L}(1+\varepsilon,\chi)\right|\leqq-\frac{\zeta'}{\zeta}(1+\varepsilon)<\frac{c_0}{\varepsilon}\quad(\varepsilon>0).\]
}\Qt{10}{``On Dirichlet Series Corresponding to Complex Characters''}. For first we have
\[\EqKey{en-eq-151-5}\zeta_{\varkappa}(s)=\zeta(s)\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s}=\sum_{n=1}^{\infty}\frac{1}{n^s}\cdot\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s},\tag{5}\]
where \(\chi(n)\) is the character \(\left(\frac{-k}{n}\right)\mo{k}\); second, for \(k>4\) we have
\[h(k)=\frac{\sqrt{k}}{\pi}\sum_{n=1}^{\infty}\frac{\chi(n)}{n};\]
\NFolio{LA18b}{287}third, Mr. \Sp{Gronwall} showed in the place cited that with a suitable choice of \(b_1=b_1(a)>0\), for every real nonprincipal character \(\chi(n)\mo{k}\) satisfying
\[\EqKey{en-eq-151-6}\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s}\neq 0\text{ for }s\geqq 1-\frac{a}{\log k},\tag{6}\]
the estimate
\[\EqKey{en-eq-151-7}\sum_{n=1}^{\infty}\frac{\chi(n)}{n}>\frac{b_1}{\log k(\log\log k)^{\frac{1}{2}}}.\tag{7}\]
holds.

Mr. \Sp{Hecke} then told me last year of the following fine, shorter proof of \Go{en-eq-150-4}{(4)}, which also proves the sharper assertion:

\emph{We have}
\[\EqKey{en-eq-153-8}h(k)>b_2\frac{\sqrt{k}}{\log k},\tag{8}\]
\emph{where \(a\) is any absolute positive constant, the hypothesis on the zeta function in question is \(\zeta_{\varkappa}(s)\neq 0\) for \(1-\frac{a}{\log k}\leqq s<1\), and a suitable positive \(b_2=b_2(a)\) can be chosen.}

Mr. \Sp{Hecke} has kindly allowed me to publish his proof of this theorem, which I will use, here for the time being; he himself intends to return to the method of proof later in a more general setting.

\textbf{Proof:} We may assume at once that \(k>4\), so that the field \(\varkappa\) contains exactly two units. For every ideal class \(\mathfrak{K}\) set
\[\zeta(s;\mathfrak{K})=\sum_{\mathfrak{b}\text{ in }\mathfrak{K}}\frac{1}{N\mathfrak{b}^s}\quad(s>1),\]
so that
\[\EqKey{en-eq-155-9}\zeta_{\varkappa}(s)=\sum_{\mathfrak{K}}\zeta(s;\mathfrak{K})\quad(s>1).\tag{9}\]
Let \(\mathfrak{a}\) denote a fixed ideal of the class \(\mathfrak{K}^{-1}\), let \(\alpha_1\), \(\alpha_2\) be any basis of \(\mathfrak{a}\), and let \(Ax^2+Bxy+Cy^2\) stand for the quadratic form \(\frac{2}{N\mathfrak{a}\sqrt{k}}(\alpha_1x+\alpha_2y)(\overline{\alpha}_1x+\overline{\alpha}_2y)\) and \(A'x^2+B'xy+C'y^2\) for the reciprocal form. Then, as is well known,\Fn{The usual proof of \Go{en-eq-155-10}{(10)} is as follows. As \(\mathfrak{b}\) runs through the class \(\mathfrak{K}\), \(\mathfrak{a}\mathfrak{b}\) runs through all principal ideals divisible by \(\mathfrak{a}\); the numbers \(\xi\neq 0\) of the ideal \(\mathfrak{a}\) correspond two at a time to one such principal ideal. Thus for \(s>1\) we have
\[\begin{gathered}2\zeta(s;\mathfrak{K})=N\mathfrak{a}^s\sum'_{x,y}\frac{1}{(N(\alpha_1x+\alpha_2y))^s}=\left(\frac{2}{\sqrt{k}}\right)^s\sum'_{x,y}\frac{1}{(Ax^2+Bxy+Cy^2)^s},\\2\left(\frac{\sqrt{k}}{2\pi}\right)^s\Gamma(s)\zeta(s;\mathfrak{K})=\sum'_{x,y}\frac{\Gamma(s)}{(\pi(Ax^2+Bxy+Cy^2))^s}\\=\sum'_{x,y}\int_{0}^{\infty}e^{-\pi(Ax^2+Bxy+Cy^2)z}z^{s-1}dz\\=\int_{0}^{\infty}z^{s-1}\sum'_{x,y}e^{-\pi(Ax^2+Bxy+Cy^2)z}dz=\int_{1}^{\infty}+\int_{0}^{1}.\end{gathered}\]
Since
\[\begin{aligned}B^2-4AC&=\frac{4}{N\mathfrak{a}^2k}((\alpha_1\overline{\alpha}_2+\overline{\alpha}_1\alpha_2)^2-4\alpha_1\overline{\alpha}_1\alpha_2\overline{\alpha}_2)=\frac{4}{N\mathfrak{a}^2k}(\alpha_1\overline{\alpha}_2-\overline{\alpha}_1\alpha_2)^2\\&=\frac{4}{N\mathfrak{a}^2k}\Delta(\alpha_1,\alpha_2)=-4\end{aligned},\]
a classical theta formula gives, for \(z>0\),
\[1+\sum'_{x,y}e^{-\pi(Ax^2+Bxy+Cy^2)z}=\frac{1}{z}\left(1+\sum'_{x,y}e^{-\pi(A'x^2+B'xy+C'y^2)\frac{1}{z}}\right),\]
and hence
\[\begin{aligned}&\frac{1}{s}+\int_{0}^{1}z^{s-1}\sum'_{x,y}e^{-\pi(Ax^2+Bxy+Cy^2)z}dz\\&=\frac{1}{s-1}+\int_{0}^{1}z^{s-2}\sum'_{x,y}e^{-\pi(A'x^2+B'xy+C'y^2)\frac{1}{z}}dz\\&=\frac{1}{s-1}+\int_{1}^{\infty}z^{-s}\sum'_{x,y}e^{-\pi(A'x^2+B'xy+C'y^2)z}dz.\end{aligned}\]
} \NFolio{LA18b}{288}\[\EqKey{en-eq-155-10}\left\{\begin{aligned}2\left(\frac{\sqrt{k}}{2\pi}\right)^s\Gamma(s)\zeta(s;\mathfrak{K})=&-\frac{1}{s(1-s)}\\&+\int_{1}^{\infty}z^{s-1}\sum'_{x,y}e^{-\pi(Ax^2+Bxy+Cy^2)z}dz\\&+\int_{1}^{\infty}z^{-s}\sum'_{x,y}e^{-\pi(A'x^2+B'xy+C'y^2)z}dz,\end{aligned}\right.\tag{10}\]
where in \(\sum'\) the variables \(x\), \(y\) run through all pairs of integral values except \(x=y=0\). \Go{en-eq-155-10}{(10)} gives the continuation of \(\zeta(s;\mathfrak{K})\) throughout the plane.

It follows from \Go{en-eq-155-10}{(10)} for real \(s\), since all the terms in both sums \(\sum'\) are positive, \NFolio{LA18b}{289}that
\[\EqKey{en-eq-156-11}2\left(\frac{\sqrt{k}}{2\pi}\right)^s\Gamma(s)\zeta(s;\mathfrak{K})>-\frac{1}{s(1-s)};\tag{11}\]
for the principal class \(\mathfrak{K}_0\) in particular we get a sharper inequality, since \(\mathfrak{a}=\mathfrak{o}\) and we may choose \(\alpha_1=1\) in it, so that the form \(Ax^2+Bxy+Cy^2\) represents the number \(\frac{2}{\sqrt{k}}\) for \(x=1\), \(y=0\):
\[\EqKey{en-eq-156-12}2\left(\frac{\sqrt{k}}{2\pi}\right)^s\Gamma(s)\zeta(s;\mathfrak{K}_0)>-\frac{1}{s(1-s)}+\int_{1}^{\infty}z^{s-1}e^{-\frac{2\pi}{\sqrt{k}}z}dz.\tag{12}\]
Adding inequality \Go{en-eq-156-12}{(12)} to the \(h(k)-1\) inequalities \Go{en-eq-156-11}{(11)} for the remaining classes gives, by \Go{en-eq-155-9}{(9)},
\[2\left(\frac{\sqrt{k}}{2\pi}\right)^s\Gamma(s)\zeta_{\varkappa}(s)>-\frac{h(k)}{s(1-s)}+\int_{1}^{\infty}z^{s-1}e^{-\frac{2\pi}{\sqrt{k}}z}dz.\]
So if \(\zeta_{\varkappa}(s)\) is negative for a certain \(s_0\) in the interval \(0<s<1\), it follows that
\[h(k)>s_0(1-s_0)\int_{1}^{\infty}z^{s_0-1}e^{-\frac{2\pi}{\sqrt{k}}z}dz.\]
Here
\[\begin{gathered}\int_{1}^{\infty}z^{s_0-1}e^{-\frac{2\pi}{\sqrt{k}}z}dz>\int_{\sqrt{k}}^{\infty}z^{s_0-1}e^{-\frac{2\pi}{\sqrt{k}}z}dz\\=(\sqrt{k})^{s_0}\int_{1}^{\infty}u^{s_0-1}e^{-2\pi u}du>(\sqrt{k})^{s_0}\int_{1}^{\infty}u^{-1}e^{-2\pi u}du=a_1k^{\frac{s_0}{2}},\end{gathered}\]
where \(a_1\) (and likewise \(a_2\), \(a_3\), \(\ldots\) later on) denotes an absolute positive constant; so we have
\[\EqKey{en-eq-156-13}h(k)>a_1s_0(1-s_0)k^{\frac{s_0}{2}}.\tag{13}\]
Now if \(\zeta_{\varkappa}(s)\) does not vanish for \(1-\frac{a}{\log k}\leqq s<1\), where we may assume without loss of generality that \(0<a<\log 7\), I set \(s_0=1-\frac{a}{\log k}\); then \(\zeta_{\varkappa}(s_0)\) is negative, since \(\zeta_{\varkappa}(s)\) changes sign as it passes through the simple pole \(s=1\), so by \Go{en-eq-156-13}{(13)} \NFolio{LA18b}{290}\[\begin{aligned}h(k)&>a_1\left(1-\frac{a}{\log k}\right)\frac{a}{\log k}k^{\frac{1}{2}-\frac{a}{2\log k}}\\&\geqq a_1\left(1-\frac{a}{\log 7}\right)\frac{a}{\log k}k^{\frac{1}{2}}e^{-\frac{a}{2}}=b_2(a)\frac{\sqrt{k}}{\log k},\end{aligned}\]
which proves \Go{en-eq-153-8}{(8)}.

That concludes Mr. \Sp{Hecke}'s communication.

Using this theorem of \Sp{Hecke}'s, two ideas of Mr. \Sp{Gronwall}'s\Fn{I mean formula \Go{en-eq-164-18}{(18)} of my text and the proof in his § 3 that \(L(s,\chi)\)---to put it briefly---cannot have two real roots too close to 1.}, and the approach of my paper cited above, I will now prove:

\emph{For every \(\omega>1\) there is a \(c=c(\omega)>0\) with the following property: If there are infinitely many negative fundamental discriminants} \Go{en-eq-148-1}{(1)} \emph{with}
\[\EqKey{en-eq-159-14}h(k)<c\frac{\sqrt{k}}{\log k},\tag{14}\]
\emph{then for all \(\nu\geqq 1\) we have}
\[\EqKey{en-eq-159-3}k^{(\nu+1)}>k^{(\nu)^{\omega}}.\tag{3}\]

\textbf{Preliminary remarks:} 1) This of course includes the theorem of mine cited at the beginning. For if \Go{en-eq-148-2}{(2)} holds for some \(\delta>0\) for the \(k=k^{(\nu)}\), I reason as follows. Given \(\omega>1\), we can choose \(\nu_1=\nu_1(\delta,\omega)\) so that for \(\nu\geqq\nu_1\) we have
\[k^{(\nu)^{\frac{1}{2}-\delta}}<c(\omega)\frac{\sqrt{k^{(\nu)}}}{\log k^{(\nu)}};\]
thus for \(\nu\geqq\nu_1\) we have
\[h(k^{(\nu)})<c\frac{\sqrt{k^{(\nu)}}}{\log k^{(\nu)}},\]
so by the new theorem, \Go{en-eq-159-3}{(3)} holds for \(\nu\geqq\nu_1\).

2) For every \(\omega>1\) the new theorem says: If \(-k\) runs through all the negative fundamental discriminants, with the possible exception of a certain sequence (which, however, I cannot specify!) satisfying \Go{en-eq-159-3}{(3)}, then
\[\liminf_{k=\infty}\left(h(k):\frac{\sqrt{k}}{\log k}\right)>0.\]

3) From inequality \Go{en-eq-134-13}{(13)} of my previous paper
\[\EqKey{en-eq-162-15}\frac{h(k_1)}{\sqrt{k_1}\log^2k_1}+\frac{h(k_2)}{\sqrt{k_2}\log^2k_2}>\frac{1}{5\log^5(k_1k_2)}\tag{15}\]
\NFolio{LA18b}{291}(where \(-k_1\) and \(-k_2\) are distinct fundamental discriminants), I could have deduced only the corresponding result for the relation
\[\EqKey{en-eq-162-16}h(k)<c\frac{\sqrt{k}}{\log^3k}\tag{16}\]
(instead of \Go{en-eq-159-14}{(14)}). Here is how \Go{en-eq-162-15}{(15)} yields that result for \Go{en-eq-162-16}{(16)}: If \(k_1<k_2\leqq k_1^{\omega}\) and if
\[h(k_1)<\frac{1}{10(\omega+1)^5}\frac{\sqrt{k_1}}{\log^3k_1},\quad h(k_2)<\frac{1}{10(\omega+1)^5}\frac{\sqrt{k_2}}{\log^3k_2},\]
then by \Go{en-eq-162-15}{(15)} we would have
\[\frac{1}{10(\omega+1)^5}\left(\frac{1}{\log^5k_1}+\frac{1}{\log^5k_2}\right)>\frac{1}{5\log^5(k_1^{\omega+1})}=\frac{1}{5(\omega+1)^5}\frac{1}{\log^5k_1},\]
and hence
\[\frac{1}{10(\omega+1)^5}\frac{2}{\log^5k_1}>\frac{1}{5(\omega+1)^5}\frac{1}{\log^5k_1},\]
though the two sides are equal. Thus for \(c=\frac{1}{10(\omega+1)^5}\) the interval \(k^{(\nu)}<k\leqq k^{(\nu)^{\omega}}\) contains no solution of \Go{en-eq-162-16}{(16)}; so \Go{en-eq-159-3}{(3)} holds.

\textbf{Proof:} Let \(\chi(n)\) be a primitive real nonprincipal character \(\mkern-8mu\mo{k}\),
\[L(s)=\sum_{n=1}^{\infty}\frac{\chi(n)}{n^s}\quad(s>0).\]
By the well-known\Fn{\emph{Handbuch}, p. 506, line 10.} \Sp{Weierstrass} product decomposition
\[\xi(s)=\left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}}\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)L(s)=Ae^{Bs}\prod_{\varrho}\left(1-\frac{s}{\varrho}\right)e^{\frac{s}{\varrho}}\]
(where \(\mathfrak{a}=0\) if \(\chi(-1)=1\), \(\mathfrak{a}=1\) if \(\chi(-1)=-1\), and \(A\), \(B\) are constants depending on \(k\), \(\chi\), while \(\varrho\) runs through the roots of \(L(s)\) that do not lie on the half-line \(s\leqq 0\)), we have
\[-\frac{L'}{L}(s)=-B+\frac{1}{2}\log\frac{k}{\pi}+\frac{1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s+\mathfrak{a}}{2}\right)-\sum_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right),\]
where the series on the right converges absolutely. By the functional equation\Fn{\emph{Handbuch}, p. 497, line 12.} \NFolio{LA18b}{292}\[\frac{\xi'}{\xi}(s)=-\frac{\xi'}{\xi}(1-s)\]
we have
\[B+\sum_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)=-B-\sum_{\varrho}\left(\frac{1}{1-s-\varrho}+\frac{1}{\varrho}\right),\]
and so, on setting \(s=1\),
\[B+\sum_{\varrho}\left(\frac{1}{1-\varrho}+\frac{1}{\varrho}\right)=-B.\]
Hence, if the \(\varrho\) are ordered by increasing absolute value of the ordinate (since \(1-\varrho\) runs through the same numbers in the corresponding order),
\[\begin{gathered}B+B+\sum_{\varrho}\frac{1}{\varrho}+\sum_{\varrho}\frac{1}{\varrho}=0,\\B+\sum_{\varrho}\frac{1}{\varrho}=0,\\-\frac{L'}{L}(s)=\frac{1}{2}\log\frac{k}{\pi}+\frac{1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s+\mathfrak{a}}{2}\right)-\sum_{\varrho}\frac{1}{s-\varrho}.\end{gathered}\]
So for real \(s\), on setting \(\varrho=\beta+\gamma i\) and taking the real part of the last equation, we have
\[\EqKey{en-eq-163-17}-\frac{L'}{L}(s)=\frac{1}{2}\log\frac{k}{\pi}+\frac{1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s+\mathfrak{a}}{2}\right)-\sum_{\varrho}\frac{s-\beta}{(s-\beta)^2+\gamma^2}.\tag{17}\]

From \Go{en-eq-163-17}{(17)} it follows first of all that for \(1<s<2\), since every term in the last sum is positive,
\[\EqKey{en-eq-164-18}\begin{gathered}-\frac{L'}{L}(s)<\frac{1}{2}\log k-\frac{1}{2}\log\pi+\frac{1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s+\mathfrak{a}}{2}\right)<\frac{1}{2}\log k+a_2\\<a_3\log k.\end{gathered}\tag{18}\]

Now let \(\chi(n)\) be an imprimitive real nonprincipal character \(\mkern-8mu\mo{k}\). Then in the notation of pp. 482--483 of the \emph{Handbuch} (\(X(n)\) the corresponding primitive character \(\mkern-8mu\mo{K}\), \(L(s,\chi)=\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s}\), \(L_0(s,X)=\sum\limits_{n=1}^{\infty}\frac{X(n)}{n^s}\)), we have
\[-\frac{L'}{L}(s,\chi)=-\sum_{p/k}\frac{X(p)\log p}{p^s-X(p)}-\frac{L_0'}{L_0}(s,X),\]
and so for \(1<s<2\), by \Go{en-eq-164-18}{(18)},
\[\EqKey{en-eq-165-19}\begin{aligned}-\frac{L'}{L}(s,\chi)&<\sum_{p/k}\frac{\log p}{p-1}+a_3\log K\leqq\sum_{p/k}\log p+a_3\log k\\&=\log\prod_{p/k}p+a_3\log k\leqq\log k+a_3\log k.\end{aligned}\tag{19}\]

\NFolio{LA18b}{293}From \Go{en-eq-164-18}{(18)} and \Go{en-eq-165-19}{(19)} it follows that for every real nonprincipal character \(\mkern-8mu\mo{k}\) and for \(1<s<2\) we have
\[\EqKey{en-eq-166-20}-\frac{L'}{L}(s)<a_4\log k.\tag{20}\]

Now let \(-k_1\) and \(-k_2\) be distinct negative fundamental discriminants, and let \(\chi_0(n)\), \(\chi_1(n)\), \(\chi_2(n)\), \(\chi_3(n)\), \(L_0(s)\), \(L_1(s)\), \(L_2(s)\), \(L_3(s)\), \(\Lambda_1(s)\), \(\Lambda_2(s)\) have the meanings they had in \Go{en-3-s4}{§ 4} of my previous paper. For \(s>1\) we have
\[\EqKey{en-eq-167-21}-\frac{L_0'}{L_0}(s)-\frac{L_1'}{L_1}(s)-\frac{L_2'}{L_2}(s)-\frac{L_3'}{L_3}(s)=\sum_{p,m}\frac{\log p}{p^{ms}}\sum_{\nu=0}^{3}\chi_{\nu}(p^m)>0,\tag{21}\]
since \(\sum\limits_{\nu=0}^{3}\chi_{\nu}(p^m)=4\) if \(\chi_1(p^m)=\chi_2(p^m)=1\), and otherwise \(=0\). Here for \(1<s<2\) we have, by \Go{en-eq-166-20}{(20)},
\[-\frac{L_3'}{L_3}(s)<a_4\log(k_1k_2),\]
and also
\[-\frac{L_0'}{L_0}(s)=-\sum_{p/k_1k_2}\frac{\log p}{p^s-1}-\frac{\zeta'}{\zeta}(s)<-\frac{\zeta'}{\zeta}(s)<\frac{1}{s-1}+a_5;\]
so by \Go{en-eq-167-21}{(21)} we have
\[\EqKey{en-eq-167-22}\frac{L_1'}{L_1}(s)+\frac{L_2'}{L_2}(s)<\frac{1}{s-1}+a_5+a_4\log(k_1k_2)<\frac{1}{s-1}+a_6\log(k_1k_2).\tag{22}\]

From
\[\frac{\Lambda_1'}{\Lambda_1}(s)=\frac{L_1'}{L_1}(s)-\sum_{p/k_1k_2}\frac{X_1(p)\log p}{p^s-X_1(p)}\]
it follows that
\[\frac{\Lambda_1'}{\Lambda_1}(s)<\frac{L_1'}{L_1}(s)+\sum_{p/k_1k_2}\log p\leqq\frac{L_1'}{L_1}(s)+\log(k_1k_2);\]
likewise
\[\frac{\Lambda_2'}{\Lambda_2}(s)<\frac{L_2'}{L_2}(s)+\log(k_1k_2).\]
Hence by \Go{en-eq-167-22}{(22)} we have
\[\EqKey{en-eq-168-23}\begin{aligned}\frac{\Lambda_1'}{\Lambda_1}(s)+\frac{\Lambda_2'}{\Lambda_2}(s)&<\frac{1}{s-1}+a_6\log(k_1k_2)+2\log(k_1k_2)\\&=\frac{1}{s-1}+a_7\log(k_1k_2).\end{aligned}\tag{23}\]

I now apply \Go{en-eq-163-17}{(17)} to \(\Lambda_1(s)\) and \(\Lambda_2(s)\). If \NFolio{LA18b}{294}both \(\Lambda_1(s)\) and \(\Lambda_2(s)\) have a positive root at all, let \(\vartheta_1\) and \(\vartheta_2\) be the largest roots of \(\Lambda_1(s)\) and \(\Lambda_2(s)\), respectively. Then for \(1<s<2\) it follows from \Go{en-eq-163-17}{(17)}, using the first bound below, that
\[\begin{gathered}\sum_{\varrho}\frac{s-\beta}{(s-\beta)^2+\gamma^2}>\frac{1}{s-\vartheta_1},\\\frac{1}{s-\vartheta_1}<\frac{\Lambda_1'}{\Lambda_1}(s)+\frac{1}{2}\log\frac{k_1}{\pi}+\frac{1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s+\mathfrak{a}}{2}\right)<\frac{\Lambda_1'}{\Lambda_1}(s)+a_8\log k_1;\end{gathered}\]
likewise
\[\frac{1}{s-\vartheta_2}<\frac{\Lambda_2'}{\Lambda_2}(s)+a_9\log k_2,\]
so by \Go{en-eq-168-23}{(23)} we have
\[\begin{aligned}\frac{1}{s-\vartheta_1}+\frac{1}{s-\vartheta_2}&<\frac{1}{s-1}+(a_7+a_8+a_9)\log(k_1k_2)\\&=\frac{1}{s-1}+a_{10}\log(k_1k_2).\end{aligned}\]
I set \(\operatorname{Min.}(\vartheta_1,\vartheta_2)=\vartheta\); then
\[\EqKey{en-eq-169-24}\frac{2}{s-\vartheta}<\frac{1}{s-1}+a_{10}\log(k_1k_2).\tag{24}\]

Here substitute for \(s\) the value
\[s_0=1+\frac{1}{2a_{10}\log(k_1k_2)};\]
since \(a_{10}>a_7>2\), we have \(1<s_0<2\). Inequality \Go{en-eq-169-24}{(24)} gives
\[\begin{gathered}\frac{2}{s_0-\vartheta}<3a_{10}\log(k_1k_2),\\\begin{aligned}1-\vartheta=(s_0-\vartheta)-(s_0-1)&>\frac{2}{3}\frac{1}{a_{10}\log(k_1k_2)}-\frac{1}{2}\frac{1}{a_{10}\log(k_1k_2)}\\&=\frac{1}{6a_{10}\log(k_1k_2)}=\frac{a_{11}}{\log(k_1k_2)}.\end{aligned}\end{gathered}.\]

So in any case \(\left(\text{since }1-\frac{a_{11}}{\log(k_1k_2)}>0\right)\) at least one of the two functions \(\Lambda_1(s)\) and \(\Lambda_2(s)\) has no root on \(s\geqq 1-\frac{a_{11}}{\log(k_1k_2)}\).

Now let \(\omega>1\) be given and \(k_1<k_2\leqq k_1^{\omega}\). Then either \(\Lambda_1(s)\), and so by \Go{en-eq-151-5}{(5)} also the zeta function belonging to \(P(\sqrt{-k_1})\),
\[\zeta_{\varkappa_1}(s)=\zeta(s)\Lambda_1(s),\]
\NFolio{LA18b}{295}has no root on \(s\geqq 1-\frac{a_{11}}{\log(k_1k_1^{\omega})}=1-\frac{a_{11}}{(\omega+1)\log k_1}\); or \(\Lambda_2(s)\), and hence the zeta function \(\zeta_{\varkappa_2}(s)\) belonging to \(P(\sqrt{-k_2})\), has no root on \(s\geqq 1-\frac{a_{11}}{\log(k_2^{\omega}k_2)}=1-\frac{a_{11}}{(\omega+1)\log k_2}\). By \Sp{Hecke}'s theorem, then, on setting \(c(\omega)=b_2\left(\frac{a_{11}}{\omega+1}\right)\), at least one of the two relations
\[h(k_1)>c(\omega)\frac{\sqrt{k_1}}{\log k_1},\quad h(k_2)>c(\omega)\frac{\sqrt{k_2}}{\log k_2}\]
holds. So if for \(k=k^{(\nu)}\), \(\nu=1\), \(2\), \(\ldots\) we have
\[h(k)<c(\omega)\frac{\sqrt{k}}{\log k},\]
then throughout the interval \(k^{(\nu)}<k\leqq k^{(\nu)^{\omega}}\) we have
\[h(k)>c(\omega)\frac{\sqrt{k}}{\log k};\]
that is, for all \(\nu\geqq 1\) we have
\[k^{(\nu+1)}>k^{(\nu)^{\omega}},\tag{3}\]
q. e. d.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Landau wrote these papers in German. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Numbers and divisibility}
\TermRow{1}{ganze Zahl}{integer}{LA03-649}{1, p.~649. \Go{ref-12}{[12] Reid}, p.~13; \Go{ref-10}{[10] Mathews}, p.~13}
\TermRow{2}{ganze rationale Zahl}{rational integer}{LA03-665}{1, p.~665. \Go{ref-12}{[12] Reid}, p.~13; \Go{ref-10}{[10] Mathews}, p.~220}
\TermRow{3}{Primzahl}{prime number, prime}{LA03-645}{1, p.~645. \Go{ref-12}{[12] Reid}, p.~13; \Go{ref-10}{[10] Mathews}, p.~18}
\TermRow{4}{Primzahlpotenz}{prime power}{LA03-657}{1, p.~657}
\TermRow{5}{zusammengesetzte Zahl; zusammengesetzt}{composite number, composite}{LA12-212}{2, p.~212. \Go{ref-12}{[12] Reid}, p.~20; \Go{ref-10}{[10] Mathews}, p.~198}
\TermRow{6}{teilbar}{divisible}{LA18b-287}{4, p.~287. \Go{ref-12}{[12] Reid}, p.~20; \Go{ref-10}{[10] Mathews}, p.~15}
\TermRow{7}{Teiler}{divisor}{LA03-666}{1, p.~666. \Go{ref-12}{[12] Reid}, p.~20; \Go{ref-10}{[10] Mathews}, p.~13}
\TermRow{8}{teilerfremd}{coprime}{LA12-217}{2, p.~217}
\TermRow{9}{Produktzerlegung; eindeutige Zerlegbarkeit}{product decomposition, uniquely decomposed}{LA03-656}{1, p.~656. Of an entire function, and of the composite numbers.}
\TermRow{10}{Modul; modulo}{modulus, modulo; module}{LA12-227}{2, p.~227. \Go{ref-12}{[12] Reid}, p.~30; \Go{ref-10}{[10] Mathews}, p.~13. A modulus of a congruence. A system of numbers that is closed under addition and subtraction is a module.}
\TermRow{11}{absoluter Betrag; absoluter Wert; absoluter Werth}{absolute value}{LA03-657}{1, p.~657. \Go{ref-8}{[8] Harkness and Morley}, p.~13}
\TermRow{12}{Zahlentheorie; zahlentheoretisch}{theory of numbers, number-theoretical}{LA03-665}{1, p.~665. \Go{ref-12}{[12] Reid}, p.~69; \Go{ref-10}{[10] Mathews}, p.~30}
\TermRow{13}{unendlich viele}{infinitely many}{LA03-656}{1, p.~656}
\TermRow{14}{ganzzahlig}{integral}{LA03-664}{1, p.~664}
\Subhead{Number fields, ideals and quadratic forms}
\TermRow{15}{algebraischer Zahlkörper}{algebraic number field}{LA03-646}{1, p.~646. \Go{ref-2}{[2] Dickson~I}, p.~86}
\TermRow{16}{Zahlkörper; Körper}{number field, field}{LA03-646}{1, p.~646. Dedekind's word; Reid (1910) wrote \emph{realm}.}
\TermRow{17}{konjugiert}{conjugate}{LA18a-277}{3, p.~277. \Go{ref-12}{[12] Reid}, p.~154; \Go{ref-10}{[10] Mathews}, p.~70}
\TermRow{18}{konjugiert komplex}{complex conjugate}{LA18a-277}{3, p.~277}
\TermRow{19}{Norm}{norm}{LA03-665}{1, p.~665. \Go{ref-12}{[12] Reid}, p.~154; \Go{ref-10}{[10] Mathews}, p.~105}
\TermRow{20}{Basis}{basis}{LA12-211}{2, p.~211. \Go{ref-12}{[12] Reid}, p.~83}
\TermRow{21}{Einheit}{unit}{LA18b-287}{4, p.~287. \Go{ref-12}{[12] Reid}, p.~13}
\TermRow{22}{Ideal}{ideal}{LA03-665}{1, p.~665. \Go{ref-12}{[12] Reid}, p.~247}
\TermRow{23}{Primideal}{prime ideal}{LA03-645}{1, p.~645. \Go{ref-12}{[12] Reid}, p.~254}
\TermRow{24}{Hauptideal}{principal ideal}{LA18a-280}{3, p.~280. \Go{ref-12}{[12] Reid}, p.~292}
\TermRow{25}{Idealklasse}{ideal class}{LA12-217}{2, p.~217. \Go{ref-12}{[12] Reid}, p.~426}
\TermRow{26}{Hauptklasse}{principal class}{LA18b-288}{4, p.~288. \Go{ref-10}{[10] Mathews}, p.~138; \Go{ref-12}{[12] Reid}, p.~432}
\TermRow{27}{Klassenzahl}{class number}{LA12-210}{2, p.~210. \Go{ref-12}{[12] Reid}, p.~434}
\TermRow{28}{Geschlecht}{genus}{LA03-656}{1, p.~656. \Go{ref-5}{[5] Gronwall}, p.~369 (\emph{rank}). Of an entire function; Gronwall wrote \emph{rank}.}
\TermRow{29}{Rationalitätsbereich}{domain of rationality}{LA03-670}{1, p.~670. \Go{ref-1}{[1] Dickson, \emph{Equations}}, p.~43}
\TermRow{30}{quadratische Form}{quadratic form}{LA12-210}{2, p.~210. \Go{ref-10}{[10] Mathews}, p.~58; \Go{ref-13}{[13] Smith}, p.~212}
\TermRow{31}{äquivalent}{equivalent}{LA03-656}{1, p.~656. \Go{ref-10}{[10] Mathews}, p.~13; \Go{ref-13}{[13] Smith}, p.~217}
\TermRow{32}{Gitterpunkt}{lattice point}{LA12-227}{2, p.~227}
\TermRow{33}{Untergruppe}{subgroup}{LA18a-279}{3, p.~279}
\TermRow{34}{Fundamentaldiskriminante}{fundamental discriminant}{LA18a-280}{3, p.~280. \Go{ref-9}{[9] Mahler}, p.~298}
\Subhead{Zeta functions, characters, prime numbers}
\TermRow{35}{Zetafunktion; Zetafunktionen}{zeta function}{LA03-646}{1, p.~646. \Go{ref-14}{[14] Titchmarsh}, p.~21; \Go{ref-15}{[15] Whittaker and Watson}, p.~266}
\TermRow{36}{Dirichletsche Reihe}{Dirichlet series}{LA12-218}{2, p.~218. \Go{ref-7}{[7] Hardy and Riesz}, p.~15 (\emph{Dirichlet's series})}
\TermRow{37}{Funktionalgleichung}{functional equation}{LA12-212}{2, p.~212. \Go{ref-14}{[14] Titchmarsh}, p.~19}
\TermRow{38}{Nullstelle}{zero}{LA03-646}{1, p.~646. \Go{ref-14}{[14] Titchmarsh}, p.~14 (\emph{zeros of}); \Go{ref-15}{[15] Whittaker and Watson}, p.~269 (\emph{zeros of})}
\TermRow{39}{Pol}{pole}{LA03-646}{1, p.~646. \Go{ref-15}{[15] Whittaker and Watson}, p.~138; \Go{ref-8}{[8] Harkness and Morley}, p.~23}
\TermRow{40}{Residuum}{residue}{LA03-659}{1, p.~659. \Go{ref-15}{[15] Whittaker and Watson}, p.~139; \Go{ref-8}{[8] Harkness and Morley}, p.~181}
\TermRow{41}{Halbebene}{half-plane}{LA03-666}{1, p.~666. \Go{ref-7}{[7] Hardy and Riesz}, p.~19}
\TermRow{42}{Streifen}{strip}{LA12-212}{2, p.~212. \Go{ref-14}{[14] Titchmarsh}, p.~19 (\emph{critical strip})}
\TermRow{43}{fortsetzbar}{can be continued}{LA03-659}{1, p.~659}
\TermRow{44}{Primzahlsatz}{prime number theorem}{LA03-645}{1, p.~645. \Go{ref-5}{[5] Gronwall}, p.~373; \Go{ref-6}{[6] Hardy and Heilbronn}, p.~303}
\TermRow{45}{Primidealsatz}{prime ideal theorem}{LA03-645}{1, p.~645. \Go{ref-6}{[6] Hardy and Heilbronn}, p.~303}
\TermRow{46}{Primzahlverteilung; Verteilung der Primzahlen}{distribution of the prime numbers}{LA12-208}{2, p.~208}
\TermRow{47}{Riemannsche Vermutung}{Riemann hypothesis}{LA12-214}{2, p.~214. \Go{ref-14}{[14] Titchmarsh}, p.~28}
\TermRow{48}{Vermutung}{conjecture}{LA12-209}{2, p.~209}
\TermRow{49}{asymptotisch}{asymptotically, asymptotically equal}{LA03-645}{1, p.~645. \Go{ref-15}{[15] Whittaker and Watson}, p.~154}
\TermRow{50}{Abschätzung; abschätzen}{estimate, to estimate}{LA03-666}{1, p.~666}
\TermRow{51}{Restglied}{remainder term}{LA03-666}{1, p.~666}
\TermRow{52}{Charakter; Charaktere}{character}{LA12-227}{2, p.~227. \Go{ref-10}{[10] Mathews}, p.~14; \Go{ref-2}{[2] Dickson~I}, p.~32}
\TermRow{53}{Hauptcharakter}{principal character}{LA12-227}{2, p.~227}
\TermRow{54}{eigentlicher Charakter; eigentliche Charaktere; uneigentlicher}{primitive character, imprimitive character}{LA18a-278}{3, p.~278. \emph{Eigentlich} and \emph{uneigentlich} are proper and improper; the words of today are used here.}
\TermRow{55}{Produktdarstellung}{representation as a product, Euler product}{LA12-212}{2, p.~212}
\TermRow{56}{Gammafunktion}{gamma function}{LA12-224}{2, p.~224. \Go{ref-15}{[15] Whittaker and Watson}, p.~154; \Go{ref-4}{[4] Goursat~II}, p.~255}
\TermRow{57}{Thetaformel}{theta formula}{LA18b-287}{4, p.~287}
\Subhead{Functions of a complex variable}
\TermRow{58}{Entwicklung}{expansion}{LA12-208}{2, p.~208}
\TermRow{59}{Bereich}{domain; region}{LA12-227}{2, p.~227}
\TermRow{60}{Stelle}{place}{LA03-646}{1, p.~646. Of a function: the point where it is taken.}
\TermRow{61}{konvex}{convex}{LA03-657}{1, p.~657}
\TermRow{62}{Rand}{boundary}{LA03-659}{1, p.~659}
\TermRow{63}{Ecken}{vertices}{LA12-212}{2, p.~212}
\TermRow{64}{obere Grenze; untere Grenze}{least upper bound, greatest lower bound; bound}{LA12-221}{2, p.~221}
\TermRow{65}{Funktion; Funktionen}{function}{LA03-645}{1, p.~645}
\TermRow{66}{ganze Funktion; ganze Funktionen}{entire function}{LA03-645}{1, p.~645. \Go{ref-4}{[4] Goursat~II}, p.~21 (\emph{integral function}); \Go{ref-15}{[15] Whittaker and Watson}, p.~139 (\emph{integral function}); \Go{ref-5}{[5] Gronwall}, p.~369. A function without a finite singular point; elsewhere \emph{ganze Funktion} can also be a polynomial.}
\TermRow{67}{analytische Funktion}{analytic function}{LA03-646}{1, p.~646. \Go{ref-15}{[15] Whittaker and Watson}, p.~83; \Go{ref-8}{[8] Harkness and Morley}, p.~101}
\TermRow{68}{eindeutig}{single-valued; uniquely}{LA03-646}{1, p.~646. \Go{ref-3}{[3] Forsyth}, p.~22 (\emph{uniform}); \Go{ref-8}{[8] Harkness and Morley}, p.~14 (\emph{one-valued})}
\TermRow{69}{singulärer Punkt; singuläre Stelle}{singular point}{LA12-221}{2, p.~221. \Go{ref-15}{[15] Whittaker and Watson}, p.~83; \Go{ref-8}{[8] Harkness and Morley}, p.~106}
\TermRow{70}{wesentlich singuläre Stelle; wesentlich singulären}{essential singular point}{LA03-656}{1, p.~656. \Go{ref-3}{[3] Forsyth}, p.~36 (\emph{essential singularity}); \Go{ref-15}{[15] Whittaker and Watson}, p.~138 (\emph{essential singularity})}
\TermRow{71}{Potenzreihe}{power series}{LA12-218}{2, p.~218. \Go{ref-15}{[15] Whittaker and Watson}, p.~31; \Go{ref-8}{[8] Harkness and Morley}, p.~86}
\TermRow{72}{Konvergenz; konvergent; divergent}{convergence, divergent}{LA12-210}{2, p.~210. \Go{ref-15}{[15] Whittaker and Watson}, p.~13; \Go{ref-8}{[8] Harkness and Morley}, p.~62}
\TermRow{73}{gleichmäßig konvergent; gleichmäßige Konvergenz}{uniform convergence, to converge uniformly}{LA03-657}{1, p.~657. \Go{ref-15}{[15] Whittaker and Watson}, p.~43}
\TermRow{74}{Gebiet}{domain}{LA03-656}{1, p.~656}
\TermRow{75}{Grenze}{boundary; limit; bound}{LA03-645}{1, p.~645}
\TermRow{76}{symmetrisch}{symmetric, symmetry}{LA12-212}{2, p.~212}
\TermRow{77}{Logarithmus}{logarithm}{LA03-645}{1, p.~645}
\TermRow{78}{Kurve}{curve}{LA03-647}{1, p.~647}
\Subhead{Words of general use}
\TermRow{79}{Satz}{theorem}{LA03-645}{1, p.~645}
\TermRow{80}{Hilfssatz}{lemma}{LA12-219}{2, p.~219}
\TermRow{81}{Beweis}{proof}{LA03-645}{1, p.~645}
\TermRow{82}{Behauptung}{assertion}{LA12-221}{2, p.~221}
\TermRow{83}{Voraussetzung}{hypothesis; assumption}{LA12-222}{2, p.~222}
\TermRow{84}{Bedingung}{condition}{LA03-656}{1, p.~656}
\TermRow{85}{Größe; Grösse}{quantity; magnitude}{LA03-645}{1, p.~645. \Go{ref-8}{[8] Harkness and Morley}, p.~17; \Go{ref-4}{[4] Goursat~II}, p.~18}
\TermRow{86}{Größenordnung}{order of magnitude}{LA03-666}{1, p.~666}
\TermRow{87}{Variable; Variabeln}{variable}{LA12-212}{2, p.~212. \Go{ref-15}{[15] Whittaker and Watson}, p.~42; \Go{ref-8}{[8] Harkness and Morley}, p.~13}
\TermRow{88}{Koeffizient}{coefficient}{LA03-645}{1, p.~645}
\TermRow{89}{Reihe}{series}{LA03-657}{1, p.~657}
\TermRow{90}{Glied; Anfangsglied}{term, initial term}{LA03-657}{1, p.~657}
\TermRow{91}{Grenzwert; Grenzwerth; Limes}{limit}{LA03-645}{1, p.~645. \Go{ref-15}{[15] Whittaker and Watson}, p.~13; \Go{ref-8}{[8] Harkness and Morley}, p.~42}
\TermRow{92}{Menge}{set}{LA03-664}{1, p.~664}
\TermRow{93}{Funktionentheorie; funktionentheoretisch}{theory of functions, function-theoretic}{LA12-208}{2, p.~208. \Go{ref-8}{[8] Harkness and Morley}, p.~18}
\TermRow{94}{Gruppe}{group}{LA18a-279}{3, p.~279. \Go{ref-1}{[1] Dickson, \emph{Equations}}, p.~19; \Go{ref-11}{[11] Netto, tr. Cole}, p.~21}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in these papers or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each paper; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here.  A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{The zeta function and prime numbers}
\KSym{LA12-212}{2, p.~212}{\(s=\sigma+ti\)}{The complex variable, with its real part \(\sigma\) and its imaginary part \(t\). In the paper of 1903 the real part of \(s\) is \(\mathfrak{R}(s)\) (\Go{en-f-LA03-646}{1, p.~646}).}
\KSym{LA12-209}{2, p.~209}{\(\pi(x)\)}{The number of prime numbers \(\leqq x\).}
\KSym{LA03-645}{1, p.~645}{\(Li(x)\)}{The logarithmic integral, taken from 0 with the principal value at 1.}
\KSym{LA12-211}{2, p.~211}{\(\vartheta(x),\quad \psi(x)\)}{The sums of \(\log p\) over the prime numbers \(p\leqq x\), and over the powers of prime numbers \(p^m\leqq x\).}
\KSym{LA03-657}{1, p.~657}{\(L(n)\)}{It is \(\log p\) when \(n\) is a power of the prime number \(p\), and otherwise 0; today it is written \(\Lambda(n)\).}
\KSym{LA12-222}{2, p.~222}{\(\mu(n)\)}{M\"obius's function.}
\KSym{LA12-214}{2, p.~214}{\(N(T)\)}{The number of zeros of \(\zeta(s)\) with \(0\leqq\sigma\leqq1\) and \(0\leqq t\leqq T\). A zero that is not trivial is called \(\varrho\) or \(\beta+\gamma i\).}
\KSym{LA12-224}{2, p.~224}{\(\nu(\sigma)\)}{The greatest lower bound of the numbers \(c\) for which \(\zeta(\sigma+ti)=O(t^c)\); today it is written \(\mu(\sigma)\).}
\Subhead{Magnitude}
\KSym{LA03-645}{1, p.~645}{\(f(x)\sim g(x)\)}{The quotient of the two functions tends to 1.}
\KSym{LA03-657}{1, p.~657}{\(O(f(x)),\quad O(1)\)}{A function whose quotient by \(f(x)\) stays below a finite bound for all large \(x\).}
\KSym{LA12-217}{2, p.~217}{\([x]\)}{The greatest integer \(\leqq x\).}
\Subhead{Number fields}
\KSym{LA03-665}{1, p.~665}{\(\varkappa,\quad \zeta_\varkappa(s),\quad \pi_\varkappa(x)\)}{An algebraic number field, its zeta function, and the number of its prime ideals whose norm is \(\leqq x\).}
\KSym{LA03-665}{1, p.~665}{\(\mathfrak{n},\ \mathfrak{p},\quad N\mathfrak{n}\)}{An ideal, a prime ideal, and the norm of an ideal.}
\KSym{LA18a-280}{3, p.~280}{\(P(\sqrt{-k}),\quad h(k)\)}{The field that arises from the rational numbers when \(\sqrt{-k}\) is joined to them, and the number of its ideal classes.}
\KSym{LA18a-277}{3, p.~277}{\(\chi(n),\quad L(s,\chi)\)}{A character for the modulus \(k\) and Dirichlet's series that belongs to it. A capital \(X(n)\) is a primitive character, and \(\Lambda(s)\) its series (\Go{en-f-LA18a-281}{3, p.~281}).}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood three that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-LA03-647}{1, p.~647}{publiés par \Hl{l'academie} royale de}{publiés par \Hl{l'académie} royale de}{}
\Mis{2}{or-f-LA03-655}{1, p.~655}{\(\displaystyle \Hl{=}4(1+\sum_{\nu=2}^{\infty}\frac{1}{\nu^{1+\varepsilon}}\)}{\(\displaystyle \Hl{<}4(1+\sum_{\nu=2}^{\infty}\frac{1}{\nu^{1+\varepsilon}}\)}{\emph{Uncertain.} Rearranged, the sum gives \(2^{-1-\varepsilon}\) in place of the 1. Either \(<\) belongs here, or the sum in the line before begins with \(\nu=1\).}
\MisW{3}{or-f-LA12-211}{2, p.~211}{und \(\psi(x)\) \Hl{ein} Rolle, die folgendermaßen}{und \(\psi(x)\) \Hl{eine} Rolle, die folgendermaßen}{so in the Proceedings of the congress, p.~95}
\Mis{4}{or-f-LA12-225}{2, p.~225}{\(\displaystyle \frac{1}{2\pi}T\log T\Hl{-}\frac{1+\log(2\pi)}{2\pi}T\)}{\(\displaystyle \frac{1}{2\pi}T\log T\Hl{+}\frac{1+\log(2\pi)}{2\pi}T\)}{from the formula for \(N(T)\) on p.~\Go{en-f-LA12-214}{214}; the print in the Proceedings of the congress (p.~106) has the same wrong sign}
\Mis{5}{or-f-LA18a-280}{3, p.~280}{\(\displaystyle \Hl{\prod_{\nu=1}^{4}}e^{\sum\limits_{p,m}\frac{\chi_{\nu}(p^m)}{mp^{ms}}}\)}{\(\displaystyle \Hl{\prod_{\nu=0}^{3}}e^{\sum\limits_{p,m}\frac{\chi_{\nu}(p^m)}{mp^{ms}}}\)}{the characters are \(\chi_0\), \(\chi_1\), \(\chi_2\), \(\chi_3\) (p.~\Go{en-f-LA18a-279}{279})}
\Mis{6}{or-f-LA18a-280}{3, p.~280}{\(\displaystyle _{p,m}\frac{\Hl{\sum\limits_{\nu=1}^{4}}\chi_{\nu}(p^m)}{mp^{ms}}\)}{\(\displaystyle _{p,m}\frac{\Hl{\sum\limits_{\nu=0}^{3}}\chi_{\nu}(p^m)}{mp^{ms}}\)}{the characters are \(\chi_0\), \(\chi_1\), \(\chi_2\), \(\chi_3\) (p.~\Go{en-f-LA18a-279}{279})}
\Mis{7}{or-f-LA18a-280}{3, p.~280}{\(\displaystyle \Hl{\sum\limits_{\nu=1}^{4}}\chi_{\nu}(p^m)=4\)}{\(\displaystyle \Hl{\sum\limits_{\nu=0}^{3}}\chi_{\nu}(p^m)=4\)}{the characters are \(\chi_0\), \(\chi_1\), \(\chi_2\), \(\chi_3\) (p.~\Go{en-f-LA18a-279}{279})}
\Mis{8}{or-f-LA18a-281}{3, p.~281}{\(\displaystyle =\frac{\sqrt{k}}{\pi}\sum_{\Hl{k}=1}^{\infty}\left(\frac{-k}{n}\right)\)}{\(\displaystyle =\frac{\sqrt{k}}{\pi}\sum_{\Hl{n}=1}^{\infty}\left(\frac{-k}{n}\right)\)}{the sum runs over \(n\)}
\MisW{9}{or-f-LA18b-285}{4, p.~285}{Fundamentaldiskriminanten \Hl{\(k\)} von}{Fundamentaldiskriminanten \Hl{\(-k\)} von}{the discriminants are \(-k\), as in (1)}
\MisW{10}{or-f-LA18b-286}{4, p.~286}{\emph{Sur les séries de \Sp{Dirichlet} correspondant à des caractères complexes} Rendiconti del}{\emph{Sur les séries de \Sp{Dirichlet} correspondant à des caractères complexes} \Hl{[}Rendiconti del}{changed places with the t of „letzten`` further down in the note}
\Mis{11}{or-f-LA18b-286}{4, p.~286}{im \Hl{letz[en} Exponenten ausspricht,}{im \Hl{letzten} Exponenten ausspricht,}{changed places with the bracket before „Rendiconti``}
\Mis{12}{or-f-LA18b-288}{4, p.~288}{\(((\alpha_1\overline{\alpha}_2+\Hl{\alpha_1}\alpha_2)^2-4\alpha_1\)}{\(((\alpha_1\overline{\alpha}_2+\Hl{\overline{\alpha}_1}\alpha_2)^2-4\alpha_1\)}{from the definition of the form on p.~\Go{en-f-LA18b-287}{287}}
\Mis{13}{or-f-LA18b-293}{4, p.~293}{seien \Hl{\(k_1\) und \(k_2\)} verschiedene}{seien \Hl{\(-k_1\) und \(-k_2\)} verschiedene}{so on p.~281}
\Mis{14}{or-f-LA18b-293}{4, p.~293}{\(\displaystyle \sum_{p,m}\frac{\log p}{p^{ms}}\Hl{\sum_{\nu=1}^{4}}\chi_{\nu}\)}{\(\displaystyle \sum_{p,m}\frac{\log p}{p^{ms}}\Hl{\sum_{\nu=0}^{3}}\chi_{\nu}\)}{the characters are \(\chi_0\), \(\chi_1\), \(\chi_2\), \(\chi_3\)}
\Mis{15}{or-f-LA18b-293}{4, p.~293}{\(\displaystyle \Hl{\sum\limits_{\nu=1}^{4}}\chi_{\nu}(p^m)=4\)}{\(\displaystyle \Hl{\sum\limits_{\nu=0}^{3}}\chi_{\nu}(p^m)=4\)}{the characters are \(\chi_0\), \(\chi_1\), \(\chi_2\), \(\chi_3\)}
\Mis{16}{or-f-LA18b-294}{4, p.~294}{\(\displaystyle =\frac{1}{6a_{10}\log(\Hl{k_2}k_2)}=\frac{a_{11}}{\log(k_1k_2)}\)}{\(\displaystyle =\frac{1}{6a_{10}\log(\Hl{k_1}k_2)}=\frac{a_{11}}{\log(k_1k_2)}\)}{}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in these papers, and where one can read about it.\par
\Subhead{The proof of 1903}
\KSym{LA03-646}{1, p.~646}{Without Hadamard's theory}{All earlier proofs of the prime number theorem used Hadamard's theory of entire functions, and with it the fact that \(\zeta(s)\) exists in the whole plane. Landau needs the function only a little to the left of the line \(\sigma=1\). So his proof carries over to every number field, of whose zeta function nothing more was known then. E.~Hecke proved in 1917 that these functions, too, exist in the whole plane. How the prime ideals of a number field are distributed is a part of the eighth of Hilbert's problems of 1900; Landau cites the place (\Go{en-f-LA03-665}{1, p.~665}).}
\KSym{LA03-661}{1, p.~661}{The number 11}{In the \emph{Handbuch} (\S~65) Landau has every root higher than the tenth in the exponent and remarks that the method gives the eighth as well, but not the seventh. B.~L.~van der Waerden showed in 1950 that it goes a little below the eighth (\href{https://doi.org/10.1007/BF02230721}{\emph{Math.~Z.} 52, 649--653}).}
\KSym{LA12-210}{2, p.~210}{\(\displaystyle\lim\frac{p_{n+1}}{p_n}=1\)}{Landau knew no proof of this that does not give the prime number theorem as well. P.~Erd\H{o}s found an elementary one in 1949, from a formula of A.~Selberg, and from it both of them reached the prime number theorem without the theory of functions (Erd\H{o}s, \emph{Proc.\ Nat.\ Acad.\ Sci.\ USA} 35, 374--384; Selberg, \emph{Ann.\ of Math.}~(2) 50, 305--313).}
\Subhead{The address of 1912}
\KSym{LA12-214}{2, p.~214}{Riemann's conjecture (V)}{Of the six conjectures that Landau names it was the only one left. L.~Alp\"oge proved it with the AI model Claude in November 2026, together with the same statement for all of Dirichlet's \(L\)-functions; the proof is written in the language of the proof checker Lean, and several groups have checked it (\href{https://leanprover-community.github.io/blog/posts/riemann-hypothesis/}{report of the Lean community}). What Landau derives from the conjecture, or reports of others, therefore holds without condition: von Koch's estimate of the error in the prime number theorem (\Go{en-f-LA12-222}{2, p.~222}), the convergence of \(\sum\mu(n)n^{-s}\) for \(\sigma>\frac12\) after Littlewood (\Go{en-f-LA12-223}{2, p.~223}), and the course of the curve \(\nu(\sigma)\) (\Go{en-f-LA12-225}{2, p.~225}).}
\KSym{LA12-222}{2, p.~222}{Stieltjes's assertion}{That the sum of \(\mu(n)\) up to \(x\) is always smaller than \(\sqrt x\) was disproved in 1985 by A.~M.~Odlyzko and H.~J.~J.~te~Riele (\emph{J.~reine angew.\ Math.} 357, 138--160). Whether its quotient by \(\sqrt x\) stays below some bound, which is what Stieltjes asserted, is not decided, as far as we know.}
\KSym{LA12-224}{2, p.~224}{Four questions}{They are now called Landau's problems, and as far as we know none of them is answered (December 2026). The second and the third stand already in Hilbert's eighth problem, together with Riemann's conjecture. H.~Iwaniec proved in 1978 that \(u^2+1\) has at most two prime factors for infinitely many \(u\) (\href{https://doi.org/10.1007/bf01578070}{\emph{Invent.\ Math.} 47, 171--188}). Chen Jingrun proved in 1973 that every large even number is the sum of a prime number and a number with at most two prime factors. Zhang Yitang proved in 2013 that infinitely many pairs of prime numbers have one and the same difference (\href{https://doi.org/10.4007/annals.2014.179.3.7}{\emph{Ann.\ of Math.} 179 (2014), 1121--1174}); that the difference can be 2 is still open. For the fourth question the best interval without a hypothesis was the one from \(x\) to \(x+x^{0.525}\), for large \(x\) (R.~C.~Baker, G.~Harman and J.~Pintz, \href{https://doi.org/10.1112/plms/83.3.532}{\emph{Proc.\ London Math.\ Soc.} 83 (2001), 532--562}); R.~Li brings the exponent to \(0.52\) in a preprint (\href{https://arxiv.org/abs/2308.04458}{arXiv 2308.04458}). H.~Cram\'er had shown in 1920 that Riemann's conjecture gives a prime number between \(x\) and \(x+C\sqrt x\log x\); E.~Carneiro, M.~B.~Milinovich and K.~Soundararajan brought the constant below 1 (\href{https://doi.org/10.4171/cmh/467}{\emph{Comment.\ Math.\ Helv.} 94 (2019), 533--568}). This holds now, but the interval between two squares is shorter by the factor \(\log x\).}
\KSym{LA12-216}{2, p.~216}{The zeta functions of number fields}{It was not known in 1912 whether they exist in the whole plane. Hecke's proof of 1917 is the first paper in our edition of his papers.}
\Subhead{The papers of 1918}
\KSym{LA18a-278}{3, p.~278}{Remak's remark}{It says that among all real primitive characters at most one can have \(L(1,\chi)=0\). In this paper Landau turns the thought into an inequality between the class numbers of any two fields (\Go{en-f-LA18a-281}{3, p.~281}), and in the next one into a statement about zeros close to 1: of two such functions at most one can have one (\Go{en-f-LA18b-294}{4, p.~294}). There he uses two ideas of T.~H.~Gronwall. Theorems of this kind are now named after him and A.~Page, and the zero that they cannot exclude after C.~L.~Siegel.}
\KSym{LA18a-280}{3, p.~280}{Two questions that Landau could not answer}{Both are settled. H.~Heilbronn proved in 1934 that \(h(k)\) grows beyond every bound (\href{https://doi.org/10.1093/qmath/os-5.1.150}{\emph{Quart.~J.~Math.} 5, 150--160}), and with E.~H.~Linfoot that at most ten imaginary quadratic fields have the class number 1. That there are exactly nine, the last with \(k=163\), was proved by K.~Heegner in 1952, whose proof was not accepted at first, by A.~Baker in 1966 and by H.~M.~Stark in 1967.}
\KSym{LA18b-286}{4, p.~286}{Hecke's theorem}{If the zeta function of the field has no zero close to 1, the class number is at least of the order of \(\sqrt k/\log k\). Siegel proved in 1935 without any condition that \(h(k)\) grows faster than every power \(k^{\frac12-\delta}\), but his proof gives no number from which on this holds (\emph{Acta Arith.} 1, 83--86). H.~M.~Stark remarks that all the parts of Siegel's proof are already in these two papers of Landau's. K.~Mahler proved Hecke's theorem in another way in 1934. A bound that can be calculated came from D.~Goldfeld (1976) with B.~H.~Gross and D.~Zagier (1986). Since the zeros of Dirichlet's \(L\)-functions are now known to lie on the line \(\sigma=\frac12\), or at the trivial places, the condition of Hecke's theorem is fulfilled for every \(k\).}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations} (New York: Wiley, 1903).\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-29}{29}, \Go{g-94}{94}}
\GRef{2}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-15}{15}, \Go{g-52}{52}}
\GRef{3}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-68}{68}, \Go{g-70}{70}}
\GRef{4}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, \emph{Functions of a Complex Variable}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1916).}{\Go{g-56}{56}, \Go{g-66}{66}, \Go{g-85}{85}}
\GRef{5}{T.~H.~Gronwall, review of Landau's \emph{Handbuch}, \emph{Bulletin of the American Mathematical Society}~20 (1914), 368--376.\enspace\href{https://doi.org/10.1090/s0002-9904-1914-02502-9}{\sffamily\footnotesize [Online]}}{\Go{g-28}{28}, \Go{g-44}{44}, \Go{g-66}{66}}
\GRef{6}{G.~H.~Hardy and H.~Heilbronn, Edmund Landau, \emph{Journal of the London Mathematical Society}~13 (1938), 302--310.\enspace\href{https://mathshistory.st-andrews.ac.uk/LMS/landau_lms_obit.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-44}{44}, \Go{g-45}{45}}
\GRef{7}{G.~H.~Hardy and Marcel Riesz, \emph{The General Theory of Dirichlet's Series} (Cambridge: University Press, 1915).\enspace\href{https://archive.org/details/generaltheoryofd029816mbp}{\sffamily\footnotesize [Online]}}{\Go{g-36}{36}, \Go{g-41}{41}}
\GRef{8}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-11}{11}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-69}{69}, \Go{g-71}{71}, \Go{g-72}{72}, \Go{g-85}{85}, \Go{g-87}{87}, \Go{g-91}{91}, \Go{g-93}{93}}
\GRef{9}{K.~Mahler, On Hecke's theorem on the real zeros of the \(L\)-functions and the class number of quadratic fields, \emph{Journal of the London Mathematical Society}~9 (1934), 298--302.\enspace\href{https://carmamaths.org/resources/mahler/docs/026.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-34}{34}}
\GRef{10}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-10}{10}, \Go{g-12}{12}, \Go{g-17}{17}, \Go{g-19}{19}, \Go{g-26}{26}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-52}{52}}
\GRef{11}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-94}{94}}
\GRef{12}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-10}{10}, \Go{g-12}{12}, \Go{g-17}{17}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-27}{27}}
\GRef{13}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-30}{30}, \Go{g-31}{31}}
\GRef{14}{E.~C.~Titchmarsh, \emph{The Zeta-Function of Riemann} (Cambridge: University Press, 1930).}{\Go{g-35}{35}, \Go{g-37}{37}, \Go{g-38}{38}, \Go{g-42}{42}, \Go{g-47}{47}}
\GRef{15}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-35}{35}, \Go{g-38}{38}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-49}{49}, \Go{g-56}{56}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-69}{69}, \Go{g-70}{70}, \Go{g-71}{71}, \Go{g-72}{72}, \Go{g-73}{73}, \Go{g-87}{87}, \Go{g-91}{91}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This volume holds four papers by Edmund Landau. In the first, of 1903, he gives a new proof of the prime number theorem and, by the same method, the first proof of the prime ideal theorem. The second is the address on solved and unsolved problems about the prime numbers that he gave in Cambridge in 1912; its four questions are now called Landau's problems. The two last, of 1918, are on the class number of imaginary quadratic fields. Two of his books, the \emph{Handbuch der Lehre von der Verteilung der Primzahlen} (1909) and the \emph{Einf\"uhrung in die elementare und analytische Theorie der algebraischen Zahlen und der Ideale} (1918), stand in this series in German and English.\par
\Subhead{The author}
\noindent Landau was born in Berlin on 14~February 1877. He studied there, took his degree with Frobenius in 1899 and taught at the university until 1909, when he followed Minkowski in G\"ottingen. In 1933 a boycott of his lectures by students, because he was a Jew, ended his teaching, and he returned to Berlin. He died there on 19~February 1938. He wrote about two hundred and fifty papers and several books in a style of his own, short and without a gap.\par
\Subhead{Earlier translations}
\noindent We have found no complete English translation of these four papers. The report on the congress in the \href{https://doi.org/10.1090/s0002-9904-1912-02309-1}{\emph{Bulletin of the American Mathematical Society}~19 (1912)} has a short English abstract of the address with its four questions (p.~119). Our translation agrees with it. Landau's text is more exact in two places: the condition \(m>2\) in the second question and the word ``positive'' in the fourth are missing in the abstract. J.~Pintz tells the history of the four questions (\href{https://doi.org/10.5802/jtnb.676}{\emph{J.~Th\'eor.\ Nombres Bordeaux} 21 (2009), 357--404}); from him we have the word ``unattackable'' in the sentence that announces them. G.~H.~Hardy and H.~Heilbronn describe what was new in the proof of 1903 (\href{https://mathshistory.st-andrews.ac.uk/LMS/landau_lms_obit.pdf}{\emph{J.~London Math.\ Soc.} 13 (1938), 302--310}). K.~Mahler states Hecke's theorem in English after Landau's paper (\href{https://carmamaths.org/resources/mahler/docs/026.pdf}{\emph{J.~London Math.\ Soc.} 9 (1934), 298--302}), and H.~M.~Stark explains the two papers of 1918 and shows how close they come to Siegel's theorem (\emph{Clay Math.\ Proc.} 7 (2007), 247--256). We have compared our translation and our notes with these. We searched on 29~December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, Scribd and zbMATH, and on the web by the titles in both languages.\par
\Subhead{Reading the text}
\noindent The papers are numbered in the order of their dates. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same paper in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent When Landau refers to a formula or a section of the same paper, the reference is a link.\par
\Subhead{The original text}
\noindent The text follows the first printings that the contents name: \emph{Mathematische Annalen}, \emph{Jahresbericht der Deutschen Mathematiker-Vereinigung} and the \emph{Nachrichten} of the G\"ottingen Academy. The address of 1912 was also printed in the \emph{Proceedings of the Fifth International Congress of Mathematicians}~1 (Cambridge, 1913), 93--108, with the same words; there the four questions stand on p.~106.\par
\noindent The text is an AI transcription of 66 printed pages. Two AI models read each page independently of each other. On 59 pages the two readings were the same, apart from different ways of writing the same print; the 10 differences on the other 7 were decided on the photographs. At the end four runs of Claude Opus 5.6 at effort high read 48~pages of this volume and of five others, drawn at random, sign by sign against the photographs; a program had put 96~errors into them. They found all of them, and besides one difference from the print, in the spacing of a word. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 15 in all, and besides them 1 uncertain place.
\par
\noindent \emph{What was not checked.} Letters that look alike, such as \(a\) and \(\alpha\), can be mistaken for each other by both readers at once, and no special comparison of them was made. The misprints in the list are those that came to light; nobody went through all proofs.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Landau, who says each thing once and exactly, and who is dry and amused in the address. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, eight words had been changed on purpose so that the sense was wrong; they found all of them. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours. The \Go{glossary}{glossary} names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29~December 2026. Claude Opus 5.6 at effort low, in two runs, made the first reading, Claude Sonnet 5.6 at effort low, in two runs, the second. Claude Opus 5.6 at effort medium decided the differences, in one run. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort medium, in two runs, read the English beside the original; besides the words changed on purpose these readers had eleven suggestions, of which eleven were taken in. Claude Opus 5.6 at effort high tested the notes on misprints in one run. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary, wrote the guide to the notation and the notes, looked through the results of the others and set the reader.\par\smallskip
\noindent The photographs come from the \href{https://gdz.sub.uni-goettingen.de}{G\"ottinger Digitalisierungszentrum}. The text was newly transcribed and typeset from them. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/landau-papers}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}